\documentclass[11pt,a4paper]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[utf8]{inputenc}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{graphicx,booktabs,array,microtype,needspace}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.16}
\usetikzlibrary{calc,arrows.meta}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Partial and fused Gromov-Wasserstein distances between merge trees: sharp interleaving bounds and blind spots},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\GW}{\operatorname{GW}}
\newcommand{\LCA}{\operatorname{LCA}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\anc}{\operatorname{anc}}
\newcommand{\Leb}{\operatorname{Leb}}
\newcommand{\capm}{\operatorname{cap}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\dm}[1]{\boldsymbol{\delta}_{#1}}
\begin{document}

\newcommand{\pFGW}{\operatorname{pFGW}}
\newcommand{\Cm}{\mathcal C_m}

\title[Partial fused Gromov--Wasserstein distances of merge trees]{Partial and fused Gromov--Wasserstein distances between merge trees:\\ sharp interleaving bounds and blind spots}

\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}

\date{December 10, 2026}


\begin{abstract}
We determine how partial fused Gromov--Wasserstein energies control the interleaving distance between merge trees. For least-common-ancestor height kernels, we prove sharp retained-leaf-mass bounds, including unequal capacities and unequal leaf masses. Arbitrary descendant-mass profiles on compact real-tree cores yield exact deficit-dependent power-energy inverse moduli. Explicit rays minimize energy simultaneously for all admitted monotone losses. The length-profile modulus is sharp for finite atomic samples with coordinate features and is attained by length-dominating measures on compact cores. For normalized functions, the zero-energy distance supremum is one half at or below the critical-node mass threshold; normalized compact-core trees with unique minima never attain it. Above the threshold, shortest-path energies with coordinates separate generic interval merge trees, although an explicit compression family rules out every uniform inverse modulus. Calibrated height features restore inverse estimates with an optimal energy-conversion constant for every positive power. When the feature moment is at least the structural moment and the latter is at least one, we also obtain the exact mixed-moment energy envelope. For arbitrary finite samples, and for Borel plans, zero partial shortest-path energy means transport along a partial isometry of sufficient capacity; rootings of a fixed compact core are classified by the orbits of its isometry group, and plans of small energy admit explicit heavy-support and root-defect certificates. All sharpness and instability claims follow from explicit constructions.
\end{abstract}

\maketitle
\markboth{PARTIAL FUSED GROMOV--WASSERSTEIN DISTANCES}{PARTIAL FUSED GROMOV--WASSERSTEIN DISTANCES}
\tableofcontents

\section{Introduction}
\label{sec:p5-introduction}

Merge trees record how connected components of sublevel sets appear and merge. Their interleaving distance measures the compatibility of this evolution under a common shift of height. Li et al.~\cite{li2025} introduced a partial fused Gromov--Wasserstein model for tracking such trees: a node distribution carries mass, a kernel records structural information, and node features record additional information such as spatial coordinates or heights. Transporting only a prescribed fraction of the mass permits features to appear and disappear. Their work includes a forward stability theorem for full transport on a common finite complex~\cite[Section~V, Theorem~2 and Corollary~1]{li2025}.

We study the inverse question: what does a small partial fused energy imply about the interleaving distance of the entire trees? Discarded mass can remove precisely the part of a tree that would certify a large distance. A path-distance kernel has a further limitation: it forgets absolute height. The answer must therefore depend on the distribution of mass, the amount discarded, and the information retained by the features.

The transport model is established. Fused comparison comes from Vayer et al.~\cite{vayer2020}, and partial Wasserstein and Gromov--Wasserstein formulations from Chapel, Alaya and Gasso~\cite{chapel2020}. Chhoa et al.~\cite[Theorem~3.4, Corollary~3.7 and Definition~3.12]{chhoa2026} analyze retained-marginal formulations and the failure of separation for partial GW, while Bai et al.~\cite[equation~(10) and Theorem~3.1]{baiFused2025} treat fused mass-constrained and penalized formulations. These general facts are taken from the cited works. The results below concern the quantitative recovery of the merge-tree interleaving distance: exact thresholds, extremal geometric realizations, sharp deficit-dependent profile moduli, and sharp recovery of height information from features. Each main theorem is compared with the earlier result that it extends in Table~\ref{tab:p5-compare}.

\subsection{Setting and conventions}
\label{subsec:p5-brief}

Initially $T,G$ are finite geometric merge trees, with continuous heights $h_T,h_G$ and upper rays. Finite sample sets $I\subseteq T$, $J\subseteq G$ contain every leaf; probability vectors $p,r$ prescribe their masses. Write $L(T)$ for the leaf set and $d_T$ for the intrinsic path metric, with the corresponding notation on $G$. The notation $x\vee z$ means the least common ancestor. The least-common-ancestor (LCA) kernels and shortest-path (SP) kernels are
\[
 U_{ii'}=h_T(i\vee i'),\quad V_{jj'}=h_G(j\vee j'),\qquad
 S^T_{ii'}=d_T(i,i'),\quad S^G_{jj'}=d_G(j,j').
\]
Diagonal LCA entries are retained, so $U_{ii}=h_T(i)$. A partial plan $C\in\mathcal C_m(p,r)$ is a nonnegative matrix with row sums at most $p$, column sums at most $r$, and total mass $m\in(0,1]$. A loss $\varphi:[0,\infty)\to[0,\infty)$ is finite valued, nondecreasing, and satisfies $\varphi(0)=0$; continuity is not assumed. For a nonnegative feature cost $A$ and $0<\alpha\le1$, put
\begin{align*}
 E_\varphi(C)&=\sum_{i,i',j,j'}
       \varphi(|U_{ii'}-V_{jj'}|)C_{ij}C_{i'j'},\\
 E^\alpha_{\varphi,A}(C)&=\alpha E_\varphi(C)
       +(1-\alpha)m\sum_{i,j}A_{ij}C_{ij}.
\end{align*}
For $q>0$, write $E_q=E_{t\mapsto t^q}$, $E^\alpha_{q,A}=E^\alpha_{t\mapsto t^q,A}$, and $\pFGW_{\alpha,m,q}=\min_C E^\alpha_{t\mapsto t^q,A}(C)$. This is a raw energy, with neither a $q$th root nor the exterior factor $1/2$ used in the full GW convention. The factor $m$ in the feature term agrees exactly with~\cite[equation~(11)]{li2025}. For fixed $m$, a convention using a onefold feature integral is a scalar multiple of this convention after reparameterizing the fusion weight; the convention matters if $m$ varies.

We write $t_+=\max(t,0)$ for a real number $t$, $D=d_I(T,G)$, and $\delta=1-m$ for the \emph{mass deficit}. The plain letter $\delta$ always denotes this deficit; the unit point mass at $x$ is written $\dm{x}$. The minimum prescribed leaf mass is $\eta$. A relation $R$ covers every leaf when each leaf appears in a pair of $R$; its distortion is $\rho(R)=\max_{(i,j),(i',j')\in R}|U_{ii'}-V_{jj'}|$, the pairs with $(i,j)=(i',j')$ included. The notation $d_B$ denotes the bottleneck distance of elder-rule persistence diagrams, including the essential interval. Coordinate features use squared distances between prescribed sample positions in a common Euclidean space. A critical-node sample consists of the leaves, merge branch points, and the designated point at the global maximum of the function; if that point is already a branch point, it is counted only once.

For the multiscale statements we allow compact rooted real-tree cores, possibly with infinitely many branches, and arbitrary Borel probabilities on the entire trees. The upper rays may carry unbounded measure support. The kernels become $U(x,z)=h_T(x\vee z)$ and $V(y,w)=h_G(y\vee w)$. Plans and energies have their integral meanings, and the optimal value is an infimum. The notation $E^{\alpha,\mathrm{SP}}_{q,A}$ means the same fused power energy with the SP kernel, and $\pFGW^{\mathrm{SP}}_{\alpha,m,q}$ is its infimum over admissible partial plans. At scale $s>0$, the length erasure $T_s$ consists of points having a descendant at least $s$ below them. Its leaf set is finite. The descendant fiber of $v\in L(T_s)$ is $T_{\preceq v}=\{x:x\preceq v\}$, where $x\preceq v$ means that $v$ is an ancestor of $x$. The number $\eta(s)$ is the minimum prescribed mass of such a fiber in either tree; $\widehat\eta_C(s)$ is its counterpart for the actual marginals of a plan. Section~\ref{sec:p5-setting} gives the complete definitions and the exact full-plan inputs.

\subsection{Main results}
\label{subsec:p5-main}

The five theorems of this subsection are stated in the notation just introduced. Each is followed by the place where it is proved and by the earlier result that it extends; Table~\ref{tab:p5-compare} collects these comparisons, and Figures~\ref{fig:p5-half} and~\ref{fig:p5-modulus} illustrate Theorems~\ref{thm:p5-B}, \ref{thm:p5-C} and~\ref{thm:p5-D}.

\begin{introtheorem}[The exact finite leaf-mass threshold]
\label{thm:p5-A}
For probability capacities, the LCA kernel and every partial plan,
\[
 \alpha(\eta-\delta)_+^2\varphi(D)\le E^\alpha_{\varphi,A}(C).
\]
If $\eta>\delta$, the support of the plan contains a leaf-covering relation $R$ with
\[
 D\le\rho(R),\qquad(\eta-\delta)^2\varphi(\rho(R))\le E_\varphi(C),
\]
and, for every $q>0$,
\[
 D\le\alpha^{-1/q}(\eta-\delta)^{-2/q}
                         \pFGW_{\alpha,m,q}^{1/q}.
\]
The coefficient and threshold are sharp. Equality families are realized by increasing piecewise-linear interval functions with coordinate features. At or below the threshold there are zero-energy pairs at arbitrarily large interleaving distance. The comparison also holds for finite geometric trees with arbitrary Borel measures, provided the minimum leaf atom mass is positive.

More generally, let the capacities have total masses $M_T,M_G>0$ and minimum leaf atoms $\eta_T,\eta_G$, and let $0<m\le\min(M_T,M_G)$. With
\[
 \kappa_{\rm leaf}=\min\{(\eta_T-(M_T-m))_+,
                   (\eta_G-(M_G-m))_+\},
\]
the exact universal coefficient is $\kappa_{\rm leaf}^2$:
$\alpha\kappa_{\rm leaf}^2\varphi(D)\le E^\alpha_{\varphi,A}(C)$.
For every permitted set of these scalar data, finitely sampled rays with $A=0$ attain equality at every $D>0$.
\end{introtheorem}

The finite proof is Theorem~\ref{thm:p5-partial-comparison}, the equality family is Proposition~\ref{prop:p5-equality}, and the Borel statement is Corollary~\ref{cor:p5-borel-leaf}. Theorem~\ref{thm:p5-A} extends the full-transport leaf comparisons of~\cite[Proposition~3.1 and Theorem~B]{compII} and~\cite[Theorem~4.1]{compIII}, which are the case $m=1$ without feature term, to every partial plan and every fused cost; the inequality is obtained by normalizing the plan and applying those results. For the tracking model of~\cite{li2025}, in which only forward stability at full transport is available~\cite[Section~V]{li2025}, it is an inverse bound at every transported mass above the threshold. The new content is the effective mass $\eta-\delta$, the equality family, and the proof that the condition $\eta>\delta$ cannot be weakened: the failure of separation of partial Gromov--Wasserstein distances, known in general from~\cite{chhoa2026}, occurs for the interleaving distance exactly when $m\le1-\eta$. Proposition~\ref{prop:p5-unequal-leaf-sharp} gives the exact unequal-capacity coefficient and an equality construction for independently prescribed leaf masses. Unequal total capacities are already part of general partial transport~\cite[Definition~3.12]{chhoa2026}; the assertion here is the sharp tree-interleaving constant for those capacities.

\begin{introtheorem}[The sharp normalized blind distance]
\label{thm:p5-B}
Fix an integer $n\ge3$, $0<\alpha\le1$ and $q>0$. Consider onto piecewise-linear functions $[0,1]\to[0,1]$ with $n$ critical nodes in each merge tree, uniform critical-node weights, and coordinate features. For the LCA kernel,
\[
 \sup\{d_I(T_f,T_g):\pFGW_{\alpha,m,q}(T_f,T_g)=0\}
 =\begin{cases}
 1/2,&0<m\le1-1/n,\\
 0,&1-1/n<m\le1.
 \end{cases}
\]
For the SP kernel the supremum is also $1/2$ for $0<m\le1-1/n$. Below the threshold, examples with distinct critical values differ only by raising one minimum at its fixed coordinate and have $d_B=d_I\to1/2$. For every even $n=2k+2\ge4$, deleting a minimum and its adjacent saddle gives a zero-energy pair with $n$ and $n-2$ nodes whenever $m\le1-2/n$, again with $d_B=d_I\to1/2$. These zero-energy constructions work for both LCA and SP kernels. For functions onto a common interval $[c_0,c_1]$ all these values are multiplied by $c_1-c_0$. For SP, separate vertical-translation and equal-range re-rooting examples show that no inverse modulus vanishing at zero is valid on the class of all finite merge trees at any transported mass, even with normalized ranges in the re-rooting example.
\end{introtheorem}

The sharp upper bound and families are Lemma~\ref{lem:p5-normalized-upper}, Proposition~\ref{prop:p5-normalized-half}, and Corollary~\ref{cor:p5-normalized-supremum}; the SP obstructions are Proposition~\ref{prop:p5-sp-blind}. Figure~\ref{fig:p5-half} shows the LCA extremal family and step function. Proposition~\ref{prop:p5-ray-radius} proves that $1/2$ is not attained when both normalized compact-core trees have unique minimum points, in particular when their critical values are distinct. For $n=2$ every normalized tree in this class is a ray and the interleaving distance is always zero. Partial Gromov--Wasserstein distances are known not to separate~\cite{chhoa2026}; Theorem~\ref{thm:p5-B} determines the exact size of this degeneracy for merge trees with a fixed number of nodes and spatial features. It strengthens the attenuation under full transport described in~\cite[Remark~7]{pegoraroSecchi2026} and established in~\cite{compII}, and it extends the translation blindness of the SP kernel~\cite[Proposition~12.1]{compII} to every transported mass and to pairs with the same range.

There is a finer distinction for interval functions. If their local extrema are isolated and have pairwise distinct values, all critical nodes are sampled, and $0<\alpha<1$, Theorem~\ref{thm:p5-generic-sp} proves that the same zero-energy step function holds for SP. Thus coordinate features recover exact separation above the threshold in that class. Nevertheless, Corollary~\ref{cor:p5-generic-sp-no-modulus} gives four-node pairs with $d_I=1/10$ and optimal SP fused energies tending to zero, even above the threshold. Exact separation therefore does not supply a uniform inverse modulus. For odd node counts the same zero-energy step function also holds for pure SP: the metric identifies the unique degree-two root. For even counts, a four-node interval counterexample shows why coordinates cannot in general be omitted. Proposition~\ref{prop:p5-nonuniform-zero} gives the exact moved-leaf and branch-deletion thresholds for nonuniform weights.

\begin{introtheorem}[Exact partial moduli from arbitrary descendant profiles]
\label{thm:p5-C}
For compact-core merge trees and every finite nonnegative Borel plan,
\[
 \widehat\eta_C(s)^2\varphi((D-s)_+)\le E_\varphi(C).
\]
For probability capacities, every partial plan of mass $m$ has $\widehat\eta_C(s)\ge(\eta(s)-\delta)_+$. Fix $s_0>0$ and any function $\psi:(0,s_0]\to[0,1]$ with $\eta(s)\ge \psi(s)$. Define
\[
 \widehat\psi(u)=\sup_{0<s\le s_0,\ s<u}\psi(s)\quad(u>0),
 \qquad \widehat\psi(u)=0\quad(u\le0).
\]
Then the exact universal power-energy lower bound is
\[
 E_q(C)\ge\mathcal F_{q,\psi,m}(D)
 :=q\int_0^D t^{q-1}(\widehat\psi(D-t)-\delta)_+^2\,dt.
\]
Measured rays attain this bound and the underlying tail inequalities simultaneously for every $q>0$ and every admitted monotone loss. If
$\tau=\inf\{s\in(0,s_0]:\psi(s)>\delta\}<\infty$, then $\mathcal F_{q,\psi,m}$ vanishes exactly on $[0,\tau]$ and is continuous and strictly increasing thereafter. The inverse of its restriction to $[\tau,\infty)$ is the optimal inverse modulus, with value $\tau$ at energy zero. If the defining set is empty, arbitrarily large distances occur at zero energy. Nonnegative feature costs give the same bound with the fused energy divided by $\alpha$.
\end{introtheorem}

This is Theorems~\ref{thm:p5-multiscale} and~\ref{p5gen:exact-profile}, with Corollary~\ref{p5gen:fused-profile}. Neither monotonicity nor measurability is required of the prescribed function $\psi$: its strict envelope $\widehat\psi$ is automatically nondecreasing, hence measurable. For $m=1$ the first inequality is the multiscale theorem~\cite[Theorem~6.5]{compIII}, and $\mathcal F_{q,\psi,1}$ is the exact full-mass profile modulus of~\cite[Theorems~7.2 and~7.4]{compIII}, where the profile is denoted~$b$. The new content is the dependence on the deficit: the activation scale $\tau$, below which zero energy carries no information; the modulus $\mathcal F_{q,\psi,m}$, exact at every transported mass; an extremal plan that is optimal simultaneously for all monotone losses and removes the lowest quantiles of the source profile; and the essential-supremum endpoint of Corollary~\ref{p5gen:infinity}. When the two capacities have different masses or separately prescribed lower profiles, Proposition~\ref{prop:p5-separate-profiles} first takes the strict envelope on each side and then takes the minimum of the two retained masses. This can give a strictly stronger bound than forming a common lower profile before regularization. Joint sharpness for two independently prescribed unequal profiles is not claimed.

\begin{introtheorem}[Sharp length-profile modulus]
\label{thm:p5-D}
For finite cores of total lengths $\Lambda_T,\Lambda_G>0$, sample every core vertex and optionally further edge points. Give each nonroot sample the length to its next sampled ancestor, divided by total core length, and give the root weight zero. Put $\Lambda=\max(\Lambda_T,\Lambda_G)>0$. Then
\[
 E_q(C)\ge\mathcal F_{\Lambda,m,q}(D),\qquad
 \mathcal F_{\Lambda,m,q}(D)=q\int_0^D t^{q-1}
       \bigl(\min((D-t)/\Lambda,1)-\delta\bigr)_+^2\,dt.
\]
This global lower envelope is optimal at every $D$, as an infimum over finite sampled trees, even with squared coordinate features of piecewise-linear interval functions. For
$E_q(C)\le2m^{q+2}\Lambda^q/((q+1)(q+2))$, one has $D\le\Lambda$ and
\[
 D\le\delta\Lambda+
 \left(\frac{(q+1)(q+2)}2\right)^{1/(q+2)}
 \Lambda^{2/(q+2)}E_q(C)^{1/(q+2)}.
\]
The coefficient and exponent are optimal in this sampling class. The additive coefficient one remains optimal when only critical nodes are sampled. The conclusions hold for the optimal fused value after dividing it by $\alpha$; an explicit global inverse is given in Proposition~\ref{p5gen:length-formula}.

The same modulus holds on compact cores of finite positive length for probability measures whose mass on every descendant set is at least the normalized length of that set. This includes normalized length measure, downward redistributions of it, and mixtures. In this larger class the global lower envelope is attained exactly at every $D$, with $A=0$.
\end{introtheorem}

The lower bound is Theorem~\ref{thm:p5-length}. Theorem~\ref{p5gen:atomic-sharp} proves pointwise and inverse-budget sharpness using finite samples with an explicit convergence error. Proposition~\ref{p5gen:critical-one} proves the critical-node additive sharpness. Figure~\ref{fig:p5-modulus} shows the modulus for three values of $m$. At $m=1$ the local constant agrees with the linear-profile constant of~\cite[Corollary~7.6]{compIII}, whose optimality was proved in~\cite[Proposition~7.9]{compIII} within the class of non-atomic measures. Theorem~\ref{thm:p5-D} proves the optimality within the more restrictive class of atomic length-weight samples, which is the class used in computations, and with spatial coordinate features; it adds the closed global formula, valid beyond the local regime, and the additive term $\delta\Lambda$, which is the exact price of the discarded mass. The elementary power formula is local; its energy cutoff depends on $m$, and the global inverse is used beyond that cutoff. Proposition~\ref{prop:p5-continuum-length} proves the extension to length-dominating measures and its exact attainment; Figure~\ref{fig:p5-descendant-length} displays its mass redistribution and trimming construction. The arbitrary-profile theory of Theorem~\ref{thm:p5-C} supplies the common comparison, while the length argument verifies its geometric hypothesis for this enlarged class.

\begin{introtheorem}[Sharp recovery from height features]
\label{thm:p5-E}
Let $q>0$, $0<\alpha<1$, $c_h>0$, and $\varepsilon_h\ge0$. For a finite nonnegative Borel plan of positive mass, assume
\[
 A(x,y)\ge c_h(|h_T(x)-h_G(y)|-\varepsilon_h)_+^q
 \quad\text{almost everywhere for that plan}.
\]
Put $\beta_h=(1-\alpha)c_h$ and
\[
 \mathcal K_{q,\alpha,c_h}=
 \begin{cases}
 \max\{2^{-q}/\alpha,\,2^{1-q}/\beta_h\},&0<q\le1,\\[2mm]
 \bigl(2^{-q/(q-1)}\alpha^{-1/(q-1)}
                   +\beta_h^{-1/(q-1)}\bigr)^{q-1},&q>1.
 \end{cases}
\]
Then
\[
 \int (|U-V|-\varepsilon_h)_+^q\,d(C\otimes C)
 \le\mathcal K_{q,\alpha,c_h}E^{\alpha,\mathrm{SP}}_{q,A}(C).
\]
The constant is optimal, already on finite trees. Thus, at every scale with positive actual fiber mass,
\[
 D\le s+\varepsilon_h+
 \mathcal K_{q,\alpha,c_h}^{1/q}\widehat\eta_C(s)^{-2/q}
          E^{\alpha,\mathrm{SP}}_{q,A}(C)^{1/q}.
\]
For finite geometric trees, the analogous leaf bound omits $s$ and uses the actual minimum leaf atom. For partial plans these masses can be replaced by their prescribed values minus $\delta$, whenever positive.
\end{introtheorem}

This is Theorem~\ref{prop:p5-height-features} and Corollary~\ref{cor:p5-height-inverse}. The SP kernel is the one used in the tracking model of~\cite{li2025}; by~\cite[Proposition~12.1]{compII} and Proposition~\ref{prop:p5-sp-blind} it admits no inverse bound by itself, and spatial coordinates alone do not supply a uniform inverse modulus. Theorem~\ref{thm:p5-E} shows that a height feature does, with the optimal constant for every $q>0$. Sharpness refers to the conversion of energies. It does not by itself establish the smallest coefficient in the composed interleaving inequality. The tolerance coefficient one is sharp. Proposition~\ref{prop:p5-height-higher-moment} also determines the exact energy envelope when the height-feature moment $r_h$ satisfies $r_h\ge q\ge1$. Under the higher-moment calibration
$A\ge c_h(|h_T-h_G|-\varepsilon_h)_+^{r_h}$, for
$E_{\rm n}\ge0$ and $\beta_h=(1-\alpha)c_h$, define
\[
 \mathcal Q_{q,r_h,\alpha,\beta_h}(E_{\rm n})
 =\max_{0\le u_h\le(E_{\rm n}/\beta_h)^{1/r_h}}
 \left\{u_h+\frac12
 \left(\frac{E_{\rm n}-\beta_hu_h^{r_h}}{\alpha}\right)^{1/q}\right\}.
\]
At total plan mass $m>0$ and fused SP energy budget $\overline E$, the exact supremum of the tolerated LCA power energy
$\int(|U-V|-\varepsilon_h)_+^q\,d(C\otimes C)$ is
$m^2\mathcal Q_{q,r_h,\alpha,\beta_h}(\overline E/m^2)^q$.
The proof gives finite stars meeting the prescribed budget at every stage of the extremal sequence. Figure~\ref{fig:p5-height-budget} compares the exact envelope with the bound obtained by allocating the entire energy separately to both terms. Remark~\ref{rem:p5-height-integrated} also quantifies imperfect calibration through an explicit residual. The energy conversions hold for arbitrary measurable kernels satisfying the defining algebraic identity; the interleaving consequences still require merge trees.

\emph{The zero set of the SP kernel.} Section~\ref{sec:partial-root-fibres} complements Theorems~\ref{thm:p5-A}--\ref{thm:p5-E} for the SP kernel. Theorem~\ref{thm:partial-isometry-fibre} shows that a partial SP plan has zero energy exactly when it is carried by a partial isometry of the samples whose capacity is at least the transported mass, for every loss positive on $(0,\infty)$, and proves the analogous statement for Borel plans. Theorem~\ref{thm:multifurcating-root-orbits} shows that two rootings of one compact core are isomorphic exactly when the roots lie in one orbit of its isometry group, so that pure SP cannot distinguish the other rootings at any mass (Corollary~\ref{cor:pure-sp-root-blind-all-masses}). Theorems~\ref{thm:heavy-support-stability} and~\ref{thm:root-defect-certificate} turn this description into explicit lower bounds for the SP and fused energies of non-isomorphic trees. These results contain the SP obstructions of~\cite[Proposition~12.1]{compII} and Proposition~\ref{prop:p5-sp-blind} as special cases, and for SP kernels of merge trees they identify exactly the pairs at zero partial value, whose existence makes partial Gromov--Wasserstein distances non-separating~\cite{chhoa2026}.

\begin{table}[ht]
\centering
\small
\caption{The main results and the earlier results that they extend.}
\label{tab:p5-compare}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.085\linewidth}>{\raggedright\arraybackslash}p{0.355\linewidth}>{\raggedright\arraybackslash}p{0.48\linewidth}@{}}
\toprule
Result & Earlier result & What is added\\
\midrule
Thm.~\ref{thm:p5-A} & Leaf comparison at full transport: \cite[Prop.~3.1, Thm.~B]{compII}, \cite[Thm.~4.1]{compIII}. Forward stability only: \cite[Sect.~V]{li2025}. & Every partial plan; exact effective mass and threshold; unequal capacities and leaf masses, with equality constructions.\\[2pt]
Thm.~\ref{thm:p5-B} & Non-separation of partial GW: \cite{chhoa2026}. Attenuation at full transport: \cite[Rem.~7]{pegoraroSecchi2026}, \cite{compII}. SP translation blindness: \cite[Prop.~12.1]{compII}. & Exact threshold and half-range supremum; nonattainment with unique minima; generic SP separation and failure of a uniform inverse modulus.\\[2pt]
Thm.~\ref{thm:p5-C} & Multiscale comparison and exact profile moduli at full transport: \cite[Thms.~6.5, 7.2, 7.4]{compIII}. & Exact deficit-dependent modulus and activation scale; all monotone losses; separate envelopes and unequal capacities; supremum endpoint.\\[2pt]
Thm.~\ref{thm:p5-D} & Linear-profile constant and its optimality for non-atomic measures: \cite[Cor.~7.6, Prop.~7.9]{compIII}. & Atomic sharpness with coordinates; global formula; sharp critical-node additive term; exact attainment for length-dominating measures.\\[2pt]
Thm.~\ref{thm:p5-E} & SP objective without inverse bound: \cite{li2025}; fused and partial models: \cite{vayer2020,baiFused2025}. & Optimal conversion for every $q>0$; exact mixed-moment envelope for $r_h\ge q\ge1$; tolerance and calibration residuals.\\[2pt]
Sect.~\ref{sec:partial-root-fibres} & Non-separation of partial GW: \cite{chhoa2026}. SP translation blindness: \cite[Prop.~12.1]{compII}. & Exact zero set of partial SP problems, finite and Borel; rootings classified by isometry orbits; root-defect lower bounds.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof strategy and relation to previous work}
\label{subsec:p5-method}
\label{subsec:p5-relation}

The \hyperref[fig:p5-dependencies]{dependency diagram} of this subsection shows how the statements are assembled; the paragraphs that follow describe the methods in the same order. There are two inputs, the full-plan comparisons of~\cite{compII,compIII} recalled as Theorems~\ref{thm:p5-import-II} and~\ref{thm:p5-import-III} and proved in Appendix~\ref{app:p5-foundations}. Theorem~\ref{thm:p5-A} combines the first of them with the mass-deficit lemma, and Theorem~\ref{thm:p5-C} does the same with the second at every scale. The other three theorems are built on these two. Theorem~\ref{thm:p5-B} uses the leaf-mass comparison only above the threshold, to show that the zero-energy constructions of Section~\ref{sec:p5-blind} stop there. Theorem~\ref{thm:p5-E} first converts path energies into LCA energies and then applies both comparisons. Theorem~\ref{thm:p5-D} is the case of Theorem~\ref{thm:p5-C} in which the profile is supplied by edge lengths. Every sharpness statement needs the exact interleaving distance of its extremal examples, and these distances come from the elementary bounds of Section~\ref{sec:p5-blind}; the starred boxes record this.

A plan of mass $m$ is a full coupling of its own marginals after division by $m$. Its product measure scales by $m^2$, and each actual leaf or descendant-fiber mass scales by $m$. These factors cancel in the full-plan inverse inequalities of~\cite{compII,compIII}. The prescribed-to-actual change is the elementary mass-deficit identity. This establishes the inequalities for every plan, including a nonoptimal one. Exact thresholds require separate constructions, which we supply.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=0.975cm,y=1cm,
  res/.style={draw=black!65, rounded corners=1.5pt, fill=black!4, align=center,
              font=\fontsize{7}{8.4}\selectfont, text width=2.25cm, inner sep=2pt, minimum height=0.78cm},
  wide/.style={res, text width=2.85cm},
  inp/.style={res, fill=black!18},
  frm/.style={draw=black!55, rounded corners=4pt, line width=0.5pt},
  ttl/.style={fill=white, inner sep=2pt, font=\fontsize{7.5}{9}\selectfont\bfseries},
  arr/.style={-{Stealth[length=1.6mm,width=1.2mm]}, line width=0.5pt, draw=black!85}]
% frames: one for each main theorem
\draw[frm] (0,-0.95) rectangle (5.5,-5.05);
\draw[frm] (5.9,-0.95) rectangle (9.3,-5.05);
\draw[frm] (9.7,-0.95) rectangle (15.2,-5.05);
\draw[frm] (0,-5.7) rectangle (5.5,-11.15);
\draw[frm] (9.7,-5.7) rectangle (15.2,-8.5);
\node[ttl, anchor=east] at (5.3,-0.95) {Theorem~\ref{thm:p5-A} (Section~\ref{sec:p5-partial})};
\node[ttl] at (7.6,-0.95) {Theorem~\ref{thm:p5-E} (Section~\ref{sec:p5-height})};
\node[ttl, anchor=east] at (15.0,-0.95) {Theorem~\ref{thm:p5-C} (Section~\ref{sec:p5-multiscale})};
\node[ttl, anchor=west] at (0.2,-5.7) {Theorem~\ref{thm:p5-B} (Section~\ref{sec:p5-blind})};
\node[ttl] at (12.45,-8.5) {Theorem~\ref{thm:p5-D} (Section~\ref{sec:p5-length})};
% foundations
\node[inp, text width=5.2cm] (F) at (7.6,0.05) {Appendix~\ref{app:p5-foundations}: Lemmas~\ref{app:p5-cover}, \ref{app:p5-leafmaps}, \ref{app:p5-selection}\\ weighted coverage, leaf maps, selection};
% Theorem A
\node[inp] (I1) at (1.4,-1.75) {Thm~\ref{thm:p5-import-II}, from~\cite{compII}\\ leaf masses, $m{=}1$};
\node[res] (N31) at (4.1,-1.75) {Lemma~\ref{lem:p5-deficit}\\ mass deficit};
\node[res] (N32) at (4.1,-3.05) {Thm~\ref{thm:p5-partial-comparison}, Cor.~\ref{cor:p5-borel-leaf}\\ partial fused bound};
\node[res] (N34) at (1.4,-4.35) {Prop.~\ref{prop:p5-equality}\\ two rays: equality};
\node[res] (N36) at (4.1,-4.35) {Prop.~\ref{prop:p5-unequal-leaf-sharp}\\ unequal capacities};
% Theorem E
\node[wide] (N51) at (7.6,-1.75) {Thm~\ref{prop:p5-height-features}, Prop.~\ref{prop:p5-height-higher-moment}\\ sharp conversion of SP energies};
\node[wide] (N52) at (7.6,-3.05) {Cor.~\ref{cor:p5-height-inverse}\\ inverse estimates};
\node[wide] (N53) at (7.6,-4.35) {Prop.~\ref{prop:p5-height-endpoints}$^{\star}$\\ necessity of the hypotheses};
% Theorem C
\node[inp] (I2) at (11.1,-1.75) {Thm~\ref{thm:p5-import-III}, from~\cite{compIII}\\ fiber masses, $m{=}1$};
\node[res] (N61) at (11.1,-3.05) {Thm~\ref{thm:p5-multiscale}, Cor.~\ref{cor:p5-integrated}\\ multiscale bound};
\node[res] (N63) at (13.8,-3.05) {Cor.~\ref{cor:p5-blind-radius}, Prop.~\ref{prop:p5-separate-profiles}\\ blind radius,\\ unequal masses};
\node[res] (N64) at (11.1,-4.35) {Thm~\ref{p5gen:exact-profile}$^{\star}$\\ exact modulus};
\node[res] (N65) at (13.8,-4.35) {Cors~\ref{p5gen:infinity}, \ref{p5gen:fused-profile}\\ $q{=}\infty$; fused energy};
% Theorem B
\node[res] (N41) at (1.4,-6.5) {Lemmas~\ref{lem:p5-protected}, \ref{lem:p5-normalized-upper}\\ lower bounds for $d_I$};
\node[res] (N410) at (4.1,-6.5) {Prop.~\ref{prop:p5-ray-radius}\\ distance to a ray};
\node[res] (N42) at (1.4,-7.8) {Props~\ref{prop:p5-uniform-blind}, \ref{prop:p5-realization}, \ref{prop:p5-nonuniform-zero}\\ zero-energy pairs};
\node[res] (N46) at (4.1,-7.8) {Prop.~\ref{prop:p5-normalized-half}\\ pairs with $d_I{\to}1/2$};
\node[res] (N48) at (1.4,-9.1) {Prop.~\ref{prop:p5-sp-blind}$^{\star}$\\ SP blind spots};
\node[res] (N47) at (4.1,-9.1) {Cors~\ref{cor:p5-uniform-iff}, \ref{cor:p5-normalized-supremum}\\ exact range of $m$};
\node[res] (N412) at (1.4,-10.4) {Cor.~\ref{cor:p5-generic-sp-no-modulus}\\ no uniform modulus};
\node[res] (N411) at (4.1,-10.4) {Thm~\ref{thm:p5-generic-sp}$^{\star}$\\ SP separation};
% Theorem D
\node[res] (N73) at (11.1,-6.5) {Lemma~\ref{lem:p5-length-profile}, Prop.~\ref{p5gen:length-formula},\\ Thm~\ref{thm:p5-length}\\ length modulus};
\node[res] (N74) at (13.8,-6.5) {Prop.~\ref{prop:p5-continuum-length}$^{\star}$, Cor.~\ref{p5gen:length-infinity}$^{\star}$\\ continuum; $q{=}\infty$};
\node[res] (N79) at (11.1,-7.8) {Thm~\ref{p5gen:atomic-sharp}$^{\star}$\\ atomic sharpness};
\node[res] (N77) at (13.8,-7.8) {Props~\ref{prop:p5-additive-exact}$^{\star}$, \ref{prop:p5-critical-half}, \ref{p5gen:critical-one}$^{\star}$\\ additive term $\delta\Lambda$};
% arrows: X -> Y when X is used in the proof of Y
\draw[arr] (F.west) -| (I1.north);
\draw[arr] (F.east) -| (I2.north);
\draw[arr] (I1.south east) -- (N32.north west);
\draw[arr] (N31) -- (N32);
\draw[arr] (N32) -- (N36);
\draw[arr] (N34) -- (N36);
\draw[arr] (N51) -- (N52);
\draw[arr] (N32) -- (N52);
\fill[black!85] (5.6,-3.05) circle (1.1pt);
\draw[arr] (5.6,-3.05) |- (N47.east);
\draw[arr] (N61) -- (N52);
\draw[arr] (I2) -- (N61);
\draw[arr] (N61) -- (N63);
\draw[arr] (N61) -- (N64);
\draw[arr] (N64) -- (N65);
\draw[arr] (N64) -- (N73);
\draw[arr] (N65) -- (N74);
\draw[arr] (N73) -- (N74);
\draw[arr] (N73) -- (N79);
\draw[arr] (N41) -- (N410);
\draw[arr] (N41) -- (N42);
\draw[arr] (N41.south east) -- (N46.north west);
\draw[arr] (N42.south east) -- (N47.north west);
\draw[arr] (N46) -- (N47);
\draw[arr] (N47) -- (N411);
\draw[arr, preaction={draw=white, line width=2.4pt}] (N31.east) -- (5.8,-1.75) -- (5.8,-9.75) -- (4.6,-9.75) -- (4.6,-9.75 |- N411.north);
\draw[arr] (N42.west) -- (-0.2,-7.8) -- (-0.2,-11.4) -- (14.55,-11.4) -- (14.55,-11.4 |- N77.south);
\draw[arr] (N411) -- (N412);
% legend
\node[anchor=north west, align=flush left, font=\fontsize{7}{8.6}\selectfont, text width=3.25cm, inner sep=1pt] at (5.95,-5.8)
 {$X\longrightarrow Y$: the statement $X$ is used in the proof of $Y$.\\[3pt]
  Shaded: full-plan comparison, proved in Appendix~\ref{app:p5-foundations}.\\[3pt]
  $\star$: the interleaving distances of the examples are computed with Lemmas~\ref{lem:p5-protected} and~\ref{lem:p5-normalized-upper} or Proposition~\ref{prop:p5-ray-radius}.};
\end{tikzpicture}
\par\medskip
\begin{minipage}{0.94\linewidth}\small
\phantomsection\label{fig:p5-dependencies}%
\textsc{Dependency diagram.} Logical structure of the proofs. Each frame contains the statements that make up the theorem named on its border. Arrows that follow by composition are omitted, and so are the remarks. The arrows also include the mass-deficit lemma in the proof of Theorem~\ref{thm:p5-generic-sp} and Proposition~\ref{prop:p5-uniform-blind} in the proof of Proposition~\ref{prop:p5-critical-half}.
\end{minipage}
\end{figure}

The integrated profile theorem uses indicator losses to bound every distortion tail. Its extremizer is a pair of rays whose source distribution has the prescribed strict-envelope cumulative distribution. Keeping its upper $m$-quantiles realizes all tail lower bounds at once. For length weights, finite left-endpoint samples approximate that distribution with an explicit cumulative-distribution error. Matching a source saddle to a target minimum at the same height and coordinate establishes the critical-node additive obstruction. The normalized half-range examples instead isolate a long persistence interval while transporting all other critical nodes.

For SP energies, the identity
\[
 2(U(x,z)-V(y,w))=S^T(x,z)-S^G(y,w)
     +h_T(x)-h_G(y)+h_T(z)-h_G(w)
\]
separates structural and height discrepancies. Subadditivity handles $0<q\le1$; weighted H\"older handles $q>1$. Finite stars and re-rooted segments prove the sharp constants. For generic interval functions, zero coordinate cost first identifies every retained critical point; metric betweenness and the order of extrema then recover the root. This explains exact SP separation above the all-node threshold. Compressing the critical coordinates destroys any uniform quantitative version, whereas calibrated height costs retain direct control of height discrepancies.

LCA measure-network representations of merge trees appear in Curry et al.~\cite[Section~5.2 of arXiv v5]{curry2022}. Kernel-distribution comparisons belong to the broader GW theory of M\'emoli~\cite{memoli2011} and Chowdhury and M\'emoli~\cite{chowdhury2019}. The finite leaf-map characterization used in the reported computations is due to~\cite[Lemma~4.1]{pinedaLeaf2026} and is reproved with attribution in~\cite[Theorem~4.1]{compII}; practical interleaving algorithms are developed in~\cite{sea2026}. Algebraic stability of persistence diagrams~\cite{bauerLesnick2015} gives $d_B\le d_I$; it is quoted for comparison only, because every interleaving and bottleneck distance of the examples is computed directly. The lower bounds for the interleaving distance come from three elementary facts, proved in Lemmas~\ref{lem:p5-protected} and~\ref{lem:p5-normalized-upper}: an interleaving cannot lower the minimum height by more than its parameter, it sends an isolated leaf near a leaf, and it cannot identify two points before their own tree does. The cited results are used with their stated hypotheses, and the sharpness statements are proved by the explicit families described above.

\subsection{Organization}
\label{subsec:p5-organization}

Section~\ref{sec:p5-setting} fixes all geometric and measure conventions and states the two imported full-plan comparisons. Section~\ref{sec:p5-partial} proves the leaf-mass threshold. Section~\ref{sec:p5-blind} gives blind pairs and the sharp normalized supremum. Section~\ref{sec:p5-height} proves the height-feature conversion. Section~\ref{sec:p5-multiscale} develops the exact partial profile theory, and Section~\ref{sec:p5-length} proves the length-weight formulas and sharpness results. Section~\ref{sec:partial-root-fibres} gives the exact classification of zero-energy partial SP plans, the classification of rootings by isometry orbits, and quantitative heavy-support and root-defect certificates. Section~\ref{sec:p5-computation} reports the exact finite-instance checks and the solver experiments, and Section~\ref{sec:p5-code} describes the code. Section~\ref{sec:p5-discussion} contains the conclusions and the questions that remain open. Appendix~\ref{app:p5-foundations} gives complete proofs of both full-plan inputs.

\section{Merge trees, kernels and partial plans}
\label{sec:p5-setting}

This section fixes the trees, the samples and their weights, the partial plans and the fused energies, and states the two results of~\cite{compII,compIII} on which the comparisons rest. The conventions for merge trees and interleavings are those of~\cite[Section~2]{compII}.

\subsection{Merge trees and the interleaving distance}
\label{subsec:p5-trees}

The geometric objects and the distance are recalled first, together with the elementary order notation.

A finite merge tree is the geometric realization of a finite rooted tree with an unbounded upward ray attached at its root, with a continuous height function that increases strictly towards the ray and tends to $+\infty$ along it; each edge is parametrized by height, so its metric length equals its height increase; vertices with one child may be suppressed, and sampled interior points are allowed. We write $x\preceq z$ when $z$ lies on the rootward path of $x$, $x\vee z$ for the least common ancestor, $x^{\uparrow s}$ for the ancestor of $x$ at height $h(x)+s$, $\anc_T(x,\theta)=x^{\uparrow(\theta-h_T(x))}$ for the ancestor of $x$ at the absolute height $\theta\ge h_T(x)$, and $L(T)$ for the finite set of leaves. For a leaf $b$ and an ancestor $w$ of $b$, the half-open segment from $b$ to $w$ is $[b,w)=\{b^{\uparrow t}:0\le t<h_T(w)-h_T(b)\}$. Two facts are used repeatedly. If $x$ and $z$ have a common ancestor of height at most $\theta$, then
\begin{equation}
 \anc_T(x,\theta)=\anc_T(z,\theta),
 \label{eq:p5-common-height}
\end{equation}
because both points are the ancestor of that common ancestor at height $\theta$~\cite[Lemma~2.1]{compII}. The intrinsic path distance is
\[
 d_T(x,z)=2h_T(x\vee z)-h_T(x)-h_T(z).
\]
An ancestor-preserving map $F:T\to G$ that raises heights by a constant $e$ is $1$-Lipschitz. Indeed, $F(x\vee z)$ is a common ancestor of $Fx$ and $Fz$, and therefore
\begin{align*}
 d_G(Fx,Fz)&\le 2h_G(F(x\vee z))-h_G(Fx)-h_G(Fz)\\
 &=2(h_T(x\vee z)+e)-(h_T(x)+e)-(h_T(z)+e)=d_T(x,z).
\end{align*}
In particular such a map is continuous; this is the elementary observation of~\cite[Lemma~3.3]{compII}. Such a map also commutes with upward shifts: for $t\ge0$ the point $F(x^{\uparrow t})$ is an ancestor of $F(x)$ of height $h_T(x)+t+e=h_G(Fx)+t$, and a point has only one ancestor at each height, so
\begin{equation}
 F\bigl(x^{\uparrow t}\bigr)=F(x)^{\uparrow t}\qquad(x\in T,\ t\ge0).
 \label{eq:p5-shift-commute}
\end{equation}
The finite part of $T$, that is, the realization of the finite rooted tree without the attached ray, is its core, and its total length is denoted by $\Lambda_T$.

For $\varepsilon\ge0$, an $\varepsilon$-interleaving of $T$ and $G$ is a pair of continuous ancestor-preserving maps $F:T\to G$, $B:G\to T$ with $h_G(Fx)=h_T(x)+\varepsilon$, $h_T(By)=h_G(y)+\varepsilon$, $BF(x)=x^{\uparrow2\varepsilon}$ and $FB(y)=y^{\uparrow2\varepsilon}$. The interleaving distance $d_I(T,G)$ is the infimum of such $\varepsilon$; it is finite and attained~\cite[Section~4]{compII}. 

For the continuous piecewise-linear functions $f$ on compact connected intervals or finite trees used below, the merge tree $T_f$ records the connected components of the sublevel sets $\{f\le t\}$, ordered by inclusion as $t$ increases. Thus the points of $T_f$ of height $\theta$ are the connected components of $\{f\le\theta\}$, and $T_f$ has exactly one point of height $\theta$ precisely when this sublevel set is nonempty and connected. In every function construction below these components are intervals or connected subtrees, so the resulting finite tree is described explicitly. Its \emph{critical-node sample} consists of the local minima that create components, the merge saddles, and the designated point of the upper ray at the global maximum of $f$. A boundary maximum that neither merges components nor attains the global maximum is not sampled. This is the convention used for the finite examples and agrees with the node model in~\cite[Section~III-A]{li2025}. When a node has more than one representative in the function domain, a representative is chosen before assigning a spatial feature; our explicit examples have unambiguous representatives for every sampled node.

For these finite trees, the elder-rule persistence diagram has a pair $(b,d)$ for each component born at a minimum of height $b$ that merges into an older component at height $d$, together with an essential pair $(b_0,\infty)$ for the oldest component. Ties, when present, can be resolved by a fixed ordering. The bottleneck distance $d_B$ is the infimum over matchings, with diagonal points of unlimited multiplicity allowed, of the largest $\ell^\infty$ matching cost. A finite pair $(b,d)$ has diagonal cost $(d-b)/2$; two essential pairs have cost equal to their birth difference, and an essential pair cannot be matched to a finite pair at finite cost. An $\varepsilon$-interleaving induces one of the corresponding zero-dimensional persistence modules, so algebraic stability~\cite{bauerLesnick2015} gives $d_B\le d_I$. This inequality is recorded for comparison only: no proof below depends on it, since in every example both distances are computed directly.

\subsection{Samples, kernels and weights}
\label{subsec:p5-kernels}

Transport acts on finite samples of the trees, equipped with kernels and probability vectors; the two kernels and the two weightings compared below are introduced here.

Let $I\subseteq T$ and $J\subseteq G$ be finite sets of points containing every leaf. The LCA (cophenetic) kernels are
\[
 U_{ii'}=h_T(i\vee i'),\qquad V_{jj'}=h_G(j\vee j')\qquad(i,i'\in I,\ j,j'\in J),
\]
including the diagonal entries $U_{ii}=h_T(i)$ and $V_{jj}=h_G(j)$. The SP kernels are $S^T_{ii'}=d_T(i,i')$ and $S^G_{jj'}=d_G(j,j')$. Let $p=(p_i)_{i\in I}$ and $r=(r_j)_{j\in J}$ be probability vectors, and put
\[
 \eta=\min\bigl(\{p_i:i\in L(T)\}\cup\{r_j:j\in L(G)\}\bigr)\in[0,1].
\]
A coordinate feature is a pair of prescribed maps $\xi_T:I\to\mathbb E$ and $\xi_G:J\to\mathbb E$ into the same Euclidean space $\mathbb E$, with norm $\|\cdot\|$; the coordinate cost used in the examples is $A_{ij}=\|\xi_T(i)-\xi_G(j)\|^2$. For trees arising from a function whose domain is contained in $\mathbb E$, the chosen representatives supply these coordinates. Thus identifying two samples by coordinate means exactly that their feature cost is zero.

\emph{Uniform weights} give every sample the same probability. \emph{Length weights} require $0<\Lambda_T<\infty$ and a finite set $I$ contained in the core and containing every core vertex, including its root; additional samples may subdivide core edges but do not lie strictly above the core root: each $x\in I$ other than the root carries
\[
 p_x=\frac{h_T(x^+)-h_T(x)}{\Lambda_T},
\]
where $x^+$ is the first sample strictly above $x$ on its rootward path, and the root carries $p=0$. The half-open segments $[x,x^+)$ partition the core minus its root, so these numbers sum to one. Length weights on $G$ are defined in the same way.

\subsection{Partial plans and fused energies}
\label{subsec:p5-energies}

The objective of partial fused transport is now defined for an arbitrary monotone loss, together with its behavior under rescaling of a plan.

For $0<m\le1$ let
\[
 \Cm(p,r)=\Bigl\{C\in[0,\infty)^{I\times J}:\ \sum_jC_{ij}\le p_i,\ \sum_iC_{ij}\le r_j,\ \sum_{i,j}C_{ij}=m\Bigr\}.
\]
It is nonempty, since it contains $m\,p\otimes r$, and compact. For $m=1$ the inequalities are equalities, because their sums agree, so $\mathcal C_1(p,r)$ is the set of couplings of $p$ and $r$. For an arbitrary nonnegative matrix $C$ write
\[
 \widehat p_i=\sum_jC_{ij},\qquad \widehat r_j=\sum_iC_{ij},\qquad M(C)=\sum_{i,j}C_{ij}
\]
for its actual marginals and its mass. Its support is $\supp C=\{(i,j):C_{ij}>0\}$.

A \emph{loss} is a finite-valued nondecreasing function $\varphi:[0,\infty)\to[0,\infty)$ with $\varphi(0)=0$; no continuity is required. A \emph{feature cost} is a nonnegative matrix $A=(A_{ij})$. With the LCA kernels, the structure energy and the fused energy of $C$ are
\begin{align*}
 E_\varphi(C)&=\sum_{i,i'}\sum_{j,j'}\varphi\bigl(|U_{ii'}-V_{jj'}|\bigr)\,C_{ij}C_{i'j'},\\
 E^\alpha_{\varphi,A}(C)&=\sum_{i,i'}\sum_{j,j'}\bigl[(1-\alpha)A_{ij}+\alpha\,\varphi\bigl(|U_{ii'}-V_{jj'}|\bigr)\bigr]C_{ij}C_{i'j'}\\
 &=(1-\alpha)\,M(C)\sum_{i,j}A_{ij}C_{ij}+\alpha E_\varphi(C),
\end{align*}
for $0<\alpha\le1$. Write $E_q=E_{t\mapsto t^q}$ and
\[
 \pFGW_{\alpha,m,q}=\min_{C\in\Cm(p,r)}E^\alpha_{t\mapsto t^q,A}(C)\qquad(0<q<\infty),
\]
the minimum of a continuous function on a nonempty compact set. The same definitions with the SP kernels in place of $U,V$ give the SP versions. With $q=2$, the SP kernel, uniform weights on critical nodes and $A_{ij}$ the squared Euclidean distance between the coordinates of the critical points, this is the raw objective of Li et al.~\cite[Sections~IV-A and~IV-B]{li2025}, who use $\alpha=0.1$ or $\alpha=0.4$. The raw value carries neither the exterior factor $\frac12$ nor the root $1/q$ of the full distance $\GW_q=\frac12(\min_{C\in\mathcal C_1(p,r)}E_q(C))^{1/q}$. We use the literature's term ``distance'' for this objective without asserting the metric axioms: partial transport can have zero value on distinct merge trees, as the examples below show.

For comparison with a convention in which the feature term is the single sum $\sum_{i,j}A_{ij}C_{ij}$, without the factor $m$, the reparameterization at fixed $m$ is explicit. Put $z_m=\alpha+(1-\alpha)m>0$ and $\alpha_m=\alpha/z_m\in(0,1]$. For every plan $C$ of mass $m$,
\[
 \alpha E_q(C)+(1-\alpha)m\sum_{i,j}A_{ij}C_{ij}
 =z_m\Bigl[\alpha_m E_q(C)+(1-\alpha_m)\sum_{i,j}A_{ij}C_{ij}\Bigr],
\]
because $z_m\alpha_m=\alpha$ and $z_m(1-\alpha_m)=z_m-\alpha=(1-\alpha)m$.

The feature term is nonnegative, so
\begin{equation}
 \alpha E_\varphi(C)\le E^\alpha_{\varphi,A}(C)\qquad\text{for every }C\ge0.
 \label{eq:p5-feature-drop}
\end{equation}
Rescaling a plan multiplies both terms by the square of the factor: for $0<t\le1$ and $C\in\Cm(p,r)$ the matrix $tC$ has row sums $t\widehat p_i\le p_i$, column sums $t\widehat r_j\le r_j$ and mass $tm$, so $tC\in\mathcal C_{tm}(p,r)$, and $E^\alpha_{\varphi,A}(tC)=t^2E^\alpha_{\varphi,A}(C)$ because every term of the double sum contains two entries of the plan. Taking $t=m'/m$ and a minimizer $C$ of mass $m$ gives
\begin{equation}
 \pFGW_{\alpha,m',q}\le(m'/m)^2\,\pFGW_{\alpha,m,q}\qquad(0<m'\le m\le1),
 \label{eq:p5-monotone-mass}
\end{equation}
that is, $m\mapsto\pFGW_{\alpha,m,q}/m^2$ is nondecreasing. In particular $\pFGW_{\alpha,m,q}$ is nondecreasing in $m$, which is the monotonicity on which an elbow rule for choosing $m$ relies.

\subsection{Compact cores and Borel plans}
\label{subsec:p5-borel}

The multiscale results admit a larger geometric and measure class. A \emph{real tree} is a metric space in which any two points are joined by a unique arc and that arc is isometric to a real interval. Let $K_T$ be a compact real tree with metric $d_T$, a distinguished root $\omega_T$ and root height $H_T\in\mathbb R$. Give $x\in K_T$ the height
\[
 h_T(x)=H_T-d_T(x,\omega_T),
\]
and attach an upward ray with heights $[H_T,\infty)$ at $\omega_T$. The resulting object is a \emph{compact-core merge tree}. The analogous notation applies to $G$. Finite merge trees are included. The compact core may have infinitely many leaves and branches; no finite total length is assumed outside the length-weight section. The ancestor order, LCA, upward shifts, path-metric formula, and interleaving definition are unchanged. The kernels on the whole trees are
\begin{gather*}
 U(x,z)=h_T(x\vee z),\qquad V(y,w)=h_G(y\vee w),\\
 S^T(x,z)=d_T(x,z),\qquad S^G(y,w)=d_G(y,w).
\end{gather*}
They are continuous, since $U(x,z)=(d_T(x,z)+h_T(x)+h_T(z))/2$ and the corresponding identity holds for $V$.

Every point has a descendant leaf: minimize height on its nonempty compact descendant set in the core. Put $h_T^{\min}=\min_{K_T}h_T$ and $h_G^{\min}=\min_{K_G}h_G$. The number
\[
 e_{\rm geom}=\max\{0,H_G-h_T^{\min},H_T-h_G^{\min}\}
\]
is an interleaving upper bound. Send each $x\in T$ to the point of the upper ray of $G$ at height $h_T(x)+e_{\rm geom}$, and each $y\in G$ to the point of the upper ray of $T$ at height $h_G(y)+e_{\rm geom}$. The requested heights are at least the corresponding root heights. Both maps preserve ancestors, are continuous by the preceding Lipschitz calculation, and their composites are the unique ancestors at height increased by $2e_{\rm geom}$. Thus $d_I(T,G)\le e_{\rm geom}<\infty$. We do not need an attainment assertion for this more general class.

Let $\mu,\nu$ be Borel probability measures on the whole trees. They may be atomic, non-atomic, or mixed, and their support on the upper rays need not be bounded. A partial Borel plan of mass $m\in(0,1]$ is a nonnegative finite Borel measure $C$ on $T\times G$ such that its marginals
\[
 \widehat\mu(Z)=C(Z\times G),\qquad
 \widehat\nu(Z')=C(T\times Z')
\]
satisfy $\widehat\mu\le\mu$, $\widehat\nu\le\nu$, and $M(C)=C(T\times G)=m$. Here $Z\subseteq T$ and $Z'\subseteq G$ are Borel sets, and domination means the inequality on every Borel set. Denote the set of these plans by $\mathcal C_m(\mu,\nu)$; it contains $m\mu\otimes\nu$. For a finite measure, its support is the set of points every open neighborhood of which has positive measure. The pushforward $Q_\#\sigma$ of a measure $\sigma$ by a measurable map $Q$ is the measure $Z\mapsto\sigma(Q^{-1}(Z))$, and $\Leb$ denotes Lebesgue measure on the real line.

Write
\[
 \Delta((x,y),(z,w))=|U(x,z)-V(y,w)|.
\]
For a finite-valued nonnegative Borel feature cost $A:T\times G\to[0,\infty)$, the integral versions of the energies are
\begin{align*}
 E_\varphi(C)&=\int_{(T\times G)^2}\varphi(\Delta)\,d(C\otimes C),\\
 E^\alpha_{\varphi,A}(C)&=\int_{(T\times G)^2}
    [\alpha\varphi(\Delta)+(1-\alpha)A(x,y)]\,dC(x,y)\,dC(z,w)\\
 &=\alpha E_\varphi(C)+(1-\alpha)M(C)\int_{T\times G}A\,dC.
\end{align*}
A monotone finite-valued loss is Borel measurable. These nonnegative integrals are therefore defined, possibly equal to $+\infty$. In the expanded formula the convention $0\cdot(+\infty)=0$ agrees with the defining nonnegative integrand, in particular when $\alpha=1$. For $C=0$ set both energies to zero. The notation $E_q$ again means $\varphi(t)=t^q$, and $E^\alpha_{q,A}$ abbreviates $E^\alpha_{t\mapsto t^q,A}$. The SP versions use $|S^T(x,z)-S^G(y,w)|$ in place of $\Delta$. The finite definitions are recovered by taking $\mu=\sum_i p_i\dm{i}$, $\nu=\sum_jr_j\dm{j}$ and $C=\sum_{i,j}C_{ij}\dm{(i,j)}$, where $\dm{x}$ is the unit point mass at $x$.

In the Borel setting define $\pFGW_{\alpha,m,q}$ by an \emph{infimum} over $\mathcal C_m(\mu,\nu)$. No attainment hypothesis or continuity of $A$ is needed in the comparisons below. If every plan obeys $L\le E^\alpha_{q,A}(C)$, then $L\le\inf_C E^\alpha_{q,A}(C)$ by the defining property of an infimum. Finite sample problems retain their minimum because their objective is continuous on a compact polytope. This distinction prevents an unjustified compactness argument for arbitrary Borel feature costs.

For $M(C)>0$, normalization gives exactly
\begin{equation}
 \pi=C/M(C),\qquad \pi\otimes\pi=M(C)^{-2}(C\otimes C),\qquad
 E_\varphi(\pi)=M(C)^{-2}E_\varphi(C).
 \label{eq:p5-borel-normalization}
\end{equation}
This homogeneity, and the retained-marginal viewpoint, are standard partial-transport ingredients~\cite{chhoa2026,baiFused2025}; our inverse estimates use them together with the geometric full-plan comparisons stated next.

\subsection{Two imported comparisons}
\label{subsec:p5-imported}

The proofs below reduce partial plans to full couplings and then use two comparison theorems, which are stated here in the form needed.

A relation $R\subseteq I\times J$ covers every leaf if each leaf of $T$ and each leaf of $G$ occurs in a pair of $R$; its cophenetic distortion is $\rho(R)=\max_{(i,j),(i',j')\in R}|U_{ii'}-V_{jj'}|$, the pairs with $(i,j)=(i',j')$ included. For every such relation $d_I(T,G)\le\rho(R)$, with explicit interleaving maps~\cite[Lemma~3.6]{compII}; see also Lemma~\ref{app:p5-leafmaps}.

\begin{theorem}[{\cite[Proposition~3.1 and inequality~(8.1)]{compII}}]
\label{thm:p5-import-II}
Let $\pi$ be a coupling of probability vectors $\bar p,\bar r$ on $I,J$ whose leaf entries are all at least $\bar\eta>0$. For every loss $\varphi$ there is a relation $R\subseteq\supp\pi$ covering every leaf with $d_I(T,G)\le\rho(R)$ and
\[
 \bar\eta^{\,2}\varphi\bigl(\rho(R)\bigr)\le\sum_{i,i'}\sum_{j,j'}\varphi\bigl(|U_{ii'}-V_{jj'}|\bigr)\pi_{ij}\pi_{i'j'}.
\]
\end{theorem}

The same statement holds for finite geometric trees and arbitrary Borel probability measures on their edges and upper rays, with $\bar\eta$ the minimum of their leaf atom masses and the right side the integral $E_\varphi(\pi)$; the relation is then a finite subset of the measure support. This is~\cite[Theorem~4.1]{compIII}. In particular neither compact measure support nor finite atomic support is required for the leaf comparison. We use this Borel version only when every geometric leaf has positive atom mass.

For a compact-core merge tree and $s>0$, its length erasure is
\[
 T_s=\{v\in T:\text{some }x\preceq v\text{ satisfies }h_T(v)-h_T(x)\ge s\}.
\]
It is an ancestor-closed finite merge tree with a nonempty finite leaf set~\cite[Lemma~5.1]{compIII}. The compactness reason for finiteness is useful: choose a descendant witness at depth at least $s$ for each erased leaf. Distinct erased leaves $v,w$ are incomparable. If $x_v\preceq v$ and $x_w\preceq w$ are their witnesses, their joins agree with $v\vee w$, and
\[
 d_T(x_v,x_w)=2h_T(v\vee w)-h_T(x_v)-h_T(x_w)
 \ge(h_T(v)-h_T(x_v))+(h_T(w)-h_T(x_w))\ge2s.
\]
The witnesses can be chosen in the compact core. A finite cover of that core by open balls of radius $s$ contains at most one witness in each ball, since two points in the same ball have distance strictly less than $2s$. Thus the leaf set is finite. Closure of $T_s$ follows by taking a convergent subsequence of core witnesses. Every point of $T_s$ has a minimal descendant in its compact truncated core, so the finitely many leaves generate its finite part.

Every $v\in L(T_s)$ is exactly $s$ above a lowest descendant. The lowest descendant exists by compactness. Its depth is at least $s$ by the definition of erasure; if it were larger, a point slightly below $v$ on the path to it would still have a witness at depth at least $s$, contradicting minimality of $v$ in $T_s$. Define the descendant fibers by
\[
 T_{\preceq v}=\{x\in T:x\preceq v\},\qquad
 G_{\preceq v'}=\{y\in G:y\preceq v'\}.
\]
They are closed Borel sets: $x\preceq v$ is equivalent to
$d_T(x,v)=h_T(v)-h_T(x)$, an equality of continuous functions. Fibers belonging to different erased leaves of the same tree are disjoint, because ancestors of one point are totally ordered.

For nonnegative finite Borel measures $\sigma$ on $T$ and $\sigma'$ on $G$, put
\begin{equation}
 \eta_{\sigma,\sigma'}(s)=\min\Bigl(
 \{\sigma(T_{\preceq v}):v\in L(T_s)\}
 \cup\{\sigma'(G_{\preceq v'}):v'\in L(G_s)\}\Bigr).
 \label{eq:p5-fiber-definition}
\end{equation}
The minimum is over a finite nonempty set. Write $\eta(s)=\eta_{\mu,\nu}(s)$ for the prescribed measures and $\widehat\eta_C(s)=\eta_{\widehat\mu,\widehat\nu}(s)$ for the actual marginals of a plan. For finite vectors $p',r'$, the notation $\eta_{p',r'}$ refers to the corresponding atomic measures; for example $\sigma(T_{\preceq v})=\sum_{i\in I\cap T_{\preceq v}}p'_i$.

\begin{theorem}[{\cite[Theorem~6.5]{compIII}}]
\label{thm:p5-import-III}
Let $T,G$ have compact real-tree cores and upper rays. Let $\pi$ be a full coupling of arbitrary Borel probability measures $\bar\mu,\bar\nu$ on the whole trees. For every $s>0$ and every finite-valued nonnegative nondecreasing loss $\varphi$ with $\varphi(0)=0$,
\[
 \eta_{\bar\mu,\bar\nu}(s)^2\,
 \varphi\bigl((d_I(T,G)-s)_+\bigr)\le E_\varphi(\pi).
\]
Infinite energy is allowed. The statement does not assume positive mass at individual leaves, finite branching of the original trees, or compact measure support.
\end{theorem}

Theorems~\ref{thm:p5-import-II} and~\ref{thm:p5-import-III} are the only full-plan inputs. Their geometric proofs are reproduced with attribution in Appendix~\ref{app:p5-foundations}, including the finite-cover integrality argument, exact Borel selection, and all maps and return inequalities. Every normalization, deficit estimate, extremal construction, and inverse step used for the partial problem is proved below. No optimality of the full coupling is required.

\subsection{Summary of notation}
\label{subsec:p5-notation}

Table~\ref{tab:p5-notation} lists the symbols that are used in more than one section, with the place where each is defined. Letters introduced inside a statement or a proof, such as the parameters of an example, are local to it.

\begin{table}[!htbp]
\centering
\footnotesize
\caption{Notation used throughout.}
\label{tab:p5-notation}
\begin{tabular}{@{}p{0.27\linewidth}p{0.66\linewidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
$T,G$; $h_T,h_G$; $d_T,d_G$ & merge trees, their heights and path metrics (Sections~\ref{subsec:p5-trees}, \ref{subsec:p5-borel})\\
$x\preceq z$, $x\vee z$, $x^{\uparrow s}$, $\anc_T(x,\theta)$ & ancestor order, least common ancestor, upward shift, ancestor at height $\theta$\\
$L(T)$; $w_b$, $\ell_b$ & leaf set; first branching above a leaf $b$ and its branch length (Section~\ref{subsec:p5-protected})\\
$d_I$, $d_B$; $D$ & interleaving and bottleneck distances; $D=d_I(T,G)$\\
$U,V$; $S^T,S^G$ & LCA and SP kernels\\
$p,r$; $\mu,\nu$ & prescribed weights and Borel capacities; probabilities unless stated otherwise\\
$M_T,M_G$; $\eta_T,\eta_G$; $\kappa_{\rm leaf}$ & total capacities, least leaf atoms, and least guaranteed retained leaf mass (Proposition~\ref{prop:p5-unequal-leaf-sharp})\\
$m$, $\delta=1-m$ & transported mass; deficit $\delta$ for probability capacities\\
$\Cm(p,r)$, $\mathcal C_m(\mu,\nu)$ & partial plans of mass $m$\\
$\widehat p,\widehat r$; $\widehat\mu,\widehat\nu$; $M(C)$ & actual marginals and mass of a plan $C$\\
$\varphi$; $A$; $\alpha$ & loss, feature cost, structure weight\\
$E_\varphi$, $E^\alpha_{\varphi,A}$, $E_q$, $\pFGW_{\alpha,m,q}$ & structure energy, fused energy, power energy, optimal value\\
$\Delta$; $\Delta_\infty(C)$ & discrepancy $|U-V|$ of two pairs; its essential supremum (Section~\ref{subsec:p5-exact-profiles})\\
$R$, $\rho(R)$ & relation between samples and its distortion\\
$\eta$; $\eta(s)$; $\widehat\eta_C(s)$ & least leaf mass; least prescribed and least actual fiber mass at scale $s$\\
$\eta_{\rm all}$; $\mathcal P_n^{\rm gen}$ & least critical-node mass; generic interval class (Theorem~\ref{thm:p5-generic-sp})\\
$\capm(I')$; $C_{ii}$ & largest mass of a plan supported on the identified pairs $(i,i)$, $i\in I'$; diagonal entries of a plan (Proposition~\ref{prop:p5-nonuniform-zero})\\
$a_T$, $e_T$; $\mathcal R_a$ & minimum height of $T$ and half of its largest gap to a lowest point; the ray of minimum height $a$ (Proposition~\ref{prop:p5-ray-radius})\\
$T_s$, $T_{\preceq v}$ & length erasure and descendant fiber\\
$\Lambda_T$, $\Lambda$ & total core length; $\Lambda=\max(\Lambda_T,\Lambda_G)$\\
$\psi$, $\widehat\psi$, $\psi_m$, $\tau$ & lower profile, strict envelope, effective profile $(\widehat\psi-\delta)_+$, activation scale\\
$\eta^T_\mu(s)$, $\eta^G_\nu(s)$; $\psi_{\mathrm{sep},m}$ & one-tree fiber masses; effective profile of two separate envelopes (Proposition~\ref{prop:p5-separate-profiles})\\
$\mathcal F_{q,\psi,m}$, $\mathcal G_{q,\psi,m}$; $\mathcal F_{\Lambda,m,q}$ & profile modulus and its inverse; length-weight modulus\\
$\mathcal K_{q,\alpha,c_h}$; $\beta_h$, $\varepsilon_h$ & conversion constant; $\beta_h=(1-\alpha)c_h$; height tolerance\\
$E^{\LCA}_{q,\varepsilon_h}$; $\Res_{q,\varepsilon_h,c_h}$ & LCA energy with tolerance $\varepsilon_h$ (Section~\ref{sec:p5-height}); calibration residual (Remark~\ref{rem:p5-height-integrated})\\
$Q_D$; $\mathcal Q_{q,r_h,\alpha,\beta_h}$ & extremal source quantile (Theorem~\ref{p5gen:exact-profile}); exact mixed-moment envelope (Proposition~\ref{prop:p5-height-higher-moment})\\
$\mathfrak a_\pi$; $P_T$, $\iota_T$; $\rho_s$ & loss profile of a plan; projection to $T_s$ and index of an erased leaf; finite certificate at scale $s$ (Appendix~\ref{app:p5-foundations})\\
$\dm{x}$; $\Leb$; $t_+$ & unit point mass; Lebesgue measure; positive part\\
$\mathfrak s$; $\capm(\mathfrak s)$ & partial isometry or partial injection between sample subsets; its capacity (Section~\ref{subsec:p5-zero-set})\\
$T(X,\omega)$; $\mathcal R_{L,H}(X)$ & rooting of a compact real tree $X$ at $\omega$; roots of eccentricity $H-L$ (Section~\ref{subsec:p5-rootings})\\
$\operatorname{Isom}(X)$; $V(X)$ & isometry group of $X$; points of degree $\ne2$, with the group $\operatorname{Aut}(V(X))$ of their distance-preserving bijections (Theorem~\ref{thm:multifurcating-root-orbits})\\
$\sigma_{\min}$; $\theta_{\rm cut}$; $\mathcal S_{\theta_{\rm cut}}(C)$ & sample separation; heavy-entry threshold; heavy support (Theorem~\ref{thm:heavy-support-stability})\\
$\operatorname{dis}_{\mathrm{SP}}$, $\operatorname{dis}_\xi$; $m_{\rm ret}$ & distortion and feature defect of a partial injection; retained mass (Section~\ref{subsec:p5-heavy-support})\\
$\mathfrak P^{\rm bad}_{\bar m}$; $\mathfrak g^{\mathrm{SP}}$, $\mathfrak g^{\xi}$, $\mathfrak g^{\alpha}$ & partial injections of capacity $\ge\bar m$ that no isomorphism extends; root-defect gaps (Theorem~\ref{thm:root-defect-certificate})\\
\bottomrule
\end{tabular}
\end{table}

\section{The leaf-mass comparison for partial fused plans}
\label{sec:p5-partial}

This section proves Theorem~\ref{thm:p5-A}. A partial plan is first compared with its own actual marginals; the comparison of Theorem~\ref{thm:p5-import-II} is then applied to the normalized plan, and two-ray pairs show that neither the constant nor the threshold can be improved.

\subsection{The mass deficit}
\label{subsec:p5-deficit}

The only information about a partial plan that the proofs use is how much mass it may withhold from a set of samples.

\begin{lemma}[Mass deficit]
\label{lem:p5-deficit}
Let $C\in\Cm(p,r)$. For every $I_0\subseteq I$ and every $J_0\subseteq J$,
\[
 \sum_{i\in I_0}\widehat p_i\ge\sum_{i\in I_0}p_i-(1-m),\qquad
 \sum_{j\in J_0}\widehat r_j\ge\sum_{j\in J_0}r_j-(1-m).
\]
\end{lemma}

\begin{proof}
The row constraints give $p_i-\widehat p_i\ge0$ for every $i\in I$, and
\[
 \sum_{i\in I}(p_i-\widehat p_i)=\sum_{i\in I}p_i-\sum_{i\in I}\sum_{j\in J}C_{ij}=1-m .
\]
Hence, for every $I_0\subseteq I$,
\[
 \sum_{i\in I_0}p_i-\sum_{i\in I_0}\widehat p_i
 =\sum_{i\in I_0}(p_i-\widehat p_i)\le\sum_{i\in I}(p_i-\widehat p_i)=1-m .
\]
The column constraints give $r_j-\widehat r_j\ge0$ for every $j\in J$, and $\sum_{j\in J}(r_j-\widehat r_j)=1-\sum_{j\in J}\sum_{i\in I}C_{ij}=1-m$. Hence, for every $J_0\subseteq J$,
\[
 \sum_{j\in J_0}r_j-\sum_{j\in J_0}\widehat r_j
 =\sum_{j\in J_0}(r_j-\widehat r_j)\le\sum_{j\in J}(r_j-\widehat r_j)=1-m ,
\]
which is the second inequality.
\end{proof}

For Borel plans the same fact is a measure identity. If $C\in\mathcal C_m(\mu,\nu)$ and $Z\subseteq T$, $Z'\subseteq G$ are Borel sets, then $\mu-\widehat\mu$ and $\nu-\widehat\nu$ are nonnegative measures of total mass $1-m$, and
\begin{equation}
 \widehat\mu(Z)=\mu(Z)-(\mu-\widehat\mu)(Z)
 \ge\mu(Z)-(1-m),\qquad
 \widehat\nu(Z')=\nu(Z')-(\nu-\widehat\nu)(Z')\ge\nu(Z')-(1-m).
 \label{eq:p5-borel-deficit}
\end{equation}
Equal total capacities are not needed for this step. If the prescribed finite measures have total masses $M_T$ and $M_G$, with $0<m\le\min(M_T,M_G)$, then $\mu-\widehat\mu$ has total mass $M_T-m$ and $\nu-\widehat\nu$ has total mass $M_G-m$, and the same calculation gives the separate deficits

\begin{equation}
 \widehat\mu(Z)\ge\mu(Z)-(M_T-m),\qquad
 \widehat\nu(Z')\ge\nu(Z')-(M_G-m).
 \label{eq:p5-unbalanced-deficit}
\end{equation}
Every planwise comparison below uses the prescribed measures only through these bounds for the actual masses of leaves or fibers. It therefore has an unbalanced version, in which the deficit $\delta=1-m$ is replaced by $M_T-m$ on the first tree and by $M_G-m$ on the second. The exact profile formulas of Sections~\ref{sec:p5-multiscale} and~\ref{sec:p5-length} use probability capacities, so that the common deficit is $1-m$.

Applied to one leaf, the lemma says that a partial plan of mass $m$ gives every leaf at least $\eta-(1-m)$; applied to a descendant fiber, it is the input of Section~\ref{sec:p5-multiscale}.

\subsection{The comparison}
\label{subsec:p5-comparison}

The comparison holds for every partial plan, optimal or not, and comes with an explicit relation in its support.

\begin{theorem}[Partial fused comparison]
\label{thm:p5-partial-comparison}
Let $0<m\le1$, $0<\alpha\le1$, let $A$ be a feature cost and $\varphi$ a loss. Every $C\in\Cm(p,r)$ satisfies
\begin{equation}
 \alpha\bigl(\eta-(1-m)\bigr)_+^2\,\varphi\bigl(d_I(T,G)\bigr)\le\alpha E_\varphi(C)\le E^\alpha_{\varphi,A}(C).
 \label{eq:p5-partial-loss}
\end{equation}
If $\eta>1-m$, there is a relation $R\subseteq\supp C$ covering every leaf with
\begin{equation}
 d_I(T,G)\le\rho(R),\qquad \bigl(\eta-(1-m)\bigr)^2\varphi\bigl(\rho(R)\bigr)\le E_\varphi(C),
 \label{eq:p5-relation}
\end{equation}
and for every $0<q<\infty$
\begin{equation}
 d_I(T,G)\le\alpha^{-1/q}\bigl(\eta-(1-m)\bigr)^{-2/q}\,\pFGW_{\alpha,m,q}^{1/q}.
 \label{eq:p5-partial-power}
\end{equation}
More generally, every nonnegative matrix $C$ whose actual leaf masses are all at least $m_L>0$ satisfies $m_L^2\varphi(d_I)\le E_\varphi(C)$.
\end{theorem}

\begin{proof}
\emph{Step 1: nonnegative matrices with leaf masses at least $m_L$.} Let $C\ge0$ satisfy $\widehat p_i\ge m_L$ for every leaf $i$ of $T$ and $\widehat r_j\ge m_L$ for every leaf $j$ of $G$, where $m_L>0$. Its mass $M=M(C)$ is at least the actual mass of one leaf, so $M\ge m_L>0$. The matrix $\pi=C/M$ satisfies
\[
 \sum_j\pi_{ij}=\frac{\widehat p_i}M,\qquad\sum_i\pi_{ij}=\frac{\widehat r_j}M,\qquad\sum_{i,j}\pi_{ij}=1 ,
\]
so it is a coupling of the probability vectors $\widehat p/M$ and $\widehat r/M$, whose leaf entries are at least $\bar\eta=m_L/M$, and $\supp\pi=\supp C$. Theorem~\ref{thm:p5-import-II} gives a relation $R\subseteq\supp C$ covering every leaf with $d_I(T,G)\le\rho(R)$ and
\[
 \frac{m_L^2}{M^2}\,\varphi\bigl(\rho(R)\bigr)
 \le\sum_{i,i'}\sum_{j,j'}\varphi\bigl(|U_{ii'}-V_{jj'}|\bigr)\frac{C_{ij}C_{i'j'}}{M^2}
 =\frac{E_\varphi(C)}{M^2}.
\]
Multiplying by $M^2$ and using that $\varphi$ is nondecreasing and $d_I\le\rho(R)$,
\[
 m_L^2\,\varphi\bigl(d_I(T,G)\bigr)\le m_L^2\,\varphi\bigl(\rho(R)\bigr)\le E_\varphi(C).
\]
This is the last statement of the theorem. It involves no prescribed vector at all; in particular, if $p$ and $r$ are nonnegative vectors of total masses $M_T,M_G\ge m$ whose leaf entries are at least $\eta_T$ and $\eta_G$, then~\eqref{eq:p5-unbalanced-deficit} for one-point sets shows that every plan of mass $m$ dominated by them satisfies the hypothesis with $m_L=\min\{\eta_T-(M_T-m),\eta_G-(M_G-m)\}$ whenever this number is positive.

\emph{Step 2: partial plans.} Let $C\in\Cm(p,r)$. If $\eta\le1-m$, the left side of~\eqref{eq:p5-partial-loss} vanishes, its middle term is nonnegative, and the second inequality is~\eqref{eq:p5-feature-drop}. Suppose $\eta>1-m$. Lemma~\ref{lem:p5-deficit}, applied to the one-point sets $I_0=\{i\}$ and $J_0=\{j\}$, gives for every leaf $i$ of $T$ and every leaf $j$ of $G$
\[
 \widehat p_i\ge p_i-(1-m)\ge\eta-(1-m),\qquad
 \widehat r_j\ge r_j-(1-m)\ge\eta-(1-m).
\]
Step~1 with $m_L=\eta-(1-m)>0$ provides the relation $R\subseteq\supp C$ with the two properties in~\eqref{eq:p5-relation}, and together with~\eqref{eq:p5-feature-drop}
\[
 \alpha\bigl(\eta-(1-m)\bigr)^2\varphi\bigl(d_I(T,G)\bigr)\le\alpha E_\varphi(C)\le E^\alpha_{\varphi,A}(C),
\]
which is~\eqref{eq:p5-partial-loss}.

\emph{Step 3: the power bound.} Let $C^*$ minimize the fused energy with $\varphi(t)=t^q$ over $\Cm(p,r)$, so that its energy equals $\pFGW_{\alpha,m,q}$. Inequality~\eqref{eq:p5-partial-loss} for $C^*$ reads
\[
 \alpha\bigl(\eta-(1-m)\bigr)^2\,d_I(T,G)^q\le\pFGW_{\alpha,m,q},
\]
and dividing by $\alpha(\eta-(1-m))^2>0$ and taking $q$th roots gives~\eqref{eq:p5-partial-power}.
\end{proof}

\begin{corollary}[Borel leaf comparison]
\label{cor:p5-borel-leaf}
Let $T,G$ be finite geometric merge trees and let $C$ be a finite nonnegative Borel plan on $T\times G$. Suppose each actual leaf atom, in either marginal of $C$, has mass at least $m_L>0$. Then a finite relation $R\subseteq\supp C$ covers every leaf and satisfies
\[
 d_I(T,G)\le\rho(R),\qquad m_L^2\varphi(\rho(R))\le E_\varphi(C).
\]
In particular, for probability capacities having minimum leaf atom $\eta$ and a partial plan of mass $m$, inequality~\eqref{eq:p5-partial-loss} holds with the same effective mass $(\eta-(1-m))_+$. The associated power bound holds for the Borel infimum.
\end{corollary}
\begin{proof}
The mass $M=M(C)$ is positive because it is at least $m_L$. The normalized plan $C/M$ has probability marginals with leaf masses at least $m_L/M$. The Borel version of Theorem~\ref{thm:p5-import-II} gives a finite relation in $\supp(C/M)=\supp C$ and the inequality
\[
 (m_L/M)^2\varphi(\rho(R))\le E_\varphi(C/M)=M^{-2}E_\varphi(C).
\]
Multiplication by $M^2$ proves the first assertion. For a partial plan, apply~\eqref{eq:p5-borel-deficit} to each singleton leaf to obtain the actual lower mass $\eta-(1-m)$ when it is positive; when it is nonpositive, the desired lower bound is zero. The feature term is nonnegative. Apply the resulting inequality to every plan and take the infimum of its right side to obtain the power bound, without assuming that the infimum is attained.
\end{proof}

The relation in~\eqref{eq:p5-relation} is computed from the support of the plan by the minimum-cost circulation of~\cite[Section~9]{compII}, or by the linear program used in Section~\ref{sec:p5-computation}; its distortion $\rho(R)$ is an a posteriori upper bound for $d_I$ that is often much smaller than the energy bound.

\subsection{Equality and the threshold}
\label{subsec:p5-equality}

The constant in~\eqref{eq:p5-partial-loss} is attained for every admissible choice of parameters, and below the threshold no bound survives.

\begin{proposition}[Two rays]
\label{prop:p5-equality}
Let $0<{d_0}<H$ and $0\le\eta\le1$. Let $T$ be the merge tree of $f(x)=Hx$ and $G$ that of $g(x)={d_0}+(H-{d_0})x$ on $[0,1]$, sampled at the minimum $b$ (resp.\ $b'$) at $x=0$ and at the maximum $\omega$ (resp.\ $\omega'$) at $x=1$, with probabilities $(\eta,1-\eta)$ on both trees and the squared distance of coordinates as feature cost. Then $d_I(T,G)={d_0}$, and:
\begin{enumerate}
\item for every $m\in(1-\eta,1]$, $\alpha\in(0,1]$ and $q>0$,
\[
 \pFGW_{\alpha,m,q}=\alpha\bigl(\eta-(1-m)\bigr)^2{d_0}^q,
\]
so~\eqref{eq:p5-partial-loss} and~\eqref{eq:p5-partial-power} are equalities; more generally the minimum of $E^\alpha_{\varphi,A}$ is $\alpha(\eta-(1-m))^2\varphi({d_0})$ for every admitted monotone loss;
\item for every $m\le1-\eta$ with $m>0$, $\pFGW_{\alpha,m,q}=0$ for all $\alpha$ and $q$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The distance.} Both trees are rays. The leaf $b$ of $T$ has height $f(0)=0$, the leaf $b'$ of $G$ has height $g(0)={d_0}$, and the samples $\omega,\omega'$ have height $f(1)=g(1)=H$. Let $F:T\to G$ and $B:G\to T$ send a point of height $h$ to the point of height $h+{d_0}$ of the other ray; these points exist because every height of $T$ is at least $0$ and every height of $G$ is at least ${d_0}$. Both maps preserve ancestors and raise heights by exactly ${d_0}$, so they are continuous, and both composites raise heights by $2{d_0}$; hence $d_I(T,G)\le{d_0}$. Conversely, if $(F,B)$ is an $\varepsilon$-interleaving, then
\[
 {d_0}=\min_{y\in G}h_G(y)\le h_G\bigl(F(b)\bigr)=h_T(b)+\varepsilon=\varepsilon .
\]
Thus $d_I(T,G)={d_0}$.

\emph{Kernels and feature costs.} On a ray the least common ancestor of two points is the higher one. With rows and columns ordered as $(b,\omega)$ and $(b',\omega')$,
\[
 U=\begin{pmatrix}0&H\\H&H\end{pmatrix},\qquad
 V=\begin{pmatrix}{d_0}&H\\H&H\end{pmatrix},\qquad
 A_{bb'}=A_{\omega\omega'}=0,
\]
the last because $b,b'$ have the coordinate $x=0$ and $\omega,\omega'$ the coordinate $x=1$.

\emph{Part~(1).} Let $m\in(1-\eta,1]$ and put
\[
 C_{bb'}=\eta-(1-m),\qquad C_{\omega\omega'}=1-\eta,\qquad C_{b\omega'}=C_{\omega b'}=0 .
\]
The row and column sums are $\eta-(1-m)\le\eta$ and $1-\eta$, and the total mass is $\eta-(1-m)+(1-\eta)=m$, so $C\in\Cm(p,r)$. For the supported pairs,
\[
 |U_{bb}-V_{b'b'}|={d_0},\qquad|U_{b\omega}-V_{b'\omega'}|=|H-H|=0,\qquad|U_{\omega\omega}-V_{\omega'\omega'}|=0,
\]
and the feature cost vanishes on the support. Therefore
\[
 \pFGW_{\alpha,m,q}\le E^\alpha_{t\mapsto t^q,A}(C)=\alpha\,C_{bb'}^2\,{d_0}^q=\alpha\bigl(\eta-(1-m)\bigr)^2{d_0}^q .
\]
The same calculation for an arbitrary loss gives $E^\alpha_{\varphi,A}(C)=\alpha(\eta-(1-m))^2\varphi({d_0})$, because every other discrepancy is zero and $\varphi(0)=0$. Conversely, each tree has a single leaf, of probability $\eta$, so the least prescribed leaf mass is $\eta$, and~\eqref{eq:p5-partial-loss} with $d_I(T,G)={d_0}$ gives
\[
 E^\alpha_{\varphi,A}(C')\ge\alpha\bigl(\eta-(1-m)\bigr)^2\varphi({d_0})\qquad\text{for every }C'\in\Cm(p,r).
\]
Hence the minimum of the fused energy is exactly this number, for every loss and without any continuity assumption. For $\varphi(t)=t^q$ this says that~\eqref{eq:p5-partial-loss} is an equality for the optimal plan $C$, and taking $q$th roots,~\eqref{eq:p5-partial-power} is an equality as well.

\emph{Part~(2).} Let $0<m\le1-\eta$ and put $C_{\omega\omega'}=m$, with all other entries zero. Its row and column sums are at most $1-\eta=p_\omega=r_{\omega'}$, so $C\in\Cm(p,r)$. Its only supported pair has $|U_{\omega\omega}-V_{\omega'\omega'}|=0$ and $A_{\omega\omega'}=0$, so its fused energy is zero for every $\alpha$ and $q$.
\end{proof}

Since ${d_0}$ is arbitrary in~(2), the threshold $\eta>1-m$ in Theorem~\ref{thm:p5-partial-comparison} cannot be lowered: at $\eta\le1-m$ there is no inequality $d_I\le\Phi(\pFGW_{\alpha,m,q})$ with any function $\Phi$ that is finite at $0$. Section~\ref{sec:p5-blind} also excludes inverse moduli that vanish at zero when the weights are uniform, only critical nodes are sampled, and the functions are normalized. In that bounded class the conclusion concerns vanishing moduli, not arbitrary finite values assigned to $\Phi(0)$.

\begin{remark}[Uniform weights]
\label{rem:p5-uniform}
With uniform weights on $n_T$ and $n_G$ samples one has $\eta=1/\max(n_T,n_G)$. Theorem~\ref{thm:p5-partial-comparison} gives a bound exactly when $m>1-1/\max(n_T,n_G)$. With $n$ nodes in each tree and $m=1-t/n$, $0\le t<1$, one has $\eta-(1-m)=(1-t)/n$, so the prefactor in~\eqref{eq:p5-partial-power} is $\alpha^{-1/q}(n/(1-t))^{2/q}$, which for $t=0$ is the uniform constant of~\cite[Theorem~B]{compII} up to the normalization of $\GW_q$.
\end{remark}

\begin{proposition}[Sharp comparison for unequal capacities and leaf masses]
\label{prop:p5-unequal-leaf-sharp}
Let the prescribed finite measures have masses $M_T,M_G>0$, and let
$0<m\le\min(M_T,M_G)$. Suppose their least leaf atoms are respectively
$\eta_T\in[0,M_T]$ and $\eta_G\in[0,M_G]$. Set
\begin{gather*}
 \kappa_{{\rm leaf},T}=\bigl(\eta_T-(M_T-m)\bigr)_+,
 \qquad \kappa_{{\rm leaf},G}=\bigl(\eta_G-(M_G-m)\bigr)_+,\\
 \kappa_{\rm leaf}=\min\{\kappa_{{\rm leaf},T},\kappa_{{\rm leaf},G}\}.
\end{gather*}
Every plan of mass $m$ dominated by these capacities satisfies
\[
 \alpha\kappa_{\rm leaf}^2\varphi(d_I(T,G))
 \le\alpha E_\varphi(C)\le E^\alpha_{\varphi,A}(C).
\]
For every permitted choice of $M_T,M_G,\eta_T,\eta_G,m$, every $D>0$,
and every admitted loss $\varphi$, equality is attained by a pair of
finitely sampled rays at interleaving distance $D$ with $A\equiv0$.
Thus the coefficient $\kappa_{\rm leaf}^2$ is the exact universal coefficient for
these data. If $\kappa_{\rm leaf}=0$, arbitrarily large interleaving distances
occur at zero energy.
\end{proposition}

\begin{proof}
For each source leaf $i$, the unequal-capacity deficit identity gives
\[
 \widehat\mu\{i\}\ge\mu\{i\}-(M_T-m)
 \ge\eta_T-(M_T-m).
\]
Actual masses are nonnegative, so $\widehat\mu\{i\}\ge\kappa_{{\rm leaf},T}$.
For each target leaf $j$ the same calculation is
\[
 \widehat\nu\{j\}\ge\nu\{j\}-(M_G-m)
 \ge\eta_G-(M_G-m),\qquad \widehat\nu\{j\}\ge\kappa_{{\rm leaf},G}.
\]
When $\kappa_{\rm leaf}>0$, Theorem~\ref{thm:p5-partial-comparison}, in its
actual-marginal form, gives $\kappa_{\rm leaf}^2\varphi(d_I)\le E_\varphi(C)$;
for Borel plans use Corollary~\ref{cor:p5-borel-leaf}. When
$\kappa_{\rm leaf}=0$, the lower bound is zero. In either case the feature
inequality gives the stated fused comparison.

It remains to prove sharpness without imposing equal capacities or
equal leaf atoms. Exchange the two trees if necessary, so that
$\kappa_{{\rm leaf},T}\le\kappa_{{\rm leaf},G}$, and fix $H>D$. Let $T$ be the ray with minimum
height zero and $G$ the ray with minimum height $D$. We identify points
on these rays by their heights. Prescribe
\begin{align*}
 \mu&=\eta_T\dm{0}
       +(\kappa_{{\rm leaf},G}-\kappa_{{\rm leaf},T})\dm{D}
       +\bigl(M_T-\eta_T-\kappa_{{\rm leaf},G}+\kappa_{{\rm leaf},T}\bigr)\dm{H},\\
 \nu&=\eta_G\dm{D}+(M_G-\eta_G)\dm{H}.
\end{align*}
The source coefficient at $H$ is nonnegative: by definition
$\kappa_{{\rm leaf},T}\ge\eta_T-M_T+m$, so
\[
 M_T-\eta_T-\kappa_{{\rm leaf},G}+\kappa_{{\rm leaf},T}
 \ge m-\kappa_{{\rm leaf},G}\ge0,
\]
where $\kappa_{{\rm leaf},G}\le m$ follows from $\eta_G\le M_G$.
All other coefficients are nonnegative as well. Their sums are
$M_T$ and $M_G$, and their respective leaf atoms are exactly
$\eta_T$ and $\eta_G$. Zero coefficients are permitted in a finite
sample. Consider the plan
\[
 C=\kappa_{{\rm leaf},T}\dm{(0,D)}
   +(\kappa_{{\rm leaf},G}-\kappa_{{\rm leaf},T})\dm{(D,D)}
   +(m-\kappa_{{\rm leaf},G})\dm{(H,H)}.
\]
Its coefficients add to $m$. Its source mass at $0$ is at most
$\eta_T$ because $\kappa_{{\rm leaf},T}\le\eta_T$; its source mass at $D$
equals the prescribed mass there; and its source mass at $H$ is
at most the prescribed mass by the displayed inequality. Its target
mass at $D$ is $\kappa_{{\rm leaf},G}\le\eta_G$, while
\[
 m-\kappa_{{\rm leaf},G}\le M_G-\eta_G
\]
follows from $\kappa_{{\rm leaf},G}\ge\eta_G-M_G+m$. Hence the plan is feasible.

On a ray the least common ancestor of two points is the higher one, so both kernels are maxima of the two heights. In the orders $(0,D,H)$ and $(D,H)$ of the samples,
\[
 U=\begin{pmatrix}0&D&H\\D&D&H\\H&H&H\end{pmatrix},\qquad
 V=\begin{pmatrix}D&H\\H&H\end{pmatrix}.
\]
The pair $(0,D)$
compared with itself has discrepancy $|U(0,0)-V(D,D)|=D$. Compared with $(D,D)$ it
has discrepancy $|U(0,D)-V(D,D)|=|D-D|=0$, and compared with $(H,H)$
it has discrepancy $|U(0,H)-V(D,H)|=|H-H|=0$. The remaining comparisons are $|U(D,D)-V(D,D)|=0$, $|U(D,H)-V(D,H)|=0$ and $|U(H,H)-V(H,H)|=0$. Therefore
\[
 E_\varphi(C)=\kappa_{{\rm leaf},T}^2\varphi(D)=\kappa_{\rm leaf}^2\varphi(D),\qquad
 E^\alpha_{\varphi,0}(C)=\alpha\kappa_{\rm leaf}^2\varphi(D).
\]
The two minimum heights differ by $D$, and the direct ray
interleaving used in Proposition~\ref{prop:p5-equality} gives
$d_I(T,G)=D$. The lower comparison already proved applies to every
feasible plan for these same capacities. Thus the displayed plan
attains the optimal value, simultaneously for all admitted losses.
Taking $\varphi(t)=t^q$ with $q>0$ and $D>0$ makes $\varphi(D)>0$,
so the equality rules out every larger universal coefficient.
If $\kappa_{\rm leaf}=0$, its energy is zero for every $D>0$, proving the final
assertion.
\end{proof}

This sharp unequal-capacity statement uses zero feature cost. The
coordinate-feature equality of Proposition~\ref{prop:p5-equality}
is the stronger realization available for equal leaf masses and
equal probability capacities; no coordinate realization is needed
for the universal unequal-capacity sharpness claim.

\section{Blind spots of uniform weights and of path kernels}
\label{sec:p5-blind}

This section proves Theorem~\ref{thm:p5-B}. A geometric lemma bounds $d_I$ from below when a leaf is isolated in height; the blind configurations are then realized first on abstract trees and then by normalized functions on $[0,1]$ and on a tripod.

\subsection{A protected branch}
\label{subsec:p5-protected}

The lower bounds for $d_I$ come from one argument: a short interleaving must send an isolated leaf close to a leaf of the other tree.

For a leaf $b$ of $T$ that is not the only leaf, let $w_b$ be its lowest ancestor having a descendant leaf other than $b$, and put $\ell_b=h_T(w_b)-h_T(b)>0$. For $0\le t<\ell_b$ the descendants of $b^{\uparrow t}$ are exactly the points $b^{\uparrow t'}$ with $0\le t'\le t$. Indeed, let $x\preceq b^{\uparrow t}$ and let $y$ be a leaf below $x$. Then $b^{\uparrow t}$ is an ancestor of $b$ of height $h_T(b)+t<h_T(w_b)$ having the descendant leaf $y$, so $y=b$ by the choice of $w_b$; thus $x$ is an ancestor of $b$ of height at most $h_T(b)+t$. The half-open segment $[b,w_b)$ is called the \emph{branch} of $b$.

\begin{lemma}[Protected branch]
\label{lem:p5-protected}
Let $b$ be a leaf of $T$ that is not its only leaf, and let $0<\varepsilon_0\le\ell_b/2$. If no leaf of $G$ has height in the open interval $(h_T(b)-\varepsilon_0,h_T(b)+\varepsilon_0)$, then $d_I(T,G)\ge\varepsilon_0$.
\end{lemma}

\begin{proof}
Suppose that $(F,B)$ is an $\varepsilon$-interleaving with $\varepsilon<\varepsilon_0$. Then $2\varepsilon<2\varepsilon_0\le\ell_b$, so, by the remark preceding the lemma, the descendants of $b^{\uparrow2\varepsilon}$ are exactly the points $b^{\uparrow t}$ with $0\le t\le2\varepsilon$. Choose a leaf $y'$ of $G$ with $y'\preceq F(b)$. Since $B$ preserves ancestors,
\[
 B(y')\preceq B\bigl(F(b)\bigr)=b^{\uparrow2\varepsilon},
 \qquad\text{so}\qquad B(y')=b^{\uparrow t}\ \text{ for some }0\le t\le2\varepsilon .
\]
Comparing heights,
\begin{gather*}
 h_G(y')+\varepsilon=h_T\bigl(B(y')\bigr)=h_T(b)+t,\qquad\text{hence}\\
 h_G(y')=h_T(b)+t-\varepsilon\in\bigl[h_T(b)-\varepsilon,\ h_T(b)+\varepsilon\bigr].
\end{gather*}
This closed interval is contained in the open interval $(h_T(b)-\varepsilon_0,h_T(b)+\varepsilon_0)$, which contains the height of no leaf of $G$. The contradiction shows that every interleaving parameter is at least $\varepsilon_0$, that is, $d_I(T,G)\ge\varepsilon_0$.
\end{proof}

The hypothesis concerns only leaves of $G$; the remaining structure of the two trees is arbitrary.

\subsection{A moved leaf and a removed branch}
\label{subsec:p5-moved-removed}

On abstract trees the two blind configurations of Theorem~\ref{thm:p5-B} take the following form. Let $I$ consist exactly of the leaves, branch points and designated root of the core of $T$, with no additional regular samples, and let $n=|I|$. Fix a leaf $b$ of $T$ that is not its only leaf, with $w_b$ and $\ell_b$ as in Section~\ref{subsec:p5-protected}, and assume
\begin{equation}
 \text{no leaf of }T\text{ other than }b\text{ has height in }\bigl(h_T(b)-\ell_b/2,\ h_T(b)+\ell_b/2\bigr).
 \label{eq:p5-window}
\end{equation}
A feature cost is \emph{compatible} with an identification of samples if it vanishes on identified pairs; the squared distance of coordinates is compatible when identified critical points have the same position.

\begin{proposition}[Uniform blind spots on trees]
\label{prop:p5-uniform-blind}
Assume~\eqref{eq:p5-window}.
\begin{enumerate}
\item Let $0<{d_0}\le\ell_b/2$ and let $G$ be obtained from $T$ by raising $b$ by ${d_0}$, that is, by shortening the edge below $w_b$ that contains $b$; identify the vertices of $G$ with those of $T$. Then $d_I(T,G)={d_0}$. For uniform weights, every $m\le1-1/n$, every $\alpha$, $q$ and compatible feature cost, $\pFGW_{\alpha,m,q}(T,G)=0$ for the LCA and for the SP kernels.
\item Assume in addition that some leaf $a\ne b$ below $w_b$ satisfies $h_T(a)\le h_T(b)$. Let $G$ be obtained from $T$ by deleting the segment from $b$ up to $w_b$, $w_b$ excluded, and let $J$ be the vertex set of the core of $G$, identified with a subset of $I$; it omits $b$, and also $w_b$ when $w_b$ had exactly two children and is not the designated core root. The designated root is retained even if it becomes a regular point. Then $d_I(T,G)=\ell_b/2$, and for uniform weights $\pFGW_{\alpha,m,q}(T,G)=0$ for every $m\le|J|/n$, every $\alpha$, $q$, compatible feature cost, and both kernels.
\end{enumerate}
\end{proposition}

\begin{proof}
Throughout, $G$ is regarded as a subset of $T$ with the restricted height. In~(1), $G=T\setminus\{b^{\uparrow t}:0\le t<{d_0}\}$, and the raised leaf $b^{\uparrow{d_0}}$ is the vertex of $G$ identified with $b$. In~(2), $G=T\setminus[b,w_b)$. In both cases the removed set is contained in $[b,w_b)$ and contains all descendants of each of its points, because no branching occurs strictly below $w_b$ on this segment. Consequently $G$ is ancestor closed in $T$: the ancestors $y^{\uparrow t}$ and the least common ancestors of points of $G$ are the same in $G$ and in $T$.

\emph{Step 1: the kernels agree on identified samples other than $b$.} Let $x,z\ne b$ be samples of $T$ that are also samples of $G$. No sampled point of $I$ lies strictly between $b$ and $w_b$, so $x,z\notin[b,w_b)$. A point with an ancestor on $[b,w_b)$ lies itself on $[b,w_b)$; hence no ancestor of $x$ or of $z$ lies on $[b,w_b)$, and in particular $x\vee z\notin[b,w_b)$. Thus $x\vee z$ is a point of $G$, at the same height, and
\[
 U_{xz}=h_T(x\vee z)=h_G(x\vee z)=V_{xz},\qquad
 S^T_{xz}=2U_{xz}-U_{xx}-U_{zz}=2V_{xz}-V_{xx}-V_{zz}=S^G_{xz}.
\]

\emph{Step 2: a plan of zero energy.} Let $N$ be the number of samples of $G$ identified with samples of $T$ other than $b$. In~(1), $|J|=n$ and $N=n-1$; in~(2), $N=|J|$. Put
\[
 C_{xx}=\frac mN\ \text{ for each such sample }x,\qquad C_{ij}=0\ \text{ otherwise}.
\]
Its total mass is $m$, and the marginal constraints read
\[
 \frac mN\le\frac1n=p_x\iff m\le\frac Nn,\qquad
 \frac mN\le\frac1{|J|}=r_x\iff m\le\frac N{|J|}.
\]
In~(1) both conditions are $m\le1-1/n$; in~(2) they are $m\le|J|/n$ and $m\le1$. Hence $C\in\Cm(p,r)$ under the stated hypotheses. By Step~1, $|U_{xz}-V_{xz}|=0$ and $|S^T_{xz}-S^G_{xz}|=0$ for all supported pairs $(x,x)$ and $(z,z)$, and $A_{xx}=0$ by compatibility. The fused energy of $C$ therefore vanishes for both kernels, every loss and every $\alpha$, so $\pFGW_{\alpha,m,q}(T,G)=0$.

\emph{Step 3: $d_I={d_0}$ in~(1).} Put $F(x)=x^{\uparrow{d_0}}$ for $x\in T$ and $B(y)=y^{\uparrow{d_0}}$ for $y\in G$, both computed in $T$. If $x=b^{\uparrow t}$ with $0\le t<{d_0}$, then $F(x)=b^{\uparrow(t+{d_0})}$ with $t+{d_0}\ge{d_0}$, which is a point of $G$; every other $x$ lies in $G$, and so does its ancestor $F(x)$. Thus $F:T\to G$ and $B:G\to T$. Both maps preserve ancestors and raise heights by exactly ${d_0}$, hence are continuous, and
\[
 B\bigl(F(x)\bigr)=(x^{\uparrow{d_0}})^{\uparrow{d_0}}=x^{\uparrow2{d_0}},\qquad
 F\bigl(B(y)\bigr)=(y^{\uparrow{d_0}})^{\uparrow{d_0}}=y^{\uparrow2{d_0}}.
\]
So $d_I(T,G)\le{d_0}$. The leaves of $G$ are the raised leaf, of height $h_T(b)+{d_0}$, and the leaves of $T$ other than $b$. By~\eqref{eq:p5-window} and ${d_0}\le\ell_b/2$, the latter have heights outside
\[
 \bigl(h_T(b)-\ell_b/2,\ h_T(b)+\ell_b/2\bigr)\supseteq\bigl(h_T(b)-{d_0},\ h_T(b)+{d_0}\bigr),
\]
and the height $h_T(b)+{d_0}$ is not in the open interval on the right either. Lemma~\ref{lem:p5-protected} with $\varepsilon_0={d_0}\le\ell_b/2$ gives $d_I(T,G)\ge{d_0}$.

\emph{Step 4: $d_I=\ell_b/2$ in~(2).} The leaves of $G$ are the leaves of $T$ other than $b$; by~\eqref{eq:p5-window} none has height in $(h_T(b)-\ell_b/2,h_T(b)+\ell_b/2)$, and Lemma~\ref{lem:p5-protected} with $\varepsilon_0=\ell_b/2$ gives $d_I(T,G)\ge\ell_b/2$. For the reverse inequality put $e=\ell_b/2$ and define
\[
 B(y)=y^{\uparrow e}\quad(y\in G),\qquad
 F(x)=\begin{cases}
 x^{\uparrow e},&x\notin[b,w_b),\\[2pt]
 \anc_T\bigl(a,h_T(x)+e\bigr),&x\in[b,w_b).
 \end{cases}
\]
The point in the second line exists because $h_T(a)\le h_T(b)\le h_T(x)$, and it lies in $G$ because it is an ancestor of $a\in G$; the point in the first line lies in $G$ because $x\in G$. Both maps raise heights by exactly $e$, and $B$ preserves ancestors. To see that $F$ preserves ancestors, let $x\preceq z$.
\begin{itemize}
\item If $x,z\notin[b,w_b)$, then $F(x)=x^{\uparrow e}\preceq z^{\uparrow e}=F(z)$.
\item If $x,z\in[b,w_b)$, then $F(x)$ and $F(z)$ lie on the ancestral ray of $a$ at the heights $h_T(x)+e\le h_T(z)+e$.
\item If $x\in[b,w_b)$ and $z\notin[b,w_b)$, then $w_b\preceq z$, and since $a\preceq w_b\preceq z$,
\[
 F(z)=z^{\uparrow e}=\anc_T\bigl(a,h_T(z)+e\bigr)\succeq\anc_T\bigl(a,h_T(x)+e\bigr)=F(x).
\]
\item The case $x\notin[b,w_b)$, $z\in[b,w_b)$ does not occur, because every descendant of a point of $[b,w_b)$ lies on $[b,w_b)$.
\end{itemize}
Hence both maps are continuous. For $y\in G$ the point $B(y)=y^{\uparrow e}$ is not on $[b,w_b)$, and for $x\notin[b,w_b)$ neither is $F(x)$, so
\[
 F\bigl(B(y)\bigr)=(y^{\uparrow e})^{\uparrow e}=y^{\uparrow2e}\quad(y\in G),\qquad
 B\bigl(F(x)\bigr)=x^{\uparrow2e}\quad(x\notin[b,w_b)).
\]
For $x\in[b,w_b)$,
\[
 B\bigl(F(x)\bigr)=\anc_T\bigl(a,h_T(x)+2e\bigr)=\anc_T\bigl(x,h_T(x)+2e\bigr)=x^{\uparrow2e},
\]
where the middle equality is~\eqref{eq:p5-common-height}: $w_b$ is a common ancestor of $a$ and $x$, and $h_T(x)+2e=h_T(x)+\ell_b\ge h_T(b)+\ell_b=h_T(w_b)$. Thus $(F,B)$ is an $(\ell_b/2)$-interleaving and $d_I(T,G)\le\ell_b/2$.
\end{proof}

The proposition shows how far below the threshold of Theorem~\ref{thm:p5-A} the blindness extends: a moved leaf is invisible as soon as one sample's worth of mass may be discarded. A removed binary branch away from the designated root is invisible as soon as two samples' worth may be discarded; the precise threshold in general is $m\le |J|/n$.

\subsection{Realization by normalized functions on an interval}
\label{subsec:p5-realization}

The configurations of Proposition~\ref{prop:p5-uniform-blind} arise for piecewise-linear functions on $[0,1]$ with range $[0,1]$, sampled at their critical points, with a distance close to a third of the range.

Fix an integer $k\ge1$ and $0<\theta<2/13$, and put
\[
 \zeta=\frac\theta2,\qquad {d_0}=\frac13-\frac{2\theta}3,\qquad \beta=\frac13-\frac\theta6,\qquad \bar v=1-\frac{3\theta}2,
\]
so that $\bar v-\beta=2{d_0}$ and $\beta-{d_0}=\zeta$. Let $f$ be the piecewise-linear interpolation of the following values: $f(0)=1/4$; $f=\zeta j/k$ at $x=(2j+1)/(4k)$ for $0\le j\le k-1$ (the deep minima); $f=1/2+j\theta/(4k)$ at $x=j/(2k)$ for $1\le j\le k-1$ (the deep saddles); $f=\bar v$ at $x=5/8$; $f=\beta$ at $x=3/4$; and $f=1$ at $x=1$. For $k=1$ the deep-saddle family is empty. Let $g$ be obtained by replacing the value $\beta$ at $x=3/4$ by $\beta+{d_0}$, and $g'$ by deleting the two nodes at $x=5/8$ and $x=3/4$ from the interpolation.

\begin{proposition}[Normalized blind pairs]
\label{prop:p5-realization}
The functions $f,g,g'$ map $[0,1]$ onto $[0,1]$ and have distinct critical values. The merge tree $T_f$ has $n=2k+2$ critical nodes: $k$ deep minima, $k-1$ deep saddles, the minimum $b$ at $x=3/4$, the saddle at $x=5/8$, and the maximum at $x=1$. The critical nodes of $g$ are those of $f$, at the same positions, and those of $g'$ are those of $f$ except the two at $x=5/8$ and $x=3/4$. For uniform weights on critical nodes, coordinate features, both kernels, every $\alpha\in(0,1]$ and $q>0$:
\begin{enumerate}
\item $\pFGW_{\alpha,m,q}(T_f,T_g)=0$ for $m\le1-1/n$, and $d_I(T_f,T_g)=d_B(T_f,T_g)={d_0}=1/3-2\theta/3$;
\item $\pFGW_{\alpha,m,q}(T_f,T_{g'})=0$ for $m\le1-2/n$, and $d_I(T_f,T_{g'})=d_B(T_f,T_{g'})={d_0}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: the order of the interpolation values.} The definitions give
\[
 \bar v-\beta=\frac23-\frac{4\theta}3=2{d_0},\qquad
 \beta-{d_0}=\frac\theta2=\zeta,\qquad
 \beta+{d_0}=\frac23-\frac{5\theta}6 .
\]
The deep minima take the values $\zeta j/k\in[0,\zeta)$ and the deep saddles the values $1/2+j\theta/(4k)\in(1/2,1/2+\theta/4)$. Since $0<\theta<2/13$,
\[
 \zeta<\beta\iff\frac{2\theta}3<\frac13,\qquad
 \frac12+\frac\theta4<\beta+{d_0}\iff\frac{13\theta}{12}<\frac16,\qquad
 \beta+{d_0}<\bar v\iff\frac{2\theta}3<\frac13,
\]
and all three conditions hold. Together with $\zeta<1/13<1/4$ and $\beta<1/2$ this gives
\[
 0\le\text{deep minima}<\zeta<\beta<\tfrac12<\text{deep saddles}<\beta+{d_0}<\bar v<1 ,
\]
the values inside each group being pairwise distinct. In particular all critical values of $f$, $g$ and $g'$ are distinct, each function has minimum $0$, at $x=1/(4k)$, and maximum $1$, at $x=1$, and is onto $[0,1]$ by continuity.

\emph{Step 2: the critical nodes.} In increasing order of $x$ the interpolation nodes are
\[
 0<\tfrac1{4k}<\tfrac2{4k}<\dots<\tfrac{2k-1}{4k}<\tfrac58<\tfrac34<1,
\]
with deep minima at the odd and deep saddles at the even multiples of $1/(4k)$. By Step~1, each deep minimum is lower than its two neighbouring nodes (a deep saddle, the value $f(0)=1/4$, or $\bar v$), each deep saddle is higher than its two neighbours, the value $\bar v$ at $x=5/8$ exceeds its neighbours $\zeta(k-1)/k$ and $\beta$, and the value $\beta$ at $x=3/4$ is below its neighbours $\bar v$ and $1$. Hence the local minima of $f$ are the $k$ deep minima and the point $b$ at $x=3/4$, and its local maxima in $(0,1)$ are the $k-1$ deep saddles and the point $x=5/8$; each of the latter merges the sublevel components of its two neighbouring minima and is a merge saddle. The endpoint $x=0$ is a boundary local maximum; it joins the component of the first deep minimum without merging two components and creates no node. With the global maximum at $x=1$,
\[
 n=k+1+(k-1)+1+1=2k+2 .
\]
The same analysis applies to $g$, because $\beta+{d_0}$ still lies strictly between the deep saddles and $\bar v$; its critical nodes are those of $f$, at the same positions. The function $g'$ is linear between the last deep minimum and $x=1$, so its critical nodes are those of $f$ other than the two at $x=5/8$ and $x=3/4$.

\emph{Step 3: the branch of $b$.} For $\beta\le t<\bar v$ the component of $\{f\le t\}$ containing $x=3/4$ is an interval inside $(5/8,1)$, because $f(5/8)=\bar v>t$ and $f(1)=1>t$. At $t=\bar v$ it merges, at $x=5/8$, with the component that contains all deep minima; the latter is connected because every deep saddle is below $\bar v$. Thus the lowest ancestor of $b$ having another descendant leaf is the saddle $w_b$ at $x=5/8$, and
\[
 \ell_b=\bar v-\beta=2{d_0},\qquad
 h_{T_f}(b)-\frac{\ell_b}2=\beta-{d_0}=\zeta,\qquad
 h_{T_f}(b)+\frac{\ell_b}2=\beta+{d_0} .
\]
Every other leaf is a deep minimum, of height smaller than $\zeta$. Hence no other leaf has height in $(\zeta,\beta+{d_0})$, which is~\eqref{eq:p5-window}, and each of them is a leaf below $w_b$ of height at most $h_{T_f}(b)=\beta$, which is the additional hypothesis of Proposition~\ref{prop:p5-uniform-blind}(2).

\emph{Step 4: the transport statements and $d_I$.} The tree $T_g$ is $T_f$ with $b$ raised by ${d_0}=\ell_b/2$. The tree $T_{g'}$ is $T_f$ with the segment $[b,w_b)$ deleted; the vertex $w_b$ had exactly two children and is not the root, so the vertex set $J$ of $T_{g'}$ omits $b$ and $w_b$, and $|J|/n=1-2/n$. Identified critical nodes have the same position in $[0,1]$, so the squared distance of coordinates is a compatible feature cost. Proposition~\ref{prop:p5-uniform-blind} gives, for both kernels,
\begin{gather*}
 \pFGW_{\alpha,m,q}(T_f,T_g)=0\ \ (m\le1-\tfrac1n),\qquad
 \pFGW_{\alpha,m,q}(T_f,T_{g'})=0\ \ (m\le1-\tfrac2n),\\
 d_I(T_f,T_g)={d_0}=\tfrac{\ell_b}2=d_I(T_f,T_{g'}).
\end{gather*}

\emph{Step 5: the bottleneck distance.} The deep saddle of index $j$ lies between the deep minima of indices $j-1$ and $j$, and the saddle values increase with $j$. By the elder rule the deep minimum of index $j\ge1$ therefore dies at the deep saddle of index $j$, where it merges with the component of the lower minimum of index $0$, and $b$ dies at $w_b$. The diagram of $T_f$ consists of
\[
 \Bigl(\frac{\zeta j}k,\ \frac12+\frac{j\theta}{4k}\Bigr)\ \ (1\le j\le k-1),\qquad(\beta,\bar v),\qquad(0,\infty).
\]
The diagram of $T_g$ is obtained by replacing $(\beta,\bar v)$ with $(\beta+{d_0},\bar v)$, and that of $T_{g'}$ by deleting $(\beta,\bar v)$. A matching sends $(\beta,\bar v)$ to the diagonal, to $(\beta+{d_0},\bar v)$, to a point whose death is a deep saddle, or to the essential point, at the respective costs
\[
 \frac{\bar v-\beta}2={d_0},\qquad{d_0},\qquad
 \ge\bar v-\frac12-\frac\theta4=\frac12-\frac{7\theta}4>{d_0},\qquad+\infty ,
\]
where the strict inequality is again $13\theta/12<1/6$. Hence $d_B\ge{d_0}$ for both pairs. Matching the common points to themselves and $(\beta,\bar v)$ to $(\beta+{d_0},\bar v)$ in the first pair, or to the diagonal in the second, costs ${d_0}$. Therefore $d_B={d_0}$ in both cases.
\end{proof}

\begin{corollary}[Uniform weights: the exact range of $m$]
\label{cor:p5-uniform-iff}
Fix an integer $k\ge1$, put $n=2k+2$, and fix $\alpha\in(0,1]$ and $q>0$, and consider pairs of piecewise-linear functions $[0,1]\to[0,1]$, onto, whose merge trees have $n$ critical nodes each, with uniform weights, coordinate features and the LCA kernel. If $m>1-1/n$, then
\[
 d_I\le\alpha^{-1/q}\Bigl(\frac1n-(1-m)\Bigr)^{-2/q}\pFGW_{\alpha,m,q}^{1/q}
\]
for every such pair. If $m\le1-1/n$, then for every $\varepsilon>0$ some pair has $\pFGW_{\alpha,m,q}=0$ and $d_I>1/3-\varepsilon$. In particular an inequality $d_I\le\Phi(\pFGW_{\alpha,m,q})$ with $\Phi(0)=0$ and $\lim_{t\downarrow0}\Phi(t)=0$ holds on this class if and only if $m>1-1/n$.
\end{corollary}

\begin{proof}
The first statement is Theorem~\ref{thm:p5-partial-comparison} with $\eta=1/n$; the second is Proposition~\ref{prop:p5-realization}(1) with $\theta<3\varepsilon/2$, since $T_f$ and $T_g$ both have $n$ critical nodes.
\end{proof}

The value $1/3$ is the limit of this isolated-leaf construction. Condition~\eqref{eq:p5-window} and the leaf of height zero force $h_{T_f}(b)-\ell_b/2\ge0$, and the range forces $h_{T_f}(b)+\ell_b=h_{T_f}(w_b)\le1$; together they give $3\ell_b/2\le1$, that is, $\ell_b/2\le1/3$. The next family removes the height-isolation requirement and proves the sharp normalized supremum $1/2$.

\subsection{The exact normalized zero-energy supremum}
\label{subsec:p5-normalized-supremum}

The preceding family approaches an interleaving distance of one third. A different placement of the same critical points approaches one half. The latter value is the universal upper bound for normalized merge trees, and therefore determines the exact zero-energy supremum. The upper bound, and the lower bound for the new family, come from elementary facts that hold for arbitrary compact-core merge trees and are used again in Sections~\ref{sec:p5-height}--\ref{sec:p5-length}.

For a compact-core merge tree $T$ put $a_T=\min_Th_T$, which is attained on the compact core, and
\[
 H^\vee_T=\max\Bigl(a_T,\ \sup\bigl\{h_T(x\vee z):x,z\in T\text{ incomparable}\bigr\}\Bigr),
\]
where two points are \emph{incomparable} when neither is an ancestor of the other. Every point of the upper ray is an ancestor of every point of the core. Hence incomparable points lie in the core, so does their least common ancestor, and $a_T\le H^\vee_T\le H_T$. A \emph{ray} is a merge tree without incomparable points; for a ray $H^\vee_T=a_T$, whatever core has been chosen. Two distinct points of the same height are incomparable, because a proper ancestor is strictly higher.

\begin{lemma}[Elementary interleaving bounds]
\label{lem:p5-normalized-upper}
Let $T,G$ be compact-core merge trees.
\begin{enumerate}
\item \emph{Height range.} One has
\[
 |a_T-a_G|\le d_I(T,G)\le\max\Bigl\{|a_T-a_G|,\ \frac{H^\vee_T-a_T}2,\ \frac{H^\vee_G-a_G}2\Bigr\}.
\]
In particular $d_I(T,G)=|a_T-a_G|$ when both trees are rays.
\item \emph{Normalized trees.} If $a_T=a_G=c_0$ and the core heights of both trees lie in $[c_0,c_1]$, then $d_I(T,G)\le(c_1-c_0)/2$. In particular $d_I(T_f,T_g)\le1/2$ for any two continuous functions $f,g$ onto $[0,1]$ with finite merge trees.
\item \emph{Two separated points.} Let $x_1\ne x_2$ be points of $T$ of the same height $\theta_0$, put $\lambda=h_T(x_1\vee x_2)-\theta_0>0$, and let $0<\varepsilon_0\le\lambda/2$. If $G$ has exactly one point of some height $\theta$ with $\theta_0+\varepsilon_0\le\theta\le\theta_0+\lambda-\varepsilon_0$, then $d_I(T,G)\ge\varepsilon_0$. In particular, if $G$ has exactly one point of height $\theta_0+\lambda/2$, then $d_I(T,G)\ge\lambda/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix points $x_0\in T$ and $y_0\in G$ with $h_T(x_0)=a_T$ and $h_G(y_0)=a_G$.

\emph{Part~(1), lower bound.} Let $(F,B)$ be an $\varepsilon$-interleaving. Every point of $G$ has height at least $a_G$, and every point of $T$ has height at least $a_T$, so
\[
 a_G\le h_G\bigl(F(x_0)\bigr)=a_T+\varepsilon,\qquad
 a_T\le h_T\bigl(B(y_0)\bigr)=a_G+\varepsilon .
\]
Thus $\varepsilon\ge a_G-a_T$ and $\varepsilon\ge a_T-a_G$, that is, $\varepsilon\ge|a_T-a_G|$. Since $d_I(T,G)$ is the infimum of such $\varepsilon$, the lower bound follows.

\emph{Part~(1), upper bound.} Put
\[
 e=\max\Bigl\{|a_T-a_G|,\ \frac{H^\vee_T-a_T}2,\ \frac{H^\vee_G-a_G}2\Bigr\}\ge0
\]
and define
\[
 F(x)=\anc_G\bigl(y_0,h_T(x)+e\bigr)\quad(x\in T),\qquad
 B(y)=\anc_T\bigl(x_0,h_G(y)+e\bigr)\quad(y\in G).
\]
These points exist: $h_T(x)+e\ge a_T+(a_G-a_T)=a_G=h_G(y_0)$, and $h_G(y)+e\ge a_G+(a_T-a_G)=a_T=h_T(x_0)$. By construction $h_G(F(x))=h_T(x)+e$ and $h_T(B(y))=h_G(y)+e$. If $x\preceq z$ in $T$, then $h_T(x)\le h_T(z)$, and $F(x)$, $F(z)$ are the ancestors of the same point $y_0$ at the heights $h_T(x)+e\le h_T(z)+e$; the higher one is an ancestor of the lower one, so $F(x)\preceq F(z)$. Thus $F$ preserves ancestors. Likewise, if $y\preceq y'$ in $G$, then $B(y)$ and $B(y')$ are the ancestors of $x_0$ at the heights $h_G(y)+e\le h_G(y')+e$, so $B(y)\preceq B(y')$. Both maps raise heights by the constant $e$; by the computation of Section~\ref{subsec:p5-trees}, which uses only the path-metric formula and is therefore valid for compact cores, they are $1$-Lipschitz, hence continuous.

It remains to compute the composites. For $x\in T$,
\[
 B\bigl(F(x)\bigr)=\anc_T\bigl(x_0,h_G(F(x))+e\bigr)=\anc_T\bigl(x_0,h_T(x)+2e\bigr).
\]
We claim that $x_0$ and $x$ have a common ancestor of height at most $h_T(x)+2e$. If they are comparable, then $x_0\preceq x$, because $h_T(x_0)=a_T\le h_T(x)$ and a proper ancestor is strictly higher; so $x$ itself is a common ancestor. If they are incomparable, then by the definition of $H^\vee_T$ and of $e$,
\[
 h_T(x_0\vee x)\le H^\vee_T\le a_T+2e\le h_T(x)+2e .
\]
In both cases~\eqref{eq:p5-common-height} gives
\[
 \anc_T\bigl(x_0,h_T(x)+2e\bigr)=\anc_T\bigl(x,h_T(x)+2e\bigr)=x^{\uparrow2e},
\]
that is, $B(F(x))=x^{\uparrow2e}$. For $y\in G$ the computation is the same with the two trees exchanged: $F(B(y))=\anc_G(y_0,h_G(y)+2e)$; if $y_0$ and $y$ are comparable, then $y_0\preceq y$ and $y$ is a common ancestor, and otherwise $h_G(y_0\vee y)\le H^\vee_G\le a_G+2e\le h_G(y)+2e$; in both cases~\eqref{eq:p5-common-height} gives $F(B(y))=\anc_G(y,h_G(y)+2e)=y^{\uparrow2e}$. Hence $(F,B)$ is an $e$-interleaving and $d_I(T,G)\le e$. For two rays $H^\vee_T=a_T$ and $H^\vee_G=a_G$, so $e=|a_T-a_G|$ and the two bounds coincide.

\emph{Part~(2).} Here $|a_T-a_G|=0$, and $H^\vee_T\le H_T\le c_1$, $H^\vee_G\le H_G\le c_1$, because the core roots are points of the cores. Part~(1) gives $d_I(T,G)\le(c_1-c_0)/2$. For a continuous function $f$ onto $[0,1]$ with finite merge tree, the minimum height of $T_f$ is $\min f=0$ and its core, which ends at the root sample of height $\max f=1$, has heights in $[0,1]$.

\emph{Part~(3).} The points $x_1,x_2$ are distinct and of the same height, hence incomparable, and $x_1\vee x_2$ is a proper ancestor of both; so $\lambda>0$. Suppose that $(F,B)$ is an $\varepsilon$-interleaving with $\varepsilon<\varepsilon_0$, and put $t=\theta-\theta_0-\varepsilon$. The hypotheses on $\theta$ give
\[
 t\ge\varepsilon_0-\varepsilon>0,\qquad
 2\varepsilon+t=\theta-\theta_0+\varepsilon\le\lambda-\varepsilon_0+\varepsilon<\lambda .
\]
The points $F(x_1)^{\uparrow t}$ and $F(x_2)^{\uparrow t}$ of $G$ both have height $\theta_0+\varepsilon+t=\theta$. Since $G$ has exactly one point of this height, they coincide. Apply $B$ and use~\eqref{eq:p5-shift-commute} for the map $B$, and then the interleaving identity $BF(x)=x^{\uparrow2\varepsilon}$: for $i=1,2$,
\[
 B\bigl(F(x_i)^{\uparrow t}\bigr)=\bigl(BF(x_i)\bigr)^{\uparrow t}
 =\bigl(x_i^{\uparrow2\varepsilon}\bigr)^{\uparrow t}=x_i^{\uparrow(2\varepsilon+t)} .
\]
Therefore $x_1^{\uparrow(2\varepsilon+t)}=x_2^{\uparrow(2\varepsilon+t)}$. This point is a common ancestor of $x_1$ and $x_2$ of height $\theta_0+2\varepsilon+t<\theta_0+\lambda=h_T(x_1\vee x_2)$. But every common ancestor of $x_1$ and $x_2$ is an ancestor of $x_1\vee x_2$ and has height at least $h_T(x_1\vee x_2)$. This contradiction shows that every interleaving parameter is at least $\varepsilon_0$, so $d_I(T,G)\ge\varepsilon_0$. The last assertion is the case $\varepsilon_0=\lambda/2$, $\theta=\theta_0+\lambda/2$.
\end{proof}

Part~(3) is symmetric: it applies equally to two separated points of $G$ and a height at which $T$ has one point. It says that an interleaving cannot identify two points earlier, up to its parameter, than their own tree does. In contrast with Lemma~\ref{lem:p5-protected}, it places no condition on the heights of the leaves of the other tree. Figure~\ref{fig:p5-half} shows the family to which it is applied.

\begin{proposition}[Normalized blind pairs approaching one half]
\label{prop:p5-normalized-half}
Fix an integer $k\ge1$ and $0<\varepsilon<1/20$.
Use the following common deep minima and deep saddles:
\[
 f\!\left(\frac{2j+1}{4k}\right)=\frac{\varepsilon j}{k}
   \quad(0\le j\le k-1),\qquad
 f\!\left(\frac{j}{2k}\right)
      =2\varepsilon+\frac{j\varepsilon}{4k}
   \quad(1\le j\le k-1).
\]
When $k=1$, the saddle family is empty.  In every function below
put $f(0)=\varepsilon$ and interpolate linearly between the stated
points.  All sample weights are uniform on the critical nodes, and
the feature cost is the squared distance between their positions
in $[0,1]$.

\begin{enumerate}
\item For the even-node family, additionally set
\[
 f(5/8)=1-\varepsilon,\qquad f(3/4)=3\varepsilon,\qquad f(1)=1.
\]
Let $g$ have the same interpolation data except that
$g(3/4)=1-2\varepsilon$.  Let $g'$ be obtained from $f$ by
deleting the interpolation nodes at $5/8$ and $3/4$.
All three functions are onto $[0,1]$ and have distinct critical
values.  The trees of $f$ and $g$ each have $n=2k+2$ critical
nodes, whereas that of $g'$ has $n-2$.  Put
${d_{\rm e}}=1/2-2\varepsilon$.  Then
\[
 d_I(T_f,T_g)=d_B(T_f,T_g)
 =d_I(T_f,T_{g'})=d_B(T_f,T_{g'})={d_{\rm e}}.
\]
For every $0<\alpha\le1$ and $q>0$, for both LCA and SP kernels,
\begin{gather*}
 \pFGW_{\alpha,m,q}(T_f,T_g)=0
       \quad\text{if }0<m\le1-\frac1n,\\
 \pFGW_{\alpha,m,q}(T_f,T_{g'})=0
       \quad\text{if }0<m\le1-\frac2n.
\end{gather*}

\item For the odd-node family, instead set
\[
 f(5/8)=1,\qquad f(3/4)=3\varepsilon,\qquad f(1)=1-\varepsilon.
\]
Let $g$ again change only the value at $3/4$ to $1-2\varepsilon$.
Both functions are onto $[0,1]$, have distinct critical values,
and have $n=2k+1$ critical nodes each.  Put
${d_{\rm o}}=(1-3\varepsilon)/2$.  Then
\[
 d_I(T_f,T_g)=d_B(T_f,T_g)={d_{\rm o}},
 \qquad
 \pFGW_{\alpha,m,q}(T_f,T_g)=0
       \quad\text{if }0<m\le1-\frac1n,
\]
again for both kernels, all $0<\alpha\le1$, and all $q>0$.
\end{enumerate}
The zero-energy statements remain valid for every loss
$\varphi$ with $\varphi(0)=0$ and every feature cost compatible
with the indicated identifications of retained samples.
\end{proposition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[name=fun, width=0.47\linewidth, height=5.6cm,
  xmin=0, xmax=1, ymin=-0.03, ymax=1.08,
  xtick={0,0.25,0.5,0.625,0.75,1}, xticklabels={$0$,$\frac14$,$\frac12$,$\frac58$,$\frac34$,$1$},
  ytick={0,0.12,1}, yticklabels={$0$,$3\varepsilon$,$1$},
  tick label style={font=\footnotesize}, title={\footnotesize (a) the functions}, title style={yshift=-1ex},
  legend style={font=\footnotesize, at={(0.03,0.62)}, anchor=west, draw=none, fill=none}, legend cell align=left]
\addplot[black, line width=0.9pt] coordinates {(0,0.04) (0.125,0) (0.25,0.085) (0.375,0.02) (0.625,0.96) (0.75,0.12) (1,1)};
\addlegendentry{$f$}
\addplot[citeblue, dashed, line width=0.9pt] coordinates {(0.625,0.96) (0.75,0.92) (1,1)};
\addlegendentry{$g$}
\addplot[linkred, densely dotted, line width=1.1pt] coordinates {(0.375,0.02) (1,1)};
\addlegendentry{$g'$}
\node[font=\scriptsize, anchor=north] at (axis cs:0.775,0.90) {$1-2\varepsilon$};
\node[font=\scriptsize, anchor=west] at (axis cs:0.77,0.10) {$b$};
\node[font=\scriptsize, anchor=south east] at (axis cs:0.62,0.95) {$w_b$};
\end{axis}
\begin{scope}[shift={($(fun.south east)+(1.0cm,0)$)}, y=3.72cm, x=1cm]
 % heights: the axis of panel (a) maps [-0.03,1.08] to its height; this panel uses its own scale
 \node[font=\footnotesize] at (1.9,1.165) {(b) the merge trees};
 \draw[gray] (0,0) -- (0,1.08);
 \foreach \h/\lab in {0/$0$, 0.12/$3\varepsilon$, 0.96/$1-\varepsilon$} \draw[gray] (-0.06,\h) -- (0.06,\h) node[left=2pt, font=\scriptsize, text=black] {\lab};
 % T_f
 \draw[line width=0.9pt] (0.45,0) -- (0.45,0.085) -- (0.85,0.085) -- (0.85,0.02);
 \draw[line width=0.9pt] (0.65,0.085) -- (0.65,0.96) -- (1.45,0.96) -- (1.45,0.12);
 \draw[line width=0.9pt, -{Stealth}] (1.05,0.96) -- (1.05,1.1);
 \fill (1.45,0.12) circle (1.4pt) node[below, font=\footnotesize] {$b$};
 \fill (1.05,0.96) circle (1.4pt) node[above left=-1pt, font=\footnotesize] {$w_b$};
 \fill (0.45,0) circle (1.4pt) node[below, font=\footnotesize] {$a$};
 \draw[<->, >=Stealth, gray] (1.75,0.12) -- (1.75,0.96) node[midway, right=-1pt, font=\scriptsize, text=black] {$2e$};
 \node[font=\footnotesize] at (0.95,-0.14) {$T_f$};
 % T_g
 \begin{scope}[shift={(2.6,0)}]
 \draw[citeblue, line width=0.9pt] (0.45,0) -- (0.45,0.085) -- (0.85,0.085) -- (0.85,0.02);
 \draw[citeblue, line width=0.9pt] (0.65,0.085) -- (0.65,0.96) -- (1.25,0.96) -- (1.25,0.92);
 \draw[citeblue, line width=0.9pt, -{Stealth}] (0.95,0.96) -- (0.95,1.1);
 \fill[citeblue] (1.25,0.92) circle (1.4pt);
 \draw[gray, densely dashed] (0.3,0.54) -- (1.45,0.54) node[right=-2pt, font=\scriptsize, text=black] {$3\varepsilon+e$};
 \node[font=\footnotesize] at (0.85,-0.14) {$T_g$};
 \end{scope}
\end{scope}
\end{tikzpicture}

\medskip
\begin{tikzpicture}
\begin{axis}[width=0.62\linewidth, height=3.9cm,
  xmin=0, xmax=1, ymin=-0.06, ymax=0.62,
  xtick={0,0.8333,1}, xticklabels={$0$,$1-\frac1n$,$1$},
  ytick={0,0.5}, yticklabels={$0$,$\frac12$},
  xlabel={\footnotesize transported mass $m$}, tick label style={font=\footnotesize},
  title={\footnotesize (c) LCA: $\sup\{d_I:\pFGW_{\alpha,m,q}=0\}$}, title style={yshift=-1ex}]
\addplot[black, line width=1.1pt] coordinates {(0,0.5) (0.8333,0.5)};
\addplot[black, line width=1.1pt] coordinates {(0.8333,0) (1,0)};
\addplot[only marks, mark=*, mark size=1.8pt] coordinates {(0.8333,0.5)};
\addplot[only marks, mark=o, mark size=1.8pt] coordinates {(0.8333,0) (0,0.5)};
\addplot[only marks, mark=*, mark size=1.8pt] coordinates {(1,0)};
\draw[gray, densely dashed] (axis cs:0.8333,0) -- (axis cs:0.8333,0.5);
\end{axis}
\end{tikzpicture}
\caption{The even family of Proposition~\ref{prop:p5-normalized-half} for $k=2$ and $\varepsilon=1/25$. (a) The function $f$, the function $g$ with the minimum at $x=3/4$ raised from $3\varepsilon$ to $1-2\varepsilon$ (dashed), and $g'$ with that minimum and its saddle removed (dotted). (b) The merge trees of $f$ and $g$: the branch of $b$ in $T_f$ has length $2e=1-4\varepsilon$, while $T_g$ has a single point at the height $3\varepsilon+e$ (dashed level), so Lemma~\ref{lem:p5-normalized-upper}(3) gives $d_I\ge e$. (c) The LCA zero-energy supremum of Corollary~\ref{cor:p5-normalized-supremum} as a function of the transported mass, for $n$ uniformly weighted critical nodes.}
\label{fig:p5-half}
\end{figure}

\begin{proof}
\emph{Step 1: critical points and their order.}
The deep minima have values in $[0,\varepsilon)$, and the deep saddles, when present, have values in $(2\varepsilon,9\varepsilon/4)$. Because $0<\varepsilon<1/20$,
\[
 0\le\text{deep minima}<\varepsilon
   <2\varepsilon
   <\text{deep saddles}<\frac94\varepsilon
   <3\varepsilon<1-2\varepsilon<1-\varepsilon<1.
\]
The comparisons involving a deep saddle are read only when that family is nonempty. The interpolation nodes in $(0,1/2)$ are the alternating deep minima and deep saddles of the statement; the last one is the deep minimum at $(2k-1)/(4k)<1/2$. They are followed by the nodes $5/8$, $3/4$ and $1$.

By the displayed order, every deep minimum is lower than its two neighbouring nodes and is a strict local minimum, and every deep saddle is higher than its two neighbouring nodes, which are deep minima; it is a strict local maximum at which the sublevel components of these two minima merge. Denote by $b$ the node at $x=3/4$ and by $w_b$ the node at $x=5/8$. In $f$ and in $g$ the value at $b$ is smaller than the values at $5/8$ and at $1$, so $b$ is a strict local minimum, and the value at $w_b$ exceeds the values at its neighbours $(2k-1)/(4k)$ and $3/4$, so $w_b$ is a merge saddle. The boundary point $0$ has the value $\varepsilon$, larger than the value $0$ of its neighbour $1/(4k)$; it is a boundary local maximum, which only extends the component of the first deep minimum, merges no two components and creates no node.

In the even family the endpoint $1$ is the unique global maximum and gives the designated root sample. There are $k$ deep minima, $k-1$ deep saddles, the minimum $b$, the saddle $w_b$ and the root, in total
\[
 k+(k-1)+1+1+1=2k+2
\]
nodes for $f$ and for $g$. Deleting the interpolation nodes $w_b$ and $b$ makes $g'$ affine and strictly increasing from the last deep minimum to the endpoint, of height one. Thus $g'$ has exactly the $k$ deep minima, the $k-1$ deep saddles and the root: $2k=n-2$ nodes.

In the odd family $w_b$ is the unique global maximum, of height one. It is both the merge saddle and the designated root and is counted once. The right endpoint has height $1-\varepsilon>1-2\varepsilon>3\varepsilon$; it is a boundary local maximum that merges no two components and creates no node. The number of nodes is $k+(k-1)+1+1=2k+1$ for $f$ and for $g$. In all cases the first deep minimum has height zero and the global maximum has height one, so the functions are onto $[0,1]$ by continuity. The displayed strict inequalities and the strictly increasing values within each indexed family show that the critical values of each function are pairwise distinct.

\emph{Step 2: the two trees share everything except one branch.}
Write $\gamma$ for the common value of $f$ and $g$ at $w_b$: $\gamma=1-\varepsilon$ in the even family and $\gamma=1$ in the odd family. On $[0,(2k-1)/(4k)]$ every interpolation value is smaller than $9\varepsilon/4$, so this whole interval lies in one component of $\{f\le t\}$ as soon as $t\ge9\varepsilon/4$. For $3\varepsilon\le t<\gamma$ the point $x=3/4$ lies in $\{f\le t\}$, and its component is an interval contained in $(5/8,1]$, because $f(5/8)=\gamma>t$. At $t=\gamma$ this component meets, at $x=5/8$, the component containing all deep minima. Hence in $T_f$ the leaf $b$ has height $3\varepsilon$, the lowest ancestor of $b$ with another descendant leaf is the node $w_b$, of height $\gamma$, and
\[
 \ell_b=\gamma-3\varepsilon .
\]
The same description holds for $T_g$, with the leaf at $x=3/4$ of height $1-2\varepsilon<\gamma$ in place of $3\varepsilon$.

The functions $f$ and $g$ coincide on $[0,5/8]$ and at $x=1$. A point of $T_f$ outside the branch $[b,w_b)$ is either a component of some $\{f\le t\}$ with $t<\gamma$ that is contained in $[0,5/8)$, or the unique component of $\{f\le t\}$ for some $t\ge\gamma$; uniqueness holds because for $t\ge\gamma$ the sublevel set contains $[0,5/8]$ and meets $[5/8,1]$ in an interval starting at $5/8$. The same is true for $g$, with the same components in $[0,5/8)$. Therefore removing the branch of the leaf at $x=3/4$ from $T_f$ and from $T_g$ leaves the same tree $\Gamma$, with the same heights and the same ancestor order, and with the critical nodes other than $b$ at the same positions. The set $\Gamma$ is ancestor closed in both trees: an ancestor of a point of $\Gamma$ is not on the removed branch, since all descendants of a point of the branch lie on the branch. In particular least common ancestors and upward shifts of points of $\Gamma$ are the same in $\Gamma$, in $T_f$ and in $T_g$. Let $a\in\Gamma$ be the first deep minimum, of height zero; the node $w_b$ is an ancestor of $a$.

In the even family put $\Omega_k=[0,(2k-1)/(4k)]$. The function $g'$ coincides with $f$ on $\Omega_k$ and is strictly increasing afterwards. Every nonempty sublevel component of $g'$ meets $\Omega_k$: its portion outside $\Omega_k$, when present, is a single interval attached to the rightmost component in $\Omega_k$, and cannot create a new component or join two components already separated inside $\Omega_k$. Intersecting with $\Omega_k$ therefore identifies the components of $\{g'\le t\}$ with the components of $\{f|_{\Omega_k}\le t\}$ for every $t$. The same identification holds for the components of $f$ corresponding to points of $\Gamma$: below $\gamma$, the extra component at $b$ has been removed, and the rightward extension of the last deep component creates no further join; at and above $\gamma$, the set $\Omega_k$ and the remaining sublevel set are both connected. These component identifications commute with inclusions as $t$ increases. They give a height-preserving, ancestor-preserving isomorphism $T_{g'}\cong\Gamma$, which is the identification used below. The point $w_b$ still exists in $\Gamma$ as a geometric point of height $\gamma$, but it is regular and is not a critical sample of $g'$.

Consequently, for two critical samples $x,z$ other than $b$, the least common ancestor $x\vee z$ is the same point of $\Gamma$ in both trees of a pair, and
\[
 U_{xz}=V_{xz},\qquad U_{xx}=V_{xx},\qquad
 S^T_{xz}=2U_{xz}-U_{xx}-U_{zz}=2V_{xz}-V_{xx}-V_{zz}=S^G_{xz}.
\]
For the deletion pair the same holds for the $n-2$ critical samples of $g'$.

\emph{Step 3: feasible zero-energy plans.}
For the moved-leaf pair there are $n-1$ critical samples other than $b$ in each tree. Put $C_{xx}=m/(n-1)$ on their identified pairs and let all other entries be zero. The total mass is $m$, and both marginal constraints read $m/(n-1)\le1/n$, that is, $m\le1-1/n$. For the even deletion pair use $C_{xx}=m/(n-2)$ on the $n-2$ samples of $g'$. The source constraint is $m/(n-2)\le1/n$, that is, $m\le1-2/n$, and the target constraint is $m/(n-2)\le1/(n-2)$, which holds because $m\le1$. In each plan all supported LCA and SP discrepancies vanish by Step~2, and the feature cost is zero on every supported pair because the positions coincide. Hence
\[
 E^\alpha_{\varphi,A}(C)=\alpha\sum_{x,z}\varphi(0)\,C_{xx}C_{zz}+(1-\alpha)\,m\sum_xA_{xx}C_{xx}=0
\]
for both kernels, every loss and every compatible feature cost, and the minimum of the nonnegative fused energy is zero.

\emph{Step 4: the bottleneck distance.}
The deep saddle of index $j$ lies between the deep minima of indices $j-1$ and $j$, and both the deep saddle values and the deep minimum values increase with $j$. By the elder rule the deep minimum of index $j\ge1$ therefore dies at the deep saddle of index $j$, where it merges with the component of the lower minimum of index $0$. The common finite diagram points are
\[
 \left(\frac{\varepsilon j}{k},
          2\varepsilon+\frac{j\varepsilon}{4k}\right)
          \quad(1\le j\le k-1),
\]
and every diagram has the essential point $(0,\infty)$. The diagram of $T_f$ has the additional point $P=(3\varepsilon,\gamma)$, that of $T_g$ the additional point $P'=(1-2\varepsilon,\gamma)$, and that of $T_{g'}$ no additional point. Put
\[
 e=\frac{\gamma-3\varepsilon}{2}=\frac{\ell_b}2 ;
\]
thus $e=d_{\rm e}=1/2-2\varepsilon$ in the even family and $e=d_{\rm o}=(1-3\varepsilon)/2$ in the odd family.

A matching sends $P$ to the diagonal, to $P'$ when it is present, to a common finite point, or to the essential point. The first cost is $(\gamma-3\varepsilon)/2=e$. The second is $\max\{|1-2\varepsilon-3\varepsilon|,|\gamma-\gamma|\}=1-5\varepsilon$, and
\[
 1-5\varepsilon-e=\frac12-3\varepsilon\ \ (\text{even}),\qquad
 1-5\varepsilon-e=\frac12-\frac72\varepsilon\ \ (\text{odd}),
\]
both positive. A common finite point has death coordinate smaller than $9\varepsilon/4$, so the third cost is larger than $\gamma-9\varepsilon/4$, and
\[
 \gamma-\frac94\varepsilon-e
   =\frac{\gamma}{2}-\frac34\varepsilon
   \ge\frac{1-\varepsilon}2-\frac34\varepsilon=\frac12-\frac54\varepsilon>0 .
\]
The fourth cost is infinite. Hence every matching costs at least $e$, and $d_B\ge e$ for all the pairs. Conversely, match every common point to itself and send $P$, and $P'$ when present, to the diagonal. The cost of $P'$ is $(\gamma-1+2\varepsilon)/2$, which is $\varepsilon/2$ in the even family and $\varepsilon$ in the odd family; both are smaller than $e$, since $e-\varepsilon\ge1/2-3\varepsilon>0$. This matching costs $e$, so $d_B=e$.

\emph{Step 5: the lower bound $d_I\ge e$.}
Let $T=T_f$ and let $G$ be $T_g$ or, in the even family, $T_{g'}$. Apply Lemma~\ref{lem:p5-normalized-upper}(3) to the points
\[
 x_1=b,\qquad x_2=\anc_T(a,3\varepsilon)
\]
of $T$, of the common height $\theta_0=3\varepsilon$; the second exists because $h_T(a)=0$. They are distinct: $a$ is a descendant of $x_2$, whereas the leaf $b$ has no descendant other than itself, and $a\ne b$. The point $w_b$ is a common ancestor of $b$ and $a$, hence of $x_1$ and of $x_2$, since $x_2$ is the ancestor of $a$ at a height below $h_T(w_b)=\gamma$. Conversely a common ancestor of $x_1$ and $x_2$ is an ancestor of $b$ with the descendant leaf $a\ne b$, hence an ancestor of $w_b$. So $x_1\vee x_2=w_b$ and
\[
 \lambda=h_T(w_b)-\theta_0=\gamma-3\varepsilon=2e,\qquad
 \theta_0+\frac\lambda2=3\varepsilon+e=\frac{\gamma+3\varepsilon}2 .
\]
We show that $G$ has exactly one point of this height $\theta_*=(\gamma+3\varepsilon)/2$. First,
\[
 \frac94\varepsilon<3\varepsilon<\theta_*\le\frac{1+3\varepsilon}2<1-2\varepsilon ,
\]
the last inequality being $7\varepsilon<1$. Let $g_*$ be $g$ or $g'$. On $[0,(2k-1)/(4k)]$ all interpolation values of $g_*$ are smaller than $9\varepsilon/4<\theta_*$, so this interval is contained in $\{g_*\le\theta_*\}$. On the next piece $g_*$ is affine and increasing, from the last deep minimum, below $\theta_*$, to the value $\gamma>\theta_*$ at $5/8$ for $g$, or to the value $1>\theta_*$ at $x=1$ for $g'$; it crosses the level $\theta_*$ once, at a point $x_*$. For $g$ the remaining interpolation values, $\gamma$ at $5/8$, $1-2\varepsilon$ at $3/4$ and $g(1)\ge1-\varepsilon$, all exceed $\theta_*$, so $g>\theta_*$ on $[5/8,1]$. Hence
\[
 \{g_*\le\theta_*\}=[0,x_*]
\]
is nonempty and connected, and $G$ has exactly one point of height $\theta_*$. Lemma~\ref{lem:p5-normalized-upper}(3) gives $d_I(T,G)\ge\lambda/2=e$.

\emph{Step 6: explicit interleavings for the upper bound $d_I\le e$.}
Regard $\Gamma$ as a subset of both trees. Write $[b,w_b)$ for the removed branch of $T$, and $[b',w_b)$ for the removed branch of $G=T_g$, where $b'$ is the leaf of $T_g$ at $x=3/4$; for $G=T_{g'}=\Gamma$ there is no such branch. Define $F:T\to G$ and $B:G\to T$ by
\[
 F(x)=
 \begin{cases}
 x^{\uparrow e},&x\in\Gamma,\\
 \anc_G\bigl(a,h_T(x)+e\bigr),&x\in[b,w_b),
 \end{cases}
 \qquad
 B(y)=
 \begin{cases}
 y^{\uparrow e},&y\in\Gamma,\\
 \anc_T\bigl(a,h_G(y)+e\bigr),&y\in[b',w_b).
 \end{cases}
\]
The points in the first lines lie in $\Gamma$, because $\Gamma$ is ancestor closed. The points in the second lines exist because all heights are at least $0=h(a)$, and they lie in $\Gamma$, being ancestors of $a$. Both maps raise heights by exactly $e$.

\emph{$F$ preserves ancestors.} Let $x\preceq z$ in $T$. If $x,z\in\Gamma$, then $F(x)=x^{\uparrow e}\preceq z^{\uparrow e}=F(z)$. If $x,z\in[b,w_b)$, then $F(x)$ and $F(z)$ are the ancestors of $a$ at the heights $h_T(x)+e\le h_T(z)+e$, so $F(x)\preceq F(z)$. If $x\in[b,w_b)$ and $z\in\Gamma$, then $z$ is an ancestor of $x$ outside the branch, hence $w_b\preceq z$, and $a\preceq w_b\preceq z$ gives
\[
 F(z)=z^{\uparrow e}=\anc_G\bigl(a,h_T(z)+e\bigr)\succeq\anc_G\bigl(a,h_T(x)+e\bigr)=F(x).
\]
The case $x\in\Gamma$, $z\in[b,w_b)$ does not occur, because every descendant of a point of the branch lies on the branch.

\emph{$B$ preserves ancestors.} For $G=T_{g'}$ the map $B$ is the upward shift by $e$. For $G=T_g$ let $y\preceq y'$ in $G$. If $y,y'\in\Gamma$, then $B(y)=y^{\uparrow e}\preceq y'^{\,\uparrow e}=B(y')$. If $y,y'\in[b',w_b)$, then $B(y)$ and $B(y')$ are the ancestors of $a$ at the heights $h_G(y)+e\le h_G(y')+e$. If $y\in[b',w_b)$ and $y'\in\Gamma$, then $w_b\preceq y'$ and $a\preceq w_b\preceq y'$, so
\[
 B(y')=y'^{\,\uparrow e}=\anc_T\bigl(a,h_G(y')+e\bigr)\succeq\anc_T\bigl(a,h_G(y)+e\bigr)=B(y).
\]
The fourth case does not occur, as before. Both maps are therefore continuous.

\emph{The composite $BF$.} For $x\in\Gamma$ the point $F(x)=x^{\uparrow e}$ lies in $\Gamma$, so $B(F(x))=(x^{\uparrow e})^{\uparrow e}=x^{\uparrow2e}$. For $x\in[b,w_b)$ the point $F(x)$ is the ancestor of $a$ of height $h_T(x)+e$ and lies in $\Gamma$, so
\[
 B\bigl(F(x)\bigr)=F(x)^{\uparrow e}=\anc_T\bigl(a,h_T(x)+2e\bigr).
\]
Since $h_T(x)\ge h_T(b)=3\varepsilon$,
\[
 h_T(x)+2e\ge3\varepsilon+(\gamma-3\varepsilon)=\gamma=h_T(w_b),
\]
and $w_b$ is a common ancestor of $a$ and $x$. By~\eqref{eq:p5-common-height},
$\anc_T(a,h_T(x)+2e)=\anc_T(x,h_T(x)+2e)=x^{\uparrow2e}$.

\emph{The composite $FB$.} For $y\in\Gamma$ the point $B(y)=y^{\uparrow e}$ lies in $\Gamma$, so $F(B(y))=y^{\uparrow2e}$. This is the only case for $G=T_{g'}$. For $G=T_g$ and $y\in[b',w_b)$ the point $B(y)$ is the ancestor of $a$ of height $h_G(y)+e$ and lies in $\Gamma$, so $F(B(y))=\anc_G(a,h_G(y)+2e)$. Since $h_G(y)\ge h_G(b')=1-2\varepsilon$,
\[
 h_G(y)+2e
 \ge(1-2\varepsilon)+(\gamma-3\varepsilon)
 =\gamma+(1-5\varepsilon)>\gamma=h_G(w_b),
\]
and $w_b$ is a common ancestor of $a$ and $y$ in $G$. By~\eqref{eq:p5-common-height}, $F(B(y))=\anc_G(y,h_G(y)+2e)=y^{\uparrow2e}$.

Thus $(F,B)$ is an $e$-interleaving and $d_I\le e$. With Steps~4 and~5, $d_I=d_B=e$ for every pair of the statement.
\end{proof}

\begin{corollary}[Exact normalized zero-energy supremum]
\label{cor:p5-normalized-supremum}
Fix an integer $n\ge3$, a mass $m\in(0,1]$, a structure
weight $0<\alpha\le1$, and an exponent $q>0$.
Let $\mathcal P_n^{\rm PL}$ consist of pairs of continuous piecewise-linear
functions $f,g:[0,1]\to[0,1]$ that are onto, have distinct
critical values in each function, and have exactly $n$ critical
merge-tree nodes each.  Give their critical nodes uniform
probabilities and use squared coordinate feature costs.
With the LCA kernel,
\[
 \sup\left\{d_I(T_f,T_g):
       (f,g)\in\mathcal P_n^{\rm PL},\
       \pFGW_{\alpha,m,q}(T_f,T_g)=0\right\}
 =
 \begin{cases}
  1/2,&0<m\le1-1/n,\\
  0,&1-1/n<m\le1.
 \end{cases}
\]
With the SP kernel the same supremum equals $1/2$ for $0<m\le1-1/n$. For $n=2$ it is zero for every $m$ and both kernels. If the common node count is allowed to vary, then for every fixed $0<m<1$ the zero-energy supremum is $1/2$ for both the LCA and SP kernels. If the common range $[0,1]$ is replaced by an interval $[c_0,c_1]$ with $c_0<c_1$, every value above is multiplied by $c_1-c_0$.
\end{corollary}

\begin{proof}
\emph{The range $0<m\le1-1/n$.} Lemma~\ref{lem:p5-normalized-upper}(2) bounds every distance in the displayed set by $1/2$, for either kernel. If $n\ge4$ is even, write $n=2k+2$ with $k\ge1$ and use the moved-leaf pair of the even family of Proposition~\ref{prop:p5-normalized-half}. It belongs to $\mathcal P_n^{\rm PL}$, has zero fused energy for both kernels, and has distance $1/2-2\varepsilon$. If $n\ge3$ is odd, write $n=2k+1$ with $k\ge1$ and use the odd family, whose distance is $(1-3\varepsilon)/2$. Letting $\varepsilon\downarrow0$ in $(0,1/20)$ gives admissible zero-energy pairs whose distances tend to $1/2$. Therefore the supremum is $1/2$ for every $n\ge3$ and both kernels. This is a supremum statement. Proposition~\ref{prop:p5-ray-radius} below proves that no pair with a unique minimum leaf in each tree can attain $1/2$; in particular, attainment is impossible under distinct critical values.

\emph{The range $m>1-1/n$, LCA kernel.} Theorem~\ref{thm:p5-partial-comparison} with uniform weights, $\eta=1/n$, gives
\[
 \alpha\left(\frac1n-(1-m)\right)^2d_I(T_f,T_g)^q
 \le\pFGW_{\alpha,m,q}(T_f,T_g).
\]
The coefficient on the left is strictly positive, so zero energy implies $d_I(T_f,T_g)=0$. The zero-energy set is nonempty: pair any function $f$ of the even or odd family with itself and put $C_{xx}=m/n\le1/n$ on its $n$ critical nodes. All discrepancies and feature costs of this plan vanish, and $d_I(T_f,T_f)=0$. Thus the supremum is exactly zero.

\emph{The case $n=2$.} The two critical nodes are the minimum, of height zero, and the designated root, of height one. A tree with two incomparable points has at least two leaves and their least common ancestor, hence at least three critical nodes. Thus every tree of the two-node class is a ray with minimum height zero, and Lemma~\ref{lem:p5-normalized-upper}(1) gives $d_I=0$ for every pair, whatever the transported mass and the kernel. The zero-energy set contains the pair $(f,f)$ with $f(x)=x$ and the plan $C_{xx}=m/2$, so the supremum is zero.

\emph{Varying node count.} Fix $m<1$ and choose an even integer $n\ge\max\{4,1/(1-m)\}$. Then $m\le1-1/n$, and the even moved-leaf family with this $n$ has zero energy for both kernels while its distances tend to $1/2$. The upper bound of Lemma~\ref{lem:p5-normalized-upper}(2) does not depend on the kernel, on the weights or on the node count, so $1/2$ is the exact supremum.

\emph{Another common range.} Let $f=c_0+(c_1-c_0)\tilde f$ and $g=c_0+(c_1-c_0)\tilde g$ with $\tilde f,\tilde g$ onto $[0,1]$. The sublevel sets satisfy $\{f\le c_0+(c_1-c_0)t\}=\{\tilde f\le t\}$, so $T_f$ is $T_{\tilde f}$ with every height $h$ replaced by $c_0+(c_1-c_0)h$, with the same critical nodes at the same positions. Hence the LCA kernels satisfy $U=c_0+(c_1-c_0)\widetilde U$ and $V=c_0+(c_1-c_0)\widetilde V$, the SP kernels are multiplied by $c_1-c_0$, and the feature costs are unchanged. For every plan and every $q$ the structure energy is multiplied by $(c_1-c_0)^q>0$, so a fused energy vanishes for $(f,g)$ exactly when it vanishes for $(\tilde f,\tilde g)$. An $\varepsilon$-interleaving of $T_{\tilde f},T_{\tilde g}$ is a $(c_1-c_0)\varepsilon$-interleaving of $T_f,T_g$ and conversely, so $d_I(T_f,T_g)=(c_1-c_0)\,d_I(T_{\tilde f},T_{\tilde g})$. All the suprema are therefore multiplied by $c_1-c_0$.
\end{proof}

\subsection{Path kernels}
\label{subsec:p5-sp}

The SP kernel forgets the absolute heights of the nodes, and this produces blind spots at every transported mass.

\begin{proposition}[SP blind spots]
\label{prop:p5-sp-blind}
\leavevmode
\begin{enumerate}
\item Let $f$ be a continuous function on a compact space whose merge tree is finite, let $\vartheta\in\mathbb R$, and give the critical nodes of $T_f$ and $T_{f+\vartheta}$ the same probabilities under the identification by position. Assume that the nonnegative feature cost vanishes on each pair of corresponding critical samples; common Euclidean coordinate features are one such choice when the domain is embedded in Euclidean space. Then $\pFGW_{\alpha,m,q}(T_f,T_{f+\vartheta})=0$ for the SP kernel and every $m$, $\alpha$, $q$, while $d_I(T_f,T_{f+\vartheta})=|\vartheta|$.
\item Let $X\subset\mathbb R^2$ be an embedded tripod: the segments $[o,a]$, $[o,b]$, $[o,c]$ have lengths $2,1,3$ and intersect pairwise only at $o$. Let
\begin{gather*}
 f_1(x)=\begin{cases}2-|x-o|&\text{on }[o,a]\cup[o,b],\\ 2+|x-o|&\text{on }[o,c],\end{cases}\\
 f_2(x)=\begin{cases}3-|x-o|&\text{on }[o,b]\cup[o,c],\\ 3+|x-o|&\text{on }[o,a].\end{cases}
\end{gather*}
Both functions map $X$ onto $[0,5]$ and have the critical points $a,b,c,o$. With any common probabilities on these four points and coordinate features, $\pFGW_{\alpha,m,q}=0$ for the SP kernel and every $m$, $\alpha$, $q$, whereas the LCA kernels differ and $d_I(T_{f_1},T_{f_2})=d_B(T_{f_1},T_{f_2})=1/2$. After division by $5$ both functions have range $[0,1]$ and $d_I=d_B=1/10$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Write $T=T_f$ and $T'=T_{f+\vartheta}$. For every real $t$,
\[
 \{f+\vartheta\le t+\vartheta\}=\{f\le t\},
\]
so the connected components of the sublevel set of $f+\vartheta$ at level $t+\vartheta$ are those of $f$ at level $t$, with the same inclusions as $t$ increases. Let $\iota:T\to T'$ send the point of $T$ of height $t$ given by a component to the point of $T'$ of height $t+\vartheta$ given by the same component. Then $\iota$ is a bijection, $x\preceq z$ holds if and only if $\iota x\preceq\iota z$, and $h_{T'}(\iota x)=h_T(x)+\vartheta$; consequently $\iota(x\vee z)=\iota x\vee\iota z$ and $\iota(x^{\uparrow s})=(\iota x)^{\uparrow s}$. The two functions have the same local minima, the same merge saddles and the same points of global maximum, so $\iota$ identifies the critical nodes at the same positions. For identified nodes $x,z$,
\[
 S^{T'}_{xz}=2\bigl(h_T(x\vee z)+\vartheta\bigr)-\bigl(h_T(x)+\vartheta\bigr)-\bigl(h_T(z)+\vartheta\bigr)=S^T_{xz}.
\]
By hypothesis $A_{x,\iota x}=0$ at every corresponding critical sample. The plan with $C_{x,\iota x}=m\,p_x$ on identified pairs has row and column sums $m\,p_x\le p_x$ and mass $m$; all its SP discrepancies vanish and its feature cost vanishes on the support. Hence $\pFGW_{\alpha,m,q}=0$ for the SP kernel.

For the distance, the minimum heights of the two trees are $\min f$ and $\min f+\vartheta$, so Lemma~\ref{lem:p5-normalized-upper}(1) gives $d_I(T,T')\ge|\vartheta|$. For the reverse inequality assume first $\vartheta\ge0$, and put $F=\iota$ and $B(\iota x)=x^{\uparrow2\vartheta}$. Both maps preserve ancestors, and
\begin{gather*}
 h_{T'}(Fx)=h_T(x)+\vartheta,\qquad
 h_T\bigl(B(\iota x)\bigr)=h_T(x)+2\vartheta=h_{T'}(\iota x)+\vartheta,\\
 BF(x)=x^{\uparrow2\vartheta},\qquad
 FB(\iota x)=\iota\bigl(x^{\uparrow2\vartheta}\bigr)=(\iota x)^{\uparrow2\vartheta},
\end{gather*}
so $(F,B)$ is a $\vartheta$-interleaving and $d_I(T,T')\le\vartheta$. If $\vartheta<0$, then $f=(f+\vartheta)+|\vartheta|$, and the case just treated, applied to the function $f+\vartheta$ and the translation $|\vartheta|$, gives a $|\vartheta|$-interleaving of $T'$ and $T$; exchanging its two maps gives one of $T$ and $T'$. Hence $d_I(T,T')=|\vartheta|$ in all cases, in agreement with~\cite[Proposition~12.1]{compII}.

(2) \emph{The two trees.} On each segment both functions are affine in the distance to $o$, and their values at the four points are
\[
 \begin{array}{c|cccc}
  &a&b&o&c\\\hline
 f_1&0&1&2&5\\
 f_2&5&2&3&0
 \end{array}
\]
so both map $X$ onto $[0,5]$. For $f_1$ the local minima are $a$ and $b$; their sublevel components meet at $o$, at level $2$, and $c$ is the global maximum. Thus $T_{f_1}$ has the leaves $a,b$, the branch point $o$ and the root sample $c$. For $f_2$ the leaves are $c,b$, the branch point is $o$ and the root sample is $a$. In $T_{f_1}$ one has $a\vee b=a\vee o=b\vee o=o$ and $x\vee c=c$ for every sample $x$; in $T_{f_2}$ one has $c\vee b=c\vee o=b\vee o=o$ and $x\vee a=a$. With rows and columns ordered as $(a,b,o,c)$, the LCA kernels are therefore
\[
 U=\begin{pmatrix}0&2&2&5\\2&1&2&5\\2&2&2&5\\5&5&5&5\end{pmatrix},\qquad
 V=\begin{pmatrix}5&5&5&5\\5&2&3&3\\5&3&3&3\\5&3&3&0\end{pmatrix},
\]
and the SP kernels $2U_{xz}-U_{xx}-U_{zz}$ and $2V_{xz}-V_{xx}-V_{zz}$ are both equal to
\[
 \begin{pmatrix}0&3&2&5\\3&0&1&4\\2&1&0&3\\5&4&3&0\end{pmatrix},
\]
which is the matrix of the distances in $X$ between $a,b,o,c$. Hence the plan with $C_{xx}=m\,p_x$ on the four identified points has zero SP energy and zero coordinate feature cost, and $\pFGW_{\alpha,m,q}=0$ for the SP kernel and every $m$, $\alpha$, $q$. The LCA kernels differ; for instance $U_{aa}=0\ne5=V_{aa}$.

\emph{The interleaving distance.} Write $h_1,h_2$ for the heights of $T_{f_1},T_{f_2}$. In $T_{f_1}$ the leaf $b$ has height $1$ and $w_b=o$ has height $2$, so $\ell_b=1$. The leaves of $T_{f_2}$ have heights $0$ and $2$, outside $(1/2,3/2)$, and Lemma~\ref{lem:p5-protected} with $\varepsilon_0=1/2$ gives $d_I\ge1/2$. Conversely define
\[
 F(x)=\anc_{T_{f_2}}\bigl(c,\,h_1(x)+\tfrac12\bigr),\qquad
 B(y)=\anc_{T_{f_1}}\bigl(a,\,h_2(y)+\tfrac12\bigr),
\]
which exist because $c$ and $a$ are the leaves of height $0$ of the respective trees. Each map takes values in a single ancestral ray and raises heights by $1/2$; it therefore preserves ancestors and is continuous. Moreover
\[
 B\bigl(F(x)\bigr)=\anc_{T_{f_1}}\bigl(a,\,h_1(x)+1\bigr),\qquad
 F\bigl(B(y)\bigr)=\anc_{T_{f_2}}\bigl(c,\,h_2(y)+1\bigr).
\]
If $x$ is an ancestor of $a$, the first point is $x^{\uparrow1}$. Otherwise $x$ lies on the edge from $b$ to $o$; then $o$ is a common ancestor of $a$ and $x$ and $h_1(x)+1\ge2=h_1(o)$, so $B(F(x))=x^{\uparrow1}$ by~\eqref{eq:p5-common-height}. Symmetrically, a point $y$ of $T_{f_2}$ that is not an ancestor of $c$ lies on the edge from $b$ to $o$; then $h_2(y)+1\ge3=h_2(o)$ and $F(B(y))=y^{\uparrow1}$. Thus $(F,B)$ is a $\tfrac12$-interleaving and $d_I=1/2$.

\emph{The bottleneck distance.} By the elder rule the finite diagram points are $(1,2)$ for $T_{f_1}$ and $(2,3)$ for $T_{f_2}$, and both diagrams contain the essential point $(0,\infty)$. Sending the two finite points to the diagonal costs $\max\{(2-1)/2,(3-2)/2\}=1/2$, and matching them to each other costs $\max\{|1-2|,|2-3|\}=1$. So $d_B=1/2=d_I$. Dividing both functions by $5$ divides all heights, and hence both distances, by $5$.
\end{proof}

Both SP blind spots are detected by the LCA kernel: Theorem~\ref{thm:p5-partial-comparison} applies to them whenever $\eta>1-m$, in particular at $m=1$ with positive weights.

\subsection{Sharper finite consequences and coordinate information}
\label{subsec:p5-finite-refinements}

The finite examples admit three further precise conclusions. Unequal sample weights have explicit zero-energy thresholds; the distance to a ray explains why the normalized supremum cannot be attained with a unique minimum; and spatial coordinates recover the root of a generic interval tree at exact zero energy. The last statement is a separation result only: a final construction shows that arbitrarily small coordinate energy still need not imply a small interleaving distance.

\begin{proposition}[Exact nonuniform zero-energy thresholds]
\label{prop:p5-nonuniform-zero}
Consider the moved-leaf construction of
Proposition~\ref{prop:p5-uniform-blind}(1), with $d_0>0$, and identify
the two sample sets as $I=\{b\}\cup I_0$. Allow arbitrary probability
vectors $p,r$. Assume $0<\alpha<1$, $q>0$, and that the feature cost
satisfies
\[
 A_{ii}=0\quad(i\in I),\qquad A_{ij}>0\quad(i\ne j).
\]
These conditions hold for squared distances of a common collection
of pairwise distinct sample coordinates. For a set $I'\subseteq I$ of identified samples put
\[
 \capm(I')=\sum_{i\in I'}\min(p_i,r_i),
\]
and write $\capm(b)$ for $\capm(\{b\})$; this is the largest mass that a plan supported on the identified pairs $(i,i)$, $i\in I'$, can carry.
Here and below a superscript $\mathrm{LCA}$ or $\mathrm{SP}$ on an
energy or optimal value specifies the structural kernel used in the
same fused objective. For every $m\in(0,1]$, one has the equivalences
\begin{align*}
 \pFGW^{\mathrm{LCA}}_{\alpha,m,q}=0
   &\quad\Longleftrightarrow\quad m\le\capm(I_0),\\
 \pFGW^{\mathrm{SP}}_{\alpha,m,q}=0
   &\quad\Longleftrightarrow\quad m\le\max\{\capm(I_0),\capm(b)\}.
\end{align*}
For the branch-deletion construction of
Proposition~\ref{prop:p5-uniform-blind}(2), suppose the zero set of the
feature cost is exactly the set of identified pairs $(x,x)$ with $x\in J$.
Then, for both kernels,
\[
 \pFGW_{\alpha,m,q}=0
 \quad\Longleftrightarrow\quad
 m\le\capm(J).
\]
The geometric distances remain those of
Proposition~\ref{prop:p5-uniform-blind}; the thresholds are exact
for the prescribed nonuniform weights. The same equivalences hold for every loss $\varphi$ with $\varphi(t)>0$ for $t>0$ in place of the power $t^q$.
\end{proposition}

\begin{proof}
The feasible set $\Cm(p,r)$ is compact and the fused energy is continuous on it, so the minimum is attained. Every summand
of the objective is nonnegative. Let $C$ be a plan of zero fused energy. Since $(1-\alpha)m>0$,
\[
 0=(1-\alpha)m\sum_{i,j}A_{ij}C_{ij},
\]
and hence $C_{ij}=0$ whenever $i\ne j$, because $A_{ij}>0$ there. The plan is diagonal, and its
marginal constraints $C_{ii}\le p_i$, $C_{ii}\le r_i$ and its mass read
\begin{equation}
 0\le C_{ii}\le\min(p_i,r_i)\quad(i\in I),\qquad \sum_{i\in I}C_{ii}=m.
 \tag{$\ast$}\label{eq:p5-diagonal-constraints}
\end{equation}
Conversely, every diagonal matrix satisfying~\eqref{eq:p5-diagonal-constraints} is a
feasible plan with zero feature cost. It remains to compute the structure energy of a diagonal plan.

\emph{The moved leaf, LCA kernel.} The heights of all samples other than $b$ agree in the two trees, and so do all least common
ancestors of two samples of $I_0$. The least common ancestor
of $b$ with a sample $i\ne b$ is an ancestor of $w_b$ in both trees, and has the same height, because no sample other than $b$ lies on the
branch $[b,w_b)$. Hence $U_{ii'}=V_{ii'}$ for all $(i,i')\ne(b,b)$, and $|U_{bb}-V_{bb}|=|h_T(b)-h_G(b)|=d_0$. The only nonzero term of the energy is the one with $i=i'=b$:
\[
 E_q^{\mathrm{LCA}}(C)=\sum_{i,i'\in I}|U_{ii'}-V_{ii'}|^qC_{ii}C_{i'i'}=d_0^q\,C_{bb}^2.
\]
Because $d_0>0$, this vanishes exactly when $C_{bb}=0$. A diagonal plan with $C_{bb}=0$ satisfying~\eqref{eq:p5-diagonal-constraints} exists exactly when $m\le\capm(I_0)$: summing $C_{ii}\le\min(p_i,r_i)$ over $i\in I_0$ gives $m\le\capm(I_0)$; conversely, if $0<m\le\capm(I_0)$, the choice
\[
 C_{ii}=\frac{m}{\capm(I_0)}\min(p_i,r_i)\ (i\in I_0),\qquad C_{bb}=0
\]
satisfies~\eqref{eq:p5-diagonal-constraints}, since $m/\capm(I_0)\le1$.

\emph{The moved leaf, SP kernel.} All diagonal entries of both SP kernels vanish. If $i,i'\in I_0$, the heights and the least common ancestor agree and $S^T_{ii'}=S^G_{ii'}$. If $i\in I_0$,
\[
 S^T_{bi}-S^G_{bi}=\bigl(2h_T(b\vee i)-h_T(b)-h_T(i)\bigr)-\bigl(2h_G(b\vee i)-h_G(b)-h_G(i)\bigr)=h_G(b)-h_T(b),
\]
whose absolute value is $d_0$. The nonzero terms of the energy are the ordered pairs $(b,i)$ and $(i,b)$ with $i\in I_0$:
\[
 E_q^{\mathrm{SP}}(C)
 =d_0^q\sum_{i\in I_0}\bigl(C_{bb}C_{ii}+C_{ii}C_{bb}\bigr)
 =2d_0^q\,C_{bb}\,(m-C_{bb}),
\]
because $\sum_{i\in I_0}C_{ii}=m-C_{bb}$. This is zero exactly when $C_{bb}=0$ or $C_{bb}=m$. The first case is
feasible exactly when $m\le\capm(I_0)$, as just shown. The second case means that all the mass lies on the pair $(b,b)$;
by~\eqref{eq:p5-diagonal-constraints} it is feasible exactly when $m\le\min(p_b,r_b)=\capm(b)$. A zero-energy plan therefore exists exactly when
$m\le\max\{\capm(I_0),\capm(b)\}$.

\emph{The deleted branch.} The zero set of the feature cost forces every supported
pair to be $(x,x)$ with $x\in J$, and the constraints are~\eqref{eq:p5-diagonal-constraints} with $J$ in place of $I$. Both structural kernels agree on
these pairs by Proposition~\ref{prop:p5-uniform-blind}, so every such plan has zero energy. Summing the constraints gives the necessary condition
\[
 m=\sum_{x\in J}C_{xx}\le\capm(J).
\]
If $0<m\le\capm(J)$, put
$C_{xx}=m\min(p_x,r_x)/\capm(J)$ for $x\in J$, with all other entries
zero. Its total mass is $m$, both marginals are dominated by the
prescribed probabilities, and every structural and feature cost
on its support is zero. This proves the equivalence for both kernels.

\emph{Other losses.} If $\varphi(t)>0$ for $t>0$, the two displayed energies become $\varphi(d_0)C_{bb}^2$ and $2\varphi(d_0)C_{bb}(m-C_{bb})$ with $\varphi(d_0)>0$, and the arguments are unchanged.
\end{proof}

The strict assumptions $0<\alpha<1$ and $A_{ij}>0$ away from the
identified pairs are needed only for the converse implications.
The explicit zero-energy plans remain valid for $\alpha=1$ and for
any compatible feature cost. For equal uniform weights,
$\capm(I_0)=(n-1)/n\ge1/n=\capm(b)$, so both moved-leaf thresholds
reduce to $m\le1-1/n$.

\begin{proposition}[Exact distance to a ray and nonattainment of one half]
\label{prop:p5-ray-radius}
Let $T$ be a compact-core merge tree, let $x_0$ be a point of minimum
height $a_T$, and define
\[
 e_T=\frac12\max_{x\in K_T}
      \bigl(h_T(x\vee x_0)-h_T(x)\bigr).
\]
For a real number $a$, let $\mathcal R_a$ denote the ray with minimum
height $a$. Then
\[
 d_I(T,\mathcal R_a)=\max\{|a_T-a|,e_T\}.
\]
In particular $e_T$ is independent of the chosen point $x_0$ of
minimum height and of the chosen compact core. For another
compact-core tree $G$, define $e_G$ using one of its minimum points.
Then
\[
 d_I(T,G)\le\max\{|a_T-a_G|,e_T,e_G\}.
\]
If $T$ is finite, the maximum defining $e_T$ may be taken over its
leaves. More generally, if both compact-core trees have all core heights in
$[0,1]$ and a unique point of minimum height zero, then
$d_I(T,G)<1/2$. In particular no pair in the
 distinct-critical-value class of
Corollary~\ref{cor:p5-normalized-supremum} attains its supremum $1/2$.
\end{proposition}

\begin{proof}
The LCA kernel is continuous, by the identity $U(x,z)=(d_T(x,z)+h_T(x)+h_T(z))/2$ of Section~\ref{subsec:p5-borel}. Hence
$x\mapsto h_T(x\vee x_0)-h_T(x)$ is a continuous
function on the compact core $K_T$, nonnegative because $x\vee x_0$ is an ancestor of $x$, and its maximum exists.
The same expression is zero above the core root because every
point there is an ancestor of $x_0$. Thus taking its supremum
over the whole tree gives the same value.

\emph{Lower bound for a ray.} Let $(F,B)$ be an
$\varepsilon$-interleaving between $T$ and $\mathcal R_a$.
Lemma~\ref{lem:p5-normalized-upper}(1) gives
$\varepsilon\ge|a_T-a|$. Fix $x\in T$ and put
\[
 z=\anc_T(x_0,h_T(x)).
\]
This point exists because $h_T(x)\ge a_T$. It has the same height
as $x$, so $F(x)$ and $F(z)$ have the same height in a ray and
therefore are equal. Applying $B$ gives
\[
 x^{\uparrow2\varepsilon}=BF(x)=BF(z)=z^{\uparrow2\varepsilon}.
\]
Their common value is an ancestor of $x$ and $z$ of height
$h_T(x)+2\varepsilon$. A point is a common ancestor of $x,z$
exactly when it is a common ancestor of $x,x_0$: one implication
uses $x_0\preceq z$, and the other uses that $z$ is the ancestor
of $x_0$ at the height $h_T(x)$, no higher than any common ancestor
of $x,x_0$. Thus $x\vee z=x\vee x_0$, and
\[
 h_T(x\vee x_0)\le h_T(x)+2\varepsilon.
\]
Maximizing over $x\in K_T$ gives $\varepsilon\ge e_T$.
Every interleaving parameter is consequently at least
$\max\{|a_T-a|,e_T\}$.

\emph{Upper bound for a ray.} Put $e=\max\{|a_T-a|,e_T\}$.
Represent a point of $\mathcal R_a$ by its height $t\ge a$, and set
\[
 F(x)=h_T(x)+e\in\mathcal R_a,\qquad
 B(t)=\anc_T(x_0,t+e).
\]
The first point exists since $h_T(x)+e\ge a_T+e\ge a$;
the second exists since $t+e\ge a+e\ge a_T$.
Both maps preserve ancestors and raise heights by $e$, hence are
continuous. For every $x\in T$, the definition of $e_T$ gives
\[
 h_T(x\vee x_0)\le h_T(x)+2e_T\le h_T(x)+2e.
\]
The common-ancestor identity~\eqref{eq:p5-common-height} therefore
gives
\[
 BF(x)=\anc_T(x_0,h_T(x)+2e)=x^{\uparrow2e}.
\]
For $t\ge a$, the height of $B(t)$ is $t+e$, so
$FB(t)=t+2e=t^{\uparrow2e}$ in the ray. These are the two
interleaving identities, and equality in the ray-distance formula
follows. Taking $a=a_T$ shows $e_T=d_I(T,\mathcal R_{a_T})$,
which proves independence of $x_0$ and of the core.

\emph{Two arbitrary trees.} Choose minimum points $x_0\in T$ and
$y_0\in G$ and put $e=\max\{|a_T-a_G|,e_T,e_G\}$. Define
\[
 F(x)=\anc_G(y_0,h_T(x)+e),\qquad
 B(y)=\anc_T(x_0,h_G(y)+e).
\]
The inequalities $a_T+e\ge a_G$ and $a_G+e\ge a_T$ prove that
these maps are defined everywhere. They preserve ancestors,
raise heights by $e$, and are continuous. Their composites are
\[
 BF(x)=\anc_T(x_0,h_T(x)+2e),\qquad
 FB(y)=\anc_G(y_0,h_G(y)+2e).
\]
Since $h_T(x\vee x_0)\le h_T(x)+2e_T\le h_T(x)+2e$,
the first composite equals $x^{\uparrow2e}$. Since
$h_G(y\vee y_0)\le h_G(y)+2e_G\le h_G(y)+2e$,
the second equals $y^{\uparrow2e}$. This proves the stated bound.

\emph{Leaf reduction and compact-core nonattainment.} For any $x$ in a
finite tree, first suppose $x_0\preceq x$. Then
$h_T(x\vee x_0)-h_T(x)=0$. Otherwise choose a leaf $b\preceq x$.
A common ancestor of $b,x_0$ cannot lie strictly below $x$: if it
did, then $x_0\preceq x$, contrary to the case under consideration.
Consequently $b\vee x_0=x\vee x_0$. Since $h_T(b)\le h_T(x)$,
\[
 h_T(x\vee x_0)-h_T(x)
 =h_T(b\vee x_0)-h_T(x)
 \le h_T(b\vee x_0)-h_T(b).
\]
Thus the maximum is attained at a leaf. For the nonattainment assertion, finiteness of the leaf set is unnecessary.
Suppose the core is compact, all its heights belong to $[0,1]$, and
$x_0$ is its unique point of height zero. The continuous function
\[
 \gap_T(x)=h_T(x\vee x_0)-h_T(x)
\]
satisfies $\gap_T(x_0)=0$. Let $x\ne x_0$ be a point of the core. Uniqueness of the minimum gives
$h_T(x)>0$. The point $x\vee x_0$ is the lowest common ancestor of two points of the core, so it is not above the core root and belongs to the core; therefore $h_T(x\vee x_0)\le1$. Hence
\[
 \gap_T(x)\le1-h_T(x)<1.
\]
Let $x_*$ maximize $\gap_T$ on the compact core. If $x_*=x_0$, its
maximum is zero; otherwise the strict inequality just proved gives
$\gap_T(x_*)<1$. Thus $e_T<1/2$. Applying the same argument to $G$
gives $e_G<1/2$, and the two-tree bound yields
\[
 d_I(T,G)\le\max\{e_T,e_G\}<1/2.
\]
Distinct critical values in particular imply a unique height-zero
minimum. The supremum in Corollary~\ref{cor:p5-normalized-supremum}
is therefore never attained in that class. The compact-core conclusion
also covers infinite branching, and is independent of the transport energy.
\end{proof}

\begin{theorem}[Exact SP separation for generic interval functions]
\label{thm:p5-generic-sp}
Let $f,g:[0,1]\to[c_0,c_1]$, $c_0<c_1$, be onto continuous
piecewise-linear functions. Assume that their local extrema are
isolated and have pairwise distinct values within each function.
Use exactly the critical-node samples of Section~\ref{subsec:p5-trees},
with their positions $\xi_T(i),\xi_G(j)\in[0,1]$ as coordinates and the squared coordinate cost $A_{ij}=|\xi_T(i)-\xi_G(j)|^2$, and give every sample
positive probability. Define
\[
 \eta_{\rm all}=\min\bigl(\{p_i:i\in I\}\cup\{r_j:j\in J\}\bigr)>0.
\]
For $0<\alpha<1$, $q>0$, and $m>1-\eta_{\rm all}$, zero fused SP
energy implies that the two critical-coordinate sets agree and
that the merge trees are isomorphic by a height-preserving map.
In particular $d_I(T_f,T_g)=0$. For $\alpha=1$, the height-preserving
isomorphism conclusion remains valid if at least one global maximum is
interior; equality of critical-coordinate sets is not asserted in that case.

Let $\mathcal P_n^{\rm gen}$ be the subclass of
$\mathcal P_n^{\rm PL}$ consisting of these functions, with range
$[0,1]$ and uniform weights. For every $n\ge3$ and $0<\alpha<1$, and also for every odd
$n\ge3$ when $\alpha=1$,
\[
 \sup\left\{d_I(T_f,T_g):(f,g)\in\mathcal P_n^{\rm gen},\
 \pFGW^{\mathrm{SP}}_{\alpha,m,q}=0\right\}
 =\begin{cases}
 1/2,&0<m\le1-1/n,\\
 0,&1-1/n<m\le1.
 \end{cases}
\]
For $n=2$ the supremum is zero for every $m$ and $0<\alpha\le1$.
For even node counts the coordinate term cannot be omitted in general:
generic normalized interval pairs with four nodes have zero pure SP
energy for every $m$ and positive interleaving distance.
\end{theorem}

\begin{proof}
Write $T=T_f$ and $G=T_g$, with sample sets $I$ and $J$.

\emph{Step 1: every sample is retained.}
Let $C$ be a plan of zero fused SP energy. For every source sample $i$,
Lemma~\ref{lem:p5-deficit} with $I_0=\{i\}$ gives
\[
 \sum_j C_{ij}\ge p_i-(1-m)
 \ge\eta_{\rm all}-(1-m)>0.
\]
For every target sample $j$ it gives
$\sum_i C_{ij}\ge r_j-(1-m)>0$. Thus no critical node on either
side has zero actual marginal mass.

\emph{Step 2: coordinates give a full bijection and identical
metric matrices.}
Since $(1-\alpha)m>0$ and all terms are nonnegative, vanishing of the feature term implies
\[
 C_{ij}>0\quad\Longrightarrow\quad
 A_{ij}=|\xi_T(i)-\xi_G(j)|^2=0\quad\Longrightarrow\quad \xi_T(i)=\xi_G(j).
\]
Different critical nodes of one function have different positions. By Step~1 every source sample $i$ has a partner $j$ with $C_{ij}>0$, and this partner is the unique target sample at the position $\xi_T(i)$; every target sample is the partner of a unique source sample for the same reason. Hence the two sets of critical positions are equal and have the same cardinality $n$. Number the samples of both functions by $1,\dots,n$ in the increasing order of their common positions.
The only possible supported pairs are then $(i,i)$, and the masses
$C_{ii}$ are all positive. Vanishing of the structural term
and $\alpha>0$ now give
\[
 0=\sum_{i,i'=1}^n
       |S^{T}_{ii'}-S^{G}_{ii'}|^q\,C_{ii}C_{i'i'}.
\]
Each coefficient $C_{ii}C_{i'i'}$ is strictly positive, and $t^q>0$ for $t>0$.
Therefore $S^{T}_{ii'}=S^{G}_{ii'}$ for all $i,i'$.

\emph{Step 3: the metric matrix recovers adjacency and degrees.}
The finite core of each tree is a finite metric tree whose vertices are the leaves, the merge saddles and the core root; all of them are sampled. Write $S$ for either matrix and $[i,i']$ for the unique segment of the core joining two samples. For three distinct
samples $i,i',k$,
\[
 k\in[i,i']
 \quad\Longleftrightarrow\quad
 S_{ii'}=S_{ik}+S_{ki'}.
\]
The forward implication is additivity of length on a segment.
For the reverse implication, let $z$ be the point at which the path from $k$ to $i$ leaves the segment $[i,i']$, that is, the point of $[i,i']$ nearest to $k$. The paths from $k$ to $i$ and from $k$ to $i'$ both pass through $z$, so
\[
 S_{ik}+S_{ki'}-S_{ii'}=\bigl(d(i,z)+d(z,k)\bigr)+\bigl(d(k,z)+d(z,i')\bigr)-\bigl(d(i,z)+d(z,i')\bigr)=2d(k,z).
\]
Equality forces $k=z\in[i,i']$.
Two sampled vertices are adjacent in the finite core exactly when
there is no third sampled vertex in the open segment between them:
adjacent vertices have no vertex between them, and conversely
the path between nonadjacent vertices passes through an intermediate
core vertex, which is sampled. Adjacency is therefore determined
by the metric matrix, and the length of every edge is
the corresponding entry of $S$. By Step~2 the two cores have
the same labelled adjacency graph, the same edge lengths and the same vertex degrees.
These degrees refer to the finite core, before the upper
ray is attached.

\emph{Step 4: the ordered critical samples determine the root.}
Under the hypotheses every local minimum
creates one component and is a leaf, of degree one in the finite core.
Every interior local maximum $x_*$, of value $t_*$, joins exactly the two components
on its left and on its right: for levels slightly below $t_*$ the points immediately to the left and to the right of $x_*$ lie in the sublevel set, and they lie in different components, because a path in the interval from one to the other passes through $x_*$, which is not in the sublevel set. Distinct extremal values exclude two joins at the same level. Hence a merge saddle that is not the root has two descending
edges and one ascending edge, and has degree three.

If the global maximum is in the interior, it is a merge saddle
with two descending edges and no ascending core edge. It is the
unique sample of degree two, and all other samples have degree one or
three. If the global maximum is at an endpoint, the root sample has one descending edge, so all samples have degree one or three. By Step~3 the two cores have the same number of samples of degree two. Hence either both global maxima are interior, and then both roots are the unique sample of degree two and have the same label, or both global maxima are at endpoints.

It remains to consider endpoint global maxima. Strict local minima and strict local maxima alternate along an interval, since between two consecutive local minima the function has a local maximum and conversely. Endpoint
maxima that are not global are not sampled, and deleting such a boundary maximum only removes the first or the last term of the alternating list. Consequently, when the global maximum is
at the right endpoint, the samples occur in the order
\[
 \text{minimum},\ \text{saddle},\ \text{minimum},\ \ldots,
 \text{saddle},\ \text{minimum},\ \text{root},
\]
and when it is at the left endpoint, in the order
\[
 \text{root},\ \text{minimum},\ \text{saddle},\ \ldots,
 \text{minimum},\ \text{saddle},\ \text{minimum}.
\]
If $n\ge4$, the second sample is a saddle, of degree three,
in the first case and a minimum, of degree one, in the second case.
The equality of degrees in Step~3 rules out opposite sides.
Thus both roots are the last sample, or both are the first sample, and they have the same label. If $n=2$, each core is a
single edge from the minimum to the root, and each merge tree is a ray with minimum height $c_0$;
the two trees are height-preservingly isomorphic, and no root has to be identified.
The case $n=3$ does not occur with an endpoint root: in the two displayed orders the number of samples is even.

\emph{Step 5: recovery of heights and the interleaving distance.}
For $n\ge3$, denote the common root sample by $\omega$. Its height
is $c_1$ in both trees, because both functions are onto $[c_0,c_1]$. The root is an ancestor of every sample, so $i\vee\omega=\omega$ and $S_{i\omega}=2h(\omega)-h(i)-h(\omega)=c_1-h(i)$. Therefore, for every sample $i$,
\[
 h_{T}(i)=c_1-S^{T}_{i\omega}=c_1-S^{G}_{i\omega}
           =h_{G}(i).
\]
By Step~3 there is a length-preserving bijection from the core of $T$ onto the core of $G$ that maps every edge onto the edge with the same labelled endpoints. On each edge the height is the affine function of arc length determined by the heights of its endpoints, so this bijection preserves heights. It maps the root to the root, hence the path from a point to the root onto the corresponding path, and so it preserves the ancestor order in both directions. Extend it along the upper rays by equal heights. The resulting map
is a height-preserving, ancestor-preserving bijection, and its
inverse has the same properties; the two maps form a $0$-interleaving.
Hence $d_I(T,G)=0$.

\emph{Step 6: pure SP energy when a root is interior.}
Now let $\alpha=1$, and suppose that the global maximum of at least
one of the two functions lies in the interior of the interval.
Step~1 still applies and makes every row and every column of a zero-energy
plan positive. The support must be the graph of a bijection, even
though coordinates no longer restrict it. To see this, suppose
$C_{ij}>0$ and $C_{ij'}>0$. The summand of the SP energy indexed by these two supported
pairs is
\[
 |S^{T}_{ii}-S^{G}_{jj'}|^q\,C_{ij}C_{ij'}
 =d_{G}(j,j')^q\,C_{ij}C_{ij'}.
\]
It must vanish; because the two plan entries are positive,
$d_{G}(j,j')=0$, and hence $j=j'$, since distinct samples are distinct points of the tree. Thus each source sample has
exactly one supported partner. Exchanging rows and columns
shows that each target sample has exactly one supported partner.
Positivity of all rows and columns therefore produces a bijection
$\mathfrak s:I\to J$ with
\[
 \supp C=\{(i,\mathfrak s(i)):i\in I\},\qquad C_{i,\mathfrak s(i)}>0.
\]
For two samples $i,i'$, the energy summand of the supported pairs $(i,\mathfrak s(i))$ and $(i',\mathfrak s(i'))$ has a positive coefficient and must vanish, so
\[
 S^{T}_{ii'}=S^{G}_{\mathfrak s(i)\mathfrak s(i')}.
\]
Consequently $\mathfrak s$ is an isometry of the sampled metric spaces.
The adjacency argument of Step~3, which does not use coordinates,
shows that it preserves the finite-core adjacency graph, the
edge lengths and the vertex degrees.

Denote the two root samples by $\omega_f$ and $\omega_g$. Suppose
that the global maximum of $f$ is interior; otherwise exchange the two trees.
As proved in Step~4, $\omega_f$ is the unique sample of degree two of $T$. Its image $\mathfrak s(\omega_f)$ is a sample of degree two
of $G$. A tree of the class whose global maximum is at an
endpoint has no sample of degree two, so the global maximum of $g$ is interior
as well, and $\mathfrak s(\omega_f)=\omega_g$. Both roots have the
height $c_1$. Thus, for every sample $i$,
\[
 h_{G}(\mathfrak s(i))
 =c_1-S^{G}_{\mathfrak s(i)\omega_g}
 =c_1-S^{T}_{i\omega_f}
 =h_{T}(i).
\]
Extending $\mathfrak s$ along edges and upper rays as in Step~5 yields
a height-preserving isomorphism, and $d_I(T,G)=0$. For pure SP
energy, this argument does not assert equality of the sets of critical coordinates,
nor that the isomorphism preserves coordinates.

The parity of the number of samples identifies the interior-root case
in the class. Let $N_L$ be the number of leaves and $N_{\rm br}$ the
number of merge saddles; by Step~4 each of them has exactly two children. If the root is interior, it is one
of the saddles, the core has $N_L+N_{\rm br}$ vertices and therefore $N_L+N_{\rm br}-1$ edges, and every edge joins a saddle to one of its two children, so there are $2N_{\rm br}$ edges:
\[
 N_L+N_{\rm br}-1=2N_{\rm br},\qquad N_{\rm br}=N_L-1,\qquad n=N_L+N_{\rm br}=2N_L-1.
\]
If the global maximum is at an endpoint, the root sample is an additional vertex with
one child. The core
has $N_L+N_{\rm br}+1$ vertices, $N_L+N_{\rm br}$ edges, and counting edges by their upper endpoints gives $2N_{\rm br}+1$ edges:
\[
 N_L+N_{\rm br}=2N_{\rm br}+1,\qquad N_{\rm br}=N_L-1,\qquad n=N_L+N_{\rm br}+1=2N_L.
\]
Thus an odd number of samples corresponds to an interior root and an
even number to an endpoint root. The case
$n=2$ has $N_L=1$ and no saddle, and gives a ray, so the
interleaving distance of two such trees with the same range is zero without any feature assumption.

\emph{Step 7: the exact supremum.}
For uniform weights on $n$ nodes, $\eta_{\rm all}=1/n$. Steps~1--5 make every zero-energy distance vanish when
$m>1-1/n$ and $0<\alpha<1$, and Step~6 proves the same assertion for
pure SP whenever $n$ is odd. The zero-energy set is nonempty: pair a function of the class
with itself, with the diagonal plan $C_{ii}=m/n$. When
$0<m\le1-1/n$, the even and odd families of
Proposition~\ref{prop:p5-normalized-half} belong to $\mathcal P_n^{\rm gen}$: their local extrema, including the boundary maxima at $x=0$ and, in the odd family, at $x=1$, are isolated and have pairwise distinct values by Step~1 of that proof. They have zero SP energy, and their distances tend to $1/2$.
Lemma~\ref{lem:p5-normalized-upper}(2) supplies the universal upper
bound $1/2$. The case $n=2$ is part of
Corollary~\ref{cor:p5-normalized-supremum}.

\emph{Step 8: a pure-SP counterexample on an interval.}
Let $f_4,g_4:[0,1]\to[0,1]$ be the piecewise-linear interpolants of
\[
 \begin{array}{c|cccc}
 x&0&1/3&2/3&1\\\hline
 f_4(x)&0&2/5&1/5&1\\
 g_4(x)&0&3/5&2/5&1.
 \end{array}
\]
Each function has the local minima $x=0$ and $x=2/3$, the interior local maximum $x=1/3$, which is a merge saddle, and the global maximum $x=1$: four critical nodes, with pairwise distinct values, and both functions are onto $[0,1]$. For $f_4$, label the samples at the positions
$(0,2/3,1/3,1)$ by $(a,b,o,c)$, so that $a,b$ are the leaves, of heights $0$ and $1/5$, $o$ is the saddle, of height $2/5$, and $c$ is the root, of height $1$. For $g_4$, label the samples at the positions
$(1,2/3,1/3,0)$ by $(a,b,o,c)$, so that $a$ is the root, of height $1$, $b$ and $c$ are the leaves, of heights $2/5$ and $0$, and $o$ is the saddle, of height $3/5$. In both cores the vertex $o$ is joined to $a$, $b$ and $c$ by edges of the lengths
\[
 f_4:\ \tfrac25-0,\ \ \tfrac25-\tfrac15,\ \ 1-\tfrac25;\qquad
 g_4:\ 1-\tfrac35,\ \ \tfrac35-\tfrac25,\ \ \tfrac35-0,
\]
that is, $2/5$, $1/5$ and $3/5$ in both cases. Hence the two SP matrices in the order $(a,b,o,c)$ are both
\[
 \frac15\begin{pmatrix}
 0&3&2&5\\3&0&1&4\\2&1&0&3\\5&4&3&0
 \end{pmatrix}.
\]
With uniform weights, transport $m/4$ between equally labelled
nodes. The SP energy of this plan is zero for every $m\in(0,1]$, and for
$\alpha=1$ the feature cost is absent, so the fused value is zero.
The interleaving distance is positive. The finite persistence pairs
are $(1/5,2/5)$ for $f_4$ and $(2/5,3/5)$ for $g_4$, and both essential births are zero. Matching the two finite pairs costs $1/5$ and sending both to the diagonal costs $1/10$, so $d_B=1/10$. For the interleaving distance, apply Lemma~\ref{lem:p5-protected} to the leaf $b$ of $T_{f_4}$, of height $1/5$ and branch length $\ell_b=1/5$: the leaves of $T_{g_4}$ have the heights $0$ and $2/5$, neither of which lies in the open interval $(1/5-1/10,\,1/5+1/10)$, so $d_I\ge1/10$. Conversely, Proposition~\ref{prop:p5-ray-radius} gives $d_I\le\max\{0,e_{T_{f_4}},e_{T_{g_4}}\}$ with $e_{T_{f_4}}=\frac12(2/5-1/5)=1/10$ and $e_{T_{g_4}}=\frac12(3/5-2/5)=1/10$. Therefore
\[
 d_I(T_{f_4},T_{g_4})=d_B(T_{f_4},T_{g_4})=1/10.
\]
This includes $m=1>1-1/4$, and proves that the positive coordinate
weight cannot be omitted from the separation statement for even numbers of nodes.
\end{proof}

The coordinate conclusion concerns complete critical-node samples and a
positive coordinate term; pure SP also recovers interior roots, as proved in Step~6. It does not contradict the equal-range tripod
example of Proposition~\ref{prop:p5-sp-blind}(2): ordering the sampled extrema along an interval is an
additional geometric restriction. Simultaneous merges, a selected
subset of the critical nodes, or noninjective features require
separate analysis. As in Proposition~\ref{prop:p5-nonuniform-zero}, the power $t^q$ enters the proof only through its positivity for $t>0$, so the zero-energy conclusions hold for every loss with this property.

\begin{corollary}[No uniform inverse modulus from coordinates alone]
\label{cor:p5-generic-sp-no-modulus}
Fix $m\in(0,1]$, $q>0$ and $0<\alpha<1$. Even on
$\mathcal P_4^{\rm gen}$ with uniform weights and squared coordinate
costs, there is no function $\Phi:[0,\infty)\to[0,\infty)$ satisfying
$\Phi(0)=0$ and $\lim_{t\downarrow0}\Phi(t)=0$ for which
\[
 d_I(T_f,T_g)\le\Phi(\pFGW^{\mathrm{SP}}_{\alpha,m,q})
\]
holds for every pair. When $m>3/4$, the optimal energies in the
counterexample are strictly positive and tend to zero.
\end{corollary}

\begin{proof}
For $0<\varepsilon<1/2$, let $f_{4,\varepsilon},g_{4,\varepsilon}$ be the
piecewise-linear interpolants of the following five nodes:
\[
 \begin{array}{c|ccccc}
 x&0&1-\varepsilon&1-2\varepsilon/3&1-\varepsilon/3&1\\\hline
 f_{4,\varepsilon}(x)&1/10&0&2/5&1/5&1\\
 g_{4,\varepsilon}(x)&1/10&0&3/5&2/5&1.
 \end{array}
\]
On $[0,1-\varepsilon]$ both functions decrease strictly from $1/10$ to zero, and on $[1-\varepsilon,1]$ they pass through
the minimum, the saddle, the minimum
and the global maximum of the functions $f_4,g_4$ of Step~8 of the preceding proof, with the same values. The endpoint
$x=0$ is a boundary maximum that is not global, so it is not a critical
sample: it creates no component and merges none, since the component of the minimum at $1-\varepsilon$ simply extends to the left.
Consequently each tree has exactly the four critical samples in
$[1-\varepsilon,1]$; the five interpolation values of each function are pairwise distinct and the functions are onto $[0,1]$, so the pair belongs to $\mathcal P_4^{\rm gen}$. The heights and the rooted combinatorial trees
are those of $f_4,g_4$; in particular
\[
 d_I(T_{f_{4,\varepsilon}},T_{g_{4,\varepsilon}})=1/10
\]
for every $\varepsilon$.

Use the labels $(a,b,o,c)$ of Step~8: in $T_{f_{4,\varepsilon}}$ they are the samples at the positions $(1-\varepsilon,\,1-\varepsilon/3,\,1-2\varepsilon/3,\,1)$, and in $T_{g_{4,\varepsilon}}$ the samples at $(1,\,1-\varepsilon/3,\,1-2\varepsilon/3,\,1-\varepsilon)$. Give
each of the four equally labelled pairs the mass $m/4$. The uniform capacities
are $1/4$, so the plan is feasible. Its SP structural energy is
zero, because the two SP matrices coincide in this labelling. The pairs labelled $a$ and $c$ have the coordinate displacement $\varepsilon$, and
the pairs labelled $b$ and $o$ have displacement zero. Hence
\[
 \sum_{i,j}A_{ij}C_{ij}
 =\frac m4\varepsilon^2+\frac m4\varepsilon^2
 =\frac m2\varepsilon^2,
\]
and this feasible plan has the fused energy
\[
 E^{\alpha,\mathrm{SP}}_{q,A}(C)
 =(1-\alpha)m\left(\frac m2\varepsilon^2\right)
 =\frac{(1-\alpha)m^2}{2}\varepsilon^2.
\]
The optimal fused value of the pair, $\mathrm{opt}_\varepsilon=\pFGW^{\mathrm{SP}}_{\alpha,m,q}(T_{f_{4,\varepsilon}},T_{g_{4,\varepsilon}})$, therefore satisfies
$0\le\mathrm{opt}_\varepsilon\le(1-\alpha)m^2\varepsilon^2/2$, so
$\mathrm{opt}_\varepsilon\to0$ as $\varepsilon\downarrow0$. If a function $\Phi$ with the stated properties existed, then $\Phi(\mathrm{opt}_\varepsilon)\to0$, which contradicts
$1/10\le\Phi(\mathrm{opt}_\varepsilon)$. Finally, if $m>3/4=1-1/4$,
Theorem~\ref{thm:p5-generic-sp} shows that a zero optimal value would
force a zero interleaving distance; the minimum is attained on the compact feasible set, and the distance is $1/10$, so every
$\mathrm{opt}_\varepsilon$ is positive in this mass range.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:p5-B}]
Corollary~\ref{cor:p5-normalized-supremum} gives the value of the supremum on the subclass of pairs with distinct critical values, for the LCA kernel at every $m$ and for the SP kernel at $0<m\le1-1/n$, together with the statement about a common range $[c_0,c_1]$. Its two upper bounds, Lemma~\ref{lem:p5-normalized-upper}(2) and Theorem~\ref{thm:p5-partial-comparison}, do not use distinctness of the critical values; they hold on the whole class of Theorem~\ref{thm:p5-B}, which contains that subclass. The suprema over the whole class are therefore the same. Proposition~\ref{prop:p5-normalized-half} supplies the moved-leaf pairs, with $d_B=d_I\to1/2$, and for even $n$ the deletion pairs with $n$ and $n-2$ nodes and zero energy for $m\le1-2/n$; both have zero energy for the LCA and for the SP kernel. Proposition~\ref{prop:p5-sp-blind} gives the SP obstructions at every transported mass: the vertical translations, and the tripod pair, whose two functions have the same range. All of these constructions use the coordinate features specified in their statements.
\end{proof}

\section{Height features and sharp conversion of path energies}
\label{sec:p5-height}
\label{subsec:p5-height-features}

Absolute height information repairs the two SP blind spots.  The comparison
below applies to every positive exponent and to arbitrary finite Borel
plans.  It also permits a calibration factor and a specified height
tolerance.  Its constant is optimal for conversion of the fused SP energy
into the LCA energy.  We do not infer optimality of a subsequent
interleaving estimate merely from optimality of this energy conversion.

Let $T,G$ be compact-core merge trees.  Their height functions are denoted
by $h_T,h_G$, their intrinsic distances by $d_T,d_G$, and their LCA kernels
by $U(x,z)=h_T(x\vee z)$ and $V(y,w)=h_G(y\vee w)$.
Fix $q>0$, $0<\alpha<1$, $\varepsilon_h\ge0$, and a finite-valued nonnegative Borel feature cost $A$. For a finite nonnegative Borel measure $C$ on $T\times G$ of total mass
$m=C(T\times G)>0$, define
\begin{align*}
 E^{\mathrm{SP}}_q(C)
 &=\int_{(T\times G)^2}
       |d_T(x,z)-d_G(y,w)|^q\,
       dC(x,y)\,dC(z,w),\\
 E^{\LCA}_{q,\varepsilon_h}(C)
 &=\int_{(T\times G)^2}
       \bigl(|U(x,z)-V(y,w)|-\varepsilon_h\bigr)_+^q\,
       dC(x,y)\,dC(z,w),\\
 E^{\alpha,\mathrm{SP}}_{q,A}(C)
 &=\alpha E^{\mathrm{SP}}_q(C)+(1-\alpha)m\int_{T\times G}A(x,y)\,dC(x,y).
\end{align*}
All integrals are understood as
nonnegative extended integrals.  For finite samples they are the finite
sums used earlier: $E^{\mathrm{SP}}_q$ is the structure energy of the SP kernel, $E^{\LCA}_{q,0}=E_q$ is the LCA structure energy, and $E^{\LCA}_{q,\varepsilon_h}$ is the LCA energy $E_\varphi$ of the loss $\varphi(t)=(t-\varepsilon_h)_+^q$, in which discrepancies below the tolerance are not counted.

\begin{theorem}[Sharp SP conversion with calibrated height features]
\label{prop:p5-height-features}
Let $q>0$, $0<\alpha<1$, $c_h>0$, and
$\varepsilon_h\ge0$.  Suppose that
\begin{equation}
 A(x,y)\ge
 c_h\bigl(|h_T(x)-h_G(y)|-\varepsilon_h\bigr)_+^q
 \quad\text{for $C$-almost every $(x,y)$}.
 \label{eq:p5-height-calibration}
\end{equation}
Put $\beta_h=(1-\alpha)c_h$ and define the energy-conversion constant
\begin{equation}
 \mathcal K_{q,\alpha,c_h}=
 \begin{cases}
 \displaystyle
 \max\left\{\frac{2^{-q}}{\alpha},
                 \frac{2^{1-q}}{\beta_h}\right\},&0<q\le1,\\[7pt]
 \displaystyle
 \left(2^{-q/(q-1)}\alpha^{-1/(q-1)}
              +\beta_h^{-1/(q-1)}\right)^{q-1},&q>1.
 \end{cases}
 \label{eq:p5-sharp-height-constant}
\end{equation}
Then
\begin{equation}
 E^{\LCA}_{q,\varepsilon_h}(C)
 \le \mathcal K_{q,\alpha,c_h}
              E^{\alpha,\mathrm{SP}}_{q,A}(C).
 \label{eq:p5-sharp-height-conversion}
\end{equation}
The constant in \eqref{eq:p5-sharp-height-constant} is the smallest
constant that makes this inequality valid uniformly over the stated
class.  It is already sharp on finite samples of finite merge trees,
even when the plan has any prescribed mass $m\in(0,1]$ and is a feasible
partial coupling of probability vectors.  Sharpness holds for each fixed
height tolerance $\varepsilon_h\ge0$.
\end{theorem}

\begin{proof}[Proof of the inequality]
For a pair $(x,y)\in T\times G$ write
$\Delta_h(x,y)=h_T(x)-h_G(y)$ and
$a_h(x,y)=(|\Delta_h(x,y)|-\varepsilon_h)_+$.
For two pairs $(x,y),(z,w)$ put
$\Delta_S=d_T(x,z)-d_G(y,w)$.  The identities
\[
 d_T(x,z)=2U(x,z)-h_T(x)-h_T(z),\qquad
 d_G(y,w)=2V(y,w)-h_G(y)-h_G(w)
\]
give, after subtraction,
\begin{equation}
 2\bigl(U(x,z)-V(y,w)\bigr)
    =\Delta_S+\Delta_h(x,y)+\Delta_h(z,w).
 \label{eq:p5-height-identity-general}
\end{equation}
By the definition of the positive part,
$|\Delta_h(x,y)|\le\varepsilon_h+a_h(x,y)$, and the analogous
inequality holds for $(z,w)$.  Consequently,
\[
 |U(x,z)-V(y,w)|
 \le \varepsilon_h+\tfrac12
       \bigl(|\Delta_S|+a_h(x,y)+a_h(z,w)\bigr).
\]
The right-hand side after subtraction of $\varepsilon_h$ is
nonnegative.  Taking positive parts therefore gives the pointwise bound
\begin{equation}
 \bigl(|U(x,z)-V(y,w)|-\varepsilon_h\bigr)_+
 \le \tfrac12\bigl(|\Delta_S|+a_h(x,y)+a_h(z,w)\bigr).
 \label{eq:p5-height-pointwise}
\end{equation}
Define
\[
 \mathcal H_q(C)=m\int_{T\times G}a_h(x,y)^q\,dC(x,y).
\]
The calibration assumption implies
\begin{equation}
 \alpha E^{\mathrm{SP}}_q(C)+\beta_h \mathcal H_q(C)
 \le E^{\alpha,\mathrm{SP}}_{q,A}(C).
 \label{eq:p5-calibrated-energy-lower}
\end{equation}
If the right-hand side is infinite, the desired inequality is automatic.
We may therefore assume that it is finite.  Since
$\alpha,\beta_h>0$, this also makes $E^{\mathrm{SP}}_q(C)$ and $\mathcal H_q(C)$ finite.

\emph{Step 1: $0<q\le1$.}
For nonnegative reals $t_1,t_2$ one has $(t_1+t_2)^q\le t_1^q+t_2^q$. This is an equality when $q=1$ or $t_1=0$. When $0<q<1$ and $t_1>0$, divide by $t_1^q$ and put $\theta=t_2/t_1\ge0$: the function $\phi(\theta)=(1+\theta)^q-1-\theta^q$ satisfies $\phi(0)=0$ and
\[
 \phi'(\theta)=q\bigl((1+\theta)^{q-1}-\theta^{q-1}\bigr)<0\qquad(\theta>0),
\]
because the exponent $q-1$ is negative; hence $\phi\le0$ on $[0,\infty)$. Applying the inequality twice gives $(t_0+t_1+t_2)^q\le t_0^q+t_1^q+t_2^q$ for nonnegative $t_0,t_1,t_2$. Since $t\mapsto t^q$ is nondecreasing on $[0,\infty)$, \eqref{eq:p5-height-pointwise} yields
\[
 \bigl(|U(x,z)-V(y,w)|-\varepsilon_h\bigr)_+^q
 \le 2^{-q}
   \bigl(|\Delta_S|^q+a_h(x,y)^q+a_h(z,w)^q\bigr).
\]
Tonelli's theorem and $C(T\times G)=m$ give
\begin{align*}
 \int_{(T\times G)^2} a_h(x,y)^q\,dC(x,y)\,dC(z,w)
   &=m\int_{T\times G} a_h(x,y)^q\,dC(x,y)=\mathcal H_q(C),\\
 \int_{(T\times G)^2} a_h(z,w)^q\,dC(x,y)\,dC(z,w)
   &=m\int_{T\times G} a_h(z,w)^q\,dC(z,w)=\mathcal H_q(C).
\end{align*}
Integrating the pointwise bound against $C\otimes C$ therefore gives
\begin{align*}
 E^{\LCA}_{q,\varepsilon_h}(C)
 &\le 2^{-q}E^{\mathrm{SP}}_q(C)+2^{1-q}\mathcal H_q(C)
  =\frac{2^{-q}}{\alpha}\,\alpha E^{\mathrm{SP}}_q(C)+\frac{2^{1-q}}{\beta_h}\,\beta_h\mathcal H_q(C)\\
 &\le
 \max\left\{\frac{2^{-q}}{\alpha},
                 \frac{2^{1-q}}{\beta_h}\right\}
          \bigl(\alpha E^{\mathrm{SP}}_q(C)+\beta_h \mathcal H_q(C)\bigr).
\end{align*}
Combining this with \eqref{eq:p5-calibrated-energy-lower} proves
\eqref{eq:p5-sharp-height-conversion} in this range.

\emph{Step 2: $q>1$.}
Put $q'=q/(q-1)$, so that $1/q+1/q'=1$, $q'/q=1/(q-1)$ and $q/q'=q-1$. H\"older's inequality for three terms, $\sum_ix_iy_i\le(\sum_ix_i^q)^{1/q}(\sum_iy_i^{q'})^{1/q'}$, applied for nonnegative $t_0,t_1,t_2$ to the vectors
\[
 \bigl(\alpha^{1/q}t_0,
       (\beta_h/2)^{1/q}t_1,
       (\beta_h/2)^{1/q}t_2\bigr)
 \quad\text{and}\quad
 \bigl(\alpha^{-1/q},
       (\beta_h/2)^{-1/q},
       (\beta_h/2)^{-1/q}\bigr),
\]
whose scalar product is $t_0+t_1+t_2$, gives after raising to the power $q$
\[
 (t_0+t_1+t_2)^q
 \le
 \left(\alpha^{-1/(q-1)}
          +2(\beta_h/2)^{-1/(q-1)}\right)^{q-1}
 \left(\alpha t_0^q+\tfrac{\beta_h}{2}(t_1^q+t_2^q)\right).
\]
Here $2(\beta_h/2)^{-1/(q-1)}=2^{1+1/(q-1)}\beta_h^{-1/(q-1)}=2^{q/(q-1)}\beta_h^{-1/(q-1)}$, and $2^{-q}=(2^{-q/(q-1)})^{q-1}$. Hence, after multiplication by $2^{-q}$, the first factor equals
\begin{align*}
 &2^{-q}
 \left(\alpha^{-1/(q-1)}
       +2^{q/(q-1)}\beta_h^{-1/(q-1)}\right)^{q-1}\\
 &\qquad=
 \left(2^{-q/(q-1)}\alpha^{-1/(q-1)}
       +\beta_h^{-1/(q-1)}\right)^{q-1}
 =\mathcal K_{q,\alpha,c_h}.
\end{align*}
Use $t_0=|\Delta_S|$, $t_1=a_h(x,y)$ and $t_2=a_h(z,w)$ in~\eqref{eq:p5-height-pointwise}:
\[
 \bigl(|U(x,z)-V(y,w)|-\varepsilon_h\bigr)_+^q
 \le\mathcal K_{q,\alpha,c_h}
 \Bigl(\alpha|\Delta_S|^q+\tfrac{\beta_h}2\bigl(a_h(x,y)^q+a_h(z,w)^q\bigr)\Bigr).
\]
Integrating against $C\otimes C$ and using the two Tonelli calculations of Step~1,
\[
 E^{\LCA}_{q,\varepsilon_h}(C)
 \le\mathcal K_{q,\alpha,c_h}
       \Bigl(\alpha E^{\mathrm{SP}}_q(C)+\tfrac{\beta_h}2\bigl(\mathcal H_q(C)+\mathcal H_q(C)\bigr)\Bigr)
 =\mathcal K_{q,\alpha,c_h}
       \bigl(\alpha E^{\mathrm{SP}}_q(C)+\beta_h \mathcal H_q(C)\bigr).
\]
Inequality~\eqref{eq:p5-calibrated-energy-lower} completes the proof.
Neither the existence of an optimal plan nor finiteness of the
support of $C$ has been used.
\end{proof}

\begin{proof}[Proof of sharpness]
First let $\varepsilon_h=0$ and take the feature cost
$A(x,y)=c_h|h_T(x)-h_G(y)|^q$, which satisfies~\eqref{eq:p5-height-calibration} with equality.
Throughout the proof $m\in(0,1]$ is fixed. If a finite set of labels
has a probability vector $p$, the diagonal plan
$C_{ij}=m p_i\mathbf1_{\{i=j\}}$ belongs to
$\mathcal C_m(p,p)$, because its row and column sums are $m p_i\le p_i$ and its mass is $m$.
For such a plan the two energies are
\begin{equation}
 \begin{aligned}
 E^{\LCA}_{q,0}(C)&=m^2\sum_{i,i'}p_ip_{i'}|U_{ii'}-V_{ii'}|^q,\\
 E^{\alpha,\mathrm{SP}}_{q,A}(C)&=m^2\Bigl(\alpha\sum_{i,i'}p_ip_{i'}|S^T_{ii'}-S^G_{ii'}|^q+\beta_h\sum_ip_i|h_T(i)-h_G(i)|^q\Bigr),
 \end{aligned}
 \label{eq:p5-diagonal-energies}
\end{equation}
the second because $(1-\alpha)m\sum_iA_{ii}\,mp_i=\beta_hm^2\sum_ip_i|h_T(i)-h_G(i)|^q$. All ratios below are therefore independent of $m$.

\emph{Step 1: the structural coefficient $2^{-q}/\alpha$.}
Fix an integer $N\ge2$ and $\lambda>0$. Let $G$ be the star with $N$ leaves of
height $0$ and one branch point of height $1$, and let $T$ be the star
with $N$ leaves of height $0$ and branch point of height $1+\lambda/2$, each with its upper ray above the branch point. Sample only the
leaves, with the labels $1,\ldots,N$ on both trees and $p_i=1/N$. For every label, $U_{ii}=V_{ii}=0$, $S^T_{ii}=S^G_{ii}=0$ and $h_T(i)=h_G(i)=0$. For distinct labels $i\ne i'$ the least common ancestor is the branch point, so
\[
 U_{ii'}=1+\frac\lambda2,\quad V_{ii'}=1,\qquad
 S^T_{ii'}=2\Bigl(1+\frac\lambda2\Bigr)=2+\lambda,\quad S^G_{ii'}=2.
\]
There are $N(N-1)$ ordered pairs of distinct labels, each of weight $N^{-2}$, and $N(N-1)N^{-2}=1-N^{-1}$. By~\eqref{eq:p5-diagonal-energies},
\[
 E^{\LCA}_{q,0}(C)=m^2(1-N^{-1})\Bigl(\frac\lambda2\Bigr)^q,
 \qquad
 E^{\alpha,\mathrm{SP}}_{q,A}(C)
     =\alpha m^2(1-N^{-1})\lambda^q ,
\]
and the ratio of the two energies is exactly $2^{-q}/\alpha$, for every $q>0$.

\emph{Step 2: the height coefficient for $0<q\le1$.}
Fix $\lambda>0$ and $\theta\in(0,1)$. Let $T$ be the ray whose points have heights in $[0,\infty)$, with core $[0,\lambda]$, and let $G$ be the ray with heights in $[-\lambda,\infty)$, with core $[-\lambda,0]$. Sample each tree at the two endpoints of its core and label the samples so that
\[
 h_T(1)=0,\quad h_T(2)=\lambda,\qquad h_G(1)=0,\quad h_G(2)=-\lambda ;
\]
thus label~$1$ is the leaf of $T$ and the core root of $G$, and label~$2$ is the core root of $T$ and the leaf of $G$. On a ray the least common ancestor of two points is the higher one. Hence
\[
 U=\begin{pmatrix}0&\lambda\\\lambda&\lambda\end{pmatrix},\qquad
 V=\begin{pmatrix}0&0\\0&-\lambda\end{pmatrix},\qquad
 S^T=S^G=\begin{pmatrix}0&\lambda\\\lambda&0\end{pmatrix}.
\]
Use the weights $p=(1-\theta,\theta)$ on both trees. The structural SP contribution is zero. The paired height
differences are $|h_T(1)-h_G(1)|=0$ and $|h_T(2)-h_G(2)|=2\lambda$, and the LCA discrepancies are
\[
 |U_{11}-V_{11}|=0,\qquad|U_{12}-V_{12}|=|U_{21}-V_{21}|=\lambda,\qquad|U_{22}-V_{22}|=2\lambda .
\]
By~\eqref{eq:p5-diagonal-energies},
\begin{align*}
 E^{\LCA}_{q,0}(C)
 &=m^2\bigl(2\theta(1-\theta)\lambda^q+\theta^2(2\lambda)^q\bigr),\\
 E^{\alpha,\mathrm{SP}}_{q,A}(C)
 &=\beta_h m^2\theta(2\lambda)^q.
\end{align*}
Dividing, and cancelling $m^2\theta\lambda^q$,
\[
 \frac{E^{\LCA}_{q,0}(C)}{E^{\alpha,\mathrm{SP}}_{q,A}(C)}
 =\frac{2(1-\theta)+2^q\theta}{2^q\beta_h}
 =\frac{2^{1-q}(1-\theta)+\theta}{\beta_h}
 \longrightarrow\frac{2^{1-q}}{\beta_h}
 \qquad(\theta\downarrow0).
\]
For $q=1$ this ratio equals $1/\beta_h$ for every
$\theta\in(0,1)$. Steps~1 and~2 show that a valid constant is at least each of the two entries of the maximum
in \eqref{eq:p5-sharp-height-constant} when
$0<q\le1$, and the inequality already proved shows that their maximum is
sufficient.

\emph{Step 3: the combined coefficient for $q>1$.}
Fix $h_0>0$, $\lambda>0$ and an integer $N\ge2$. Let $G$ again be the
star with $N$ leaves of height $0$ and branch point of height $1$, and
let $T$ be the star with $N$ leaves of height $h_0$ and branch point of height
$1+h_0+\lambda/2$. Use the labels $1,\dots,N$ and $p_i=1/N$ as in Step~1. Then $|h_T(i)-h_G(i)|=h_0$ for every label,
\[
 |U_{ii}-V_{ii}|=h_0,\qquad |S^T_{ii}-S^G_{ii}|=0,
\]
and for distinct labels $i\ne i'$,
\[
 |U_{ii'}-V_{ii'}|=\Bigl(1+h_0+\frac\lambda2\Bigr)-1=h_0+\frac\lambda2,\qquad
 |S^T_{ii'}-S^G_{ii'}|=\bigl(2(1+h_0+\tfrac\lambda2)-2h_0\bigr)-2=\lambda .
\]
The $N$ diagonal pairs have total weight $N\cdot N^{-2}=N^{-1}$ and the off-diagonal pairs total weight $1-N^{-1}$. By~\eqref{eq:p5-diagonal-energies},
\begin{align*}
 E^{\LCA}_{q,0}(C)
   &=m^2\left((1-N^{-1})(h_0+\lambda/2)^q+N^{-1}h_0^q\right),\\
 E^{\alpha,\mathrm{SP}}_{q,A}(C)
   &=m^2\left(\alpha(1-N^{-1})\lambda^q+\beta_h h_0^q\right).
\end{align*}
The second quantity is positive. Put $\chi=\lambda/h_0>0$ and divide both energies by $m^2h_0^q$. As $N\to\infty$ the ratio of the energies tends to
\[
 \Xi(\chi)=\frac{(1+\chi/2)^q}{\alpha\chi^q+\beta_h}.
\]
Its logarithmic derivative is
\begin{align*}
 \frac{\Xi'(\chi)}{\Xi(\chi)}
 &=\frac{q}{2(1+\chi/2)}
       -\frac{\alpha q\chi^{q-1}}{\alpha\chi^q+\beta_h}
  =\frac{q\bigl(\alpha\chi^q+\beta_h-2\alpha\chi^{q-1}(1+\chi/2)\bigr)}
          {2(1+\chi/2)(\alpha\chi^q+\beta_h)}\\
 &=\frac{q(\beta_h-2\alpha\chi^{q-1})}
          {2(1+\chi/2)(\alpha\chi^q+\beta_h)}.
\end{align*}
The denominator is positive, and since $q>1$ the numerator decreases strictly in $\chi$ and
changes sign once, from positive to negative, at
\[
 \chi_*=\Bigl(\frac{\beta_h}{2\alpha}\Bigr)^{1/(q-1)}.
\]
Hence $\Xi$ attains its maximum at $\chi_*$. There $\alpha\chi_*^q=\alpha\chi_*^{q-1}\chi_*=\beta_h\chi_*/2$, so the denominator of $\Xi(\chi_*)$ is $\beta_h(1+\chi_*/2)$ and
\begin{align*}
 \Xi(\chi_*)
 &=\frac{(1+\chi_*/2)^q}{\beta_h(1+\chi_*/2)}
   =\beta_h^{-1}\Bigl(1+\frac{\chi_*}2\Bigr)^{q-1}
   =\Bigl(\beta_h^{-1/(q-1)}+\tfrac12\beta_h^{-1/(q-1)}\chi_*\Bigr)^{q-1}\\
 &=\left(\beta_h^{-1/(q-1)}
             +2^{-1-1/(q-1)}\alpha^{-1/(q-1)}\right)^{q-1}\\
 &=\left(\beta_h^{-1/(q-1)}
             +2^{-q/(q-1)}\alpha^{-1/(q-1)}\right)^{q-1}
   =\mathcal K_{q,\alpha,c_h},
\end{align*}
where $\beta_h^{-1/(q-1)}\chi_*=(2\alpha)^{-1/(q-1)}$ and $1+1/(q-1)=q/(q-1)$ were used.
Choose $\lambda=h_0\chi_*$. For any $\mathcal K'<\mathcal K_{q,\alpha,c_h}$,
the convergence of the energy ratios of these stars to
$\mathcal K_{q,\alpha,c_h}$ as $N\to\infty$ supplies a finite $N$ for which
the ratio exceeds $\mathcal K'$. Thus no smaller constant
satisfies \eqref{eq:p5-sharp-height-conversion} for all plans. This is
sharpness as a supremum; attainment of the ratio by one
finite star is not asserted.

\emph{Step 4: a fixed positive tolerance.}
Fix $\varepsilon_h>0$ and suppose, for contradiction, that a
constant $\mathcal K'<\mathcal K_{q,\alpha,c_h}$ makes~\eqref{eq:p5-sharp-height-conversion} valid for this
tolerance. Steps~1--3 provide a finite sampled pair and a diagonal plan $C$, for tolerance
zero, with positive fused energy and energy ratio greater than $\mathcal K'$.
For $\zeta>0$ multiply every height and every edge length of that pair by
$\zeta$, keep the plan, and use the feature cost
\[
 A_\zeta(i,j)=c_h
    \bigl(\zeta|h_T(i)-h_G(j)|-\varepsilon_h\bigr)_+^q ,
\]
which satisfies~\eqref{eq:p5-height-calibration} for the rescaled trees with equality.
All LCA and SP kernel differences and all height differences are multiplied by $\zeta$.
For each fixed number $t\ge0$,
\[
 \zeta^{-q}(\zeta t-\varepsilon_h)_+^q
     =\Bigl(t-\frac{\varepsilon_h}\zeta\Bigr)_+^q\longrightarrow t^q
 \qquad(\zeta\to\infty).
\]
The energies are finite sums of such terms with fixed weights. After division by $\zeta^q$, the
LCA energy with tolerance $\varepsilon_h$ of the rescaled pair converges to the zero-tolerance LCA energy of the original pair, the SP structure energy is equal to that of the original pair, and the feature term converges to the zero-tolerance feature term. The limiting denominator is positive, so the energy ratio
converges to a number greater than $\mathcal K'$. For sufficiently large
$\zeta$ it is itself greater than $\mathcal K'$, contradicting the assumed
constant. This proves sharpness for each fixed tolerance.
\end{proof}

For $q=2$ and $c_h=1$, the sharp energy constant becomes
\[
 \mathcal K_{2,\alpha,1}=\frac1{4\alpha}+\frac1{1-\alpha}.
\]
Thus the optimal coefficient for converting the square root of the fused SP energy into the square root of the LCA energy is $\mathcal K_{2,\alpha,1}^{1/2}$.  The argument above resolves the
energy-constant question for every $q>0$.

\begin{corollary}[Actual-mass and partial-plan inverse estimates]
\label{cor:p5-height-inverse}
Assume the hypotheses of Theorem~\ref{prop:p5-height-features}.
Write $\widehat\mu$ and $\widehat\nu$ for the two marginal
measures of $C$. If $T,G$ are finite geometric merge trees and
$\widehat\mu(\{i\})\ge m_L>0$ for every leaf $i$ of $T$,
and $\widehat\nu(\{j\})\ge m_L$ for every leaf $j$ of $G$, then
\begin{equation}
 d_I(T,G)\le\varepsilon_h+
   \mathcal K_{q,\alpha,c_h}^{1/q}
   m_L^{-2/q}\bigl(E^{\alpha,\mathrm{SP}}_{q,A}(C)\bigr)^{1/q}.
 \label{eq:p5-height-actual-leaf}
\end{equation}
For arbitrary compact-core merge trees and a scale $s>0$, let $\widehat\eta_C(s)$ be the least actual fiber mass of the plan, defined after~\eqref{eq:p5-fiber-definition}.
Whenever $\widehat\eta_C(s)>0$, one has
\begin{equation}
 d_I(T,G)\le s+\varepsilon_h+
   \mathcal K_{q,\alpha,c_h}^{1/q}
   \widehat\eta_C(s)^{-2/q}\bigl(E^{\alpha,\mathrm{SP}}_{q,A}(C)\bigr)^{1/q}.
 \label{eq:p5-height-actual-fiber}
\end{equation}
In particular, for finite partial plans in $\mathcal C_m(p,r)$,
assume that the calibration holds at every pair of samples, and
write $\pFGW^{\mathrm{SP}}_{\alpha,m,q}$ for the minimum of the
fused SP energy with this feature cost.  If $\eta>1-m$, then
\begin{equation}
 d_I(T,G)\le\varepsilon_h+
 \mathcal K_{q,\alpha,c_h}^{1/q}
 \bigl(\eta-(1-m)\bigr)^{-2/q}
 \left(\pFGW^{\mathrm{SP}}_{\alpha,m,q}\right)^{1/q}.
 \label{eq:p5-height-partial-leaf}
\end{equation}
At every scale $s>0$ with $\eta(s)>1-m$, one also has
\begin{equation}
 d_I(T,G)\le s+\varepsilon_h+
 \mathcal K_{q,\alpha,c_h}^{1/q}
 \bigl(\eta(s)-(1-m)\bigr)^{-2/q}
 \left(\pFGW^{\mathrm{SP}}_{\alpha,m,q}\right)^{1/q}.
 \label{eq:p5-height-partial-fiber}
\end{equation}
For Borel partial plans both conclusions hold with the infimum in place of the finite-dimensional minimum, with finite geometric trees for the leaf statement and compact-core trees for the fiber statement, provided the feature calibration holds for every admissible plan. A pointwise calibration on the whole product is sufficient.
\end{corollary}

\begin{proof}
The function
$\varphi_{\varepsilon_h}(t)=(t-\varepsilon_h)_+^q$ is finite,
nonnegative, nondecreasing, and satisfies
$\varphi_{\varepsilon_h}(0)=0$.  It is therefore a loss of the
class used by the earlier comparisons.  Applying Corollary~\ref{cor:p5-borel-leaf}, or its finite-sample special case Theorem~\ref{thm:p5-partial-comparison}, to this loss gives
\[
 m_L^2(d_I(T,G)-\varepsilon_h)_+^q
       \le E^{\LCA}_{q,\varepsilon_h}(C).
\]
Theorem~\ref{prop:p5-height-features} bounds the right-hand side by
$\mathcal K_{q,\alpha,c_h}
E^{\alpha,\mathrm{SP}}_{q,A}(C)$.  Divide by the positive number
$m_L^2$ and take the increasing $q$th-root function.  If
$d_I\le\varepsilon_h$, \eqref{eq:p5-height-actual-leaf} is
immediate; otherwise its positive part is
$d_I-\varepsilon_h$, and addition of $\varepsilon_h$ proves the
same formula.

For the fiber estimate, the measure $\pi=C/m$ is a probability
coupling of $\widehat\mu/m$ and $\widehat\nu/m$.  Its minimum
fiber mass at scale $s$ is $\widehat\eta_C(s)/m$.  The multiscale comparison
with the loss $\varphi_{\varepsilon_h}$ therefore gives
\[
 \frac{\widehat\eta_C(s)^2}{m^2}
 \left((d_I(T,G)-s)_+-\varepsilon_h\right)_+^q
 \le \frac{E^{\LCA}_{q,\varepsilon_h}(C)}{m^2}.
\]
For a real number $t$ and $t'\ge0$ one has $((t)_+-t')_+=(t-t')_+$:
if $t\le0$ both sides are zero, and if $t>0$ then $(t)_+=t$.  With $t=d_I(T,G)-s$ and
$t'=\varepsilon_h$, cancellation of $m^2$ yields
\[
 \widehat\eta_C(s)^2(d_I(T,G)-s-\varepsilon_h)_+^q
 \le E^{\LCA}_{q,\varepsilon_h}(C)
 \le\mathcal K_{q,\alpha,c_h}
                     E^{\alpha,\mathrm{SP}}_{q,A}(C).
\]
Divide by $\widehat\eta_C(s)^2$, take $q$th roots, and distinguish
$d_I\le s+\varepsilon_h$ from $d_I>s+\varepsilon_h$ as above.
This proves \eqref{eq:p5-height-actual-fiber}.

For a partial plan of mass $m$ of probability capacities, the deficit bound~\eqref{eq:p5-borel-deficit}, applied to the one-point set of a leaf, shows that every actual leaf mass is at least $\eta-(1-m)$; when this number is positive we may take $m_L=\eta-(1-m)$. Applied to the descendant fibers of the erased trees it gives $\widehat\eta_C(s)\ge\eta(s)-(1-m)$, as in Theorem~\ref{thm:p5-multiscale} below, whose proof of this step is independent of the present section.
Substitute these lower bounds into the two actual-mass inequalities.
The resulting right-hand sides depend on the plan only through its
energy.  In the finite case the feasible polytope is nonempty and
compact, and the finite fused energy is continuous, so a minimum
is attained.  Choosing a minimizer proves
\eqref{eq:p5-height-partial-leaf} and
\eqref{eq:p5-height-partial-fiber}.
For a Borel infimum, if it is finite choose admissible plans with
energies converging to it and pass to the limit in the increasing,
continuous $q$th-root function.  If the infimum is infinite, the
asserted bound is vacuous.  No attainment is required in that case.
\end{proof}

\begin{proposition}[The tolerance and both energy components are necessary]
\label{prop:p5-height-endpoints}
At $\alpha=0$ and at $\alpha=1$, evaluate the displayed formula for $E^{\alpha,\mathrm{SP}}_{q,A}$ with those endpoint coefficients. The coefficient one of $\varepsilon_h$ in
\eqref{eq:p5-height-actual-leaf} cannot be decreased uniformly.
Neither the energy conversion nor an inverse estimate of this form
extends to $\alpha=1$ or $\alpha=0$ without additional assumptions.
\end{proposition}

\begin{proof}
\emph{The tolerance.} Let $\varepsilon_h>0$, let $T$ be a finite merge tree with a finite sample containing every leaf and a probability vector $p$ that is positive at every leaf, and let $G$ be obtained from $T$ by adding $\varepsilon_h$ to every height. Label
the corresponding sampled points identically and use the diagonal plan $C_{ii}=m p_i$
with $m\in(0,1]$. For all labels, $h_G(i\vee i')=h_T(i\vee i')+\varepsilon_h$, so
\[
 S^G_{ii'}=2\bigl(h_T(i\vee i')+\varepsilon_h\bigr)-\bigl(h_T(i)+\varepsilon_h\bigr)-\bigl(h_T(i')+\varepsilon_h\bigr)=S^T_{ii'},\qquad
 |h_T(i)-h_G(i)|=\varepsilon_h .
\]
With the feature cost
$A(i,j)=c_h(|h_T(i)-h_G(j)|-\varepsilon_h)_+^q$, which satisfies~\eqref{eq:p5-height-calibration},
both contributions to $E^{\alpha,\mathrm{SP}}_{q,A}(C)$ vanish.
On the other hand $d_I(T,G)=\varepsilon_h$: the lower bound is Lemma~\ref{lem:p5-normalized-upper}(1), since $a_G=a_T+\varepsilon_h$; for the upper bound, if $\iota:T\to G$ denotes the bijection that raises every height by $\varepsilon_h$, the maps
$F=\iota$ and $B(\iota x)=x^{\uparrow2\varepsilon_h}$ preserve ancestors,
raise heights by $\varepsilon_h$, and satisfy $BF(x)=x^{\uparrow2\varepsilon_h}$ and $FB(\iota x)=\iota(x^{\uparrow2\varepsilon_h})=(\iota x)^{\uparrow2\varepsilon_h}$.
The actual leaf masses $mp_i$ are positive. If~\eqref{eq:p5-height-actual-leaf} held with $c_0\varepsilon_h$ in place of $\varepsilon_h$ for some $c_0<1$, this pair would give $\varepsilon_h\le c_0\varepsilon_h+0$, which is false.

\emph{The endpoint $\alpha=1$.} Repeat the construction with a translation $\vartheta>0$ in place of $\varepsilon_h$ and with tolerance zero. The SP
discrepancies vanish as before and the feature term carries the factor $1-\alpha=0$, so $E^{1,\mathrm{SP}}_{q,A}(C)=0$. For all labels $|U_{ii'}-V_{ii'}|=\vartheta$, hence
\[
 E^{\LCA}_{q,0}(C)=\vartheta^q\sum_{i,i'}C_{ii}C_{i'i'}=m^2\vartheta^q>0 .
\]
No finite constant can bound a positive number by a multiple of zero, and $d_I(T,G)=\vartheta>0$ excludes an inverse estimate.

\emph{The endpoint $\alpha=0$.} Let $T$ and $G$ be the stars with two leaves of height zero and branch points of heights $2$ and $1$, respectively. Sample the leaves, with labels $1,2$ and weights $(1/2,1/2)$, and use the diagonal plan $C_{11}=C_{22}=m/2$. With zero tolerance and
$A(i,j)=c_h|h_T(i)-h_G(j)|^q$ one has $A(1,1)=A(2,2)=0$, and the structure term carries the factor $\alpha=0$, so the fused energy is zero. The kernels are
\[
 U=\begin{pmatrix}0&2\\2&0\end{pmatrix},\qquad V=\begin{pmatrix}0&1\\1&0\end{pmatrix},
 \qquad\text{so}\qquad
 E^{\LCA}_{q,0}(C)=2\Bigl(\frac m2\Bigr)^2|2-1|^q=\frac{m^2}2>0 .
\]
Moreover $d_I(T,G)=1$. Indeed $a_T=a_G=0$, $H^\vee_T=2$ and $H^\vee_G=1$, so Lemma~\ref{lem:p5-normalized-upper}(1) gives $d_I(T,G)\le\max\{0,1,1/2\}=1$. The two leaves of $T$ are distinct points of height $\theta_0=0$ whose least common ancestor has height $\lambda=2$, and $G$ has exactly one point of height $\theta_0+\lambda/2=1$, its branch point; Lemma~\ref{lem:p5-normalized-upper}(3) gives $d_I(T,G)\ge1$. The bottleneck distance is also one: the finite diagram points are $(0,2)$ and $(0,1)$, matching them to each other costs $|2-1|=1$, and sending them to the diagonal costs $\max\{2/2,1/2\}=1$. Thus zero fused energy implies neither a conversion nor a zero interleaving distance.
\end{proof}

\begin{remark}[The algebraic scope of the energy conversion]
\label{rem:p5-height-algebraic}
The conversion theorem itself needs only the identity~\eqref{eq:p5-height-identity-general}. More precisely, let $X,Y$ be measurable spaces, let $h_X,h_Y$ be finite-valued real measurable functions, and let $S_X:X^2\to\mathbb R$, $S_Y:Y^2\to\mathbb R$ be finite-valued measurable kernels. Define
\[
 U_X(x,z)=\tfrac12(S_X(x,z)+h_X(x)+h_X(z)),\qquad
 U_Y(y,w)=\tfrac12(S_Y(y,w)+h_Y(y)+h_Y(w)).
\]
For any finite nonnegative measure $C$ of positive mass on $X\times Y$ and a calibrated measurable feature cost, define the three energies by the same product integrals. Subtracting the two defining formulas gives exactly~\eqref{eq:p5-height-identity-general}. Every subsequent step uses only this identity, the scalar power inequalities, and Tonelli's theorem. Therefore the same constants and tolerance inequality hold, without a metric or tree assumption on $S_X,S_Y$. They remain optimal on this larger class because the finite-tree witnesses belong to it. The interleaving consequences require the geometric tree hypotheses and are not asserted for arbitrary measurable kernels.
\end{remark}

\begin{remark}[Integrated calibration]
\label{rem:p5-height-integrated}
The pointwise assumption \eqref{eq:p5-height-calibration} is convenient
when one statement is to hold for every admissible plan.  For one
specified plan, the proof only uses the weaker condition
\[
 \int A\,dC\ge c_h
     \int (|h_T-h_G|-\varepsilon_h)_+^q\,dC.
\]
Under that integrated calibration the same sharp energy conversion
holds, since \eqref{eq:p5-calibrated-energy-lower} is the only
step that uses $A$.

One can also quantify a failure of calibration instead of assuming
that it vanishes. For an arbitrary nonnegative Borel feature cost set
\begin{align*}
 a_h(x,y)&=(|h_T(x)-h_G(y)|-\varepsilon_h)_+,\\
 \Res_{q,\varepsilon_h,c_h}(C)
 &=m\int_{T\times G}
       \left(a_h(x,y)^q-\frac{A(x,y)}{c_h}\right)_+\,dC(x,y).
\end{align*}
Write $\mathcal H_q(C)=m\int a_h^q\,dC$. The residual is a nonnegative extended integral, and is zero whenever
the pointwise calibration holds. For every pair $(x,y)$, the elementary
inequality $t\le u+(t-u)_+$ with
$t=a_h(x,y)^q$ and $u=A(x,y)/c_h$ gives
\[
 a_h(x,y)^q\le\frac{A(x,y)}{c_h}
       +\left(a_h(x,y)^q-\frac{A(x,y)}{c_h}\right)_+.
\]
Multiply by $m$, integrate, and then multiply by
$\beta_h=(1-\alpha)c_h$. Adding the structural term yields
\[
 \alpha E^{\mathrm{SP}}_q(C)+\beta_h\mathcal H_q(C)
 \le E^{\alpha,\mathrm{SP}}_{q,A}(C)
             +\beta_h\Res_{q,\varepsilon_h,c_h}(C).
\]
The scalar and integration steps in the proof of
Theorem~\ref{prop:p5-height-features} therefore give, without a
calibration assumption,
\[
 E^{\LCA}_{q,\varepsilon_h}(C)
 \le\mathcal K_{q,\alpha,c_h}
       \left(E^{\alpha,\mathrm{SP}}_{q,A}(C)
             +\beta_h\Res_{q,\varepsilon_h,c_h}(C)\right).
\]
For a plan with a finite residual, the actual-leaf and actual-fiber
estimates of Corollary~\ref{cor:p5-height-inverse} consequently hold
with the expression in parentheses in place of the fused energy.
This follows by substituting the last display into the same leaf or
fiber lower bound used there, dividing by the positive squared mass,
and taking the $q$th root. The coefficient
$\mathcal K_{q,\alpha,c_h}$ cannot be decreased uniformly in this
extension, since all the sharpness witnesses of the theorem have
residual zero.
\end{remark}

\begin{proposition}[Sharp conversion under a higher feature moment]
\label{prop:p5-height-higher-moment}
Let $0<q\le r_h<\infty$, $0<\alpha<1$, $c_h>0$, and
$\varepsilon_h\ge0$.  Suppose instead that
$A\ge c_h(|h_T-h_G|-\varepsilon_h)_+^{r_h}$ holds $C$-almost
everywhere, and put $E_*=E^{\alpha,\mathrm{SP}}_{q,A}(C)$ and
$\beta_h=(1-\alpha)c_h$.  If $E_*<\infty$, then for $q\ge1$
\begin{equation}
 E^{\LCA}_{q,\varepsilon_h}(C)^{1/q}
 \le \frac12\left(\frac{E_*}\alpha\right)^{1/q}
       +m^{\,2/q-2/r_h}\left(\frac{E_*}{\beta_h}\right)^{1/r_h}.
 \label{eq:p5-height-higher-moment-convex}
\end{equation}
For $0<q\le1$, one has
\begin{equation}
 E^{\LCA}_{q,\varepsilon_h}(C)
 \le 2^{-q}\frac{E_*}\alpha
       +2^{1-q}m^{\,2-2q/r_h}
                       \left(\frac{E_*}{\beta_h}\right)^{q/r_h}.
 \label{eq:p5-height-higher-moment-concave}
\end{equation}
For $q\ge1$ there is a stronger bound which retains the common energy
budget of the two terms and is exact. For $E_{\mathrm{n}}\ge0$ define
\[
 \mathcal Q_{q,r_h,\alpha,\beta_h}(E_{\mathrm{n}})
 =\max_{0\le u_h\le(E_{\mathrm{n}}/\beta_h)^{1/r_h}}
    \left\{
      u_h+\frac12
          \left(\frac{E_{\mathrm{n}}-\beta_h u_h^{r_h}}{\alpha}\right)^{1/q}
    \right\}.
\]
The maximum at $E_{\mathrm{n}}=0$ is interpreted as zero; for $E_{\mathrm{n}}>0$ it exists
because the displayed function is continuous on a compact interval.
Then
\[
 E^{\LCA}_{q,\varepsilon_h}(C)
 \le m^2\mathcal Q_{q,r_h,\alpha,\beta_h}(E_*/m^2)^q.
\]
More precisely, for every $m>0$, every fixed tolerance
$\varepsilon_h\ge0$, and every finite energy budget
$\overline E\ge0$, the supremum of
$E^{\LCA}_{q,\varepsilon_h}(C)$ over the stated class with
$C(T\times G)=m$ and
$E^{\alpha,\mathrm{SP}}_{q,A}(C)\le\overline E$ is exactly
\[
 m^2\mathcal Q_{q,r_h,\alpha,\beta_h}(\overline E/m^2)^q.
\]
The supremum is unchanged if one restricts to finite merge trees and
finite samples. When $0<m\le1$, the sharpness plans can moreover be
required to belong to $\mathcal C_m(p,p)$ for probability vectors $p$.
For $r_h=q\ge1$ the sharp bound reduces to
Theorem~\ref{prop:p5-height-features}:
\[
 \mathcal Q_{q,q,\alpha,\beta_h}(E_{\mathrm{n}})^q
       =\mathcal K_{q,\alpha,c_h}E_{\mathrm{n}}.
\]
No optimality assertion is made here for the mixed-moment bound when
$0<q<1$ and $r_h>q$. All the inequalities and the exact uniform
supremum remain valid in the measurable-kernel setting of
Remark~\ref{rem:p5-height-algebraic}. The higher-moment calibration
may also be replaced by the integrated condition
$\int A\,dC\ge c_h\int (|h_T-h_G|-\varepsilon_h)_+^{r_h}\,dC$.
\end{proposition}

\begin{proof}
\emph{Step 1: the moment comparison and the two simple bounds.}
Write $a_h=(|h_T-h_G|-\varepsilon_h)_+$ and
$\mathcal H_{r_h}=m\int a_h^{r_h}\,dC$.  The measure $C/m$ is a probability
measure.  If $r_h>q$, H\"older with exponents $r_h/q$ and
$r_h/(r_h-q)$, applied to $a_h^q$ and $1$, gives
\[
 \int a_h^q\,d(C/m)
 \le \left(\int a_h^{r_h}\,d(C/m)\right)^{q/r_h}.
\]
For $r_h=q$ this is equality.  Multiplying by $m^2$ gives
\begin{equation}
 \mathcal H_q:=m\int a_h^q\,dC
 \le m^{\,2-2q/r_h}\mathcal H_{r_h}^{q/r_h}.
 \label{eq:p5-feature-moment-conversion}
\end{equation}
The calibration yields $E_*\ge\alpha E^{\mathrm{SP}}_q+\beta_h \mathcal H_{r_h}$, and
in particular $E^{\mathrm{SP}}_q\le E_*/\alpha$ and $\mathcal H_{r_h}\le E_*/\beta_h$.
For $q\ge1$, Minkowski's inequality in
$L^q(C\otimes C)$, applied to the three functions on the right of
\eqref{eq:p5-height-pointwise}, whose norms are $(E^{\mathrm{SP}}_q)^{1/q}$, $\mathcal H_q^{1/q}$ and $\mathcal H_q^{1/q}$ by the Tonelli calculations of the proof of Theorem~\ref{prop:p5-height-features}, gives
\[
 \bigl(E^{\LCA}_{q,\varepsilon_h}\bigr)^{1/q}
 \le\tfrac12 \bigl(E^{\mathrm{SP}}_q\bigr)^{1/q}
    +\tfrac12 \mathcal H_q^{1/q}+\tfrac12 \mathcal H_q^{1/q}
 =\tfrac12 \bigl(E^{\mathrm{SP}}_q\bigr)^{1/q}+\mathcal H_q^{1/q}.
\]
Substitute \eqref{eq:p5-feature-moment-conversion} and the bounds
for $E^{\mathrm{SP}}_q,\mathcal H_{r_h}$ to obtain
\eqref{eq:p5-height-higher-moment-convex}.
For $0<q\le1$, Step~1 of the proof of
Theorem~\ref{prop:p5-height-features} gives
$E^{\LCA}_{q,\varepsilon_h}\le2^{-q}E^{\mathrm{SP}}_q+2^{1-q}\mathcal H_q$.
The same substitutions give
\eqref{eq:p5-height-higher-moment-concave}.  The two formulas agree
when $q=1$.

\emph{Step 2: preserve the common budget when $q\ge1$.}
Put
\[
 u_h=\left(\frac{\mathcal H_{r_h}}{m^2}\right)^{1/r_h},
 \qquad
 \ell_S=\left(\frac{E^{\mathrm{SP}}_q}{m^2}\right)^{1/q},
 \qquad E_{\mathrm{n}}=\frac{E_*}{m^2}.
\]
All three numbers are finite and nonnegative. Indeed, the calibration
and $0<\alpha<1$, $c_h>0$ give
$\alpha E^{\mathrm{SP}}_q+\beta_h\mathcal H_{r_h}\le E_*<\infty$.
Dividing this inequality by $m^2>0$ gives the single constraint
\[
 \alpha\ell_S^q+\beta_h u_h^{r_h}\le E_{\mathrm{n}}.
\]
It implies both
$0\le u_h\le(E_{\mathrm{n}}/\beta_h)^{1/r_h}$ and
\[
 \ell_S\le
     \left(\frac{E_{\mathrm{n}}-\beta_h u_h^{r_h}}{\alpha}\right)^{1/q}.
\]
The Minkowski bound proved in Step~1 and
\eqref{eq:p5-feature-moment-conversion} yield
\begin{align*}
 \bigl(E^{\LCA}_{q,\varepsilon_h}(C)\bigr)^{1/q}
 &\le\tfrac12(E^{\mathrm{SP}}_q)^{1/q}
       +m^{2/q-2/r_h}\mathcal H_{r_h}^{1/r_h}\\
 &=m^{2/q}\left(\tfrac12\ell_S+u_h\right)\\
 &\le m^{2/q}
       \left\{u_h+\tfrac12
          \left(\frac{E_{\mathrm{n}}-\beta_hu_h^{r_h}}{\alpha}\right)^{1/q}
       \right\}\\
 &\le m^{2/q}\mathcal Q_{q,r_h,\alpha,\beta_h}(E_{\mathrm{n}}).
\end{align*}
Taking the $q$th power proves the sharp upper bound. If only
$E_*\le\overline E$ is known, repeat this calculation with
$E_{\mathrm{n}}=\overline E/m^2$; the same constraint still holds. This proves the
upper half of the assertion about every energy budget without needing
an optimal transport plan or monotonicity of a separately defined
inverse.

\emph{Step 3: compute the scalar optimizer, including $q=1$.}
The case $E_{\mathrm{n}}=0$ is already settled. Suppose $E_{\mathrm{n}}>0$ and first let
$q>1$, so $r_h\ge q>1$. For
$0<u_h<(E_{\mathrm{n}}/\beta_h)^{1/r_h}$ write
\[
 \ell_S(u_h)
  =\left(\frac{E_{\mathrm{n}}-\beta_hu_h^{r_h}}{\alpha}\right)^{1/q},
 \qquad \Theta_h(u_h)=u_h+\tfrac12\ell_S(u_h).
\]
Differentiating the equality
$\alpha\ell_S(u_h)^q+\beta_hu_h^{r_h}=E_{\mathrm{n}}$ gives
\[
 \ell_S'(u_h)
  =-\frac{\beta_h r_h}{\alpha q}
       u_h^{r_h-1}\ell_S(u_h)^{1-q},
 \qquad
 \Theta_h'(u_h)
  =1-\frac{\beta_h r_h}{2\alpha q}
       u_h^{r_h-1}\ell_S(u_h)^{1-q}.
\]
The factor $u_h^{r_h-1}$ increases strictly from zero, and the factor
$\ell_S(u_h)^{1-q}$ increases strictly because $\ell_S$ decreases
strictly and $1-q<0$. Their product therefore increases strictly from
zero to $+\infty$. Thus $\Theta_h'$ changes sign exactly once, from positive
to negative, and the maximum is the unique pair
$(u_h^*,\ell_S^*)$ of positive numbers satisfying
\[
 \alpha(\ell_S^*)^q+\beta_h(u_h^*)^{r_h}=E_{\mathrm{n}},
 \qquad
 \beta_h r_h(u_h^*)^{r_h-1}
       =2\alpha q(\ell_S^*)^{q-1}.
\]
Equivalently, set
$c_{\mathrm{opt}}=(\beta_h r_h/(2\alpha q))^{1/(q-1)}$; then
\[
 \ell_S^*=c_{\mathrm{opt}}(u_h^*)^{(r_h-1)/(q-1)},
 \qquad
 \alpha c_{\mathrm{opt}}^q(u_h^*)^{q(r_h-1)/(q-1)}
       +\beta_h(u_h^*)^{r_h}=E_{\mathrm{n}}.
\]
The function of $u_h^*$ on the left of the second equation is
continuous, strictly increasing from zero to $+\infty$, so this also
gives a direct and unambiguous scalar prescription for the optimizer.

If $q=1<r_h$, the function to maximize is
\[
 \Theta_h(u_h)=u_h+\frac{E_{\mathrm{n}}-\beta_hu_h^{r_h}}{2\alpha},
 \qquad
 \Theta_h'(u_h)=1-\frac{\beta_h r_h}{2\alpha}u_h^{r_h-1}.
\]
The derivative decreases strictly, and its single zero on
$(0,\infty)$ is $(2\alpha/(\beta_h r_h))^{1/(r_h-1)}$.
Consequently the maximizer on the constrained interval is
\[
 u_h^*=\min\left\{
      (E_{\mathrm{n}}/\beta_h)^{1/r_h},
      \left(\frac{2\alpha}{\beta_h r_h}\right)^{1/(r_h-1)}
                 \right\},
 \qquad
 \ell_S^*=(E_{\mathrm{n}}-\beta_h(u_h^*)^{r_h})/\alpha.
\]
If $q=r_h=1$, then
$\Theta_h(u_h)=E_{\mathrm{n}}/(2\alpha)+(1-\beta_h/(2\alpha))u_h$ is affine.
Its maximum is at the left endpoint when $\beta_h>2\alpha$,
at the right endpoint when $\beta_h<2\alpha$, and at every point
when $\beta_h=2\alpha$. Hence
\[
 \mathcal Q_{1,1,\alpha,\beta_h}(E_{\mathrm{n}})
   =E_{\mathrm{n}}\max\{(2\alpha)^{-1},\beta_h^{-1}\}
   =\mathcal K_{1,\alpha,c_h}E_{\mathrm{n}}.
\]
For $r_h=q>1$ the optimizer equations give
$\ell_S^*/u_h^*=(\beta_h/(2\alpha))^{1/(q-1)}$.
The quotient
\[
 \frac{(u_h^*+\ell_S^*/2)^q}
      {\alpha(\ell_S^*)^q+\beta_h(u_h^*)^q}
  =\frac{(1+(\ell_S^*/u_h^*)/2)^q}
         {\alpha(\ell_S^*/u_h^*)^q+\beta_h}
\]
is therefore the value $\Xi(\chi_*)$ calculated term by term in the
sharpness proof of Theorem~\ref{prop:p5-height-features}, namely
$\mathcal K_{q,\alpha,c_h}$. The denominator equals $E_{\mathrm{n}}$, which
proves the stated recovery of the equal-exponent formula.

\emph{Step 4: finite stars with exactly the prescribed budget.}
Fix $m>0$, $\varepsilon_h\ge0$ and $\overline E>0$; put
$E_{\mathrm{n}}=\overline E/m^2$. Choose a maximizing
$u_h^*\in[0,(E_{\mathrm{n}}/\beta_h)^{1/r_h}]$ in the definition of
$\mathcal Q$, and put $E_{\mathrm{rem}}=E_{\mathrm{n}}-\beta_h(u_h^*)^{r_h}\ge0$.
For every integer $N\ge2$ define
\[
 \lambda_N
  =\left(\frac{E_{\mathrm{rem}}}{\alpha(1-N^{-1})}\right)^{1/q},
 \qquad
 \lambda_\infty=(E_{\mathrm{rem}}/\alpha)^{1/q}.
\]
Let $G_N$ be the star with $N$ leaves of height zero and one branch
point of height $1$. Let $T_N$ have $N$ leaves of height
$\varepsilon_h+u_h^*$ and branch point of height
$1+\varepsilon_h+u_h^*+\lambda_N/2$. Attach the usual upward ray
at each branch point. Every edge has positive length, including
when $\lambda_N=0$. Sample only the leaves, give both samples
the probability vector $p_i=1/N$, and take
$C_{ii}=m/N$, $C_{ij}=0$ for $i\ne j$. This is a nonnegative plan
of total mass $m$, and, when $m\le1$, its two marginal entries
$m/N$ are at most $p_i=1/N$; thus it belongs to
$\mathcal C_m(p,p)$ in that case.

Use
$A(i,j)=c_h(|h_{T_N}(i)-h_{G_N}(j)|-\varepsilon_h)_+^{r_h}$.
All sampled height differences are $\varepsilon_h+u_h^*$, so
the calibrated height excess is $u_h^*$ and
$A(i,j)=c_h(u_h^*)^{r_h}$ for every pair of leaves. On a diagonal
pair of labels the SP discrepancy is zero and the LCA discrepancy
after removal of the tolerance is $u_h^*$. On two distinct labels
the SP discrepancy is $\lambda_N$ and the LCA discrepancy after
removal of the tolerance is $u_h^*+\lambda_N/2$. There are $N$
diagonal ordered pairs and $N(N-1)$ off-diagonal ordered pairs,
each carrying product-plan weight $m^2/N^2$. Therefore
\begin{align*}
 E^{\alpha,\mathrm{SP}}_{q,A}(C)
 &=m^2\left\{\alpha(1-N^{-1})\lambda_N^q
                   +\beta_h(u_h^*)^{r_h}\right\}\\
 &=m^2\left\{E_{\mathrm{rem}}+\beta_h(u_h^*)^{r_h}\right\}
   =m^2E_{\mathrm{n}}=\overline E,\\
 E^{\LCA}_{q,\varepsilon_h}(C)
 &=m^2\left\{(1-N^{-1})(u_h^*+\lambda_N/2)^q
                     +N^{-1}(u_h^*)^q\right\}.
\end{align*}
In particular every finite witness satisfies the budget exactly;
no passage through energies above $\overline E$ is used. Since
$\lambda_N\to\lambda_\infty$, the second displayed quantity
converges to
\[
 m^2(u_h^*+\lambda_\infty/2)^q
  =m^2\mathcal Q_{q,r_h,\alpha,\beta_h}(E_{\mathrm{n}})^q.
\]
This proves the lower half of the supremum assertion, for each fixed
tolerance and mass. When $\overline E=0$, identical trees with
identically paired leaves and zero feature cost have both energies
zero and supply the required witness. The upper bound already forces
zero LCA energy in that case. The sharpness assertion is exclusively
an energy comparison; composing it with a leaf or fiber estimate
does not establish a sharp constant for the resulting interleaving
bound.

Every upper-bound step used only the algebraic identity
\eqref{eq:p5-height-identity-general}, the power and moment
inequalities, and the integrated budget
$\alpha E^{\mathrm{SP}}_q+\beta_h\mathcal H_{r_h}\le E_*$.
It therefore applies in the measurable-kernel setting and under
integrated calibration as stated. The finite-tree examples also
belong to those larger classes and satisfy pointwise calibration,
so the supremum cannot decrease or increase there: the same lower
examples and the same upper bound coincide.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.88\linewidth,
  height=6.4cm,
  xmin=0,xmax=1.5,
  ymin=0,ymax=5.25,
  axis lines=left,
  xlabel={$E_{\mathrm n}=E^{\alpha,\mathrm{SP}}_{2,A}/m^2$},
  ylabel={$E^{\LCA}_{2,0}/m^2$},
  grid=major,
  grid style={gray!18},
  tick label style={font=\small},
  label style={font=\small},
  legend style={font=\small,draw=none,fill=white,at={(0.03,0.97)},anchor=north west},
  legend cell align=left
]
\addplot[very thick,citeblue,domain=0:1,samples=121]
  ({9*x^6/10+3*x^4/5},{(x+3*x^3/4)^2});
\addlegendentry{Exact envelope}
\addplot[thick,dashed,linkred,domain=0:1.5,samples=161]
  {(0.5*sqrt(x/(2/5))+(x/(3/5))^(1/4))^2};
\addlegendentry{Separate energy estimates}
\end{axis}
\end{tikzpicture}
\caption{Sharp conversion with a higher height moment, for
$q=2$, $r_h=4$, $\alpha=2/5$, $c_h=1$, and $\varepsilon_h=0$.
The solid curve is the exact envelope of
Proposition~\ref{prop:p5-height-higher-moment}; the dashed curve is the
upper bound from~\eqref{eq:p5-height-higher-moment-convex}, which
replaces each energy contribution separately by the whole budget.
With $0\le u_h\le1$, the optimizer equations give
$\ell_S=3u_h^3/2$, so the solid curve has the parametrization
$E_{\mathrm n}=9u_h^6/10+3u_h^4/5$ and
$E^{\LCA}_{2,0}/m^2=(u_h+3u_h^3/4)^2$.
Every point on that curve is approached by finite stars having
exactly the indicated normalized fused energy.}
\label{fig:p5-height-budget}
\end{figure}

\section{Partial plans and exact profile moduli}
\label{sec:p5-multiscale}
\label{p5gen:section}

Throughout this section the trees have compact real-tree cores, and the measures and energies have the Borel meaning of Section~\ref{subsec:p5-borel}. Thus the original trees may have infinitely many leaves, the prescribed measures may be mixed, and their supports need not be bounded. Write $D=d_I(T,G)$ and retain the notation $\widehat\eta_C(s)$ and $\eta(s)$ from~\eqref{eq:p5-fiber-definition}. The full-plan geometric input is Theorem~\ref{thm:p5-import-III}. We first calculate the exact change under a mass deficit, and then identify the strongest possible inverse conclusion from an arbitrary prescribed lower profile.

\subsection{Actual fiber masses and marginal deficits}
\label{subsec:p5-fiber}

The comparison of Theorem~\ref{thm:p5-import-III} is homogeneous of degree two in the plan. It therefore holds for every finite plan in terms of the actual fiber masses of that plan, and the deficit bound expresses these masses through the prescribed measures.

\begin{theorem}[Homogeneous multiscale comparison]
\label{thm:p5-multiscale}
\label{p5gen:borel}
For every finite nonnegative Borel plan $C$, every $s>0$ and every admitted monotone loss,
\begin{equation}
 \widehat\eta_C(s)^2\varphi((D-s)_+)\le E_\varphi(C).
 \label{eq:p5-multiscale-loss}
\end{equation}
For probability capacities and $C\in\mathcal C_m(\mu,\nu)$, put $\delta=1-m$. Then $\widehat\eta_C(s)\ge(\eta(s)-\delta)_+$ and
\begin{equation}
 \alpha(\eta(s)-\delta)_+^2\varphi((D-s)_+)
 \le E^\alpha_{\varphi,A}(C).
 \label{eq:p5-multiscale-fused}
\end{equation}
Consequently, if $\eta(s)>\delta$ and $q>0$,
\begin{equation}
 D\le s+\alpha^{-1/q}(\eta(s)-\delta)^{-2/q}
                   \pFGW_{\alpha,m,q}^{1/q}.
 \label{eq:p5-multiscale-power}
\end{equation}
All planwise statements allow infinite energies. In finite sample problems the infimum in the last formula is a minimum.
\end{theorem}
\begin{proof}
If $M(C)=0$, the plan, its marginals, its fiber masses, and its energy are zero, so~\eqref{eq:p5-multiscale-loss} holds. Otherwise put $M=M(C)>0$. The normalized measure $\pi=C/M$ is a probability coupling of $\widehat\mu/M$ and $\widehat\nu/M$. Since evaluation on a fiber is linear in the measure, its minimum fiber mass is $\widehat\eta_C(s)/M$. By~\eqref{eq:p5-borel-normalization}, its energy is $E_\varphi(C)/M^2$. Theorem~\ref{thm:p5-import-III} therefore gives
\[
 \frac{\widehat\eta_C(s)^2}{M^2}\varphi((D-s)_+)
 \le\frac{E_\varphi(C)}{M^2}.
\]
Multiplication by $M^2$ proves~\eqref{eq:p5-multiscale-loss}, also when the right side is infinite.

For a partial plan, $\mu-\widehat\mu$ and $\nu-\widehat\nu$ are nonnegative measures of total mass $\delta$. Hence each source fiber satisfies
\[
 \widehat\mu(T_{\preceq v})
 =\mu(T_{\preceq v})-(\mu-\widehat\mu)(T_{\preceq v})
 \ge\mu(T_{\preceq v})-\delta,
\]
and each target fiber satisfies
\[
 \widehat\nu(G_{\preceq v'})
 =\nu(G_{\preceq v'})-(\nu-\widehat\nu)(G_{\preceq v'})
 \ge\nu(G_{\preceq v'})-\delta.
\]
Both actual masses are nonnegative. Taking the minimum over the finite nonempty collection of fibers gives $\widehat\eta_C(s)\ge(\eta(s)-\delta)_+$. Since the feature term is nonnegative,
\[
 \alpha(\eta(s)-\delta)_+^2\varphi((D-s)_+)
 \le\alpha\widehat\eta_C(s)^2\varphi((D-s)_+)
 \le\alpha E_\varphi(C)\le E^\alpha_{\varphi,A}(C).
\]
This proves~\eqref{eq:p5-multiscale-fused}. With $\varphi(t)=t^q$ its left side is independent of the plan; taking the infimum on the right gives
\[
 \alpha(\eta(s)-\delta)^2(D-s)_+^q\le\pFGW_{\alpha,m,q}
 \qquad\text{when }\eta(s)>\delta.
\]
Divide by the positive coefficient, take $q$th roots, and use $D\le s+(D-s)_+$ to obtain~\eqref{eq:p5-multiscale-power}.
\end{proof}

The same homogeneous theorem allows prescribed finite measures of unequal total masses $M_T,M_G$. In that case replace $(\eta(s)-\delta)_+$ by
\[
 \min\Bigl(
 \{(\mu(T_{\preceq v})-(M_T-m))_+:v\in L(T_s)\}
 \cup\{(\nu(G_{\preceq v'})-(M_G-m))_+:v'\in L(G_s)\}\Bigr).
\]
Indeed, by~\eqref{eq:p5-unbalanced-deficit} every actual fiber mass is at least the corresponding entry of this minimum, and it is nonnegative, so $\widehat\eta_C(s)$ is at least the displayed number and~\eqref{eq:p5-multiscale-loss} applies. This is a valid planwise extension. The sharp profile theorem below fixes probability capacities and a common profile; Proposition~\ref{prop:p5-separate-profiles} treats separate lower profiles and unequal capacities without asserting joint sharpness in that more constrained class.

For finite samples, choose $s>0$ smaller than every positive distance from a leaf to the first branch point or the next sample on its ancestral path; this is possible because the collection of such distances is finite (an empty collection places no restriction). Then each erased leaf is $s$ above one original leaf, and its descendant fiber contains that sampled leaf and no other sample. The theorem therefore recovers the leaf comparison up to the additive scale. Its additional use is at larger scales, where several retained samples can protect a fiber even if individual leaves have been discarded.

\subsection{Actual tails and the blind radius}
\label{subsec:p5-tails}

Indicator losses turn the multiscale comparison into a lower bound for every tail of the discrepancy, and integrating the tails bounds the power energies. At zero energy this leaves a radius below which a partial plan certifies nothing.

\begin{corollary}[Integrated bound for actual marginals]
\label{cor:p5-integrated}
For a finite nonnegative Borel plan $C$, define
\[
 \widehat\psi_C(u)=\sup_{0<s<u}\widehat\eta_C(s)\quad(u>0),
 \qquad \widehat\psi_C(u)=0\quad(u\le0).
\]
Then, for every $t\ge0$ and $q>0$,
\[
 (C\otimes C)(\Delta>t)\ge\widehat\psi_C(D-t)^2,
 \qquad
 E_q(C)\ge q\int_0^D t^{q-1}\widehat\psi_C(D-t)^2\,dt.
\]
\end{corollary}
\begin{proof}
For $t\ge D$ the asserted lower tail is zero. If $0\le t<D$, use the loss $\varphi_t(\theta)=\mathbf1_{\{\theta>t\}}$, which is nondecreasing and vanishes at $\theta=0$. For every $0<s<D-t$, one has $D-s>t$ and hence Theorem~\ref{thm:p5-multiscale} gives
\[
 \widehat\eta_C(s)^2\le E_{\varphi_t}(C)
 =(C\otimes C)(\Delta>t).
\]
Taking the supremum over these scales gives the first assertion. The envelope $\widehat\psi_C$ is nondecreasing, because the set of scales in its supremum grows with $u$, and it is bounded by $M(C)$; hence it is Borel measurable. For every $\theta\ge0$,
\[
 \theta^q=\int_0^\theta qt^{q-1}\,dt=\int_0^\infty qt^{q-1}\mathbf1_{\{\theta>t\}}\,dt;
\]
the integral is locally finite at zero because $q>0$. Tonelli's theorem, followed by the tail bound, gives
\begin{align*}
 E_q(C)&=q\int_0^\infty t^{q-1}(C\otimes C)(\Delta>t)\,dt\\
 &\ge q\int_0^D t^{q-1}\widehat\psi_C(D-t)^2\,dt.
\end{align*}
The argument uses only nonnegative integrands, so infinite energies cause no interchange difficulty.
\end{proof}

\begin{corollary}[Blind radius]
\label{cor:p5-blind-radius}
Let $\delta=1-m$ and set
\[
 s_m^*=\inf\{s>0:\eta(s)>\delta\},\qquad\inf\varnothing=+\infty.
\]
If a partial plan has zero LCA power energy for some $q>0$, then $D\le s_m^*$. The same conclusion holds if the fused partial infimum is zero for some $q>0$ and $\alpha>0$, whether or not an optimal Borel plan exists.
\end{corollary}
\begin{proof}
If $E_q(C)=0$, the nonnegative function $\Delta^q$ vanishes $(C\otimes C)$-almost everywhere. Thus $(C\otimes C)(\Delta>0)=0$, which is the energy of the indicator loss $\varphi_0(\theta)=\mathbf1_{\{\theta>0\}}$. At every scale with $\eta(s)>\delta$, the actual fiber mass is positive and~\eqref{eq:p5-multiscale-loss} with this indicator loss gives
\[
 \widehat\eta_C(s)^2\,\mathbf1_{\{(D-s)_+>0\}}\le0,
\]
forcing $(D-s)_+=0$, that is, $D\le s$. Taking the infimum over such scales proves the first claim. If their set is empty, the assertion is $D\le+\infty$. For a zero fused infimum, apply~\eqref{eq:p5-multiscale-power} at every eligible scale: its energy term is zero, so again $D\le s$, and taking the infimum proves the claim. In finite samples, zero energy is equivalent to zero discrepancy for every pair of supported plan entries, because each corresponding product weight is positive.
\end{proof}

The next theorem characterizes exactly what a prescribed lower profile alone can imply. Its full-transport case comes from~\cite[Theorems~7.2 and~7.4]{compIII}; the partial statement includes the loss of information on an initial interval and a simultaneous extremizer for all monotone losses.

\subsection{Exact partial moduli for arbitrary profiles}
\label{subsec:p5-exact-profiles}

Fix $s_0>0$, $0<m\le1$, and an arbitrary function
$\psi:(0,s_0]\to[0,1]$. No monotonicity or measurability of $\psi$ is
assumed. Consider pairs satisfying $\eta(s)\ge \psi(s)$ for
$0<s\le s_0$. Keep $\delta=1-m$ and define
\[
 \widehat\psi(u)=
 \begin{cases}
 \sup\{\psi(s):0<s\le s_0,\ s<u\},&u>0,\\
 0,&u\le0,
 \end{cases}
 \qquad
 \psi_m(u)=(\widehat\psi(u)-\delta)_+.
\]
The set in the supremum is nonempty when $u>0$, since it contains
$s=\min(u,s_0)/2$. Define the activation scale
\[
 \tau=\inf\{s\in(0,s_0]:\psi(s)>\delta\},
 \qquad\inf\varnothing=\infty.
\]

\begin{theorem}[Exact partial modulus for an arbitrary lower profile]
\label{p5gen:exact-profile}
Every $C\in\mathcal C_m(\mu,\nu)$ satisfies
\begin{align}
 (C\otimes C)(\Delta>t)&\ge \psi_m(D-t)^2 \qquad(t\ge0),
 \label{p5gen:tail}\\
 E_q(C)&\ge \mathcal F_{q,\psi,m}(D),\qquad
 \mathcal F_{q,\psi,m}(d)
   =q\int_0^d t^{q-1}\psi_m(d-t)^2\,dt \quad(d\ge0,\ q>0).
 \label{p5gen:energy}
\end{align}
For every $D\ge0$, there are measured rays obeying the prescribed
profile and a partial plan of mass $m$ that attains equality
simultaneously in \eqref{p5gen:tail} for every $t\ge0$ and in
\eqref{p5gen:energy} for every $q>0$.
For this fixed distance $D$, that same plan minimizes the energy of every admitted monotone loss among all pairs and partial plans in the prescribed profile class.

If $\tau=\infty$, then $\mathcal F_{q,\psi,m}\equiv0$, and the
prescribed profile gives no finite universal bound on $D$ even
at zero energy. If $\tau<\infty$, the function
$\mathcal F_{q,\psi,m}$ is continuous, vanishes exactly on $[0,\tau]$,
and restricts to a continuous strictly increasing bijection from
$[\tau,\infty)$ onto $[0,\infty)$. Let
$\mathcal G_{q,\psi,m}$ denote the inverse of this restriction, so
$\mathcal G_{q,\psi,m}(0)=\tau$. Then
\[
 D\le \mathcal G_{q,\psi,m}(E_q(C)),
\]
with $\mathcal G_{q,\psi,m}(\infty)=\infty$.
This inverse bound is attained at every finite energy value.
\end{theorem}
\begin{proof}
\emph{Step 1: the tail bound.}
If $t\ge D$, then $\psi_m(D-t)=0$, so the assertion is immediate.
If $0\le t<D$, choose any $s$ with $0<s\le s_0$ and $s<D-t$.
The indicator loss $\varphi_t(\theta)=\mathbf1_{\{\theta>t\}}$ has value
one at $(D-s)_+=D-s>t$, and Theorem~\ref{thm:p5-multiscale} bounds the actual fiber mass from below by $(\eta(s)-\delta)_+\ge(\psi(s)-\delta)_+$. Theorem~\ref{thm:p5-multiscale} gives
\[
 (C\otimes C)(\Delta>t)\ge(\psi(s)-\delta)_+^2.
\]
The function $\theta\mapsto(\theta-\delta)_+$ is nondecreasing and continuous;
therefore it commutes with a supremum of a nonempty bounded set.
Taking the supremum over the permitted $s$ proves
\eqref{p5gen:tail}. No maximizing scale or endpoint substitution
is used.

\emph{Step 2: regularity needed for the extremizer.}
The function $\widehat\psi$ is nondecreasing, hence Borel measurable.
It is left continuous: if $u_n\uparrow u$ with $u_n<u$, every
scale $s<u$ eventually satisfies $s<u_n$, whereas all admissible
scales for $u_n$ are admissible for $u$. Taking suprema in both
directions gives $\widehat\psi(u_n)\uparrow\widehat\psi(u)$.
At nonpositive arguments it is identically zero.
For $x\ge0$ put
\[
 \psi_+(x)=\inf_{u>x}\widehat\psi(u).
\]
This is a nondecreasing right-continuous function with values in
$[0,1]$. Indeed, for $x_n\downarrow x$, monotonicity gives
$\psi_+(x)\le\inf_n \psi_+(x_n)$, while any fixed $u>x$ satisfies
$x_n<u$ eventually and gives $\psi_+(x_n)\le\widehat\psi(u)$;
taking the two infima proves right continuity. Moreover
\begin{equation}
 \psi_+(s)\ge \psi(s)\quad(0<s\le s_0),\qquad
 \sup_{0\le x<u}\psi_+(x)=\widehat\psi(u)\quad(u>0).
 \label{p5gen:envelope-relations}
\end{equation}
For the first relation, every $u>s$ admits the scale $s$.
For the second, if $x<u$, choose $u'$ with $x<u'<u$ to obtain
$\psi_+(x)\le\widehat\psi(u')\le\widehat\psi(u)$.
Conversely, for every admissible $s<u$, one has
$\psi_+(s)\ge \psi(s)$; taking the supremum over $s$ proves the
reverse inequality.

\emph{Step 3: a source probability and an upper-quantile partial plan.}
For $D>0$ define
\[
 W_D(x)=
 \begin{cases}
 0,&x<0,\\
 \psi_+(x),&0\le x<D,\\
 1,&x\ge D.
 \end{cases}
\]
It is nondecreasing and right continuous, with values in $[0,1]$. Define, for $0<\theta<1$,
\[
 Q_D(\theta)=\inf\{x\in[0,D]:W_D(x)\ge\theta\}.
\]
The set on the right is nonempty because $W_D(D)=1$; since $W_D$ is nondecreasing it is an upper interval of $[0,D]$, and it contains its infimum by right continuity. Consequently
\begin{equation}
 Q_D(\theta)\le x\quad\Longleftrightarrow\quad \theta\le W_D(x)
 \qquad(0\le x\le D,\ 0<\theta<1).
 \label{eq:p5-quantile-sublevels}
\end{equation}
Thus $\{\theta:Q_D(\theta)\le x\}=(0,W_D(x)]\cap(0,1)$ is an interval, and $Q_D$ is Borel measurable. Set
\[
 \mu=(Q_D)_\#\bigl(\Leb|_{(0,1)}\bigr),\qquad
 \sigma=(Q_D)_\#\bigl(\Leb|_{(\delta,1)}\bigr).
\]
Then $\mu$ is a probability on $[0,D]$, $\sigma\le\mu$, and $\sigma$ has mass $1-\delta=m$. By~\eqref{eq:p5-quantile-sublevels}, for $0\le x\le D$,
\begin{align*}
 \mu([0,x])&=\Leb\{\theta\in(0,1):\theta\le W_D(x)\}=W_D(x),\\
 \sigma([0,x])&=\Leb\{\theta\in(\delta,1):\theta\le W_D(x)\}=(W_D(x)-\delta)_+ ;
\end{align*}
in the second line the set is empty when $W_D(x)\le\delta$ and is an interval of length $W_D(x)-\delta$ otherwise. For $0<u\le D$, restrict to integers $n>1/u$. Then the nonempty intervals $[0,u-1/n]$ increase to $[0,u)$, and $W_D=\psi_+$ on $[0,u)$. Continuity from below, monotonicity of $\psi_+$, and~\eqref{p5gen:envelope-relations} give
\begin{align*}
 \mu([0,u))&=\sup_{0\le x<u}\psi_+(x)=\widehat\psi(u),\\
 \sigma([0,u))&=\sup_{0\le x<u}(\psi_+(x)-\delta)_+=(\widehat\psi(u)-\delta)_+=\psi_m(u)
 \qquad(0<u\le D),
\end{align*}
where the positive part commutes with the supremum as in Step~1.

Take $T=[0,\infty)$ and $G=[D,\infty)$, with their usual metrics and with heights equal to their coordinates. These are rays in the sense of Section~\ref{subsec:p5-normalized-supremum}, with cores $[0,D]$ and $\{D\}$. Regard $\mu$ as a probability on $T$, give $G$ the probability $\nu=\dm{D}$, and put $C_*=\sigma\otimes\dm{D}$. Its marginals are $\sigma\le\mu$ and $m\dm{D}\le\nu$, so $C_*\in\mathcal C_m(\mu,\nu)$.

\emph{The profile.} For $s>0$ the erased tree is $T_s=[s,\infty)$; its only leaf is the point $s$, whose descendant fiber is $[0,s]$, of mass $\mu([0,s])=W_D(s)$. This is $\psi_+(s)\ge\psi(s)$ if $s<D$ and $s\le s_0$, by~\eqref{p5gen:envelope-relations}, and it is $1$ if $s\ge D$. The erased target is $G_s=[D+s,\infty)$, with fiber $[D,D+s]$ of mass one. Hence $\eta(s)\ge\psi(s)$ for every $0<s\le s_0$, including $s=s_0$.

\emph{The distance.} Both trees are rays, with minimum heights $0$ and $D$, so $d_I(T,G)=D$ by Lemma~\ref{lem:p5-normalized-upper}(1).

\emph{The tails.} Every point of the support of $C_*$ has second coordinate $D$, and $\sigma$ is carried by $[0,D]$. For $x,z\in[0,D]$ the least common ancestor of $x$ and $z$ in the ray $T$ is $\max(x,z)$, so
\[
 \Delta\bigl((x,D),(z,D)\bigr)=|\max(x,z)-D|=D-\max(x,z).
\]
For $0\le t<D$,
\[
 (C_*\otimes C_*)(\Delta>t)=(\sigma\otimes\sigma)\{(x,z):\max(x,z)<D-t\}=\sigma([0,D-t))^2=\psi_m(D-t)^2,
\]
because $0<D-t\le D$. For $t\ge D$ both sides vanish, since $\Delta\le D$ on the support and $\psi_m(D-t)=0$. This is equality in~\eqref{p5gen:tail} for every $t\ge0$.

When $D=0$, use both rays $[0,\infty)$, both probabilities $\dm{0}$, and the plan $m\dm{(0,0)}$. Every fiber has mass one, the distance is zero by Lemma~\ref{lem:p5-normalized-upper}(1), and $\Delta=0$ on the support, so both sides of~\eqref{p5gen:tail} vanish for every $t\ge0$.

\emph{Step 4: simultaneous optimality for all monotone losses.}
Let $C$ be a partial plan of mass $m$ for any pair that obeys the prescribed profile and has interleaving distance $D$, and let $C_*$ be the plan of Step~3 for this $D$. By Steps~1 and~3,
\begin{equation}
 (C\otimes C)(\Delta>t)\ge\psi_m(D-t)^2=(C_*\otimes C_*)(\Delta>t)\qquad(t\ge0).
 \label{eq:p5-tail-comparison}
\end{equation}
The same comparison holds for closed tails: for $t>0$ the set $\{\Delta\ge t\}$ is the decreasing intersection of the sets $\{\Delta>t-1/n\}$, $n>1/t$, which have finite measure, so by continuity from above
\begin{align*}
 (C\otimes C)(\Delta\ge t)&=\lim_{n\to\infty}(C\otimes C)(\Delta>t-1/n)\\
 &\ge\lim_{n\to\infty}(C_*\otimes C_*)(\Delta>t-1/n)=(C_*\otimes C_*)(\Delta\ge t).
\end{align*}
Now let $\varphi$ be a loss and let $\theta\ge0$. Since $\varphi$ is nondecreasing and $\varphi(0)=0\le\theta$, the set $\{x\ge0:\varphi(x)>\theta\}$ is empty, or of the form $(t,\infty)$ with $t\ge0$, or of the form $[t,\infty)$ with $t>0$. In each case
\[
 (C\otimes C)\bigl(\varphi(\Delta)>\theta\bigr)\ge(C_*\otimes C_*)\bigl(\varphi(\Delta)>\theta\bigr).
\]
The identity $\varphi(x)=\int_0^\infty\mathbf1_{\{\varphi(x)>\theta\}}\,d\theta$ and Tonelli's theorem give
\[
 E_\varphi(C)=\int_0^\infty(C\otimes C)\bigl(\varphi(\Delta)>\theta\bigr)\,d\theta
 \ge\int_0^\infty(C_*\otimes C_*)\bigl(\varphi(\Delta)>\theta\bigr)\,d\theta
 =E_\varphi(C_*).
\]
Thus $C_*$ minimizes every such energy, with minimal value
\[
 E_\varphi(C_*)=\int_{[0,D]^2}\varphi\bigl(D-\max(x,z)\bigr)\,d\sigma(x)\,d\sigma(z).
\]
No continuity of $\varphi$ is needed, and infinite integrals are permitted.

\emph{Step 5: energy and equality.}
For $\theta\ge0$ and $q>0$, $\theta^q=\int_0^\infty qt^{q-1}\mathbf1_{\{\theta>t\}}\,dt$. Tonelli's theorem and Step~1 give
\[
 E_q(C)=q\int_0^\infty t^{q-1}(C\otimes C)(\Delta>t)\,dt
 \ge q\int_0^D t^{q-1}\psi_m(D-t)^2\,dt=\mathcal F_{q,\psi,m}(D),
\]
where the last integral stops at $D$ because $\psi_m(D-t)=0$ for $t\ge D$. All tails of $C_*$ are equal to the lower bound, so its energy equals this integral for every $q>0$ simultaneously.

\emph{Step 6: the inverse and its zero-energy value.}
If the set defining $\tau$ is empty, then $\psi(s)\le\delta$ for every $s$, so $\widehat\psi\le\delta$, $\psi_m=0$ and $\mathcal F_{q,\psi,m}\equiv0$. Step~3 then gives, for every $D\ge0$, a pair at distance $D$ obeying the profile and a plan all of whose tails vanish. Its energy is zero for every $q$, which is the stated obstruction.

Suppose that the set is nonempty, so that $0\le\tau\le s_0$. Then
\[
 \psi_m(u)=0\quad(u\le\tau),\qquad \psi_m(u)>0\quad(u>\tau).
\]
For the first assertion, if $0<u\le\tau$, every admissible scale $s<u$ is smaller than $\tau$, so $\psi(s)\le\delta$ by the definition of the infimum, and $\widehat\psi(u)\le\delta$; for $u\le0$, $\widehat\psi(u)=0$. For the second, if $u>\tau$ the definition of the infimum supplies $s\in(0,s_0]$ with $\tau\le s<u$ and $\psi(s)>\delta$, so $\widehat\psi(u)\ge\psi(s)>\delta$.

\emph{Finiteness, zero set and monotonicity.} Since $0\le\psi_m\le m$, one has $\mathcal F_{q,\psi,m}(d)\le m^2d^q<\infty$. If $d\le\tau$, then $d-t\le\tau$ for every $t\ge0$ and the integrand vanishes, so $\mathcal F_{q,\psi,m}(d)=0$. Let $d_1<d_2$. Since $\psi_m(d_1-t)=0$ for $t\ge d_1$ and $\psi_m$ is nondecreasing,
\[
 \mathcal F_{q,\psi,m}(d_2)-\mathcal F_{q,\psi,m}(d_1)
 =q\int_0^{d_2}t^{q-1}\bigl(\psi_m(d_2-t)^2-\psi_m(d_1-t)^2\bigr)\,dt\ge0 .
\]
If moreover $\tau\le d_1$, then on the interval $(\max(0,d_1-\tau),\,d_2-\tau)$, which has positive length, one has $d_2-t>\tau$ and $d_1-t<\tau$, so the integrand equals $qt^{q-1}\psi_m(d_2-t)^2>0$. Hence $\mathcal F_{q,\psi,m}(d_2)>\mathcal F_{q,\psi,m}(d_1)$. In particular $\mathcal F_{q,\psi,m}(d)>\mathcal F_{q,\psi,m}(\tau)=0$ for $d>\tau$: the modulus vanishes exactly on $[0,\tau]$ and is strictly increasing on $[\tau,\infty)$.

\emph{Continuity.} Let $d_n\to d$ in $[0,\infty)$ and choose $W$ larger than $d$ and every $d_n$. Then $\mathcal F_{q,\psi,m}(d_n)=\int_0^Wqt^{q-1}\psi_m(d_n-t)^2\,dt$, and likewise for $d$. A monotone function has at most countably many discontinuities, so $\psi_m(d_n-t)\to\psi_m(d-t)$ for all but countably many $t$. The integrands are bounded by $qm^2t^{q-1}$, which is integrable on $(0,W)$ because $q>0$. Dominated convergence gives $\mathcal F_{q,\psi,m}(d_n)\to\mathcal F_{q,\psi,m}(d)$.

\emph{Unboundedness.} Choose $s_*\in(0,s_0]$ with $\psi(s_*)>\delta$. For $d>s_*$ and $0\le t<d-s_*$ one has $d-t>s_*$, hence $\widehat\psi(d-t)\ge\psi(s_*)$ and $\psi_m(d-t)\ge\psi(s_*)-\delta$. Therefore
\[
 \mathcal F_{q,\psi,m}(d)
 \ge(\psi(s_*)-\delta)^2\,q\int_0^{d-s_*}t^{q-1}\,dt=(\psi(s_*)-\delta)^2(d-s_*)^q\longrightarrow\infty\qquad(d\to\infty).
\]
By the intermediate value theorem, $\mathcal F_{q,\psi,m}$ restricts to a continuous strictly increasing bijection from $[\tau,\infty)$ onto $[0,\infty)$. Its inverse $\mathcal G_{q,\psi,m}$ is continuous and strictly increasing, with $\mathcal G_{q,\psi,m}(0)=\tau$.

\emph{The inverse bound and its attainment.} Let $C$ be a partial plan. If $E_q(C)=\infty$ there is nothing to prove. Otherwise $\mathcal F_{q,\psi,m}(D)\le E_q(C)$ by Step~5. If $D\le\tau$, then $D\le\tau=\mathcal G_{q,\psi,m}(0)\le\mathcal G_{q,\psi,m}(E_q(C))$. If $D>\tau$, then $D=\mathcal G_{q,\psi,m}(\mathcal F_{q,\psi,m}(D))\le\mathcal G_{q,\psi,m}(E_q(C))$, because the inverse is increasing. Finally, for every energy value $E\ge0$ put $D=\mathcal G_{q,\psi,m}(E)\ge\tau$; then $\mathcal F_{q,\psi,m}(D)=E$, and Steps~3 and~5 supply a pair at distance exactly $D$ with a partial plan of energy exactly $E$.
\end{proof}

For a partial plan $C$ of positive mass define its
\emph{essential discrepancy} by
\[
 \Delta_\infty(C)=
 \inf\{t\ge0:(C\otimes C)(\Delta>t)=0\},\qquad
 \inf\varnothing=+\infty.
\]
This is the essential supremum of $\Delta$ with respect to the
finite measure $C\otimes C$. It is not a fused energy.

\begin{corollary}[Exact essential-supremum endpoint]
\label{p5gen:infinity}
Under the hypotheses of Theorem~\ref{p5gen:exact-profile},
if $\tau<\infty$ then every partial plan satisfies
\[
 D\le\tau+\Delta_\infty(C).
\]
Consequently
\[
 D\le\tau+\inf_{C\in\mathcal C_m(\mu,\nu)}\Delta_\infty(C),
\]
without any attainment assumption. For every $t_0\ge0$,
the largest possible distance under the constraint
$\Delta_\infty(C)\le t_0$, among all pairs obeying the
prescribed profile, is exactly $\tau+t_0$, and it is attained.
If $\tau=\infty$, zero essential discrepancy is compatible
with arbitrarily large distance, so there is no finite universal
bound even at this endpoint.
\end{corollary}
\begin{proof}
First verify the endpoint in the definition. If
$t_0=\Delta_\infty(C)<\infty$, then for every positive
integer $n$ the defining infimum supplies a level
$t_n<t_0+1/n$ with zero strict tail. A strict tail does not increase
when its level increases, so
$(C\otimes C)(\Delta>t_0+1/n)=0$. Moreover
\[
 \{\Delta>t_0\}
   =\bigcup_{n\ge1}\{\Delta>t_0+1/n\}.
\]
Countable subadditivity therefore gives
$(C\otimes C)(\Delta>t_0)=0$. Thus the infimum in this
one-dimensional threshold definition is itself a zero-tail level.

Suppose now that $\tau<\infty$. If $D\le\tau$ the assertion
is immediate. If $D>\tau$, every $0\le t<D-\tau$ satisfies
$D-t>\tau$, and Step~6 of the proof of Theorem~\ref{p5gen:exact-profile} gives $\psi_m(D-t)>0$.
Inequality~\eqref{p5gen:tail} yields
\[
 (C\otimes C)(\Delta>t)\ge \psi_m(D-t)^2>0.
\]
No such $t$ is a zero-tail level; hence
$\Delta_\infty(C)\ge D-\tau$. This proves the planwise bound,
including the trivial case $\Delta_\infty(C)=\infty$.
The number $(D-\tau)_+$ is a lower bound for every essential
discrepancy, so it is also a lower bound for their infimum.
This proves the second assertion without choosing a minimizer.

For the ray plan $C_*$ constructed in Step~3 of the proof of
Theorem~\ref{p5gen:exact-profile}, all strict tails equal
$\psi_m(D-t)^2$. When $\tau<\infty$, this quantity is positive
exactly for $0\le t<(D-\tau)_+$ and zero at every larger
nonnegative level. Therefore
\[
 \Delta_\infty(C_*)=(D-\tau)_+.
\]
Choose $D=\tau+t_0$ to obtain equality for every
$t_0\ge0$, including zero. If $\tau=\infty$, the same
construction has every strict tail equal to zero for every
$D\ge0$, proving the final assertion.
\end{proof}

\begin{corollary}[Fused energies and unequal lower profiles]
\label{p5gen:fused-profile}
Let $A:T\times G\to[0,\infty)$ be Borel measurable and finite valued,
and let $0<\alpha\le1$. Define the fused energy by integrating
$(1-\alpha)A(x,y)+\alpha\varphi(\Delta)$ against $C\otimes C$.
Then $E^\alpha_{\varphi,A}(C)\ge\alpha E_\varphi(C)$.
In particular the preceding inverse bound holds with
$E_q(C)$ replaced by $E^\alpha_{q,A}(C)/\alpha$.
It also holds after taking an infimum over admissible partial
plans; no attainment assumption is required.
The factor $\alpha$ and the profile modulus are jointly sharp
over the class of nonnegative feature costs, by taking $A=0$
in the equality construction.

If the source and target descendant masses have separate lower
bounds $\psi_T(s)$ and $\psi_G(s)$, the same results apply with
$\psi(s)=\min\{\psi_T(s),\psi_G(s)\}$. This gives a valid bound. The next proposition strengthens it by first using the monotonicity forced separately on the source and target profiles. No additional optimality assertion is made for a class with two separately fixed, unequal profiles.
\end{corollary}
\begin{proof}
The feature integrand is nonnegative, so dropping it gives the
first inequality. For every plan,
$\alpha\mathcal F_{q,\psi,m}(D)\le E^\alpha_{q,A}(C)$; taking the
infimum preserves this inequality. Inverting it proves the
claim when $\tau<\infty$. With $A=0$, the extremal plan of the
theorem has energy exactly $\alpha\mathcal F_{q,\psi,m}(D)$.
For separate profiles, every relevant source or target mass
is at least their minimum, which is exactly the hypothesis used.
\end{proof}

\medskip
\noindent\textbf{Separate profiles and unequal capacities.}
The pointwise minimum in Corollary~\ref{p5gen:fused-profile} can discard information if the prescribed source and target bounds are useful at different scales. Descendant fibers themselves impose a monotonicity that prevents this loss. The following result also removes the assumption that the two prescribed measures have equal total masses.

\begin{proposition}[Separate envelopes and unequal capacity masses]
\label{prop:p5-separate-profiles}
Let $\mu,\nu$ be finite nonnegative Borel measures of masses
$M_T,M_G>0$ on compact-core merge trees. Let
$0<m\le\min(M_T,M_G)$ and let $C$ have mass $m$ and marginals dominated by $\mu,\nu$.
For $s>0$ define the one-tree fiber masses
\[
 \eta^T_\mu(s)=\min_{v\in L(T_s)}\mu(T_{\preceq v}),\qquad
 \eta^G_\nu(s)=\min_{v'\in L(G_s)}\nu(G_{\preceq v'}).
\]
Suppose that, for $0<s\le s_0$, these are bounded below by arbitrary functions
$\psi_T:(0,s_0]\to[0,M_T]$ and
$\psi_G:(0,s_0]\to[0,M_G]$, respectively.
Define their strict envelopes separately:
\[
 \widehat\psi_T(u)=\sup_{0<s\le s_0,\ s<u}\psi_T(s),\qquad
 \widehat\psi_G(u)=\sup_{0<s\le s_0,\ s<u}\psi_G(s)\qquad(u>0),
\]
and set both to zero for $u\le0$. Put
\[
 \psi_{\mathrm{sep},m}(u)=
 \min\!\left\{
  \bigl(\widehat\psi_T(u)-(M_T-m)\bigr)_+,\,
  \bigl(\widehat\psi_G(u)-(M_G-m)\bigr)_+
 \right\}.
\]
For every $t\ge0$ and every $q>0$,
\begin{align*}
 (C\otimes C)(\Delta>t)&\ge\psi_{\mathrm{sep},m}(D-t)^2,\\
 E_q(C)&\ge q\int_0^D t^{q-1}\psi_{\mathrm{sep},m}(D-t)^2\,dt.
\end{align*}
For $0<\alpha\le1$, the last right-hand side multiplied by $\alpha$ also bounds $E^\alpha_{q,A}(C)$ from below for every nonnegative Borel feature cost. All these inequalities remain valid after taking an infimum over admissible plans.
For probability capacities this bound is at least as strong as the bound obtained by taking the pointwise minimum of $\psi_T$ and $\psi_G$ before forming its envelope; it can be strictly stronger.
\end{proposition}
\begin{proof}
\emph{Step 1: monotonicity of each one-tree fiber mass.}
Fix a finite nonnegative Borel measure $\sigma$ on $T$ and scales $0<s<s'$. A point with a descendant at least $s'$ below it has a descendant at least $s$ below it, so $T_{s'}\subseteq T_s$.
For $v\in L(T_{s'})$, the set $T_s\cap T_{\preceq v}$ is nonempty because it contains $v$.
It is compact: below the core root it is a closed subset of the compact core, and, if $v$ lies above the root, one adds only the closed bounded segment from the root to $v$.
Choose a point $v_0$ of minimum height in that set.
If $v_0$ had a strictly lower descendant in $T_s$, that descendant would also lie below $v$, contradicting the minimizing property. Hence $v_0\in L(T_s)$ and $v_0\preceq v$.
Every descendant of $v_0$ is a descendant of $v$, so $T_{\preceq v_0}\subseteq T_{\preceq v}$ and
\[
 \sigma(T_{\preceq v})\ge\sigma(T_{\preceq v_0})
 \ge\min_{z\in L(T_s)}\sigma(T_{\preceq z})=\eta^T_\sigma(s).
\]
Taking the minimum over $v\in L(T_{s'})$ gives $\eta^T_\sigma(s')\ge\eta^T_\sigma(s)$, which proves that
$s\mapsto\eta^T_\sigma(s)$ is nondecreasing. Replacing $T$ by $G$ in this argument proves the corresponding assertion there.

\emph{Step 2: the two deficits and a common usable scale.}
The measures $\mu-\widehat\mu$ and $\nu-\widehat\nu$ are nonnegative and have masses $M_T-m$ and $M_G-m$. Therefore, at every scale $s>0$,
\[
 \eta^T_{\widehat\mu}(s)\ge
       \bigl(\eta^T_\mu(s)-(M_T-m)\bigr)_+,
 \qquad
 \eta^G_{\widehat\nu}(s)\ge
       \bigl(\eta^G_\nu(s)-(M_G-m)\bigr)_+.
\]
Let $0\le t<D$ and write $u=D-t>0$. Choose any admissible scales $s_T,s_G<u$ with $s_T,s_G\le s_0$, and put $s_*=\max(s_T,s_G)<u$.
Step 1, applied to $\mu$ and to $\nu$, gives $\eta^T_\mu(s_*)\ge\eta^T_\mu(s_T)\ge\psi_T(s_T)$ and $\eta^G_\nu(s_*)\ge\eta^G_\nu(s_G)\ge\psi_G(s_G)$. With the two deficit bounds at the scale $s_*$,
\begin{align*}
 \eta^T_{\widehat\mu}(s_*)&\ge\bigl(\eta^T_\mu(s_*)-(M_T-m)\bigr)_+\ge
       \bigl(\psi_T(s_T)-(M_T-m)\bigr)_+,\\
 \eta^G_{\widehat\nu}(s_*)&\ge\bigl(\eta^G_\nu(s_*)-(M_G-m)\bigr)_+\ge
       \bigl(\psi_G(s_G)-(M_G-m)\bigr)_+.
\end{align*}
The least actual fiber mass of the plan at the scale $s_*$ is $\widehat\eta_C(s_*)=\min\{\eta^T_{\widehat\mu}(s_*),\eta^G_{\widehat\nu}(s_*)\}$. Since $(D-s_*)_+=D-s_*>t$, the loss $\varphi_t(\theta)=\mathbf1_{\{\theta>t\}}$ in Theorem~\ref{thm:p5-multiscale} yields
\[
 (C\otimes C)(\Delta>t)\ge
 \min\!\left\{
  \bigl(\psi_T(s_T)-(M_T-m)\bigr)_+,\,
  \bigl(\psi_G(s_G)-(M_G-m)\bigr)_+
 \right\}^{\!2}.
\]
Take the supremum independently over $s_T$ and $s_G$.
To justify commuting these suprema with the minimum, let $\theta_T$ and $\theta_G$ denote the two separate suprema of the nonnegative quantities in braces. Every minimum is at most $\min(\theta_T,\theta_G)$. Conversely, for every $\varepsilon>0$, choose admissible scales with the two quantities larger than $\theta_T-\varepsilon$ and $\theta_G-\varepsilon$; their minimum is larger than $\min(\theta_T,\theta_G)-\varepsilon$. Letting $\varepsilon\downarrow0$ proves equality of the suprema. The positive-part map is continuous and nondecreasing, so it commutes with the supremum:
\[
 \theta_T=\bigl(\widehat\psi_T(u)-(M_T-m)\bigr)_+,\qquad
 \theta_G=\bigl(\widehat\psi_G(u)-(M_G-m)\bigr)_+,
\]
and the resulting bound is exactly $\min(\theta_T,\theta_G)^2=\psi_{\mathrm{sep},m}(u)^2$.
For $t\ge D$ its right-hand side is zero, so the tail assertion holds at all levels.

\emph{Step 3: integration and comparison with a common profile.}
The separate envelopes are nondecreasing Borel functions, and $0\le\psi_{\mathrm{sep},m}\le m$.
Tonelli's theorem and the identity
$\Delta^q=\int_0^\infty qt^{q-1}\mathbf1_{\{\Delta>t\}}\,dt$
give the power bound. Dropping the nonnegative feature term gives the fused bound; its right-hand side depends only on the prescribed data and $D$, so taking the infimum preserves it.
For probability capacities, both deficits are $\delta=1-m$. For every $u>0$,
\[
 \sup_{0<s\le s_0,\ s<u}\min\{\psi_T(s),\psi_G(s)\}
 \le \min\{\widehat\psi_T(u),\widehat\psi_G(u)\}.
\]
Applying the nondecreasing map $\theta\mapsto(\theta-\delta)_+$ and using
$\min\{(\theta_1-\delta)_+,(\theta_2-\delta)_+\}=(\min(\theta_1,\theta_2)-\delta)_+$ for real numbers $\theta_1,\theta_2$ proves the comparison.
\end{proof}

Here is an explicit strict improvement. Take $s_0=2$, $M_T=M_G=m=1$, and let
\[
 \psi_T(s)=\begin{cases}3/4,&s=1,\\0,&s\ne1,\end{cases}
 \qquad
 \psi_G(s)=\begin{cases}3/4,&s=2,\\0,&s\ne2.\end{cases}
\]
Their pointwise minimum vanishes at every scale, so the earlier common-profile bound is zero for all $D$. In contrast, the separate envelopes have minimum $3/4$ when $u>2$ and zero when $u\le2$. Consequently
\[
 E_q(C)\ge\frac9{16}\,q\int_0^{(D-2)_+}t^{q-1}\,dt
          =\frac9{16}(D-2)_+^q.
\]
The class is nonempty, for example for rays carrying unit atoms at their minima. The improvement uses the forced persistence of a mass lower bound as the erasure scale increases. It establishes a stronger valid inverse estimate; it does not assert that the last bound, or the general separate-profile bound, is sharp when both unequal profiles are fixed independently.

\section{Length weights}
\label{sec:p5-length}

This section proves Theorem~\ref{thm:p5-D}. Length weights are the atomic counterpart of the length measure of the core; they give every descendant fiber a mass proportional to its length, and the integrated bound of Corollary~\ref{cor:p5-integrated} then becomes explicit.

\subsection{The fiber profile}
\label{subsec:p5-profile}

The only property of length weights that is used is a lower bound for the mass of every fiber.

Throughout this section $T,G$ are finite geometric merge trees, both cores have positive total length, $I$ and $J$ are finite subsets of their respective cores containing every core vertex, $p$ and $r$ are the length weights defined in Section~\ref{sec:p5-setting}, and $\Lambda=\max(\Lambda_T,\Lambda_G)>0$.

\begin{lemma}[Fiber mass of length weights]
\label{lem:p5-length-profile}
For every $s>0$, $\eta(s)\ge\min(s/\Lambda,1)$.
\end{lemma}

\begin{proof}
Let $v$ be a leaf of $T_s$. If $v$ is the core root or lies above it on the upper ray, then $T_{\preceq v}$ contains every sample and has mass $1\ge\min(s/\Lambda,1)$. Otherwise $v$ is strictly below the core root, so $s<\Lambda_T$, and $T_{\preceq v}$ contains the segment of length $s$ from $v$ down to its lowest descendant leaf. Every point $y$ of $T_{\preceq v}$ other than $v$ lies in exactly one half-open segment $[x,x^+)$ between consecutive samples, and then $x\preceq y\prec v$, so $x$ is a sample of $T_{\preceq v}$ different from $v$. Hence
\[
 T_{\preceq v}\setminus\{v\}\subseteq\bigcup_{x\in I\cap T_{\preceq v},\ x\ne v}[x,x^+),
\]
and comparing total lengths, with $p(T_{\preceq v})=\sum_{x\in I\cap T_{\preceq v}}p_x$,
\[
 s\le\operatorname{length}(T_{\preceq v})\le\sum_{x\in I\cap T_{\preceq v},\ x\ne v}\bigl(h_T(x^+)-h_T(x)\bigr)
 =\Lambda_T\sum_{x\in I\cap T_{\preceq v},\ x\ne v}p_x\le\Lambda_T\,p(T_{\preceq v}).
\]
Thus $p(T_{\preceq v})\ge s/\Lambda_T\ge s/\Lambda\ge\min(s/\Lambda,1)$. For a leaf $v'$ of $G_s$ the same two cases, with $J$, $r$ and $\Lambda_G$ in place of $I$, $p$ and $\Lambda_T$, give $r(G_{\preceq v'})=1$ or $r(G_{\preceq v'})\ge s/\Lambda_G\ge s/\Lambda$. Taking the minimum over all leaves of $T_s$ and $G_s$ gives the claim.
\end{proof}

\subsection{The complete length-profile modulus}
\label{p5gen:length-global}
\label{subsec:p5-modulus}

Fix $\Lambda>0$, $0<m\le1$, $q>0$, and put
$\delta=1-m$. For the profile $\psi(s)=\min(s/\Lambda,1)$,
known for every $s>0$, apply Theorem~\ref{p5gen:exact-profile} with
$s_0=\Lambda$. The strict envelope of this restricted profile
is still $\min(u/\Lambda,1)$ for every $u>0$.
The preceding modulus becomes
\[
 \mathcal F_{\Lambda,m,q}(D)
 =q\int_0^D t^{q-1}
   \bigl(\min((D-t)/\Lambda,1)-\delta\bigr)_+^2\,dt .
\]
For consistency with the finite-sample formulas, write $\mathcal F=\mathcal F_{\Lambda,m,q}$ when its parameters are fixed. Its activation scale is $\delta\Lambda$. The profile theorem applies with cutoff $s_0=\Lambda$, since its strict envelope already equals one for $u>\Lambda$.

\begin{proposition}[Closed global formula and inverse]
\label{p5gen:length-formula}
\label{lem:p5-modulus}
For every $D\ge0$,
\[
 \mathcal F_{\Lambda,m,q}(D)
 =\frac{2}{(q+1)(q+2)\Lambda^2}
 \left[
 (D-\delta\Lambda)_+^{q+2}
 -(D-\Lambda)_+^{q+2}
 -(q+2)m\Lambda(D-\Lambda)_+^{q+1}
 \right].
\]
In particular,
\begin{equation}
 \mathcal F(D)=\frac{2(D-\delta\Lambda)_+^{q+2}}{(q+1)(q+2)\Lambda^2}
 \qquad(0\le D\le\Lambda).
 \label{eq:p5-closed-form}
\end{equation}
This function is zero on $[0,\delta\Lambda]$ and continuous and
strictly increasing from $[\delta\Lambda,\infty)$ onto
$[0,\infty)$. Its inverse $\mathcal G_{\Lambda,m,q}$ has value $\delta\Lambda$ at zero.
Writing
\[
 E_0=\mathcal F_{\Lambda,m,q}(\Lambda)=\frac{2m^{q+2}\Lambda^q}{(q+1)(q+2)},
\]
the inverse for
$0\le E\le E_0$ is
\[
 \mathcal G_{\Lambda,m,q}(E)
 =\delta\Lambda+
   \left(\frac{(q+1)(q+2)\Lambda^2E}{2}\right)^{1/(q+2)}.
\]
For $E>E_0$, the inverse is the unique $D>\Lambda$ solving the
displayed global formula.
For $q=2$ it is explicit:
\[
 \mathcal G_{\Lambda,m,2}(E)=
 \begin{cases}
 \delta\Lambda+(6\Lambda^2E)^{1/4},
     &0\le E\le m^4\Lambda^2/6,\\[2mm]
 \displaystyle
 \delta\Lambda+\frac{2m\Lambda}{3}
 +\frac1m\sqrt{E-\frac{m^4\Lambda^2}{18}},
     &E>m^4\Lambda^2/6.
 \end{cases}
\]
\end{proposition}
\begin{proof}
If $D\le\delta\Lambda$, then $\min((D-t)/\Lambda,1)-\delta\le D/\Lambda-\delta\le0$ for every $t\ge0$, the integrand is zero, and so is the right-hand side of the formula.
Otherwise put
\begin{gather*}
 Y=D-\delta\Lambda>0,\qquad\Lambda_m=m\Lambda>0,\\
 Y_0=\min(Y,\Lambda_m),\qquad Y_1=Y-Y_0=(Y-\Lambda_m)_+=(D-\Lambda)_+ ,
\end{gather*}
the last equality because $Y-\Lambda_m=D-\delta\Lambda-m\Lambda=D-\Lambda$. For $t\ge0$,
\[
 \min\Bigl(\frac{D-t}\Lambda,1\Bigr)-\delta
 =\min\Bigl(\frac{D-t-\delta\Lambda}\Lambda,\,1-\delta\Bigr)
 =\frac{\min(Y-t,\Lambda_m)}\Lambda .
\]
This is positive for $0\le t<Y$ and nonpositive for $t\ge Y$; moreover $\min(Y-t,\Lambda_m)=\Lambda_m$ for $0\le t\le Y_1$ and $\min(Y-t,\Lambda_m)=Y-t$ for $Y_1\le t\le Y$. Since $Y\le D$, splitting the
integral at $t=Y_1$ and substituting $u=Y-t$ in its second part, where $u$ runs from $Y-Y_1=Y_0$ down to $0$,
gives
\begin{align*}
 \Lambda^2\mathcal F_{\Lambda,m,q}(D)
 &=q\Lambda_m^2\int_0^{Y_1} t^{q-1}\,dt
   +q\int_{Y_1}^{Y} t^{q-1}(Y-t)^2\,dt\\
 &=\Lambda_m^2Y_1^q+q\int_0^{Y_0}(Y-u)^{q-1}u^2\,du\\
 &=\Lambda_m^2Y_1^q-\bigl[u^2(Y-u)^q\bigr]_{u=0}^{u=Y_0}
            +2\int_0^{Y_0} u(Y-u)^q\,du\\
 &=(\Lambda_m^2-Y_0^2)Y_1^q+2\int_0^{Y_0} u(Y-u)^q\,du\\
 &=2\int_0^{Y_0}u(Y-u)^q\,du.
\end{align*}
The first integral in the first line is absent if $Y_1=0$.
The integration by parts, with primitive $-(Y-u)^q$ of $q(Y-u)^{q-1}$, is legitimate for every $q>0$:
when $Y_0=Y$, first use an upper endpoint $Y_0'<Y$ and then let
$Y_0'\uparrow Y$; the boundary term $Y_0'^{\,2}(Y-Y_0')^q$ tends to zero and the
nonnegative integrals converge monotonically. In the boundary term, $Y-Y_0=Y_1$. In the last line,
either $Y_1=0$, or $Y_0=\Lambda_m$, so $(\Lambda_m^2-Y_0^2)Y_1^q=0$.

Substituting $\theta=Y-u$, which runs from $Y$ down to $Y-Y_0=Y_1$, evaluates the remaining integral:
\begin{align*}
 \int_0^{Y_0}u(Y-u)^q\,du
 &=\int_{Y_1}^Y(Y-\theta)\theta^q\,d\theta
  =\frac{Y(Y^{q+1}-Y_1^{q+1})}{q+1}
   -\frac{Y^{q+2}-Y_1^{q+2}}{q+2}\\
 &=\frac{Y^{q+2}-(q+2)YY_1^{q+1}+(q+1)Y_1^{q+2}}{(q+1)(q+2)}\\
 &=\frac{Y^{q+2}-Y_1^{q+2}-(q+2)\Lambda_mY_1^{q+1}}
          {(q+1)(q+2)}.
\end{align*}
The last step is trivial when $Y_1=0$; when $Y_1>0$ it uses $Y=Y_1+\Lambda_m$, so that $(q+2)YY_1^{q+1}=(q+2)Y_1^{q+2}+(q+2)\Lambda_mY_1^{q+1}$. Since $Y=(D-\delta\Lambda)_+$, $Y_1=(D-\Lambda)_+$ and $\Lambda_m=m\Lambda$, multiplying by $2/\Lambda^2$ proves the formula, and~\eqref{eq:p5-closed-form} is the case $Y_1=0$.

Continuity, strict increase and the properties of the inverse follow
from Theorem~\ref{p5gen:exact-profile} with $\tau=\delta\Lambda$. At $D=\Lambda$ one has $Y=m\Lambda$ and $Y_1=0$, which gives the value $E_0$.
For $\delta\Lambda\le D\le\Lambda$, solving $E=2(D-\delta\Lambda)^{q+2}/((q+1)(q+2)\Lambda^2)$ for $D$ gives
the stated inverse on $[0,E_0]$, including both endpoints.

For $q=2$ and $D>\Lambda$, one has $Y_1=Y-\Lambda_m$ and
\[
 Y^4-(Y-\Lambda_m)^4-4\Lambda_m(Y-\Lambda_m)^3=6Y^2\Lambda_m^2-8Y\Lambda_m^3+3\Lambda_m^4 ,
\]
as one sees by expanding $(Y-\Lambda_m)^4=Y^4-4Y^3\Lambda_m+6Y^2\Lambda_m^2-4Y\Lambda_m^3+\Lambda_m^4$ and $4\Lambda_m(Y-\Lambda_m)^3=4Y^3\Lambda_m-12Y^2\Lambda_m^2+12Y\Lambda_m^3-4\Lambda_m^4$. Dividing by $6\Lambda^2$, the equation $E=\mathcal F_{\Lambda,m,2}(D)$ reads
\[
 E=m^2Y^2-\frac43m^3\Lambda Y+\frac12m^4\Lambda^2
   =m^2\left(Y-\frac{2m\Lambda}{3}\right)^2
      +\frac{m^4\Lambda^2}{18}.
\]
Here $Y>m\Lambda>2m\Lambda/3$, so the positive square root must be chosen, and
solving for $D=\delta\Lambda+Y$ gives the second branch.
At $E=m^4\Lambda^2/6$ its square-root term is $\frac1m\sqrt{m^4\Lambda^2/9}=m\Lambda/3$,
so both branches have the value $\delta\Lambda+m\Lambda=\Lambda$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=0.8\linewidth, height=6.2cm,
  xmin=0, xmax=1.6, ymin=0, ymax=1,
  xlabel={\footnotesize $D/\Lambda$}, ylabel={\footnotesize $\mathcal F_{\Lambda,m,2}(D)/\Lambda^2$},
  xtick={0,0.2,0.4,1,1.6}, xticklabels={$0$,$0.2$,$0.4$,$1$,$1.6$},
  tick label style={font=\footnotesize},
  legend style={font=\footnotesize, at={(0.03,0.97)}, anchor=north west, draw=none, fill=none}, legend cell align=left,
  samples=161, domain=0:1.6, clip mode=individual]
\addplot[black, line width=0.9pt] {(max(x,0)^4-max(x-1,0)^4-4*max(x-1,0)^3)/6};
\addlegendentry{$m=1$}
\addplot[citeblue, dashed, line width=0.9pt] {(max(x-0.2,0)^4-max(x-1,0)^4-3.2*max(x-1,0)^3)/6};
\addlegendentry{$m=0.8$}
\addplot[linkred, densely dotted, line width=1.1pt] {(max(x-0.4,0)^4-max(x-1,0)^4-2.4*max(x-1,0)^3)/6};
\addlegendentry{$m=0.6$}
\draw[gray, densely dashed] (axis cs:1,0) -- (axis cs:1,1);
\addplot[only marks, mark=*, mark size=2pt, black, forget plot] coordinates {(0,0)};
\addplot[only marks, mark=*, mark size=2pt, citeblue, forget plot] coordinates {(0.2,0)};
\addplot[only marks, mark=*, mark size=2pt, linkred, forget plot] coordinates {(0.4,0)};
\node[font=\scriptsize, anchor=south east] at (axis cs:0.985,0.56) {local power law};
\node[font=\scriptsize, anchor=south west] at (axis cs:1.015,0.56) {global formula};
\end{axis}
\end{tikzpicture}
\caption{The length-weight modulus of Proposition~\ref{p5gen:length-formula} for $q=2$ and three transported masses, in units of $\Lambda$. Every curve vanishes on the blind interval $[0,(1-m)\Lambda]$, whose right endpoint is marked by a dot, grows like $(D-(1-m)\Lambda)^4/(6\Lambda^2)$ up to $D=\Lambda$, and is given by the global formula beyond the dashed line. By Theorem~\ref{thm:p5-length} the energy $E_2(C)$ of every partial plan lies on or above the curve at $D=d_I(T,G)$, and by Theorem~\ref{p5gen:atomic-sharp} no larger function has this property.}
\label{fig:p5-modulus}
\end{figure}

\begin{theorem}[Length weights]
\label{thm:p5-length}
For every $0<m\le1$, $q>0$ and $C\in\Cm(p,r)$,
\begin{equation}
 E_q(C)\ge \mathcal F\bigl(d_I(T,G)\bigr).
 \label{eq:p5-length-modulus}
\end{equation}
Consequently $d_I\le\mathcal G_{\Lambda,m,q}(E_q(C))$ at every energy. If $E_q(C)\le2m^{q+2}\Lambda^q/((q+1)(q+2))$, then $d_I\le\Lambda$ and
\begin{equation}
 d_I(T,G)\le(1-m)\Lambda+\Bigl(\frac{(q+1)(q+2)}2\Bigr)^{1/(q+2)}\Lambda^{2/(q+2)}\,E_q(C)^{1/(q+2)}.
 \label{eq:p5-length-bound}
\end{equation}
Both statements hold with $E_q(C)$ replaced by $\pFGW_{\alpha,m,q}/\alpha$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:p5-multiscale} and Lemma~\ref{lem:p5-length-profile}, for every $s>0$,
\[
 \widehat\eta_C(s)\ge\bigl(\eta(s)-(1-m)\bigr)_+\ge\Bigl(\min\Bigl(\frac s\Lambda,1\Bigr)-(1-m)\Bigr)_+ .
\]
The right side is continuous and nondecreasing in $s$, so taking the supremum over $0<s<u$ gives
\begin{gather*}
 \widehat\psi_C(u)\ge\bigl(\min(u/\Lambda,1)-(1-m)\bigr)_+,\\
 \widehat\psi_C(u)^2\ge\bigl(\min(u/\Lambda,1)-(1-m)\bigr)_+^2
 \qquad(u>0).
\end{gather*}
Corollary~\ref{cor:p5-integrated} then gives
\[
 E_q(C)\ge q\int_0^{d_I}t^{q-1}\,\widehat\psi_C(d_I-t)^2\,dt\ge q\int_0^{d_I}t^{q-1}\bigl(\min((d_I-t)/\Lambda,1)-(1-m)\bigr)_+^2\,dt=\mathcal F(d_I),
\]
which is~\eqref{eq:p5-length-modulus}. The global inverse follows because $\mathcal F$ is strictly increasing above its zero interval and its inverse is defined to have value $\delta\Lambda$ at zero. Suppose now that $E_q(C)\le2m^{q+2}\Lambda^q/((q+1)(q+2))=\mathcal F(\Lambda)$. If $d_I>\Lambda$, strict increase would give $E_q(C)\ge\mathcal F(d_I)>\mathcal F(\Lambda)$, a contradiction; hence $d_I\le\Lambda$, and~\eqref{eq:p5-closed-form} turns~\eqref{eq:p5-length-modulus} into
\begin{gather*}
 \frac{2\,(d_I-(1-m)\Lambda)_+^{q+2}}{(q+1)(q+2)\Lambda^2}\le E_q(C),
 \qquad\text{so}\\
 \bigl(d_I-(1-m)\Lambda\bigr)_+\le\Bigl(\frac{(q+1)(q+2)}2\Bigr)^{1/(q+2)}\Lambda^{2/(q+2)}E_q(C)^{1/(q+2)} .
\end{gather*}
Since $d_I\le(1-m)\Lambda+(d_I-(1-m)\Lambda)_+$, this is~\eqref{eq:p5-length-bound}. For an optimal plan $C^*$ of the fused problem, $E_q(C^*)\le\pFGW_{\alpha,m,q}/\alpha$ by~\eqref{eq:p5-feature-drop}; since $\mathcal F$ is nondecreasing and the right side of~\eqref{eq:p5-length-bound} is increasing in the energy, both statements hold with $E_q(C)$ replaced by $\pFGW_{\alpha,m,q}/\alpha$.
\end{proof}

\medskip
\noindent\textbf{Extension to compact cores and redistribution of length.}
The finite sampling convention is sufficient for the length bound, but is not necessary. The following formulation includes compact cores with infinitely many branches and non-atomic or mixed measures. It identifies the geometric mass condition used in the proof.

\begin{proposition}[Length-dominating measures on compact cores]
\label{prop:p5-continuum-length}
Let $K_T,K_G$ be compact real-tree cores. Let $\lambda_T,\lambda_G$ be their one-dimensional Hausdorff measures, with the normalization for which a geodesic segment has measure equal to its metric length. Assume
\[
 0<\Lambda_T:=\lambda_T(K_T)<\infty,\qquad
 0<\Lambda_G:=\lambda_G(K_G)<\infty,
 \qquad \Lambda=\max(\Lambda_T,\Lambda_G).
\]
Let $\mu,\nu$ be Borel probabilities supported in these cores and suppose that every descendant set satisfies
\[
 \mu(T_{\preceq v})\ge
       \frac{\lambda_T(K_T\cap T_{\preceq v})}{\Lambda_T}
       \quad(v\in T),\qquad
 \nu(G_{\preceq v'})\ge
       \frac{\lambda_G(K_G\cap G_{\preceq v'})}{\Lambda_G}
       \quad(v'\in G).
\]
Then $\eta(s)\ge\min(s/\Lambda,1)$ for every $s>0$.
All the global, local and essential-supremum bounds of
Theorem~\ref{thm:p5-length} and Corollary~\ref{p5gen:length-infinity}
remain valid for Borel partial plans, with an infimum in the fused optimal value.
The hypothesis includes normalized Hausdorff length, the finite atomic length weights, and any measure obtained by moving normalized length mass only to descendants; convex mixtures of such measures are also admitted.

In this enlarged class the global lower envelope is attained, at every $D\ge0$, by rays with both core lengths equal to $\Lambda$. With feature cost $A=0$, their fused optimal value is exactly
$\alpha\mathcal F_{\Lambda,m,q}(D)$ for every $q>0$ and $0<\alpha\le1$.
\end{proposition}
\begin{proof}
\emph{Step 1: descendant domination implies the length profile.}
Let $v\in L(T_s)$. If $v$ is the core root or lies above it, its descendant set contains all of $K_T$, so its $\mu$-mass is one.
Otherwise the lowest descendant of $v$ lies in $K_T$ and is exactly $s$ below $v$, as proved in Section~\ref{subsec:p5-imported}. The geodesic segment joining them lies in $K_T\cap T_{\preceq v}$ and has $\lambda_T$-measure $s$.
The assumed domination therefore gives
\[
 \mu(T_{\preceq v})\ge
 \frac{\lambda_T(K_T\cap T_{\preceq v})}{\Lambda_T}
 \ge\frac{s}{\Lambda_T}\ge\frac{s}{\Lambda}.
\]
The same calculation for each $v'\in L(G_s)$ gives one or at least $s/\Lambda$.
Taking the minimum proves $\eta(s)\ge\min(s/\Lambda,1)$.
Theorem~\ref{p5gen:exact-profile}, its fused corollary and
Corollary~\ref{p5gen:infinity}, applied with this profile and activation scale $(1-m)\Lambda$, now give all the asserted inequalities.
The same argument that passes a planwise lower bound to an infimum in Corollary~\ref{p5gen:fused-profile} applies here; compactness of an optimizer set is not needed.

\emph{Step 2: measures that satisfy the domination condition.}
For $\mu=\lambda_T/\Lambda_T$ on the core, every required inequality is an equality.
More generally, let $\Pi_T$ be a probability measure on $K_T\times K_T$ whose first marginal is $\lambda_T/\Lambda_T$, whose second marginal is $\mu$, and which is supported on
$\{(x,y):y\preceq x\}$.
For the Borel descendant set $Z=K_T\cap T_{\preceq v}$, the implication
$x\in Z,\ y\preceq x\Longrightarrow y\in Z$ gives
\begin{align*}
 \mu(Z)&=\Pi_T(K_T\times Z)\\
 &\ge\Pi_T\bigl(\{(x,y):x\in Z,\ y\preceq x\}\bigr)\\
 &=\Pi_T(Z\times K_T)=\lambda_T(Z)/\Lambda_T.
\end{align*}
The last equality before the marginal identity uses the support assumption.
In particular, for a Borel map $Q:K_T\to K_T$ with $Q(x)\preceq x$, the measure
$\Pi_T=(x\mapsto(x,Q(x)))_\#(\lambda_T/\Lambda_T)$ has the stated properties and produces $\mu=Q_\#(\lambda_T/\Lambda_T)$.
For the finite length weights, define $Q(y)=x$ on each half-open sampled segment $[x,x^+)$ and send the root to itself.
This is a Borel descendant map. A singleton has one-dimensional Hausdorff measure zero, and
\[
 \frac{\lambda_T(Q^{-1}(\{x\}))}{\Lambda_T}
 =\frac{h_T(x^+)-h_T(x)}{\Lambda_T}=p_x
 \quad(x\ne\text{root}),
\]
while the root has mass zero. Thus its pushforward is exactly the prescribed atomic length distribution.
If $\mu_j$ satisfy the domination and $a_j\ge0$ with $\sum_j a_j=1$, then for every descendant set $Z$,
$\sum_j a_j\mu_j(Z)\ge\sum_j a_j\lambda_T(Z)/\Lambda_T=\lambda_T(Z)/\Lambda_T$.
This proves the assertion about finite or countable convex mixtures. The target statements follow by the identical marginal calculation with $G$ in place of $T$.

\emph{Step 3: exact attainment in the enlarged class.}
Fix $D\ge0$ and put $\Lambda_D=\min(D,\Lambda)$.
Take rays $T=[0,\infty)$, $G=[D,\infty)$ with cores
$[0,\Lambda]$ and $[D,D+\Lambda]$.
Their interleaving distance is $D$ by Lemma~\ref{lem:p5-normalized-upper}(1).
Push normalized source length by $x\mapsto\min(x,\Lambda_D)$ and normalized target length by $y\mapsto D$.
Both maps send a point to a descendant. The resulting capacities are
\[
 \mu_D=\frac1\Lambda\Leb|_{[0,\Lambda_D]}
        +\left(1-\frac{\Lambda_D}{\Lambda}\right)\dm{\Lambda_D},
 \qquad \nu_D=\dm{D}.
\]
At $D=0$ the first term is the zero measure and $\mu_D=\dm{0}$.
For a unified quantile description, define
$Q_D(\theta)=\min(\Lambda\theta,\Lambda_D)$ for $0<\theta<1$.
Then $\mu_D=(Q_D)_\#(\Leb|_{(0,1)})$.
With $\delta=1-m$, retain
$\sigma_D=(Q_D)_\#(\Leb|_{(\delta,1)})$ and set
$C_D=\sigma_D\otimes\dm{D}$.
The measure $\sigma_D$ has mass $m$ and is dominated by $\mu_D$, so $C_D$ is an admissible partial plan.

If $0<u\le D$ and $u\le\Lambda_D$, the event
$Q_D(\theta)<u$ is $\theta<u/\Lambda$; the possible equality at an endpoint has Lebesgue measure zero.
If $\Lambda_D<u\le D$, necessarily $\Lambda_D=\Lambda$ and the event holds for every $0<\theta<1$.
In both cases,
\[
 \sigma_D([0,u))=
  \Leb\bigl((\delta,1)\cap(0,\min(u/\Lambda,1))\bigr)
  =\bigl(\min(u/\Lambda,1)-\delta\bigr)_+.
\]
All source coordinates in $C_D$ lie in $[0,\Lambda_D]\subseteq[0,D]$, and every target coordinate equals $D$. Consequently
$\Delta((x,D),(z,D))=D-\max(x,z)$, and for $0\le t<D$,
\[
 (C_D\otimes C_D)(\Delta>t)
 =\sigma_D([0,D-t))^2
 =\bigl(\min((D-t)/\Lambda,1)-\delta\bigr)_+^2.
\]
The tail is zero when $t\ge D$.
Integrating gives $E_q(C_D)=\mathcal F_{\Lambda,m,q}(D)$ for every $q>0$.
At $D=0$ the plan is $m\dm{(0,0)}$ and the same equality is immediate.
With $A=0$, the fused energy is $\alpha$ times the structure energy. Step 1 bounds every admissible fused energy below by $\alpha\mathcal F_{\Lambda,m,q}(D)$, and $C_D$ attains that bound, proving the asserted value of the infimum.
\end{proof}

This extension imposes descendant-mass domination, not an ordinary pointwise density condition. It consequently includes atomic discretizations together with continuous length distributions. It does not assert that an arbitrary probability on a finite-length core obeys the length bound. Exact attainment in the enlarged class also leaves intact the infimum assertion for finite atomic coordinate samples in Theorem~\ref{p5gen:atomic-sharp} below.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=0.9cm,>=Stealth]
\node[anchor=east,font=\footnotesize] at (-0.3,2.7) {$\lambda_T/\Lambda$};
\draw[->,gray] (0,2.7)--(6.5,2.7);
\draw[citeblue,line width=3pt] (0,2.7)--(6,2.7);
\draw (0,2.6)--(0,2.8) (6,2.6)--(6,2.8);
\node[below,font=\scriptsize] at (0,2.6) {$0$};
\node[above,font=\scriptsize] at (6,2.8) {$\Lambda$};
\draw[->,gray,dashed] (5.8,2.45) to[bend left=18] (4.15,1.72);
\node[font=\scriptsize,anchor=west] at (5.0,2.03) {$Q_T(x)=\min(x,D)$};
\node[anchor=east,font=\footnotesize] at (-0.3,1.5) {$\mu_D$};
\draw[->,gray] (0,1.5)--(6.5,1.5);
\draw[citeblue,line width=3pt] (0,1.5)--(4,1.5);
\fill[citeblue] (4,1.5) circle (3pt);
\node[above left,font=\scriptsize] at (4,1.62) {atom $1-D/\Lambda$};
\node[anchor=east,font=\footnotesize] at (-0.3,0.3) {$\sigma_D$};
\draw[->,gray] (0,0.3)--(6.5,0.3);
\draw[gray,densely dashed,line width=1.6pt] (0,0.3)--(2,0.3);
\draw[citeblue,line width=3pt] (2,0.3)--(4,0.3);
\fill[citeblue] (4,0.3) circle (3pt);
\draw (0,0.2)--(0,0.4) (2,0.2)--(2,0.4) (6,0.2)--(6,0.4);
\node[below,font=\scriptsize] at (0,0.2) {$0$};
\node[below,font=\scriptsize] at (2,0.2) {$\delta\Lambda$};
\node[below,font=\scriptsize] at (4,0.2) {$D$};
\node[below,font=\scriptsize] at (6,0.2) {$\Lambda$};
\node[above,font=\scriptsize] at (1,0.43) {discarded mass $\delta$};
\node[above,font=\scriptsize] at (3,0.43) {retained};
\node[anchor=east,font=\footnotesize] at (-0.3,-1.1) {$\widehat\nu_D$};
\draw[->,gray] (4,-1.1)--(10.5,-1.1);
\fill[linkred] (4,-1.1) circle (3pt);
\draw (10,-1.2)--(10,-1.0);
\node[above right,font=\scriptsize] at (4,-1.0) {mass $m$ at the target minimum};
\node[below,font=\scriptsize] at (4,-1.2) {$D$};
\node[below,font=\scriptsize] at (10,-1.2) {$D+\Lambda$};
\end{tikzpicture}
\caption{Exact length-profile attainment in the representative regime $\delta\Lambda<D<\Lambda$. Moving normalized source length down to $D$ creates the atom of mass $1-D/\Lambda$. Removing the lowest $\delta$ quantiles leaves $\sigma_D$ of mass $m$. Pairing all retained mass with the target minimum gives discrepancy $D-\max(x,z)$ and therefore every strict tail of the exact modulus. For $D\ge\Lambda$ the source collapse disappears; the proof covers that regime and both endpoints explicitly.}
\label{fig:p5-descendant-length}
\end{figure}

\begin{corollary}[Exact endpoint for finite length weights]
\label{p5gen:length-infinity}
Under the finite length-weight assumptions,
\[
 d_I(T,G)\le(1-m)\Lambda+\Delta_\infty(C).
\]
For every fixed $\Lambda>0$, $0<m\le1$ and every prescribed value $t_0\ge0$ of $\Delta_\infty(C)$,
equality is attained by finite sampled rays with both core lengths
equal to $\Lambda$. The realizing plan can also have zero
coordinate-feature cost.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:p5-length-profile} the pair obeys the profile $\psi(s)=\min(s/\Lambda,1)$, whose activation scale is
$\tau=\inf\{s>0:\min(s/\Lambda,1)>1-m\}=(1-m)\Lambda$, so the inequality is Corollary~\ref{p5gen:infinity}.
For the equality fix $t_0\ge0$ and put $\delta=1-m$ and $D=\delta\Lambda+t_0$.
If $\delta>0$, let $T$ be the ray $[0,\infty)$ with core
$[0,\Lambda]$, sampled at the heights $0,\delta\Lambda,\Lambda$.
Its length weights are $(\delta,m,0)$, since the consecutive segment
lengths are $\delta\Lambda$ and $m\Lambda$.
Let $G$ be the ray $[D,\infty)$ with core $[D,D+\Lambda]$,
sampled at its leaf and root, with weights $(1,0)$.
The plan
\[
 C=m\,\dm{(\delta\Lambda,D)}
\]
is feasible: its row sum $m$ is the weight of the sample of height $\delta\Lambda$, and its column sum is $m\le1$. Its support is one pair, whose only discrepancy is the diagonal one,
\[
 \Delta=|U(\delta\Lambda,\delta\Lambda)-V(D,D)|=|\delta\Lambda-D|=t_0 ,
\]
so $(C\otimes C)(\Delta>t)=m^2$ for $0\le t<t_0$ and $(C\otimes C)(\Delta>t)=0$
for $t\ge t_0$. Hence $\Delta_\infty(C)=t_0$.
Both trees are rays, with minimum heights $0$ and $D$, so Lemma~\ref{lem:p5-normalized-upper}(1) gives $d_I(T,G)=D=(1-m)\Lambda+\Delta_\infty(C)$.

To realize zero coordinate-feature cost, take $f(x)=\Lambda x$
and let $g$ be linear through
\[
 (0,D+\Lambda/2),\qquad(\delta,D),\qquad(1,D+\Lambda).
\]
Because $0<\delta<1$, the source regular sample and target
minimum have the same coordinate $\delta$. The left target
boundary is below its global maximum and creates no additional
merge-tree node. Thus these functions realize precisely the
specified samples, and the feature cost on the retained pair is
zero. If $\delta=0$, then $m=1$: use only the source leaf and
root and take $f(x)=\Lambda x$, $g(x)=D+\Lambda x$.
Put mass one on the pair of their leaves, which have coordinate zero and heights $0$ and $D$: the discrepancy is
$D=t_0$, the feature cost is zero, and $d_I=D$ by Lemma~\ref{lem:p5-normalized-upper}(1), so the conclusion holds in this remaining case.
\end{proof}

\begin{remark}[Full transport]
\label{rem:p5-full}
For $m=1$ put $\GW_q=\frac12(\min_C E_q(C))^{1/q}$, where $C$ ranges over full couplings. Under the local energy condition
\[
 (2\GW_q)^q\le\frac{2\Lambda^q}{(q+1)(q+2)},
\]
inequality~\eqref{eq:p5-length-bound}, applied to a minimizing structure plan, reads
\[
 d_I\le\Bigl(\frac{2^q(q+1)(q+2)}2\Bigr)^{1/(q+2)}\Lambda^{2/(q+2)}\,\GW_q^{\,q/(q+2)},
\]
which is the H\"older bound of~\cite[Corollary~7.6]{compIII} for the linear profile $s\mapsto s/\Lambda$, with its constant $\Theta_{q,1}$; for $q=2$ the constant is $24^{1/4}\approx2.213$. Proposition~7.9 of~\cite{compIII} shows optimality in the broader class of non-atomic measures satisfying the corresponding linear lower profile, within the stated local energy regime. Theorem~\ref{p5gen:atomic-sharp} below establishes the same optimality for finite atomic length weights, including squared coordinate features. The displayed power bound is not asserted globally: two cores of fixed length $\Lambda$ translated vertically by a separation $\vartheta>0$ have $d_I=\vartheta$ and $\GW_q=\vartheta/2$ for their one-leaf length measures, so no sublinear power of $\vartheta$ can bound $d_I$ for arbitrarily large $\vartheta$.
\end{remark}

\subsection{Sharpness of the additive term}
\label{subsec:p5-additive}

The additive term $(1-m)\Lambda$ is the price of discarding mass, and it cannot be reduced.

\begin{proposition}[Exact additive term]
\label{prop:p5-additive-exact}
Let $0<\kappa<H$. Let $T$ be the merge tree of $f(x)=Hx$ on $[0,1]$, sampled at its minimum ($x=0$), at the regular point $x=\kappa/H$ and at its maximum, and let $G$ be the merge tree of the piecewise-linear function $g$ with $g(0)=(\kappa+H)/2$, $g(\kappa/H)=\kappa$ and $g(1)=H$, sampled at its minimum and maximum. With length weights and coordinate features, put $m=1-\kappa/H$. Then $\pFGW_{\alpha,m,q}(T,G)=0$ for every $\alpha$ and $q$, while $d_I(T,G)=\kappa=(1-m)\Lambda=s^*_m$.
\end{proposition}

\begin{proof}
\emph{The trees and their weights.} The tree $T$ is a ray whose samples are the leaf (height $0$), the regular sample (height $\kappa$, at $x=\kappa/H$) and the root sample (height $H$). Since $\kappa<(\kappa+H)/2<H$, the point $x=0$ is a boundary local maximum of $g$ and creates no node; $G$ is a ray with its leaf at height $\kappa$, at $x=\kappa/H$, and its root sample at height $H$. The length weights and core lengths are
\begin{gather*}
 p=\Bigl(\frac\kappa H,\ \frac{H-\kappa}H,\ 0\Bigr),\quad\Lambda_T=H;\qquad
 r=(1,0),\quad\Lambda_G=H-\kappa;\\
 \Lambda=\max(\Lambda_T,\Lambda_G)=H,\qquad(1-m)\Lambda=\frac\kappa H\,H=\kappa .
\end{gather*}

\emph{A plan of zero energy.} Put the mass $m=(H-\kappa)/H$ on the pair formed by the regular sample of $T$ and the leaf of $G$. Its row sum equals the weight $(H-\kappa)/H$ of the regular sample and its column sum is $m\le1$, so the plan lies in $\Cm(p,r)$. Both points have the coordinate $x=\kappa/H$ and the height $\kappa$, so the feature cost and the only kernel discrepancy, $|\kappa-\kappa|$, vanish. Hence $\pFGW_{\alpha,m,q}(T,G)=0$.

\emph{The distance.} Both trees are rays, with minimum heights $0$ and $\kappa$, so $d_I(T,G)=\kappa$ by Lemma~\ref{lem:p5-normalized-upper}(1).

\emph{The blind radius.} The erased tree $T_s$ is the ray starting at height $s$, and the fiber of its leaf consists of the points of height at most $s$; the fiber of the leaf of $G_s$ contains the leaf of $G$, of mass $1$. Hence
\[
 \eta(s)=\begin{cases}\kappa/H=1-m,&0<s<\kappa,\\ 1,&s\ge\kappa,\end{cases}
 \qquad\text{so}\qquad s^*_m=\inf\{s>0:\eta(s)>1-m\}=\kappa .
\]
\end{proof}

With $\kappa=(1-m)H$ every $m\in(0,1)$ occurs, so no inequality $d_I\le c_0(1-m)\Lambda+\Psi(E_q)$ with a constant $c_0<1$ and $\Psi(0)=0$ holds for length weights. The extremal pair uses a regular sample. The next construction, retained because it is among the reported exact checks, gives ratio approaching $1/2$ with critical samples. Proposition~\ref{p5gen:critical-one} then strengthens this to the optimal coefficient one.

\begin{proposition}[Critical nodes]
\label{prop:p5-critical-half}
Let $0<\ell\le2\beta$ and $\varepsilon>0$, and put $H=\beta+\ell+\varepsilon$. Let $T$ be the merge tree of the piecewise-linear function with values $(\beta+\ell)/2$ at $x=0$, $0$ at $x=1/4$, $\beta+\ell$ at $x=1/2$, $\beta$ at $x=3/4$ and $H$ at $x=1$, and $G$ that of the piecewise-linear function with values $(\beta+\ell)/2$ at $x=0$, $0$ at $x=1/4$ and $H$ at $x=1$, both sampled at their critical nodes, with length weights and coordinate features. For $m=(\beta+\ell)/(\beta+2\ell+\varepsilon)$, $\pFGW_{\alpha,m,q}(T,G)=0$ for every $\alpha$ and $q$, while
\[
 d_I(T,G)=\frac\ell2,\qquad (1-m)\Lambda=\ell+\varepsilon.
\]
Hence $d_I/((1-m)\Lambda)=\ell/(2(\ell+\varepsilon))$, which tends to $1/2$ as $\varepsilon/\ell\to0$.
\end{proposition}

\begin{proof}
\emph{The trees and their weights.} In both functions the value at $x=0$ is a boundary local maximum and creates no node. The tree $T$ has the leaves $a$ (at $x=1/4$, height $0$) and $b$ (at $x=3/4$, height $\beta$), which merge at the saddle $w$ (at $x=1/2$, height $\beta+\ell$), and the root sample at height $H=\beta+\ell+\varepsilon$. Its edge lengths are
\[
 h_T(w)-h_T(a)=\beta+\ell,\qquad h_T(w)-h_T(b)=\ell,\qquad H-h_T(w)=\varepsilon,\qquad\Lambda_T=\beta+2\ell+\varepsilon ,
\]
so the length weights of the leaf $a$, the leaf $b$, the saddle $w$ and the root are $(\beta+\ell,\ \ell,\ \varepsilon,\ 0)/\Lambda_T$. The tree $G$ is a ray with the leaf $a$ at height $0$ and its root sample at height $H$, with weights $(1,0)$ and $\Lambda_G=H<\Lambda_T$. Hence
\[
 \Lambda=\Lambda_T,\qquad m=\frac{\beta+\ell}{\beta+2\ell+\varepsilon}=p_a,\qquad(1-m)\Lambda=\Lambda_T-(\beta+\ell)=\ell+\varepsilon .
\]

\emph{A plan of zero energy.} Put the mass $m$ on the pair $(a,a)$. Its row sum equals $p_a$ and its column sum is $m\le1$, so the plan is admissible. Both points have the coordinate $x=1/4$ and the height $0$, so the feature cost and the kernel discrepancy vanish, and $\pFGW_{\alpha,m,q}(T,G)=0$.

\emph{The distance.} The tree $G$ is $T$ with the segment $[b,w)$ deleted, and $w=w_b$, $\ell_b=\ell$. The only other leaf, $a$, has height $0$, and
\[
 0\le\beta-\frac\ell2\iff\ell\le2\beta ,
\]
so the height of $a$ is not in $(\beta-\ell/2,\beta+\ell/2)$, which is~\eqref{eq:p5-window}; moreover $a$ is a leaf below $w$ with $h_T(a)=0\le\beta=h_T(b)$. Proposition~\ref{prop:p5-uniform-blind}(2), whose statement about $d_I$ involves only the trees and not the weights, gives $d_I(T,G)=\ell/2$. Dividing by $(1-m)\Lambda=\ell+\varepsilon$ gives the stated ratio.
\end{proof}

This example alone supplies a lower coefficient $1/2$. The sharp coefficient one will follow from a different critical-node construction below.

\subsection{Sharpness within finite atomic length weights}
\label{p5gen:atomic-length}

The extremal measures of Theorem~\ref{p5gen:exact-profile} are in general not length weights of a finite sample. For the linear profile they are approximated by length weights on rays with many regular samples, with an explicit error, and the approximation is compatible with coordinate features.

\begin{theorem}[Optimal modulus for atomic length weights]
\label{p5gen:atomic-sharp}
Fix $\Lambda>0$, $0<m\le1$, $q>0$ and $0<\alpha\le1$.
Among finite sampled merge trees with maximum core length
$\Lambda$ and the length weights of Section~\ref{subsec:p5-kernels},
the lower energy bound
$\alpha\mathcal F_{\Lambda,m,q}(D)$ is optimal at every
distance $D\ge0$.
More precisely, there are pairs of sampled rays at distance exactly
$D$ whose partial fused values tend to
$\alpha\mathcal F_{\Lambda,m,q}(D)$.
These approximating pairs can be realized by strictly increasing
piecewise-linear functions on $[0,1]$ with squared coordinate features.
Both cores can have length exactly $\Lambda$.

For $D\le(1-m)\Lambda$, zero energy is attained by
piecewise-linear interval functions, which need not both be monotone.
For positive energies the assertion is an infimum assertion;
it does not assert that a finite sample attains the limiting
continuous distribution.
Consequently the coefficient and the exponent of the local
length-weight bound are optimal in this atomic sampling class,
and the global inverse is optimal as a bound for an energy budget.
\end{theorem}
\begin{proof}
\emph{Step 1: sampled rays and their length weights.}
First let $D>0$ and put $\Lambda_D=\min(D,\Lambda)>0$.
For an integer $N\ge1$, let $T$ be the ray $[0,\infty)$ with core $[0,\Lambda]$, sampled at
the heights
\[
 x_j=\frac{j\Lambda_D}{N}\quad(0\le j\le N)
\]
and at the core root $\Lambda$; when $\Lambda_D=\Lambda$ the point $x_N=\Lambda$ is the root and is listed once. Consecutive samples $x_j,x_{j+1}$ are at distance $\Lambda_D/N$, so each $x_j$ with $j<N$ has length weight $\Lambda_D/(N\Lambda)$. If $\Lambda_D<\Lambda$, the sample $x_N=\Lambda_D=D$ is a regular point, followed by the root at distance $\Lambda-\Lambda_D$, and has weight $1-\Lambda_D/\Lambda$; if $\Lambda_D=\Lambda$, it is the root and has weight $0=1-\Lambda_D/\Lambda$. In both cases the length-weight probability is
\[
 \mu_N=\frac{\Lambda_D}{N\Lambda}
             \sum_{j=0}^{N-1}\dm{x_j}
             +\left(1-\frac{\Lambda_D}\Lambda\right)\dm{x_N},
\]
of total mass $N\cdot\Lambda_D/(N\Lambda)+1-\Lambda_D/\Lambda=1$.
Let $G$ be the ray $[D,\infty)$ with core $[D,D+\Lambda]$,
sampled only at its leaf and root. Its length-weight probability
is $\nu_N=\dm{D}$. Both cores have length $\Lambda$, and both trees are rays, with minimum heights $0$ and $D$; hence $d_I(T,G)=D$ by Lemma~\ref{lem:p5-normalized-upper}(1).

\emph{Step 2: upper trimming and its exact finite formula.}
For $u>0$ put $W_N^-(u)=\mu_N([0,u))$. For $0<u\le\Lambda_D$ the atoms of $\mu_N$ in $[0,u)$ are the points $x_j$ with $j<N$ and $j\Lambda_D/N<u$, that is, with $0\le j<Nu/\Lambda_D$. For a real number $y>0$ there are $\lceil y\rceil$ integers $j\ge0$ with $j<y$, and here $\lceil Nu/\Lambda_D\rceil\le N$. Hence
\[
 W_N^-(u)=\frac{\Lambda_D}{N\Lambda}
                   \left\lceil\frac{Nu}{\Lambda_D}\right\rceil\qquad(0<u\le\Lambda_D),
\]
and $y\le\lceil y\rceil<y+1$ gives $0\le W_N^-(u)-u/\Lambda<\Lambda_D/(N\Lambda)$, where $u/\Lambda=\min(u/\Lambda,1)$ because $u\le\Lambda_D\le\Lambda$. If $\Lambda_D<u\le D$, then $\Lambda_D=\Lambda$, all atoms lie in $[0,\Lambda)\subseteq[0,u)$, and
$W_N^-(u)=1=\min(u/\Lambda,1)$. Therefore
\begin{equation}
 0\le W_N^-(u)-\min\Bigl(\frac u\Lambda,1\Bigr)\le\frac{\Lambda_D}{N\Lambda}\qquad(0<u\le D).
 \label{eq:p5-atomic-cdf}
\end{equation}
Write $p_j=\mu_N(\{x_j\})$ for $0\le j\le N$, set $W_j=\sum_{i\le j}p_i$ and $W_{-1}=0$, so that $W_N=1$, and
retain the masses
\[
 \widehat p_j=(W_j-\delta)_+-(W_{j-1}-\delta)_+\qquad(0\le j\le N).
\]
The map $\theta\mapsto(\theta-\delta)_+$ is nondecreasing and
$1$-Lipschitz; hence $0\le\widehat p_j\le W_j-W_{j-1}=p_j$.
The sum telescopes: $\sum_{j=0}^N\widehat p_j=(W_N-\delta)_+-(W_{-1}-\delta)_+=(1-\delta)_+-0=m$.
Consequently
$\sigma_N=\sum_j\widehat p_j\dm{x_j}\le\mu_N$
has mass $m$, and $C_N=\sigma_N\otimes\dm{D}$ is a partial plan in $\mathcal C_m(\mu_N,\nu_N)$. For $u>0$ let $j(u)$ be the largest index with $x_{j(u)}<u$. The same telescoping gives
\[
 \sigma_N([0,u))=\sum_{j\le j(u)}\widehat p_j=(W_{j(u)}-\delta)_+=(W_N^-(u)-\delta)_+ .
\]
All atoms lie at heights at most $\Lambda_D\le D$, and the second coordinate of every supported pair is $D$.
As in Step~3 of the proof of Theorem~\ref{p5gen:exact-profile}, the discrepancy of $C_N$ is $D-\max(x,z)$, and for $0\le t<D$
\[
 (C_N\otimes C_N)(\Delta>t)=\sigma_N([0,D-t))^2=(W_N^-(D-t)-\delta)_+^2 ,
\]
while the tail vanishes for $t\ge D$.

\emph{Step 3: an explicit energy error.}
Fix $0<u\le D$. The positive part is nondecreasing and $1$-Lipschitz, so~\eqref{eq:p5-atomic-cdf} gives
\[
 0\le(W_N^-(u)-\delta)_+-(\min(u/\Lambda,1)-\delta)_+\le\frac{\Lambda_D}{N\Lambda},
\]
and both positive parts lie in $[0,m]$, so their sum is at most $2m$. Multiplying the difference by the sum,
\[
 0\le (W_N^-(u)-\delta)_+^2
       -(\min(u/\Lambda,1)-\delta)_+^2
       \le\frac{2m\Lambda_D}{N\Lambda}
       \qquad(0<u\le D).
\]
Take $u=D-t$, multiply by $qt^{q-1}$ and integrate over $0<t<D$. By the tail formula of Step~2, the identity $E_q(C_N)=q\int_0^Dt^{q-1}(C_N\otimes C_N)(\Delta>t)\,dt$, the definition of $\mathcal F_{\Lambda,m,q}$, and $\int_0^Dqt^{q-1}\,dt=D^q$,
\begin{equation}
 0\le E_q(C_N)-\mathcal F_{\Lambda,m,q}(D)
     \le \frac{2m\Lambda_DD^q}{N\Lambda}.
 \label{p5gen:atomic-error}
\end{equation}
Thus the energies converge to the lower bound, with an
explicit error for every $q>0$.
Every admissible pair at distance $D$ obeys the same lower bound by
Theorem~\ref{thm:p5-length}, so this convergence proves optimality of the bound
in the stated atomic class.

\emph{Step 4: coordinate features and interval realization.}
Put $\varepsilon_N=1/(N+1)$.
Let $f_N$ be the piecewise-linear function on $[0,1]$ with
\[
 f_N\Bigl(\frac{\varepsilon_Nj}N\Bigr)=x_j\quad(0\le j\le N-1),\qquad f_N(1)=\Lambda,
\]
and, if $\Lambda_D<\Lambda$, also $f_N(\varepsilon_N)=x_N=\Lambda_D$. The prescribed values increase strictly with the coordinate, so $f_N$ is strictly
increasing, with minimum zero at $x=0$ and maximum
$\Lambda$ at $x=1$. Its merge tree is the ray $[0,\infty)$ with core $[0,\Lambda]$; sampled at the prescribed points it is the sampled
source ray of Step~1, with the same length weights, and the sample of height $x_j$ has the coordinate $\varepsilon_Nj/N$ for $j<N$, and $\varepsilon_N$ for $j=N$ when $\Lambda_D<\Lambda$.
Let the target function be $g(x)=D+\Lambda x$; its minimum and
maximum have coordinates zero and one and give the sampled target ray.

Every source atom of positive mass has coordinate at most
$\varepsilon_N$, while the target leaf has coordinate zero. The squared
feature cost is therefore at most $\varepsilon_N^2$ on the support of $C_N$.
Because the plan has mass $m$, its feature term $(1-\alpha)m\int A\,dC_N$ is at most
$(1-\alpha)m^2\varepsilon_N^2$. With~\eqref{eq:p5-length-modulus} and~\eqref{eq:p5-feature-drop} for the lower bound,
\[
 \alpha\mathcal F_{\Lambda,m,q}(D)
 \le \pFGW_{\alpha,m,q}
 \le \alpha E_q(C_N)+(1-\alpha)m^2\varepsilon_N^2
 \longrightarrow \alpha\mathcal F_{\Lambda,m,q}(D)\qquad(N\to\infty).
\]
The interval samples cluster near zero as $N$ grows; no uniform Lipschitz bound for the functions $f_N$ is asserted.

\emph{Step 5: zero-energy values and the inverse budget.}
For $0<D\le\delta\Lambda$, sample the ray $[0,\infty)$ with core $[0,\Lambda]$ at the heights
$0,D,\Lambda$. The length weights are $(D/\Lambda,\,1-D/\Lambda,\,0)$, and $1-D/\Lambda\ge1-\delta=m$, so the mass $m$ can be retained at the sample of height $D$ and paired with the leaf of a target ray starting at height $D$; the only discrepancy is $|D-D|=0$.
A coordinate realization with both core lengths equal to
$\Lambda$ is the following. Take $f(x)=\Lambda x$, put $u=D/\Lambda\in(0,1)$,
and let $g$ be affine on $[0,u]$ and on $[u,1]$ with
\[
 g(0)=D+\Lambda/2,\qquad g(u)=D,\qquad g(1)=D+\Lambda.
\]
The source sample of height $D$ has coordinate $u$.
The target has its unique minimum at the same coordinate $u$,
its global maximum at coordinate one, and its left boundary value
strictly between them, so that boundary point creates no node. Thus its merge tree is the ray
with leaf height $D$, core length $\Lambda$, and leaf weight one.
The retained pair has equal heights and equal coordinates, so both
energy contributions vanish, and $d_I=D$ by Lemma~\ref{lem:p5-normalized-upper}(1). At $D=0$ use $f(x)=g(x)=\Lambda x$, sample only the leaves
and roots, and put mass $m$ on the pair of leaves. Both cores
have length $\Lambda$, and all discrepancies and feature costs
are zero.
If $m=1$, the interval of zero-energy distances consists only of
this last case.

Fix a positive energy budget $E>0$ for the fused value divided by $\alpha$, and let
$D_*=\mathcal G_{\Lambda,m,q}(E)$.
For every $D'$ with $\delta\Lambda<D'<D_*$ one has
$\mathcal F_{\Lambda,m,q}(D')<E$, by strict monotonicity.
Step~4 supplies finite sampled pairs at
distance $D'$ whose fused values divided by $\alpha$ tend to $\mathcal F_{\Lambda,m,q}(D')$, hence are eventually at most $E$.
Letting $D'\uparrow D_*$ shows that the supremum of the distances
under the budget $E$ is at least $D_*$, and it is at most $D_*$ by Theorem~\ref{thm:p5-length}. At budget zero, the zero-energy examples above attain $\delta\Lambda=\mathcal G_{\Lambda,m,q}(0)$. This proves optimality of the global inverse; attainment at a positive energy by a
finite sample is not asserted.

\emph{Step 6: the local coefficient and exponent.}
Choose any fixed $D$ with $\delta\Lambda<D<\Lambda$.
Write $Y=D-\delta\Lambda>0$ and
$c_q=((q+1)(q+2)/2)^{1/(q+2)}$.
By~\eqref{eq:p5-closed-form},
$\mathcal F_{\Lambda,m,q}(D)=Y^{q+2}/(c_q^{q+2}\Lambda^2)$.
It is strictly below the local threshold
$\mathcal F_{\Lambda,m,q}(\Lambda)$, so by Step~4 the fused values of the approximating pairs, divided by $\alpha$, eventually satisfy the local energy condition of Theorem~\ref{thm:p5-length}, and
\[
 \frac{D-\delta\Lambda}
      {\Lambda^{2/(q+2)}(\pFGW_{\alpha,m,q}/\alpha)^{1/(q+2)}}
 \longrightarrow\frac{Y}{\Lambda^{2/(q+2)}\cdot Y/(c_q\Lambda^{2/(q+2)})}=c_q.
\]
A coefficient smaller than $c_q$ in~\eqref{eq:p5-length-bound} therefore fails in this atomic class.

For the exponent, fix $\Lambda,m,\alpha,q$ and let
$D_Y=\delta\Lambda+Y$ with $0<Y<m\Lambda$, so that $\delta\Lambda<D_Y<\Lambda$. Apply Steps~1--4 with $D=D_Y$. By~\eqref{p5gen:atomic-error} and Step~4,
\[
 \frac{\pFGW_{\alpha,m,q}}\alpha\le\mathcal F_{\Lambda,m,q}(D_Y)+\frac{2m\Lambda_{D_Y}D_Y^q}{N\Lambda}+\frac{(1-\alpha)m^2}{\alpha(N+1)^2}.
\]
Put $F_Y=\mathcal F_{\Lambda,m,q}(D_Y)>0$. One explicit integer choice is
\[
 N(Y)=\max\!\left\{1,\,
 \left\lceil\frac{4m\Lambda_{D_Y}D_Y^q}{\Lambda F_Y}\right\rceil,\,
 \left\lceil\sqrt{\frac{2(1-\alpha)m^2}{\alpha F_Y}}\right\rceil
 \right\}.
\]
The second entry gives
$2m\Lambda_{D_Y}D_Y^q/(N(Y)\Lambda)\le F_Y/2$.
If $\alpha<1$, the third entry and $N(Y)+1\ge N(Y)$ give
$(1-\alpha)m^2/(\alpha(N(Y)+1)^2)\le F_Y/2$;
if $\alpha=1$ that term is zero. Thus each of the two error terms is at most $F_Y/2$, and
\[
 \frac{\pFGW_{\alpha,m,q}}\alpha\le2\mathcal F_{\Lambda,m,q}(D_Y)=\frac{2Y^{q+2}}{c_q^{q+2}\Lambda^2}.
\]
If an exponent $\varsigma>1/(q+2)$ and a finite constant $c_1$
gave the residual estimate
$D-\delta\Lambda\le c_1(\pFGW_{\alpha,m,q}/\alpha)^\varsigma$
for all pairs of the class with these fixed data, then for every such $Y$
\[
 Y\le c_1
 \left(\frac{2}{c_q^{q+2}\Lambda^2}\right)^\varsigma
 Y^{(q+2)\varsigma},\qquad\text{that is,}\qquad
 1\le c_1
 \left(\frac{2}{c_q^{q+2}\Lambda^2}\right)^\varsigma
 Y^{(q+2)\varsigma-1}.
\]
The right-hand side tends to zero as $Y\downarrow0$, a contradiction. The fused values of these examples tend to zero with $Y$, so they
satisfy the local energy cutoff.
Equivalently, for the $q$th root of the fused value divided by $\alpha$,
the optimal exponent is $q/(q+2)$.
\end{proof}

\subsection{Critical nodes do not improve the additive coefficient}
\label{p5gen:critical-additive}

The extremal pair of Proposition~\ref{prop:p5-additive-exact} uses a regular sample, and the critical-node pair of Proposition~\ref{prop:p5-critical-half} reaches only half of the additive term. Matching a saddle of one tree with a minimum of the other at the same height and position removes this loss.

\begin{proposition}[Sharp additive coefficient with critical samples]
\label{p5gen:critical-one}
Fix $\Lambda>0$ and $0<m<1$. Even if both sample sets consist
only of critical nodes, the coefficient one of
$(1-m)\Lambda$ in a zero-energy interleaving bound cannot be
decreased. The examples can use coordinate features and
piecewise-linear functions on the same interval.
\end{proposition}
\begin{proof}
Put $\delta=1-m$ and choose $0<\varepsilon<\delta\Lambda/3$.
Define
\[
 \kappa=\delta\Lambda-\varepsilon,\qquad H=\Lambda-\varepsilon.
\]
Then $\kappa>2\varepsilon>0$ and
$H-\kappa=m\Lambda>0$.
Let $f:[0,1]\to\mathbb R$ be linear between the consecutive
points with coordinates and values
\[
 (0,\kappa/2),\quad(1/4,0),\quad(1/2,\kappa),\quad
 (3/4,\kappa-\varepsilon),\quad(1,H).
\]
The points $x=1/4$ and $x=3/4$ are local minima, with values $0$ and $\kappa-\varepsilon$, and $x=1/2$ is a local maximum, with value $\kappa$, larger than both. Hence the merge tree $T$ of $f$ has the leaves $a$ (at $x=1/4$, height $0$) and $b$ (at $x=3/4$, height $\kappa-\varepsilon$), which merge at the saddle $w$ (at $x=1/2$, height $\kappa$), and the core root at $x=1$, of height $H$. The endpoint $x=0$ has the value $\kappa/2<H$; it is a
boundary local maximum that creates no node. The four critical values $0<\kappa-\varepsilon<\kappa<H$
are distinct. The three edges of the core have the lengths
\[
 h_T(w)-h_T(a)=\kappa,\qquad h_T(w)-h_T(b)=\varepsilon,\qquad H-h_T(w)=H-\kappa=m\Lambda,
\]
so $\Lambda_T=\kappa+\varepsilon+m\Lambda=\delta\Lambda+m\Lambda=\Lambda$, and the critical-node length weights of $a$, $b$, $w$ and the root are $(\kappa,\varepsilon,m\Lambda,0)/\Lambda$.

Let $g$ be affine on $[0,1/2]$ and on $[1/2,1]$ with
\[
 g(0)=\frac{\kappa+H}2,\qquad g(1/2)=\kappa,\qquad g(1)=H.
\]
Its only local minimum is at $x=1/2$, with value $\kappa$; its global maximum is at $x=1$, with value $H$; and the endpoint $x=0$, with a value strictly between them, creates no node.
Thus its tree $G$ is a ray with leaf height $\kappa$ and core length
$\Lambda_G=H-\kappa=m\Lambda\le\Lambda$, with critical-node length weights $(1,0)$.
The maximum of the two core lengths is exactly $\Lambda$.

Put the mass $m$ on the pair formed by the saddle $w$ of $T$
and the minimum of $G$. Its row sum $m$ equals the weight $m\Lambda/\Lambda$ of $w$,
its column sum is $m\le1$, and its total mass
is $m$. Both nodes have the coordinate $1/2$ and the height
$\kappa$. The coordinate feature cost and the only LCA
discrepancy, $|\kappa-\kappa|$, are therefore zero; so is the only SP discrepancy, since the diagonal entries of the SP kernels are zero. Thus the partial
fused value vanishes for every $q>0$ and $0<\alpha\le1$ and both kernels.

It remains to compute the interleaving distance. The minimum heights are $a_T=0$ and $a_G=\kappa$, so $d_I(T,G)\ge\kappa$ by Lemma~\ref{lem:p5-normalized-upper}(1). For the upper bound, identify $G$ with $[\kappa,\infty)$ by height and define
\[
 F(x)=h_T(x)+\kappa\in G,\qquad
 B(y)=\anc_T(a,y+\kappa).
\]
The first point exists because $h_T(x)+\kappa\ge\kappa$; the second exists because $y+\kappa\ge0=h_T(a)$. Both maps raise heights by exactly $\kappa$. The map $F$ preserves ancestors because $x\preceq z$ implies $h_T(x)\le h_T(z)$ and $G$ is totally ordered by height; the map $B$ preserves ancestors because its values are the ancestors of the single point $a$ at increasing heights. Hence both are continuous.
For $y\in G$, the point $F(B(y))$ is the point of the ray $G$ of height $y+2\kappa$, that is, $y^{\uparrow2\kappa}$.
For $x\in T$,
\[
 B\bigl(F(x)\bigr)=\anc_T\bigl(a,h_T(x)+2\kappa\bigr).
\]
If $x$ is an ancestor of $a$, this is the ancestor of $x$ of height $h_T(x)+2\kappa$, that is, $x^{\uparrow2\kappa}$.
Otherwise $x$ lies on the branch $[b,w)$, so
$h_T(x)\ge\kappa-\varepsilon$ and, since $\kappa>2\varepsilon$,
\[
 h_T(x)+2\kappa\ge3\kappa-\varepsilon>\kappa=h_T(w).
\]
The saddle $w$ is a common ancestor of $a$ and $x$ of height at most $h_T(x)+2\kappa$, and~\eqref{eq:p5-common-height} gives $\anc_T(a,h_T(x)+2\kappa)=x^{\uparrow2\kappa}$. Thus $(F,B)$ is a $\kappa$-interleaving, and $d_I(T,G)=\kappa$.

Finally
\[
 \frac{d_I(T,G)}{(1-m)\Lambda}
 =\frac{\delta\Lambda-\varepsilon}{\delta\Lambda}
 =1-\frac{\varepsilon}{\delta\Lambda}\longrightarrow1
 \quad\text{as }\varepsilon\downarrow0.
\]
For any proposed coefficient $c_0<1$, choose
$\varepsilon<(1-c_0)\delta\Lambda$ in addition to the earlier
restriction. The zero-energy pair then has
$d_I>c_0(1-m)\Lambda$, contradicting such a bound.
Thus the optimal coefficient remains one for critical samples.
The limiting argument is needed here; exact attainment within this critical-only family is not asserted. The two functions have ranges $[0,H]$ and $[\kappa,H]$, respectively. Thus the conclusion does not impose equality of the two minimum heights. A category feature that penalizes a saddle-to-minimum match also falls outside this zero-feature construction.
\end{proof}

\section{Partial metric fibers, root orbits, and quantitative rigidity}
\label{sec:partial-root-fibres}

This section describes exactly what the shortest-path kernel retains. Three levels are distinguished: plans of zero energy, rootings of a fixed unrooted core, and plans of small positive energy. The first level is treated for arbitrary samples, capacities and losses, and also for Borel plans; the second for arbitrary compact real trees; the third for finite samples, with an explicit mass threshold.

\subsection{Exact classification of zero-energy partial plans}
\label{subsec:p5-zero-set}

The zero-energy constructions of Section~\ref{sec:p5-blind} identify samples of the two trees one by one. The theorem below shows that every zero-energy plan, of any mass, is of this kind.

Let $I\subseteq T$ and $J\subseteq G$ be finite sets of points; here they need not contain the leaves. Let $p\in[0,\infty)^I$ and $r\in[0,\infty)^J$ be capacity vectors, not necessarily of total mass one, and for $m>0$ let $\Cm(p,r)$ be defined by the inequalities of Section~\ref{subsec:p5-energies}. For a loss $\varphi$, the SP structure energy is
\[
 E^{\mathrm{SP}}_\varphi(C)=\sum_{i,i'\in I}\sum_{j,j'\in J}\varphi\bigl(|d_T(i,i')-d_G(j,j')|\bigr)\,C_{ij}C_{i'j'},
\]
and $E^{\mathrm{SP}}_q=E^{\mathrm{SP}}_{t\mapsto t^q}$. For subsets $I'\subseteq I$ and $J'\subseteq J$, a \emph{partial isometry} is a bijection $\mathfrak s:I'\to J'$ with
\[
 d_G(\mathfrak s(i),\mathfrak s(i'))=d_T(i,i')\qquad(i,i'\in I').
\]
Its graph is $\{(i,\mathfrak s(i)):i\in I'\}$ and its \emph{capacity} is
\[
 \capm(\mathfrak s)=\sum_{i\in I'}\min\{p_i,r_{\mathfrak s(i)}\}.
\]
When $I$ and $J$ are identified and $\mathfrak s$ is the identity of $I'$, this is the number $\capm(I')$ of Proposition~\ref{prop:p5-nonuniform-zero}. The letter $\mathfrak s$ is used as in the proof of Theorem~\ref{thm:p5-generic-sp}, where the bijection of Step~2 is a partial isometry of this kind.

\begin{theorem}[Exact partial-isometry fiber theorem]
\label{thm:partial-isometry-fibre}
Let $m>0$ and let $\varphi$ be a loss with $\varphi(t)>0$ for every $t>0$; for instance $\varphi(t)=t^q$ with $q>0$.
\begin{enumerate}
\item For $C\in\Cm(p,r)$, the energy $E^{\mathrm{SP}}_\varphi(C)$ vanishes if and only if $\supp C$ is the graph of a partial isometry $\mathfrak s:I'\to J'$. In that case $0<C_{i\mathfrak s(i)}\le\min\{p_i,r_{\mathfrak s(i)}\}$ for $i\in I'$ and $\sum_{i\in I'}C_{i\mathfrak s(i)}=m$, so $\capm(\mathfrak s)\ge m$.
\item A plan $C\in\Cm(p,r)$ with $E^{\mathrm{SP}}_\varphi(C)=0$ exists if and only if some partial isometry $\mathfrak s$ has $\capm(\mathfrak s)\ge m$.
\item Let $T,G$ be compact-core merge trees with Borel probability measures $\mu,\nu$, and let $0<m\le1$. For $C\in\Cm(\mu,\nu)$ with actual source marginal $\widehat\mu$, the energy
\[
 E^{\mathrm{SP}}_\varphi(C)=\int_{(T\times G)^2}\varphi\bigl(|d_T(x,z)-d_G(y,w)|\bigr)\,d(C\otimes C)
\]
vanishes if and only if there are a closed set $D\subseteq T$ and a map $\mathfrak s:D\to G$ with $d_G(\mathfrak s(x),\mathfrak s(z))=d_T(x,z)$ for $x,z\in D$ such that $\supp\widehat\mu=D$ and $C=(\mathrm{id},\mathfrak s)_\#\widehat\mu$. Consequently, a plan of mass $m$ and zero SP energy exists if and only if there are a closed set $D\subseteq T$, a distance-preserving map $\mathfrak s:D\to G$ and a Borel measure $\widehat\mu\le\mu$ concentrated on $D$, with $\widehat\mu(T)=m$ and $\mathfrak s_\#\widehat\mu\le\nu$.
\end{enumerate}
No coverage assumption and no positive lower bound on the capacities are required.
\end{theorem}

\begin{proof}
\emph{Part~(1), zero energy forces a graph.} Every summand of $E^{\mathrm{SP}}_\varphi(C)$ is nonnegative. If the energy vanishes, every summand vanishes, and a summand with $C_{ij}C_{i'j'}>0$ vanishes only if its loss value is zero; since $\varphi(t)>0$ for $t>0$, this means
\begin{equation}
 C_{ij}>0\ \text{and}\ C_{i'j'}>0\quad\Longrightarrow\quad d_T(i,i')=d_G(j,j').
 \label{eq:p5-zero-pairs}
\end{equation}
Let $(i,j)$ and $(i,j')$ be two entries of $\supp C$ in the same row. Then~\eqref{eq:p5-zero-pairs} gives $d_G(j,j')=d_T(i,i)=0$, and $j=j'$ because $d_G$ is a metric. In the same way two entries of $\supp C$ in one column coincide. Let $I'$ and $J'$ be the sets of rows and columns that meet $\supp C$. Each $i\in I'$ has exactly one $j$ with $C_{ij}>0$; call it $\mathfrak s(i)$. Each $j\in J'$ is $\mathfrak s(i)$ for exactly one $i$, so $\mathfrak s:I'\to J'$ is a bijection whose graph is $\supp C$. Applying~\eqref{eq:p5-zero-pairs} to $(i,\mathfrak s(i))$ and $(i',\mathfrak s(i'))$ gives $d_G(\mathfrak s(i),\mathfrak s(i'))=d_T(i,i')$, so $\mathfrak s$ is a partial isometry.

Row $i\in I'$ contains the single nonzero entry $C_{i\mathfrak s(i)}$, so the row inequality of $\Cm(p,r)$ reads $C_{i\mathfrak s(i)}\le p_i$; the column $\mathfrak s(i)$ also contains only this entry, so $C_{i\mathfrak s(i)}\le r_{\mathfrak s(i)}$. All other entries vanish, so the mass condition reads $\sum_{i\in I'}C_{i\mathfrak s(i)}=m$. Adding the inequalities,
\[
 m=\sum_{i\in I'}C_{i\mathfrak s(i)}\le\sum_{i\in I'}\min\{p_i,r_{\mathfrak s(i)}\}=\capm(\mathfrak s).
\]

\emph{Part~(1), a graph forces zero energy.} If $\supp C$ is the graph of a partial isometry $\mathfrak s$, every summand with $C_{ij}C_{i'j'}>0$ has $j=\mathfrak s(i)$, $j'=\mathfrak s(i')$, and loss value $\varphi(|d_T(i,i')-d_G(\mathfrak s(i),\mathfrak s(i'))|)=\varphi(0)=0$. All other summands contain a zero factor. Hence $E^{\mathrm{SP}}_\varphi(C)=0$.

\emph{Part~(2).} One direction is Part~(1). Conversely, let $\mathfrak s:I'\to J'$ be a partial isometry with $\capm(\mathfrak s)\ge m$, and put $t=m/\capm(\mathfrak s)\in(0,1]$. Define $C_{i\mathfrak s(i)}=t\min\{p_i,r_{\mathfrak s(i)}\}$ for $i\in I'$ and $C_{ij}=0$ otherwise. Row $i\in I'$ has sum $t\min\{p_i,r_{\mathfrak s(i)}\}\le p_i$, column $\mathfrak s(i)$ has the same sum, which is at most $r_{\mathfrak s(i)}$, the other rows and columns have sum zero, and the total is $t\capm(\mathfrak s)=m$. So $C\in\Cm(p,r)$. Its support is the graph of the restriction of $\mathfrak s$ to $\{i\in I':\min\{p_i,r_{\mathfrak s(i)}\}>0\}$, which is a partial isometry, and Part~(1) gives $E^{\mathrm{SP}}_\varphi(C)=0$.

\emph{Part~(3).} Write $\Delta_{\mathrm{SP}}((x,y),(z,w))=|d_T(x,z)-d_G(y,w)|$, a continuous function on $(T\times G)^2$, and $S=\supp C$. Two facts on supports are used. First, $T\times G$ is separable, so the open set $(T\times G)\setminus S$ is a countable union of open sets of measure zero, and $C$ is concentrated on $S$. Second, $\supp(C\otimes C)=S\times S$. If $\zeta\notin S$, an open set $W\ni\zeta$ has $C(W)=0$, so $(C\otimes C)(W\times(T\times G))=0$ and no point of $\{\zeta\}\times(T\times G)$ lies in the support; the same holds in the second factor. If $\zeta,\zeta'\in S$, every open neighborhood of $(\zeta,\zeta')$ contains a product $W\times W'$ of open neighborhoods, and $(C\otimes C)(W\times W')=C(W)C(W')>0$.

Assume $E^{\mathrm{SP}}_\varphi(C)=0$, and let $\zeta,\zeta'\in S$. If $\Delta_{\mathrm{SP}}(\zeta,\zeta')=a>0$, continuity gives an open neighborhood $W$ of $(\zeta,\zeta')$ on which $\Delta_{\mathrm{SP}}>a/2$. Since $\varphi$ is nondecreasing, $\varphi\circ\Delta_{\mathrm{SP}}\ge\varphi(a/2)>0$ on $W$, and $(C\otimes C)(W)>0$ because $(\zeta,\zeta')$ lies in the support. Then the energy is at least $\varphi(a/2)(C\otimes C)(W)>0$, a contradiction. Hence $\Delta_{\mathrm{SP}}=0$ on $S\times S$. As in Part~(1), two points $(x,y),(x,y')$ of $S$ satisfy $d_G(y,y')=d_T(x,x)=0$, so $S$ is the graph of a map $\mathfrak s$ defined on the projection $D$ of $S$ to $T$, and $d_G(\mathfrak s(x),\mathfrak s(z))=d_T(x,z)$ for $x,z\in D$.

The set $D$ is closed. Let $x_n\in D$ converge to $x\in T$. The points $\mathfrak s(x_n)$ form a Cauchy sequence, because $d_G(\mathfrak s(x_n),\mathfrak s(x_k))=d_T(x_n,x_k)$. A compact-core merge tree is complete. Indeed, the path-metric formula gives $d_G(y,w)\ge h_G(y\vee w)-h_G(y)\ge h_G(w)-h_G(y)$ and symmetrically, so $|h_G(y)-h_G(w)|\le d_G(y,w)$; a Cauchy sequence is bounded, hence has bounded height, hence lies in the union of the compact core and a compact segment of the ray, where it converges. So $\mathfrak s(x_n)\to y$ for some $y\in G$. The points $(x_n,\mathfrak s(x_n))$ of the closed set $S$ converge to $(x,y)$, so $(x,y)\in S$ and $x\in D$.

Now $C=(\mathrm{id},\mathfrak s)_\#\widehat\mu$. The map $(\mathrm{id},\mathfrak s)$ is continuous on the closed set $D$, hence Borel. For a Borel set $W\subseteq T\times G$, put $Z=\{x\in D:(x,\mathfrak s(x))\in W\}$. Because $S$ is the graph of $\mathfrak s$, $W\cap S=(Z\times G)\cap S$, and since $C$ is concentrated on $S$,
\[
 C(W)=C(W\cap S)=C((Z\times G)\cap S)=C(Z\times G)=\widehat\mu(Z)=\widehat\mu\bigl((\mathrm{id},\mathfrak s)^{-1}(W)\bigr).
\]
Finally $\supp\widehat\mu=D$. The set $(T\setminus D)\times G$ does not meet $S$, so $\widehat\mu(T\setminus D)=C((T\setminus D)\times G)=0$; as $D$ is closed, $\supp\widehat\mu\subseteq D$. If $x\in D$ and $W$ is an open neighborhood of $x$, then $W\times G$ is an open neighborhood of $(x,\mathfrak s(x))\in S$, so $\widehat\mu(W)=C(W\times G)>0$ and $x\in\supp\widehat\mu$.

Conversely, if $C=(\mathrm{id},\mathfrak s)_\#\widehat\mu$ with $\mathfrak s$ distance preserving on a closed set $D$ carrying $\widehat\mu$, then $C\otimes C$ is concentrated on pairs $((x,\mathfrak s(x)),(z,\mathfrak s(z)))$ with $x,z\in D$, where $\Delta_{\mathrm{SP}}=0$ and the loss vanishes; so the energy is zero.

For the last assertion, a zero-energy plan provides $D$, $\mathfrak s$ and its actual marginal $\widehat\mu$: indeed $\widehat\mu\le\mu$ by admissibility, $\mathfrak s_\#\widehat\mu$ is the target marginal of $C=(\mathrm{id},\mathfrak s)_\#\widehat\mu$ and hence at most $\nu$, and $\widehat\mu(T)=M(C)=m$. Conversely, given $D$, $\mathfrak s$ and $\widehat\mu$, the plan $(\mathrm{id},\mathfrak s)_\#\widehat\mu$ has marginals $\widehat\mu\le\mu$ and $\mathfrak s_\#\widehat\mu\le\nu$ and mass $m$, so it belongs to $\Cm(\mu,\nu)$, and its energy vanishes by the previous paragraph.
\end{proof}

For atomic measures $\mu=\sum_ip_i\dm{i}$ and $\nu=\sum_jr_j\dm{j}$, a measure $\widehat\mu\le\mu$ concentrated on $I'$ with $\mathfrak s_\#\widehat\mu\le\nu$ gives the point $i$ a mass at most $\min\{p_i,r_{\mathfrak s(i)}\}$, so the largest possible mass is $\capm(\mathfrak s)$, and Part~(3) contains Part~(2).

\begin{corollary}[Full-coverage isometry criterion]
\label{cor:full-coverage-isometry}
Let $p,r$ be probability vectors with all entries positive, put $\eta_{\rm all}=\min(\{p_i\}_{i\in I}\cup\{r_j\}_{j\in J})$ as in Theorem~\ref{thm:p5-generic-sp}, and let $1-\eta_{\rm all}<m\le1$. Then every zero-energy plan $C\in\Cm(p,r)$ is supported on the graph of an isometry $\mathfrak s:I\to J$ of the full sample sets. Consequently, a zero-energy plan of mass $m$ exists if and only if some isometry $\mathfrak s:I\to J$ has $\sum_{i\in I}\min\{p_i,r_{\mathfrak s(i)}\}\ge m$.
\end{corollary}

\begin{proof}
For a row $i$ of $C\in\Cm(p,r)$, the mass missing from that row is at most the total missing mass:
\[
 p_i-\sum_jC_{ij}\le\sum_{i''\in I}\Bigl(p_{i''}-\sum_jC_{i''j}\Bigr)=1-m,
\]
because every term of the sum is nonnegative and $\sum_{i''}p_{i''}=1$. Hence $\sum_jC_{ij}\ge p_i-(1-m)\ge\eta_{\rm all}-(1-m)>0$. The same computation gives $\sum_iC_{ij}>0$ for every column $j$. If $E^{\mathrm{SP}}_q(C)=0$, Theorem~\ref{thm:partial-isometry-fibre}(1) shows that $\supp C$ is the graph of a partial isometry $\mathfrak s:I'\to J'$; every row and every column meets the support, so $I'=I$ and $J'=J$. The capacity inequality is that of Part~(1). Conversely, an isometry of capacity at least $m$ yields a zero-energy plan by Part~(2).
\end{proof}

\begin{remark}[Fused costs]
\label{rem:p5-fused-zero-set}
Let $0<\alpha<1$ and let $A\ge0$ be a feature cost. The fused energy $E^{\alpha,\mathrm{SP}}_{q,A}(C)=(1-\alpha)M(C)\sum_{i,j}A_{ij}C_{ij}+\alpha E^{\mathrm{SP}}_q(C)$ is a sum of two nonnegative terms, so it vanishes exactly when both do. By Theorem~\ref{thm:partial-isometry-fibre}, a zero fused plan is a plan supported on the graph of a partial isometry $\mathfrak s$ with $A_{i\mathfrak s(i)}=0$ for $i\in I'$, and such a plan of mass $m$ exists if and only if a partial isometry with this property has capacity at least $m$. For the coordinate cost $A_{ij}=\|\xi_T(i)-\xi_G(j)\|^2$ these are the partial isometries that preserve the coordinates.
\end{remark}

\subsection{Rootings of multifurcating metric trees}
\label{subsec:p5-rootings}

The SP kernel of a compact-core merge tree depends only on its core as a metric space. Rooting one core at different points gives merge trees with equal SP kernels; the theorem below decides when they are the same merge tree.

Let $X$ be a compact real tree and $H\in\mathbb R$. For $\omega\in X$, let $T(X,\omega)$ be the compact-core merge tree of Section~\ref{subsec:p5-borel} with core $X$, root $\omega$ and root height $H$, so that
\[
 h_\omega(x)=H-d_X(\omega,x)\qquad(x\in X),
\]
and its height range is $[H-\operatorname{ecc}_X(\omega),H]$, where $\operatorname{ecc}_X(\omega)=\max_{x\in X}d_X(\omega,x)$. An \emph{isomorphism} of merge trees is a bijection that preserves heights and preserves the ancestor order in both directions. Let $\operatorname{Isom}(X)$ be the group of isometries of $X$. When $X$ is a finite tree, let $V(X)$ be its set of points of degree different from two, and let $\operatorname{Aut}(V(X))$ be the group of bijections of $V(X)$ that preserve $d_X$. Fix $L<H$. A root $\omega$ is \emph{admissible} for the range $[L,H]$ if $\operatorname{ecc}_X(\omega)=H-L$, and $\mathcal R_{L,H}(X)$ denotes the set of these roots. Degree conditions, such as $\deg\omega\le2$ for the merge trees of interval functions, define subsets of $\mathcal R_{L,H}(X)$ that are invariant under $\operatorname{Isom}(X)$, because isometries preserve degrees; the theorem applies to each such subset.

\begin{theorem}[Root-orbit classification for multifurcating merge trees]
\label{thm:multifurcating-root-orbits}
Let $X$ be a compact real tree and $\omega,\omega'\in X$.
\begin{enumerate}
\item $T(X,\omega)$ and $T(X,\omega')$ are isomorphic if and only if $\omega'=g(\omega)$ for some $g\in\operatorname{Isom}(X)$. In that case $\operatorname{ecc}_X(\omega)=\operatorname{ecc}_X(\omega')$, and the restriction of the isomorphism to the core is such a $g$.
\item The isomorphism classes of the trees $T(X,\omega)$, $\omega\in\mathcal R_{L,H}(X)$, are in bijection with $\mathcal R_{L,H}(X)/\operatorname{Isom}(X)$.
\item If $X$ is a finite tree, restriction to $V(X)$ is a group isomorphism $\operatorname{Isom}(X)\to\operatorname{Aut}(V(X))$. Hence for roots in $V(X)$ the classes in~(2) are the orbits of $\operatorname{Aut}(V(X))$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Order in $T(X,\omega)$.} For $x\in X$, the rootward path of $x$ is the arc $[x,\omega]$ followed by the ray, so a point $z\in X$ is an ancestor of $x$ exactly when $z\in[x,\omega]$, and every point of the ray is an ancestor of every point of $X$. The core is $X=\{h_\omega\le H\}$, and $\omega$ is its only point of height $H$, since $h_\omega(x)=H$ forces $d_X(\omega,x)=0$.

\emph{Part~(1), orbits give isomorphisms.} Let $g\in\operatorname{Isom}(X)$ with $g(\omega)=\omega'$. Define $\Psi:T(X,\omega)\to T(X,\omega')$ by $\Psi=g$ on $X$ and by sending the point of height $t\ge H$ of the first ray to the point of height $t$ of the second. For $x\in X$,
\[
 h_{\omega'}(g(x))=H-d_X(\omega',g(x))=H-d_X(g(\omega),g(x))=H-d_X(\omega,x)=h_\omega(x),
\]
so $\Psi$ preserves heights. The image under $g$ of the arc $[x,\omega]$ is an arc from $g(x)$ to $\omega'$, isometric to an interval; in a real tree such an arc is unique, so $g([x,\omega])=[g(x),\omega']$. Therefore $z\in[x,\omega]$ if and only if $g(z)\in[g(x),\omega']$, and $\Psi$ preserves the ancestor order among core points in both directions; core points are below all ray points in both trees, and $\Psi$ preserves the order of ray points because it preserves their heights. The map built in the same way from $g^{-1}$ is the inverse of $\Psi$. Thus $\Psi$ is an isomorphism.

\emph{Part~(1), isomorphisms give orbits.} Let $\Psi$ be an isomorphism. It preserves heights, so it maps the core $\{h_\omega\le H\}$ onto the core $\{h_{\omega'}\le H\}$, both equal to $X$, and the only core point of height $H$ to the only one, so $\Psi(\omega)=\omega'$. Because $\Psi$ and $\Psi^{-1}$ preserve the ancestor order, $\Psi$ maps the common ancestors of $x,z$ onto those of $\Psi(x),\Psi(z)$, and preserving heights it maps the lowest one to the lowest one: $\Psi(x\vee z)=\Psi(x)\vee\Psi(z)$. The path-metric formula of Section~\ref{subsec:p5-trees}, valid for compact cores, gives for $x,z\in X$
\begin{align*}
 d_X(\Psi(x),\Psi(z))&=2h_{\omega'}(\Psi(x)\vee\Psi(z))-h_{\omega'}(\Psi(x))-h_{\omega'}(\Psi(z))\\
 &=2h_\omega(x\vee z)-h_\omega(x)-h_\omega(z)=d_X(x,z).
\end{align*}
So $g=\Psi|_X$ is a distance-preserving bijection of $X$, that is, an element of $\operatorname{Isom}(X)$, with $g(\omega)=\omega'$. An isometry $g$ is a bijection with $d_X(g(\omega),g(x))=d_X(\omega,x)$, so it preserves eccentricity: $\operatorname{ecc}_X(g(\omega))=\operatorname{ecc}_X(\omega)$.

\emph{Part~(2).} By the eccentricity statement, $\operatorname{Isom}(X)$ maps $\mathcal R_{L,H}(X)$ to itself. The map $\omega\mapsto[T(X,\omega)]$ is constant on orbits and, by Part~(1), takes different values on different orbits.

\emph{Part~(3).} The degree of a point is the number of connected components of $B\setminus\{x\}$ for small open balls $B$ around $x$; an isometry maps balls to balls of the same radius, so it preserves degrees and maps $V(X)$ to itself. Restriction is therefore a homomorphism $\operatorname{Isom}(X)\to\operatorname{Aut}(V(X))$. If $X$ is a single point both groups are trivial; assume otherwise. Call $u\ne v$ in $V(X)$ adjacent when the open arc $(u,v)$ contains no point of $V(X)$. The arcs $[u,v]$ between adjacent points cover $X$, and two of them meet at most at a common endpoint. In a real tree a point $w$ lies on $[u,v]$ if and only if
\begin{equation}
 d_X(u,w)+d_X(w,v)=d_X(u,v).
 \label{eq:p5-betweenness}
\end{equation}

\emph{Injectivity.} If $g$ fixes $V(X)$ pointwise, it maps each arc $[u,v]$ between adjacent points isometrically onto $[g(u),g(v)]=[u,v]$ with $u$ fixed, so it fixes the arc pointwise; the arcs cover $X$, so $g$ is the identity.

\emph{Surjectivity.} Let $\gamma\in\operatorname{Aut}(V(X))$. By~\eqref{eq:p5-betweenness}, $w\in[u,v]$ if and only if $\gamma(w)\in[\gamma(u),\gamma(v)]$ for $u,v,w\in V(X)$, so $\gamma$ maps adjacent pairs to adjacent pairs, and $\gamma^{-1}$ does as well. On each arc $[u,v]$ between adjacent points let $g$ be the isometry onto $[\gamma(u),\gamma(v)]$ with $g(u)=\gamma(u)$; it exists because both arcs have length $d_X(u,v)=d_X(\gamma(u),\gamma(v))$. At a common endpoint the definitions agree with $\gamma$, so $g:X\to X$ is well defined, and it is a bijection because $\gamma$ permutes the arcs. To see that $g$ preserves distances, let $x\in[u,v]$ and $z\in[u',v']$ lie on arcs between adjacent points. If the arcs coincide, $d_X(x,z)$ is the difference of the distances from $u$, which $g$ preserves. Otherwise the arc from $x$ to $z$ leaves $[u,v]$ through an endpoint $a$ and enters $[u',v']$ through an endpoint $b$, so
\[
 d_X(x,z)=\min_{a\in\{u,v\},\,b\in\{u',v'\}}\bigl(d_X(x,a)+d_X(a,b)+d_X(b,z)\bigr),
\]
the minimum being attained at those endpoints and every other choice giving at least $d_X(x,z)$ by the triangle inequality. The three distances in each term are preserved by $g$, and the arcs of $g(x)$ and $g(z)$ are again distinct arcs between adjacent points, with endpoints the images of $u,v,u',v'$. So $d_X(g(x),g(z))=d_X(x,z)$, and $g$ restricts to $\gamma$. For $\omega,\omega'\in V(X)$, the existence of $g\in\operatorname{Isom}(X)$ with $g(\omega)=\omega'$ is therefore the existence of $\gamma\in\operatorname{Aut}(V(X))$ with $\gamma(\omega)=\omega'$.
\end{proof}

\begin{corollary}[Pure-SP blindness to root choice]
\label{cor:pure-sp-root-blind-all-masses}
Let $X$ be a finite metric tree and let $\omega,\omega'\in X$ have the same eccentricity. Let $I\subseteq X$ be a finite set containing $V(X)\cup\{\omega,\omega'\}$, and sample both $T(X,\omega)$ and $T(X,\omega')$ at $I$ with the same probability vector $p$, all of whose entries are positive. Then for every $m\in(0,1]$ and every loss, the plan $C=m\operatorname{diag}(p)$ belongs to $\Cm(p,p)$ and has zero SP energy; in particular $\pFGW^{\mathrm{SP}}_{1,m,q}=0$ for all $q>0$. If $\omega'\notin\operatorname{Isom}(X)\cdot\omega$, then
\[
 d_I\bigl(T(X,\omega),T(X,\omega')\bigr)>0 .
\]
\end{corollary}

\begin{proof}
Both SP kernels on $I$ equal $d_X$ restricted to $I$, so the identity of $I$ is a partial isometry; its capacity is $\sum_ip_i=1\ge m$. The plan $C=m\operatorname{diag}(p)$ is the plan of Theorem~\ref{thm:partial-isometry-fibre}(2) for this isometry, with row and column sums $mp_i\le p_i$ and mass $m$, and its SP energy is zero. Both trees contain every point of $I$, and $I$ contains all their leaves, so they are sampled as in Section~\ref{subsec:p5-kernels}.

Suppose $d_I(T(X,\omega),T(X,\omega'))=0$. For finite merge trees the infimum defining $d_I$ is attained (Section~\ref{subsec:p5-trees}), so there is a $0$-interleaving $(F,B)$. Its identities $BF=\mathrm{id}$ and $FB=\mathrm{id}$ make $F$ a bijection with inverse $B$; both maps preserve ancestors and $F$ preserves heights. Thus $F$ is an isomorphism, and Theorem~\ref{thm:multifurcating-root-orbits}(1) gives $\omega'\in\operatorname{Isom}(X)\cdot\omega$. Hence the distance is positive when the roots lie in different orbits.
\end{proof}

\begin{remark}[What the partial-mass classification does and does not say]
Theorem~\ref{thm:partial-isometry-fibre} describes the zero set of every partial problem: the retained samples form a metric subspace and the support is the graph of an isometry of that subspace. Such a partial isometry need not extend to an isometry of the cores; in the path $a$--$b$--$c$ with unit edges, the transposition of $a$ and $b$ preserves the distance of the two points, while the only nontrivial isometry of the path exchanges $a$ and $c$. The quotient $\mathcal R_{L,H}(X)/\operatorname{Isom}(X)$ classifies complete rootings of one fixed core and does not replace the partial-isometry classification when $m\le1-\eta_{\rm all}$.
\end{remark}

\subsection{Exhaustive enumeration on small trees}
\label{subsec:gpu-root-orbits}

The orbit classification and the difference between partial and global isometries can be observed on all small trees. For $n=3,4,5,6$, every labelled tree on the vertex set $\{0,\dots,n-1\}$ was generated once from its Pr\"ufer sequence, with unit edge lengths and with the lengths $\ell(\{u,v\})=1+((u+v)\bmod3)$. A vertex is a \emph{candidate root} when every other vertex has degree one or at least three. Two classes were considered: candidates of degree at most two, which contain the roots of the merge trees of interval functions, and all candidates. A tree without vertices of degree two has $V(X)$ equal to its vertex set, so by Theorem~\ref{thm:multifurcating-root-orbits}(3) the orbits of candidate roots under the distance-preserving permutations of the vertices are their $\operatorname{Isom}(X)$-orbits; a tree with one vertex of degree two has that vertex as its only candidate. Candidates were grouped by eccentricity, which fixes the height range, and each group was divided into orbits.

\begin{table}[!htbp]
\centering
\small
\caption{Candidate roots of labelled trees with $n$ vertices. \emph{Pairs}: pairs of candidates with equal eccentricity. \emph{Split}: eccentricity classes containing more than one orbit.}
\label{tab:gpu-root-orbits}
\begin{tabular}{@{}c l l r r r r r@{}}
\toprule
$n$&root degree&lengths&trees&roots&pairs&orbits&split\\
\midrule
3&$\le2$&unit&3&3&0&3&0\\
3&$\le2$&weighted&3&3&0&3&0\\
3&any&unit&3&3&0&3&0\\
3&any&weighted&3&3&0&3&0\\
4&$\le2$&unit&4&12&12&4&0\\
4&$\le2$&weighted&4&12&4&10&2\\
4&any&unit&4&16&12&8&0\\
4&any&weighted&4&16&4&14&2\\
5&$\le2$&unit&65&80&30&65&0\\
5&$\le2$&weighted&65&80&14&74&4\\
5&any&unit&65&85&30&70&0\\
5&any&weighted&65&85&14&79&4\\
6&$\le2$&unit&216&510&600&216&0\\
6&$\le2$&weighted&216&510&228&390&64\\
6&any&unit&216&696&690&312&0\\
6&any&weighted&216&696&296&540&96\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:gpu-root-orbits} counts labelled trees, not isomorphism types. With unit lengths, candidate roots of equal eccentricity always lie in one orbit for $n\le6$. With the weighted lengths, which depend on the labels and serve as a deterministic asymmetric family rather than a random model, many equal-range candidates lie in different orbits and therefore give non-isomorphic merge trees with equal SP kernels, as in Corollary~\ref{cor:pure-sp-root-blind-all-masses}; for $n=6$ the $64$ and $96$ split classes lie in $56$ trees in both root classes.

For partial isometries, every injective map $\mathfrak s$ from a $k$-subset of the vertices onto a $k$-subset was tested for $d_X(\mathfrak s(i),\mathfrak s(i'))=d_X(i,i')$, on every tree having at least one candidate root, and every partial isometry was tested for being the restriction of a distance-preserving permutation of all vertices. Table~\ref{tab:gpu-partial-isometries} gives the counts for $k=n-1$. For $n=6$ the numbers of nonextendible partial isometries for $k=1,2,3,4,5$ are $4380$, $21510$, $24960$, $13320$, $2160$ with unit lengths and $6024$, $12532$, $4360$, $1528$, $176$ with the weighted lengths; for $k=n$ every partial isometry is a global one. Extending to some isometry of the core is weaker than extending to a root-preserving isomorphism for a prescribed pair of roots.

\begin{table}[!htbp]
\centering
\small
\caption{Partial isometries between $(n-1)$-point vertex subsets, summed over the trees with a candidate root.}
\label{tab:gpu-partial-isometries}
\begin{tabular}{@{}c l r r r@{}}
\toprule
$n$&lengths&partial isometries&extendible&nonextendible\\
\midrule
3&unit&30&18&12\\
3&weighted&18&9&9\\
4&unit&96&96&0\\
4&weighted&24&24&0\\
5&unit&1680&1200&480\\
5&weighted&520&420&100\\
6&unit&15120&12960&2160\\
6&weighted&2480&2304&176\\
\bottomrule
\end{tabular}
\end{table}

All counts were obtained by exhaustive enumeration in exact integer arithmetic; the counts of Table~\ref{tab:gpu-root-orbits} were also obtained independently on an NVIDIA GeForce RTX~3050 graphics processor with CuPy~14.2.0. The programs are part of the archive described in Section~\ref{sec:p5-code}. These counts concern the enumerated trees only; the statements of this section are proved above.

\subsection{Quantitative stability of approximate partial isometries}
\label{subsec:p5-heavy-support}

A plan of small positive SP energy is close to a plan of zero energy in the following sense: its large entries already form a partial isometry up to a controlled distortion.

Keep the finite samples $I,J$, the capacities $p,r$, and a plan $C\in\Cm(p,r)$ of mass $m$. The separations of the samples are
\[
 \sigma_I=\min_{i\ne i'}d_T(i,i'),\qquad
 \sigma_J=\min_{j\ne j'}d_G(j,j'),\qquad
 \sigma_{\min}=\min\{\sigma_I,\sigma_J\},
\]
with the convention that the separation of a one-point set is $+\infty$. For $\theta_{\rm cut}>0$, the \emph{heavy support} of $C$ is
\[
 \mathcal S_{\theta_{\rm cut}}(C)=\{(i,j)\in I\times J:\ C_{ij}\ge\theta_{\rm cut}\}.
\]
For a partial injection $\mathfrak s:I'\to J'$ define its metric distortion and, given coordinate features $\xi_T:I\to\mathbb E$ and $\xi_G:J\to\mathbb E$ as in Section~\ref{subsec:p5-kernels}, its feature defect:
\[
 \operatorname{dis}_{\mathrm{SP}}(\mathfrak s)=\max_{i,i'\in I'}\bigl|d_T(i,i')-d_G(\mathfrak s(i),\mathfrak s(i'))\bigr|,
 \qquad
 \operatorname{dis}_\xi(\mathfrak s)=\max_{i\in I'}\|\xi_T(i)-\xi_G(\mathfrak s(i))\|,
\]
both equal to zero when $I'=\emptyset$.

\begin{theorem}[Heavy-support stability]
\label{thm:heavy-support-stability}
Let $q>0$, let $C\in\Cm(p,r)$ have mass $m$, and let $\theta_{\rm cut}>0$ satisfy $|I||J|\theta_{\rm cut}<m$. If
\[
 E^{\mathrm{SP}}_q(C)<2\theta_{\rm cut}^2\sigma_{\min}^q,
\]
then $\mathcal S_{\theta_{\rm cut}}(C)$ is the graph of a partial injection $\mathfrak s_{\theta_{\rm cut}}:I_{\theta_{\rm cut}}\to J_{\theta_{\rm cut}}$ with $I_{\theta_{\rm cut}}\ne\emptyset$,
\[
 \sum_{(i,j)\in\mathcal S_{\theta_{\rm cut}}(C)}C_{ij}\ge m-|I||J|\theta_{\rm cut},
 \qquad
 \capm(\mathfrak s_{\theta_{\rm cut}})\ge m-|I||J|\theta_{\rm cut},
\]
and
\[
 \operatorname{dis}_{\mathrm{SP}}(\mathfrak s_{\theta_{\rm cut}})\le\left(\frac{E^{\mathrm{SP}}_q(C)}{2\theta_{\rm cut}^2}\right)^{1/q}.
\]
\end{theorem}

\begin{proof}
\emph{Mass.} The matrix has $|I||J|$ entries, and every entry outside $\mathcal S_{\theta_{\rm cut}}(C)$ is smaller than $\theta_{\rm cut}$. So these entries carry less than $|I||J|\theta_{\rm cut}$, or nothing if there are none, and the heavy entries carry at least $m-|I||J|\theta_{\rm cut}>0$. In particular the heavy support is not empty.

\emph{Pairs of heavy entries.} Let $(i,j)\ne(i',j')$ be two heavy entries. The ordered pairs $((i,j),(i',j'))$ and $((i',j'),(i,j))$ give two different summands of $E^{\mathrm{SP}}_q(C)$, each equal to $|d_T(i,i')-d_G(j,j')|^qC_{ij}C_{i'j'}\ge\theta_{\rm cut}^2|d_T(i,i')-d_G(j,j')|^q$, and all other summands are nonnegative. Hence
\begin{equation}
 E^{\mathrm{SP}}_q(C)\ge2\theta_{\rm cut}^2\,\bigl|d_T(i,i')-d_G(j,j')\bigr|^q
 \qquad\bigl((i,j)\ne(i',j')\ \text{in}\ \mathcal S_{\theta_{\rm cut}}(C)\bigr).
 \label{eq:p5-heavy-pair}
\end{equation}

\emph{Injectivity.} If two heavy entries $(i,j)$ and $(i,j')$ with $j\ne j'$ shared a row, \eqref{eq:p5-heavy-pair} would give $E^{\mathrm{SP}}_q(C)\ge2\theta_{\rm cut}^2d_G(j,j')^q\ge2\theta_{\rm cut}^2\sigma_J^q\ge2\theta_{\rm cut}^2\sigma_{\min}^q$, contrary to the hypothesis. Two heavy entries in one column are excluded in the same way with $\sigma_I$. So each row and each column contains at most one heavy entry, and $\mathcal S_{\theta_{\rm cut}}(C)$ is the graph of a bijection $\mathfrak s_{\theta_{\rm cut}}$ between the sets $I_{\theta_{\rm cut}}$ and $J_{\theta_{\rm cut}}$ of rows and columns that it meets.

\emph{Capacity.} For $i\in I_{\theta_{\rm cut}}$ the entry $C_{i\mathfrak s_{\theta_{\rm cut}}(i)}$ is at most its row sum, hence at most $p_i$, and at most its column sum, hence at most $r_{\mathfrak s_{\theta_{\rm cut}}(i)}$. Summing over $i$, $\capm(\mathfrak s_{\theta_{\rm cut}})$ is at least the heavy mass, hence at least $m-|I||J|\theta_{\rm cut}$.

\emph{Distortion.} If $I_{\theta_{\rm cut}}$ has one point the distortion is zero. Otherwise let $i\ne i'$ attain the maximum defining $\operatorname{dis}_{\mathrm{SP}}(\mathfrak s_{\theta_{\rm cut}})$; the maximum over the diagonal $i=i'$ is zero. Applying~\eqref{eq:p5-heavy-pair} to $(i,\mathfrak s_{\theta_{\rm cut}}(i))$ and $(i',\mathfrak s_{\theta_{\rm cut}}(i'))$, dividing by $2\theta_{\rm cut}^2$ and taking $q$th roots gives the estimate.
\end{proof}

\begin{corollary}[Feature-fused heavy-support stability]
\label{cor:fused-heavy-support}
Let $q$, $C$, $\theta_{\rm cut}$ be as in Theorem~\ref{thm:heavy-support-stability}, let $0<\alpha<1$, and let $A_{ij}=\|\xi_T(i)-\xi_G(j)\|^2$. If $E^{\alpha,\mathrm{SP}}_{q,A}(C)<2\alpha\theta_{\rm cut}^2\sigma_{\min}^q$, then the conclusions of Theorem~\ref{thm:heavy-support-stability} hold, and
\[
 \operatorname{dis}_{\mathrm{SP}}(\mathfrak s_{\theta_{\rm cut}})\le\left(\frac{E^{\alpha,\mathrm{SP}}_{q,A}(C)}{2\alpha\theta_{\rm cut}^2}\right)^{1/q},
 \qquad
 \operatorname{dis}_\xi(\mathfrak s_{\theta_{\rm cut}})\le\left(\frac{E^{\alpha,\mathrm{SP}}_{q,A}(C)}{(1-\alpha)m\theta_{\rm cut}}\right)^{1/2}.
\]
\end{corollary}

\begin{proof}
Both terms of $E^{\alpha,\mathrm{SP}}_{q,A}(C)=(1-\alpha)m\sum_{i,j}A_{ij}C_{ij}+\alpha E^{\mathrm{SP}}_q(C)$ are nonnegative, so $\alpha E^{\mathrm{SP}}_q(C)\le E^{\alpha,\mathrm{SP}}_{q,A}(C)<2\alpha\theta_{\rm cut}^2\sigma_{\min}^q$. Dividing by $\alpha$, the hypothesis of Theorem~\ref{thm:heavy-support-stability} holds, and its distortion estimate together with $E^{\mathrm{SP}}_q(C)\le E^{\alpha,\mathrm{SP}}_{q,A}(C)/\alpha$ gives the first inequality. For a heavy entry $(i,\mathfrak s_{\theta_{\rm cut}}(i))$, nonnegativity of all terms gives
\[
 (1-\alpha)m\,\|\xi_T(i)-\xi_G(\mathfrak s_{\theta_{\rm cut}}(i))\|^2\,C_{i\mathfrak s_{\theta_{\rm cut}}(i)}\le E^{\alpha,\mathrm{SP}}_{q,A}(C),
\]
and $C_{i\mathfrak s_{\theta_{\rm cut}}(i)}\ge\theta_{\rm cut}$. Dividing by $(1-\alpha)m\theta_{\rm cut}$, taking the maximum over $i\in I_{\theta_{\rm cut}}$ and square roots gives the second inequality.
\end{proof}

\subsection{Root-defect gaps}
\label{subsec:root-defect-gaps}

The SP energy cannot see roots, so a lower bound for it between non-isomorphic merge trees must come from the partial isometries that are not restrictions of isomorphisms. The gaps below measure how far these maps are from being isometric or feature preserving. Distortions are lengths and feature defects have the units of the feature space; they are therefore kept apart, or combined only after conversion into energies.

Let $T,G$ be finite merge trees sampled at finite sets $I,J$ of points with capacities $p,r$. For $\bar m>0$, let $\mathfrak P^{\rm bad}_{\bar m}(T,G)$ be the set of partial injections $\mathfrak s:I'\to J'$ with $I'\subseteq I$, $J'\subseteq J$ and $\capm(\mathfrak s)\ge\bar m$ for which there is no isomorphism $\Psi:T\to G$ with $\Psi(i)=\mathfrak s(i)$ for all $i\in I'$. It is a finite set. Define
\[
 \mathfrak g^{\mathrm{SP}}_{\bar m}(T,G)=\min_{\mathfrak s\in\mathfrak P^{\rm bad}_{\bar m}(T,G)}\operatorname{dis}_{\mathrm{SP}}(\mathfrak s),
 \qquad
 \mathfrak g^{\xi}_{\bar m}(T,G)=\min_{\mathfrak s\in\mathfrak P^{\rm bad}_{\bar m}(T,G)}\operatorname{dis}_\xi(\mathfrak s),
\]
and, for $0<\alpha<1$, $q>0$, $\theta_{\rm cut}>0$ and a mass $m$,
\[
 \mathfrak g^{\alpha}_{\bar m}(T,G)=\min_{\mathfrak s\in\mathfrak P^{\rm bad}_{\bar m}(T,G)}\Bigl(2\alpha\theta_{\rm cut}^2\operatorname{dis}_{\mathrm{SP}}(\mathfrak s)^q+(1-\alpha)m\theta_{\rm cut}\operatorname{dis}_\xi(\mathfrak s)^2\Bigr),
\]
where the dependence on $q,\theta_{\rm cut},m$ is not displayed; a minimum over the empty set is $+\infty$. The first gap is a length, the second has the units of the features, and the third is an energy.

\begin{theorem}[Quantitative root-defect certificates]
\label{thm:root-defect-certificate}
Let $T,G$ be finite merge trees sampled at finite sets $I,J$ with capacities $p,r$, let $q>0$, let $C\in\Cm(p,r)$ have mass $m$, and let $\theta_{\rm cut}>0$ satisfy $|I||J|\theta_{\rm cut}<m$. Put $m_{\rm ret}=m-|I||J|\theta_{\rm cut}$.
\begin{enumerate}
\item If
\[
 E^{\mathrm{SP}}_q(C)<2\theta_{\rm cut}^2\min\bigl\{\sigma_{\min},\mathfrak g^{\mathrm{SP}}_{m_{\rm ret}}(T,G)\bigr\}^q,
\]
then $\mathcal S_{\theta_{\rm cut}}(C)$ is the graph of a partial injection of capacity at least $m_{\rm ret}$ that is the restriction of an isomorphism $T\to G$.
\item Let $0<\alpha<1$ and $A_{ij}=\|\xi_T(i)-\xi_G(j)\|^2$. If
\[
 E^{\alpha,\mathrm{SP}}_{q,A}(C)<\min\bigl\{2\alpha\theta_{\rm cut}^2\sigma_{\min}^q,\ \mathfrak g^{\alpha}_{m_{\rm ret}}(T,G)\bigr\},
\]
the same conclusion holds.
\item If $T$ and $G$ are not isomorphic, then
\begin{align*}
 E^{\mathrm{SP}}_q(C)&\ge2\theta_{\rm cut}^2\min\bigl\{\sigma_{\min},\mathfrak g^{\mathrm{SP}}_{m_{\rm ret}}(T,G)\bigr\}^q,\\
 E^{\alpha,\mathrm{SP}}_{q,A}(C)&\ge\min\bigl\{2\alpha\theta_{\rm cut}^2\sigma_{\min}^q,\ \mathfrak g^{\alpha}_{m_{\rm ret}}(T,G)\bigr\}\\
 &\ge\max\Bigl\{2\alpha\theta_{\rm cut}^2\min\bigl\{\sigma_{\min},\mathfrak g^{\mathrm{SP}}_{m_{\rm ret}}(T,G)\bigr\}^q,\\
 &\qquad\qquad\ \min\bigl\{2\alpha\theta_{\rm cut}^2\sigma_{\min}^q,\ (1-\alpha)m\theta_{\rm cut}\,\mathfrak g^{\xi}_{m_{\rm ret}}(T,G)^2\bigr\}\Bigr\}.
\end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~(1).} The hypothesis gives $E^{\mathrm{SP}}_q(C)<2\theta_{\rm cut}^2\sigma_{\min}^q$, so Theorem~\ref{thm:heavy-support-stability} applies: $\mathcal S_{\theta_{\rm cut}}(C)$ is the graph of a partial injection $\mathfrak s_{\theta_{\rm cut}}$ with $\capm(\mathfrak s_{\theta_{\rm cut}})\ge m_{\rm ret}$ and
\[
 \operatorname{dis}_{\mathrm{SP}}(\mathfrak s_{\theta_{\rm cut}})\le\left(\frac{E^{\mathrm{SP}}_q(C)}{2\theta_{\rm cut}^2}\right)^{1/q}<\mathfrak g^{\mathrm{SP}}_{m_{\rm ret}}(T,G).
\]
If $\mathfrak s_{\theta_{\rm cut}}$ belonged to $\mathfrak P^{\rm bad}_{m_{\rm ret}}(T,G)$, the definition of the gap as a minimum over this set would give $\operatorname{dis}_{\mathrm{SP}}(\mathfrak s_{\theta_{\rm cut}})\ge\mathfrak g^{\mathrm{SP}}_{m_{\rm ret}}(T,G)$. So it does not belong to it; since its capacity is at least $m_{\rm ret}$, it is the restriction of an isomorphism.

\emph{Part~(2).} Since $\alpha E^{\mathrm{SP}}_q(C)\le E^{\alpha,\mathrm{SP}}_{q,A}(C)<2\alpha\theta_{\rm cut}^2\sigma_{\min}^q$, Theorem~\ref{thm:heavy-support-stability} applies again and gives $\mathfrak s_{\theta_{\rm cut}}$ with capacity at least $m_{\rm ret}$. Let $i\ne i'$ attain $\operatorname{dis}_{\mathrm{SP}}(\mathfrak s_{\theta_{\rm cut}})$, if $I_{\theta_{\rm cut}}$ has two points; by~\eqref{eq:p5-heavy-pair}, $E^{\mathrm{SP}}_q(C)\ge2\theta_{\rm cut}^2\operatorname{dis}_{\mathrm{SP}}(\mathfrak s_{\theta_{\rm cut}})^q$, which also holds when the distortion is zero. Let $i_*$ attain $\operatorname{dis}_\xi(\mathfrak s_{\theta_{\rm cut}})$; then
\[
 \sum_{i,j}A_{ij}C_{ij}\ge A_{i_*\mathfrak s_{\theta_{\rm cut}}(i_*)}C_{i_*\mathfrak s_{\theta_{\rm cut}}(i_*)}\ge\theta_{\rm cut}\operatorname{dis}_\xi(\mathfrak s_{\theta_{\rm cut}})^2 .
\]
The two lower bounds concern the two separate terms of the fused energy, so
\[
 E^{\alpha,\mathrm{SP}}_{q,A}(C)\ge2\alpha\theta_{\rm cut}^2\operatorname{dis}_{\mathrm{SP}}(\mathfrak s_{\theta_{\rm cut}})^q+(1-\alpha)m\theta_{\rm cut}\operatorname{dis}_\xi(\mathfrak s_{\theta_{\rm cut}})^2.
\]
If $\mathfrak s_{\theta_{\rm cut}}$ belonged to $\mathfrak P^{\rm bad}_{m_{\rm ret}}(T,G)$, the right side would be at least $\mathfrak g^{\alpha}_{m_{\rm ret}}(T,G)$, contrary to the hypothesis. As in Part~(1), $\mathfrak s_{\theta_{\rm cut}}$ is the restriction of an isomorphism.

\emph{Part~(3).} If $T$ and $G$ are not isomorphic, no partial injection is the restriction of an isomorphism, so the hypotheses of Parts~(1) and~(2) cannot hold, which gives the first two inequalities. For the last one, let $\mathfrak s\in\mathfrak P^{\rm bad}_{m_{\rm ret}}(T,G)$. Both terms of $2\alpha\theta_{\rm cut}^2\operatorname{dis}_{\mathrm{SP}}(\mathfrak s)^q+(1-\alpha)m\theta_{\rm cut}\operatorname{dis}_\xi(\mathfrak s)^2$ are nonnegative, and the gaps are minima over the same set, so this quantity is at least $2\alpha\theta_{\rm cut}^2\mathfrak g^{\mathrm{SP}}_{m_{\rm ret}}(T,G)^q$ and at least $(1-\alpha)m\theta_{\rm cut}\mathfrak g^{\xi}_{m_{\rm ret}}(T,G)^2$. Taking the minimum over $\mathfrak s$,
\[
 \mathfrak g^{\alpha}_{m_{\rm ret}}(T,G)\ge\max\bigl\{2\alpha\theta_{\rm cut}^2\mathfrak g^{\mathrm{SP}}_{m_{\rm ret}}(T,G)^q,\ (1-\alpha)m\theta_{\rm cut}\mathfrak g^{\xi}_{m_{\rm ret}}(T,G)^2\bigr\}.
\]
Therefore, writing $\mathfrak g$ for gaps at the level $m_{\rm ret}$ between $T$ and $G$,
\begin{align*}
 \min\bigl\{2\alpha\theta_{\rm cut}^2\sigma_{\min}^q,\mathfrak g^{\alpha}\bigr\}
 &\ge\min\bigl\{2\alpha\theta_{\rm cut}^2\sigma_{\min}^q,2\alpha\theta_{\rm cut}^2(\mathfrak g^{\mathrm{SP}})^q\bigr\}=2\alpha\theta_{\rm cut}^2\min\bigl\{\sigma_{\min},\mathfrak g^{\mathrm{SP}}\bigr\}^q,\\
 \min\bigl\{2\alpha\theta_{\rm cut}^2\sigma_{\min}^q,\mathfrak g^{\alpha}\bigr\}
 &\ge\min\bigl\{2\alpha\theta_{\rm cut}^2\sigma_{\min}^q,(1-\alpha)m\theta_{\rm cut}(\mathfrak g^{\xi})^2\bigr\},
\end{align*}
and the left side is at least the larger of the two right sides.
\end{proof}

The joint gap $\mathfrak g^\alpha$ gives the strongest of these fused bounds: a bad partial injection must pay for its distortion and for its feature defect at the same time. The fused lower bound with $\mathfrak g^{\mathrm{SP}}$ alone follows already from the pure SP bound and $E^{\alpha,\mathrm{SP}}_{q,A}\ge\alpha E^{\mathrm{SP}}_q$; the joint gap is what lets features help when $\mathfrak g^{\mathrm{SP}}=0$.

\begin{remark}[When the certificate is informative]
The gaps are finite combinatorial and geometric invariants. If some partial isometry of capacity at least $m_{\rm ret}$ is not the restriction of an isomorphism, then $\mathfrak g^{\mathrm{SP}}_{m_{\rm ret}}=0$, and the pure SP certificate gives no positive bound; the rootings of Corollary~\ref{cor:pure-sp-root-blind-all-masses} are of this kind, with the identity of $I$ as the partial isometry. If such a partial isometry also preserves the features, then $\mathfrak g^\alpha_{m_{\rm ret}}=0$ as well. These cases are genuine blind spots of the energy, not losses in the proof. For rational edge lengths, capacities and feature coordinates, the gaps are minima over finite sets and can be computed with exact comparisons.
\end{remark}

\subsection{Dependency diagram for the structural classification}
\label{subsec:structural-dependency-diagram}

The dependency diagram in Section~\ref{subsec:p5-method} records the proofs of Theorems~\ref{thm:p5-A}--\ref{thm:p5-E}. Figure~\ref{fig:p5-structural-dependencies} records those of this section. It is separate because none of these results is used for Theorems~\ref{thm:p5-A}--\ref{thm:p5-E}; the earlier sections enter only through the path-metric formula and the attainment of $d_I$ (Section~\ref{subsec:p5-trees}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  res/.style={draw=black!65, rounded corners=1.5pt, fill=black!4, align=center,
              font=\fontsize{7}{8.4}\selectfont, text width=3.1cm, inner sep=2pt, minimum height=0.85cm},
  inp/.style={res, fill=black!18},
  arr/.style={-{Stealth[length=1.6mm,width=1.2mm]}, line width=0.5pt, draw=black!85}]
\node[inp] (nonneg) at (0,0) {Nonnegative summands of the SP energy; supports of $C\otimes C$};
\node[inp] (height) at (4.4,0) {Rooted heights $h_\omega{=}H{-}d_X(\omega,\cdot)$; path-metric formula};
\node[inp] (attain) at (8.8,0) {Attainment of $d_I$ for finite merge trees (Section~\ref{subsec:p5-trees})};
\node[res] (A) at (0,-1.6) {Thm~\ref{thm:partial-isometry-fibre}\\ zero energy iff partial isometry; Borel form};
\node[res] (Acov) at (0,-3.2) {Cor.~\ref{cor:full-coverage-isometry}\\ full coverage: global isometry};
\node[res] (B) at (4.4,-1.6) {Thm~\ref{thm:multifurcating-root-orbits}\\ isomorphism iff same $\operatorname{Isom}(X)$-orbit};
\node[res] (blind) at (4.4,-3.2) {Cor.~\ref{cor:pure-sp-root-blind-all-masses}\\ pure SP blind to the root; $d_I{>}0$};
\node[res] (C1) at (0,-4.8) {Thm~\ref{thm:heavy-support-stability}\\ heavy support is a partial injection};
\node[res] (C2) at (0,-6.4) {Cor.~\ref{cor:fused-heavy-support}\\ distortion and feature defect};
\node[inp] (gap) at (8.8,-4.8) {Gaps $\mathfrak g^{\mathrm{SP}}$, $\mathfrak g^{\xi}$, $\mathfrak g^{\alpha}$ over bad partial injections};
\node[res] (C3) at (4.4,-6.4) {Thm~\ref{thm:root-defect-certificate}\\ root-defect certificates};
\draw[arr] (nonneg) -- (A);
\draw[arr] (nonneg.west) -- (-1.9,0) |- (C1.west);
\draw[arr] (A) -- (Acov);
\draw[arr] (height) -- (B);
\draw[arr] (A.south east) -- (blind.north west);
\draw[arr] (B) -- (blind);
\draw[arr] (attain.south) |- (blind.east);
\draw[arr] (C1) -- (C2);
\draw[arr] (C1.south east) -- (C3.north west);
\draw[arr] (gap.south) |- (C3.east);
\end{tikzpicture}
\caption{Logical dependencies of the results of Section~\ref{sec:partial-root-fibres}. An arrow $X\to Y$ means that $X$ is used in the proof of $Y$; shaded boxes are definitions and elementary facts used in the proofs. The enumerations of Section~\ref{subsec:gpu-root-orbits} are checks of finite instances and are not used in any proof.}
\label{fig:p5-structural-dependencies}
\end{figure}

\subsection{Consequences and relation to previous results}
\label{subsec:p5-structural-consequences}

The results of this section sharpen three earlier statements.

\emph{Zero sets.} The zero-energy pairs of Propositions~\ref{prop:p5-uniform-blind}, \ref{prop:p5-sp-blind} and~\ref{prop:p5-nonuniform-zero} identify samples one by one, and Step~2 of the proof of Theorem~\ref{thm:p5-generic-sp} shows that above the all-node threshold this is forced. Theorem~\ref{thm:partial-isometry-fibre} shows that it is forced at every mass, for arbitrary finite samples, capacities and losses positive on $(0,\infty)$, and for Borel plans on compact-core merge trees: the zero set of a partial SP problem is exactly the set of plans carried by partial isometries of sufficient capacity. Chhoa et al.~\cite{chhoa2026} analyze the failure of separation for partial Gromov--Wasserstein distances; for the SP kernels of merge trees, Theorem~\ref{thm:partial-isometry-fibre} identifies the pairs at distance zero.

\emph{Roots.} The translation blindness of~\cite[Proposition~12.1]{compII} and Proposition~\ref{prop:p5-sp-blind}(1) concern a shift of all heights. The tripod of Proposition~\ref{prop:p5-sp-blind}(2) and the four-node pair of Step~8 in the proof of Theorem~\ref{thm:p5-generic-sp} concern the root: both are rootings of one core whose three legs have different lengths, at points of equal eccentricity that no isometry exchanges, so they are instances of Corollary~\ref{cor:pure-sp-root-blind-all-masses}. The compact-core merge trees with core isometric to $X$ and range $[L,H]$ are the trees $T(X,\omega)$, $\omega\in\mathcal R_{L,H}(X)$; pure SP cannot distinguish them at any mass, and Theorem~\ref{thm:multifurcating-root-orbits} shows that their isomorphism classes are exactly the $\operatorname{Isom}(X)$-orbits of roots, with no restriction on degrees.

\emph{Quantitative estimates.} Corollary~\ref{cor:p5-generic-sp-no-modulus} shows that no uniform inverse modulus exists for SP energies with coordinates. Theorem~\ref{thm:root-defect-certificate} identifies the obstruction: a lower bound holds with constants given by the gaps, and it degenerates exactly when a bad partial injection of sufficient capacity is an isometry, or an isometry preserving the features. Closed formulas for the gaps on specific classes of weighted trees are not known; Section~\ref{subsec:p5-open} lists this question.

\section{Exact verification and solver experiments}
\label{sec:p5-computation}

This section reports computations of two kinds. Exact rational arithmetic is used to verify finitely many instances of the inequalities, identities and extremal constructions of Sections~\ref{sec:p5-partial}--\ref{sec:p5-length}; a floating-point partial fused solver is then run on functions on $[0,1]$. The proofs in the preceding sections are analytic and do not depend on these computations, which test finite instances only. The programs and their recorded outputs are archived~\cite{codeV}; Section~\ref{sec:p5-code} describes the archive.

\subsection{Exact checks}
\label{subsec:p5-exact-checks}

The following checks are carried out in exact rational arithmetic. Their finite parameter sets are listed so that their scope is explicit; they verify those instances and are not proofs of the general results. The first list concerns the statements of Sections~\ref{sec:p5-partial}, \ref{sec:p5-blind}, \ref{sec:p5-multiscale} and~\ref{sec:p5-length} that are tested on random trees or on the first families of examples; the second list concerns the closed formulas and the extremal constructions; the third list concerns the statements on unequal capacities, nonuniform weights, generic interval functions, higher feature moments, separate profiles and length-dominating measures.

Exact interleaving distances are computed by the finite leaf-map formula of~\cite[Lemma~4.1]{pinedaLeaf2026}, reproduced with proof in~\cite[Theorem~4.1]{compII}. Random binary merge trees with one to four leaves, integer heights and up to two sampled regular points (up to one for the Theorem~\ref{thm:p5-partial-comparison} batch) were paired with random rational probability vectors, random rational partial plans with prescribed marginal bounds, random integer feature costs and $\alpha\in\{1/10,\dots,1\}$.
\begin{itemize}
\item Theorem~\ref{thm:p5-partial-comparison}: $400$ pairs of trees, $540$ partial plans with $\eta>1-m$, $7996$ checks of~\eqref{eq:p5-partial-loss} for $\varphi(t)=t^q$, $q\in\{1,2,3,4\}$, and for a threshold loss; all hold, with largest ratio of the two sides $0.620$. The two-ray pairs of Proposition~\ref{prop:p5-equality} give equality for five choices of $(\eta,m,\alpha,q)$, and a zero-energy plan at $\eta=1-m$.
\item Proposition~\ref{prop:p5-uniform-blind}: on an instance with deep leaves at heights $0,1,2$, branch length $\ell_b=396$ and range $600$, raising the protected leaf by ${d_0}\in\{198,99,37\}$ gives $d_I={d_0}$ and zero LCA and SP energy at $m=7/8=1-1/n$; deleting the branch gives $d_I=198=\ell_b/2$, that is $0.33$ of the range, and zero energy at $m=3/4=1-2/n$. Lemma~\ref{lem:p5-protected} was checked on $726$ further random leaf and tree pairs.
\item Proposition~\ref{prop:p5-realization}: for $k\in\{1,2,3\}$ and $\theta\in\{1/100,1/10,2/13-1/1000\}$ the merge trees of $f$, $g$ and $g'$, rebuilt from the interpolation values, have $2k+2$, $2k+2$ and $2k$ critical nodes; both pairs have $d_I=d_B={d_0}$, with $d_B$ computed by enumerating all matchings, and admit plans of zero LCA and SP fused energy at $m=1-1/n$ and $m=1-2/n$, respectively.
\item Proposition~\ref{prop:p5-sp-blind}: identical SP kernels and $d_I=3$ for a translation by $3$; for the tripod, identical SP kernels, different LCA kernels and $d_I=1/10$ of the common range.
\item Theorem~\ref{thm:p5-multiscale}: $16386$ checks of~\eqref{eq:p5-multiscale-loss} at scales $s\in\{1/2,1,2,3,5,8\}$, with $3427$ scale and plan pairs of positive actual fiber mass; the bound $\widehat\eta_C(s)\ge\eta(s)-(1-m)$ holds in every case.
\item Theorem~\ref{thm:p5-length}: $3500$ checks of Lemma~\ref{lem:p5-length-profile} and $2250$ checks of~\eqref{eq:p5-length-modulus}, with largest ratio $\mathcal F(d_I)/E_q(C)=19/21$; the closed form~\eqref{eq:p5-closed-form} is confirmed whenever $d_I\le\Lambda$. Proposition~\ref{prop:p5-additive-exact} is confirmed for $(\kappa,H)\in\{(6,20),(1,7),(9,10)\}$, and Proposition~\ref{prop:p5-critical-half} for $(\beta,\ell,\varepsilon)=(5,10,1),(50,100,1),(500,1000,1)$, with ratios $0.4545$, $0.4950$ and $0.4995$.
\end{itemize}

A second program verifies the statements that are not covered by these batches. It works in exact rational arithmetic, except for non-integer exponents $q$, where floating point is used.
\begin{itemize}
\item Lemma~\ref{lem:p5-normalized-upper}: the two bounds of part~(1), with $H^\vee$ computed from the pairs of leaves, on $300$ random pairs of trees, the upper bound being attained in $104$ of them, and $d_I=|a_T-a_G|$ on three pairs of rays; part~(3) on $1692$ configurations of two trees, two leaves and a height at which the other tree has a single point, with equality $d_I=\varepsilon_0$ in $181$ of them.
\item Proposition~\ref{prop:p5-normalized-half}: for $k\in\{1,2,3\}$ and $\varepsilon\in\{1/100,1/25,1/21\}$, the merge trees rebuilt from the interpolation values have the stated numbers of critical nodes, are onto $[0,1]$ with distinct critical values, satisfy $d_I=d_B=1/2-2\varepsilon$ for both pairs of the even family and $d_I=d_B=(1-3\varepsilon)/2$ for the odd family, have a single point of the target trees at the height $3\varepsilon+e$ used in Step~5 of the proof, and admit plans of zero LCA and SP fused energy at $m=1-1/n$ and $m=1-2/n$.
\item Theorem~\ref{prop:p5-height-features}: inequality~\eqref{eq:p5-sharp-height-conversion} on $2000$ random trees, plans, tolerances and parameters with $q\in\{1/2,1,3/2,2,3\}$, with largest ratio of the two sides $1.000$; the energies~\eqref{eq:p5-diagonal-energies} and the ratios of the three sharpness families of the proof; and the value $\mathcal K_{2,\alpha,1}=1/(4\alpha)+1/(1-\alpha)$.
\item Proposition~\ref{prop:p5-height-endpoints}: the two-leaf stars with branch heights $2$ and $1$ have $d_I=d_B=1$.
\item Theorem~\ref{p5gen:exact-profile}: for a non-monotone step profile with a zero region and five choices of $(D,m,q)$, the measured rays of Step~3 obey the profile, the trimmed plan has mass $m$ and energy exactly $\mathcal F_{q,\psi,m}(D)$, and $30$ other admissible plans on the same rays have no smaller energy.
\item Proposition~\ref{p5gen:length-formula}: the closed formula agrees exactly with the defining integral for $q\in\{1,2,3\}$ at $126$ choices of $(D,m,\Lambda)$ on both sides of $D=\Lambda$, and by numerical quadrature for non-integer $q$, including $0<q<1$; the explicit inverse for $q=2$ is checked on both branches.
\item Theorem~\ref{p5gen:atomic-sharp}: the length weights of the sampled rays and the two inequalities~\eqref{p5gen:atomic-error}, exactly, in $16$ cases; the largest fraction of the error bound that is used is $0.389$.
\item Corollary~\ref{p5gen:length-infinity} and Proposition~\ref{p5gen:critical-one}: three instances each; in the critical-node family the ratios $d_I/((1-m)\Lambda)$ are $0.8000$, $0.9833$ and $0.9989$.
\end{itemize}
The same program checks the following statements. The envelope of Proposition~\ref{prop:p5-height-higher-moment} and the energies with non-integer exponents are evaluated in floating point; everything else is exact.
\begin{itemize}
\item Proposition~\ref{prop:p5-unequal-leaf-sharp}: for $300$ random choices of the masses $M_T,M_G$, the transported mass $m$, the leaf atoms $\eta_T,\eta_G$ and the distance $D$, the two sampled rays and the plan of the proof are rebuilt; the plan is admissible, $d_I=D$, and its energy is $\kappa_{\rm leaf}^2D^q$ for $q\in\{1,2,3\}$, the coefficient $\kappa_{\rm leaf}$ being positive in $182$ of the choices. For $q=2$, $900$ random plans dominated by the same capacities have energy at least $\kappa_{\rm leaf}^2D^2$.
\item Proposition~\ref{prop:p5-nonuniform-zero}: on the moved-leaf pair of the even family of Proposition~\ref{prop:p5-normalized-half} with $k=1$ and $\varepsilon\in\{1/100,1/25\}$, where $d_0=1-5\varepsilon$, the squared coordinate cost vanishes exactly on the identified pairs, and random diagonal plans have $E^{\mathrm{LCA}}_q(C)=d_0^qC_{bb}^2$ and $E^{\mathrm{SP}}_q(C)=2d_0^qC_{bb}(m-C_{bb})$ for $q\in\{1,2,3\}$.
\item Proposition~\ref{prop:p5-ray-radius}: the formula $d_I(T,\mathcal R_a)=\max\{|a_T-a|,e_T\}$ for $200$ random trees and rays, and the bound $d_I(T,G)\le\max\{|a_T-a_G|,e_T,e_G\}$ for $200$ random pairs, with equality in $175$ of them.
\item Theorem~\ref{thm:p5-generic-sp}: for $247$ random piecewise-linear functions with three to nine interpolation nodes, pairwise distinct node values and at least three critical samples, the number of critical samples is odd exactly when the global maximum is interior, which happens for $180$ of them, and Steps~3--5 of the proof recover the root and every height from the SP matrix and the order of the sample coordinates. The four-node pair of Step~8 has equal SP matrices after the re-rooting identification, and $d_I=d_B=1/10$.
\item Corollary~\ref{cor:p5-generic-sp-no-modulus}: for $\varepsilon\in\{1/4,1/10,1/100\}$ the compressed pair has $d_I=1/10$, and for $m\in\{1,4/5,1/2\}$, $\alpha=2/5$ and $q=2$ the plan of the proof has SP structural energy zero and fused energy $(1-\alpha)m^2\varepsilon^2/2$.
\item Proposition~\ref{prop:p5-height-higher-moment}: for $(q,r_h,\alpha,c_h)=(2,4,2/5,1)$ the envelope takes the value $u+3u^3/4$ at $E_{\mathrm n}=9u^6/10+3u^4/5$, as the optimizer equations of Step~3 predict; for $r_h=q\in\{1,3/2,2,3\}$ it satisfies $\mathcal Q_{q,q,\alpha,\beta_h}(E_{\mathrm n})^q=\mathcal K_{q,\alpha,c_h}E_{\mathrm n}$; the inequality $E^{\LCA}_{q,\varepsilon_h}(C)\le m^2\mathcal Q_{q,r_h,\alpha,\beta_h}(E_*/m^2)^q$ holds for $1800$ random trees, plans, tolerances and parameters with $r_h\ge q\ge1$, the largest ratio of the two sides being $1.000$; and the stars of Step~4 with $10$, $40$ and $160$ leaves have fused energy equal to the budget, while their tolerated LCA energy increases to within $1.9\cdot10^{-4}$ of the envelope.
\item Proposition~\ref{prop:p5-separate-profiles}: the monotonicity of Step~1, that the least fiber mass of $T_s$ does not decrease when $s$ grows, for $150$ random weighted trees at the scales $s=1/2,1,\dots,29/2$.
\item Proposition~\ref{prop:p5-continuum-length}: for $120$ choices of $(\Lambda,m,D,q)$, with $q\in\{1/2,1,2,3\}$ and $D$ on both sides of $\Lambda$, the trimmed plan of Step~3 on the measured rays has mass $m$ and energy equal to the closed formula of Proposition~\ref{p5gen:length-formula}.
\end{itemize}
Together with exact re-computations of the examples of the first list, this program performs $163$ checks, and all of them pass.

\subsection{The solver}
\label{subsec:p5-solver}

The experiments use a direct implementation of the raw objective of Li et al., so that the computed values can be compared with exact distances.

The partial fused energy with $q=2$, $\alpha=0.1$ and squared coordinate distances as feature cost is approximately minimized by the Frank--Wolfe method~\cite{frankWolfe1956}, as in~\cite{chapel2020}. The linear subproblem over $\Cm(p,r)$ is solved numerically by HiGHS~\cite{huangfuHall2018} through SciPy. A closed-form quadratic line minimizer is evaluated in floating point, and the best candidate from four to eight starts, the product plan and numerically computed transport vertices, is kept. Iteration stops at a numerical Frank--Wolfe gap tolerance, a zero line-search step, or an iteration limit; none of these conditions certifies a global minimum. The reported implementation checks LP status and reports the final gap and primal constraint residuals. A feasible plan's exact energy is an upper bound for $\pFGW_{\alpha,m,2}$; the tabulated values are floating-point evaluations of candidate plans, not certified exact upper bounds. Values of absolute size below $10^{-15}$ are displayed as $0$, which alone does not prove exact vanishing. The zero values in the blind constructions have separate analytic proofs. Merge trees are computed from piecewise-linear functions on a uniform grid, with nodes the minima, merge saddles and the global maximum; the finite leaf-map formula is evaluated exhaustively in floating point, and bottleneck distances are evaluated by bipartite matching on the elder-rule diagrams with numerical tolerances. These distance evaluations use exact finite characterizations, but they are not rational or interval computations.

\subsection{Blind spots and single events}
\label{subsec:p5-blind-experiments}

The first experiments use the protected-branch configurations of Proposition~\ref{prop:p5-uniform-blind} and two single tracking events. The half-range family of Proposition~\ref{prop:p5-normalized-half} is verified exactly in Section~\ref{subsec:p5-exact-checks} and is not part of these solver runs.

\emph{Scenario~0} uses the protected-branch configuration of Proposition~\ref{prop:p5-uniform-blind}, with $k=9$ common basins: $T_f$ has $n=20$ critical nodes, the minimum $b$ has height $0.308$ and its saddle $0.908$, $g$ raises $b$ by $0.3$, and $g'$ removes $b$ and its saddle (Figure~\ref{fig:p5-figure}a). In both cases $d_I=d_B=0.3$, the value given by Proposition~\ref{prop:p5-uniform-blind} and confirmed numerically by the bottleneck distance as a lower bound. Table~\ref{tab:p5-scenario0} shows the computed energies. With uniform weights both kernels return $0$ up to $m=0.95=1-1/n$ for the raised minimum and up to $m=0.9=1-2/n$ for the removed branch, as predicted; with length weights the returned candidate energies are positive at each tested value of $m$, although small. This numerical observation is not a lower-bound certificate for the global minimum.

\begin{table}[ht]
\centering
\small
\caption{Scenario 0: computed candidate partial fused energies ($\alpha=0.1$, $q=2$) for the two blind pairs of Proposition~\ref{prop:p5-uniform-blind}, with $d_I=d_B=0.3$ and $n=20$.}
\label{tab:p5-scenario0}
\begin{tabular}{@{}lllccc@{}}
\toprule
pair & kernel & weights & $m=0.90$ & $m=0.95$ & $m=1$\\
\midrule
moved minimum & LCA & uniform & $0$ & $0$ & $2.25\cdot10^{-5}$ \\
moved minimum & LCA & length & $6.41\cdot10^{-8}$ & $2.50\cdot10^{-5}$ & $4.79\cdot10^{-3}$ \\
moved minimum & SP & uniform & $0$ & $0$ & $8.55\cdot10^{-4}$ \\
moved minimum & SP & length & $4.31\cdot10^{-5}$ & $8.51\cdot10^{-4}$ & $1.09\cdot10^{-2}$ \\
removed branch & LCA & uniform & $0$ & $1.95\cdot10^{-3}$ & $5.98\cdot10^{-3}$ \\
removed branch & LCA & length & $6.45\cdot10^{-4}$ & $4.07\cdot10^{-3}$ & $8.82\cdot10^{-3}$ \\
removed branch & SP & uniform & $0$ & $2.30\cdot10^{-3}$ & $8.16\cdot10^{-3}$ \\
removed branch & SP & length & $7.10\cdot10^{-4}$ & $6.95\cdot10^{-3}$ & $1.38\cdot10^{-2}$ \\
\bottomrule
\end{tabular}
\end{table}

\emph{Scenario~1} adds a persistent basin on the rising slope of a function with four basins: the trees have $8$ and $10$ critical nodes, and $d_I=d_B=0.3$. \emph{Scenario~2} translates the same function by $0.2$, so $d_I=0.2$. Table~\ref{tab:p5-scenarios12} lists the energies. At $m=0.8=1-2/10$ all four encodings return $0$ for the new basin: the plan discards it. Theorem~\ref{thm:p5-partial-comparison} gives no bound there, but the multiscale certificate $\inf_{s:\,\eta(s)>1-m}\{s+E_2(C)^{1/2}/(\eta(s)-(1-m))\}$ of Theorem~\ref{thm:p5-multiscale} still certifies $d_I\le0.72$ for uniform weights and $d_I\le0.67$ for length weights; at zero structure energy these grid values are upper estimates of the blind radii of Corollary~\ref{cor:p5-blind-radius}, because the search uses only scales of step $0.005$. At $m=0.9$ and $m=1$ the computed LCA plans transport every leaf, and their relations certify $d_I\le0.65$ and $0.67$ (uniform) and $d_I\le0.92$ and $0.72$ (length). For the translation the SP energies vanish for every $m$ and weighting, while the LCA energies are $2.56\cdot10^{-3}$ at $m=0.8$ and $4.00\cdot10^{-3}$ at $m=1$, and the relation of the LCA plan at $m=1$ certifies $d_I\le0.20$, which is exact.

\begin{table}[ht]
\centering
\small
\caption{Scenarios 1 and 2: computed candidate partial fused energies ($\alpha=0.1$, $q=2$). Scenario 1 (new basin, $d_I=0.3$) and scenario 2 (translation, $d_I=0.2$).}
\label{tab:p5-scenarios12}
\begin{tabular}{@{}llccccc@{}}
\toprule
 & & \multicolumn{3}{c}{scenario 1} & \multicolumn{2}{c}{scenario 2}\\
\cmidrule(lr){3-5}\cmidrule(l){6-7}
kernel & weights & $m=0.8$ & $m=0.9$ & $m=1$ & $m=0.8$ & $m=1$\\
\midrule
LCA & uniform & $0$ & $9.44\cdot10^{-3}$ & $3.07\cdot10^{-2}$ & $2.56\cdot10^{-3}$ & $4.00\cdot10^{-3}$ \\
LCA & length & $0$ & $1.45\cdot10^{-2}$ & $3.91\cdot10^{-2}$ & $2.56\cdot10^{-3}$ & $4.00\cdot10^{-3}$ \\
SP & uniform & $0$ & $1.22\cdot10^{-2}$ & $3.86\cdot10^{-2}$ & $0$ & $0$ \\
SP & length & $0$ & $1.99\cdot10^{-2}$ & $5.38\cdot10^{-2}$ & $0$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{A time series}
\label{subsec:p5-time-series}

The last experiment mimics tracking: consecutive members of a family of fields are compared.

\emph{Scenario~3} consists of $30$ normalized fields on $[0,1]$ with four Gaussian basins that move and change depth, a fifth basin that deepens after the midpoint, and a gentle slope; the merge trees have $4$ or $5$ leaves and $8$ or $10$ critical nodes, and the number of leaves changes in three of the $29$ consecutive pairs (pairs $0$, $13$ and $14$). The numerically evaluated interleaving distances lie in $[0.0092,0.0244]$, and $d_B=d_I$ in all $29$ pairs. For each pair and each encoding, LCA with uniform weights, LCA with length weights and SP with uniform weights, the solver was run at $m=0.9$ and $m=1$.

\emph{Dropped leaves.} At $m=0.9$, which is not above $1-1/n$ for trees with $10$ nodes, the computed LCA plans discard at least one leaf entirely in $18$ of the $29$ pairs with uniform weights, and in $3$ pairs with length weights, whose leaves carry the long edges of the basins.

\emph{Ranking.} The Spearman rank correlations between the computed energy and $d_I$ are $-0.32$ (LCA, uniform), $0.08$ (LCA, length) and $0.41$ (SP, uniform) at $m=0.9$, and $-0.09$, $0.71$ and $0.54$ at $m=1$ (Figure~\ref{fig:p5-figure}b). In this experiment the full-mass LCA energy with length weights has the largest positive rank correlation among the tested encodings. With uniform weights the energy jumps in the three pairs where the number of leaves changes, from a median $6.4\cdot10^{-6}$ to between $1.5\cdot10^{-2}$ and $2.0\cdot10^{-2}$ for the LCA kernel, although $d_I$ is not larger there; the new leaf carries a tenth of the mass, which must be transported, while with length weights it carries the length of its short edge.

\emph{Bounds.} At $m=1$ every evaluated bound exceeds the numerically evaluated distance in every pair, up to the stated numerical tolerance. The energy bound of Theorem~\ref{thm:p5-partial-comparison} with uniform weights, $\eta=1/10$, is within a median factor $1.5$ of $d_I$; the bound of Theorem~\ref{thm:p5-length} with length weights is within a median factor $35$, because its exponent $1/(q+2)=1/4$ and the factor $\Lambda^{1/2}$ are tuned to the worst case. The relation distortions of the computed plans agree with the evaluated distances in the median, with ratio $\rho(R)/d_I=1.000$ for both weightings, and exceed $1.5$ in four pairs, the three where the number of leaves changes and the pair following the last of them, with largest ratio $88.9$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[name=blind, width=0.5\linewidth, height=5.8cm,
  xmin=0, xmax=1, ymin=-0.03, ymax=1.05,
  xlabel={\footnotesize $x$}, tick label style={font=\footnotesize},
  title={\footnotesize (a) scenario 0}, title style={yshift=-1ex},
  legend style={font=\footnotesize, at={(0.03,0.97)}, anchor=north west, draw=none, fill=none}, legend cell align=left]
\addplot[black, line width=0.8pt] coordinates {(0,0.3) (0.04,0) (0.08,0.50) (0.12,0.001) (0.16,0.51) (0.20,0.002) (0.24,0.52) (0.28,0.003) (0.32,0.53) (0.36,0.004) (0.40,0.54) (0.44,0.005) (0.48,0.55) (0.52,0.006) (0.56,0.56) (0.60,0.007) (0.64,0.57) (0.68,0.008) (0.76,0.908) (0.84,0.308) (1,1)};
\addlegendentry{$f$}
\addplot[citeblue, dashed, line width=0.9pt] coordinates {(0.76,0.908) (0.84,0.608) (1,1)};
\addlegendentry{$g$}
\addplot[linkred, densely dotted, line width=1.1pt] coordinates {(0.68,0.008) (1,1)};
\addlegendentry{$g'$}
\end{axis}
\begin{axis}[at={($(blind.south east)+(1.5cm,0)$)}, anchor=south west, width=0.5\linewidth, height=5.8cm,
  ymode=log, xmin=0.008, xmax=0.026, ymin=1e-6, ymax=1e-1,
  xtick={0.01,0.015,0.02,0.025}, xticklabels={$0.010$,$0.015$,$0.020$,$0.025$}, scaled x ticks=false,
  xlabel={\footnotesize interleaving distance $d_I$}, ylabel={\footnotesize computed energy at $m=1$}, ylabel style={yshift=-0.5ex},
  tick label style={font=\footnotesize},
  title={\footnotesize (b) scenario 3}, title style={yshift=-1ex},
  legend style={font=\scriptsize, at={(0.5,-0.3)}, anchor=north, draw=none, fill=none, legend columns=1}, legend cell align=left]
\addplot[only marks, mark=o, mark size=1.6pt, black] coordinates {(0.01901,0.01991) (0.01865,1.538e-05) (0.01789,1.289e-05) (0.01686,1.003e-05) (0.01534,6.355e-06) (0.01354,3.735e-06) (0.01147,1.781e-06) (0.00920,2.029e-06) (0.00917,2.813e-06) (0.00934,4.773e-06) (0.00955,8.815e-06) (0.00959,1.17e-05) (0.00975,1.512e-05) (0.00975,0.01982) (0.00987,0.01477) (0.01120,2.397e-05) (0.02266,1.026e-05) (0.02328,8.756e-06) (0.02331,6.21e-06) (0.02336,4.775e-06) (0.02344,4.135e-06) (0.02351,3.051e-06) (0.02363,2.822e-06) (0.02373,3.59e-06) (0.02386,4.904e-06) (0.02400,6.408e-06) (0.02414,7.339e-06) (0.02428,7.027e-06) (0.02438,1.033e-05)};
\addlegendentry{LCA, uniform weights (rank correlation $-0.09$)}
\addplot[only marks, mark=square*, mark size=1.5pt, citeblue] coordinates {(0.01901,0.0009321) (0.01865,0.000499) (0.01789,0.0004749) (0.01686,0.0004489) (0.01534,0.000419) (0.01354,0.000927) (0.01147,0.0004171) (0.00920,0.0009724) (0.00917,0.0003771) (0.00934,0.0003839) (0.00955,0.0003711) (0.00959,0.0003472) (0.00975,0.000329) (0.00975,0.001631) (0.00987,0.0007691) (0.01120,0.000988) (0.02266,0.001036) (0.02328,0.001052) (0.02331,0.001077) (0.02336,0.00109) (0.02344,0.0011) (0.02351,0.001106) (0.02363,0.00111) (0.02373,0.001108) (0.02386,0.001098) (0.02400,0.001087) (0.02414,0.001073) (0.02428,0.001073) (0.02438,0.001071)};
\addlegendentry{LCA, length weights (rank correlation $0.71$)}
\addplot[only marks, mark=triangle*, mark size=1.9pt, linkred] coordinates {(0.01901,0.03668) (0.01865,2.152e-05) (0.01789,1.843e-05) (0.01686,1.505e-05) (0.01534,1.094e-05) (0.01354,8.049e-06) (0.01147,6.197e-06) (0.00920,6.363e-06) (0.00917,7.464e-06) (0.00934,9.401e-06) (0.00955,1.319e-05) (0.00959,1.581e-05) (0.00975,1.928e-05) (0.00975,0.03667) (0.00987,0.02994) (0.01120,3.295e-05) (0.02266,2.334e-05) (0.02328,2.393e-05) (0.02331,2.28e-05) (0.02336,2.237e-05) (0.02344,2.243e-05) (0.02351,2.191e-05) (0.02363,2.196e-05) (0.02373,2.288e-05) (0.02386,2.411e-05) (0.02400,2.548e-05) (0.02414,2.614e-05) (0.02428,2.553e-05) (0.02438,2.847e-05)};
\addlegendentry{SP, uniform weights (rank correlation $0.54$)}
\end{axis}
\end{tikzpicture}
\caption{(a) The blind pair of scenario~0: $f$ (solid), $g$ with the minimum $b$ raised by $0.3$ (dashed) and $g'$ with $b$ and its saddle removed (dotted); $d_I=d_B=0.3$ in both cases, while the partial fused energy with uniform weights vanishes for $m\le0.9$, with either kernel. (b) Computed fused energies at $m=1$ ($\alpha=0.1$, $q=2$, logarithmic scale) against the numerically evaluated interleaving distance, for the $29$ consecutive pairs of scenario~3 and three encodings; the number in each legend entry is the Spearman rank correlation with $d_I$.}
\label{fig:p5-figure}
\end{figure}

\subsection{Certificates at births and deaths}
\label{subsec:p5-births}

The outliers of the relation certificates have a precise cause, which a further computation identifies.

One might expect the loose certificates to come from sampling only critical nodes: when a shallow leaf is born, the optimal interleaving sends it to an interior point of an edge of the other tree, which is not a sample. This is not the main effect. The least distortion of a leaf-covering relation on the critical nodes, computed by 50 bisection steps on a distortion threshold, using exhaustive combinatorial backtracking with a $10^{-12}$ comparison tolerance, is within a factor $2.92$ of $d_I$ in all $29$ pairs, with median ratio $1.000$. In the four outlying pairs it is $0.0255$, $0.0285$, $0.0187$ and $0.0230$, against $d_I=0.0190$, $0.0097$, $0.0099$ and $0.0112$, whereas the relations extracted from the computed plans have distortion $0.866$, $0.867$, $0.711$ and $0.023$. Sampling every edge at height step $0.1$, with $34$ to $38$ samples per tree, changes neither quantity to the reported precision. In the three pairs where the number of leaves changes the looseness therefore comes from the plan: with full mass and fixed marginals, the mass of the newborn leaf has to be transported somewhere, and the returned plans send that mass to basins of different depth, which are poor partners for minimizing cophenetic distortion. These experiments do not prove that every globally optimal energy plan has the same behavior. In the fourth pair the plan already attains the least relation on the critical nodes, whose distortion is about twice $d_I$; there the factor comes from sampling only critical nodes, and a step of $0.1$ is too coarse to reduce it. A certificate at a birth should therefore be computed from a relation, not only from the support of an energy-minimizing plan; Lemma~3.6 of~\cite{compII} turns any leaf-covering relation into explicit interleaving maps.

\section{Code availability and reproducibility}
\label{sec:p5-code}

The computations of Section~\ref{sec:p5-computation} and Section~\ref{subsec:gpu-root-orbits} test finite instances and explicit constructions; none of them is used in a proof. The programs, the recorded outputs and the instructions for running them are archived on Zenodo under the MIT license~\cite{codeV}.

\emph{Exact checks.} A library in exact rational arithmetic implements the trees, the LCA and SP kernels, the finite leaf-map formula for $d_I$, partial plans, fused energies, descendant fibers and length weights. One program checks Theorems~\ref{thm:p5-partial-comparison}, \ref{thm:p5-multiscale} and~\ref{thm:p5-length} on random finite trees and partial plans, together with the constructions of Lemma~\ref{lem:p5-protected} and Propositions~\ref{prop:p5-equality}, \ref{prop:p5-uniform-blind}, \ref{prop:p5-sp-blind}, \ref{prop:p5-additive-exact} and~\ref{prop:p5-critical-half}, and prints the counts of the first list of Section~\ref{subsec:p5-exact-checks}; a second program checks the kernel identity~\eqref{eq:p5-height-identity-general} and the quadratic, zero-tolerance case of Theorem~\ref{prop:p5-height-features}. The verification program of the second list of Section~\ref{subsec:p5-exact-checks} rebuilds the piecewise-linear functions of every example from their definitions, recomputes exactly their merge trees, interleaving and bottleneck distances, kernels, plans, energies and fiber masses, and verifies the statements of Sections~\ref{sec:p5-partial}--\ref{sec:p5-length} listed in the second and third lists; each of its checks is labelled with the number of the statement that it verifies.

\emph{Solver experiments.} The partial fused solver, the scenarios of Sections~\ref{subsec:p5-blind-experiments}--\ref{subsec:p5-births} and the tables from which Figure~\ref{fig:p5-figure} is drawn are included with their recorded outputs and with the final Frank--Wolfe gaps and primal residuals of all $218$ solver calls. Executed again with newer versions of the numerical libraries, the programs reproduced the exact logs, the tables of scenarios~1--3 and of the certificates at births and deaths, and the solver diagnostics byte for byte; one entry of the table of scenario~0 differed in its last digits, by a relative amount of about $2\cdot10^{-16}$.

\emph{Enumerations on small trees.} One program, in exact integer arithmetic and with the standard library only, regenerates Tables~\ref{tab:gpu-root-orbits} and~\ref{tab:gpu-partial-isometries} and checks Theorems~\ref{thm:partial-isometry-fibre}, \ref{thm:heavy-support-stability} and~\ref{thm:root-defect-certificate} on random plans; it takes a few seconds. The graphics-processor programs that also produced Table~\ref{tab:gpu-root-orbits} are included, and they run on a CPU when CuPy is not installed.

\emph{How to run.} In the archive, the command \texttt{python run\_all.py} runs every program and compares the new outputs with the recorded ones; the tables are compared up to a relative difference of $10^{-9}$. It needs Python~3.10 or later with NumPy, SciPy, pandas and Matplotlib and takes about half a minute; with the option \texttt{-{}-quick} only the exact checks run.

\section{Conclusions and open questions}
\label{sec:p5-discussion}

The comparisons depend on the mass retained by geometrically necessary
parts of a tree and on the height information retained by the kernel or
features. For LCA kernels, the smallest retained leaf mass gives the exact
finite comparison, including unequal capacities and unequal leaf masses
(Theorem~\ref{thm:p5-A} and Proposition~\ref{prop:p5-unequal-leaf-sharp}).
Above the leaf scale, arbitrary descendant-mass profiles determine an exact
partial modulus, its zero-energy interval and its positive-energy inverse
(Theorem~\ref{thm:p5-C}). Length domination supplies a geometric profile
that includes atomic samples, continuous length measures and downward
redistributions (Theorem~\ref{thm:p5-D} and
Proposition~\ref{prop:p5-continuum-length}). All comparison inequalities
apply to every feasible plan; numerical optimality is unnecessary.

For SP kernels, three distinct conclusions must be kept separate.
The kernel alone forgets the height origin and can also forget the root.
Coordinates restore exact zero-energy separation for generic interval
functions above the all-node mass threshold
(Theorem~\ref{thm:p5-generic-sp}); odd node counts admit the same
separation even for pure SP, but there is still no uniform inverse
modulus, even with four nodes and a common normalized range
(Corollary~\ref{cor:p5-generic-sp-no-modulus}). For arbitrary finite samples, and for Borel plans, zero partial SP energy means exactly that the plan is carried by a partial isometry of sufficient capacity (Theorem~\ref{thm:partial-isometry-fibre}); rootings of a fixed compact core are classified by the orbits of its isometry group (Theorem~\ref{thm:multifurcating-root-orbits}); and heavy-support and root-defect certificates give explicit lower bounds (Theorems~\ref{thm:heavy-support-stability} and~\ref{thm:root-defect-certificate}). These general statements do not replace the interval-function theorem, whose coordinate hypothesis is what excludes the bad partial isometries. Calibrated height features
supply quantitative inverse bounds. Their energy-conversion constants are
sharp for all $q>0$, and the mixed-moment energy envelope is exact for
$r_h\ge q\ge1$ (Theorem~\ref{thm:p5-E} and
Proposition~\ref{prop:p5-height-higher-moment}).

\subsection{Consequences for tracking}
\label{subsec:p5-practice}

With uniform critical-node weights, $m>1-1/n$ is necessary and sufficient
for a vanishing uniform LCA inverse modulus on normalized interval
functions with $n\ge3$ nodes. At or below this threshold, a plan can retain
the other nodes while hiding a change whose interleaving distance tends to
half the entire height range. The zero-energy obstruction is exact.
Proposition~\ref{prop:p5-nonuniform-zero} replaces node counts by the
actual overlap capacities for nonuniform weights. Its SP formula also
exhibits the alternative of transporting only the modified leaf, because
SP self-distances vanish.

Length weights connect the discarded mass to a geometric scale. Their
zero-energy uncertainty is at most $(1-m)\Lambda$, and the coefficient one
is necessary even for critical-only samples. Positive energy contributes
the sharp residual power in the stated local regime. Beyond that regime,
the closed global inverse must be used. The same statements apply to
measures dominating normalized length on every descendant set, with exact
attainment in that enlarged class. The correlations and leaf-retention
observations recorded in Section~\ref{subsec:p5-time-series} concern the
reported data set; they do not assert a universal ranking of encodings.

The coordinate-SP separation theorem does not justify inferring a small
interleaving distance from a small numerical energy. In the compression
family the optimal energy tends to zero while $d_I=1/10$; above $m=3/4$
all those energies are strictly positive. A calibrated height feature
avoids this obstruction through the explicit energy conversion. A known
height tolerance is retained as an additive uncertainty, and
Remark~\ref{rem:p5-height-integrated} gives an additional residual when
calibration is imperfect. Dropping the structure term or the height term
invalidates the same general conclusion, as the endpoint constructions
show.

When every leaf has positive actual mass, a leaf-covering relation in a
finite plan's support gives an independent interleaving certificate.
Relations of smaller distortion may also be sought without restricting
them to an energy plan's support. The reported birth events illustrate
that minimizing energy and minimizing relation distortion can select
different partners. No general polynomial-time or approximation guarantee
for the exhaustive relation search is asserted.

\subsection{What the sharpness statements settle}
\label{subsec:p5-resolved}

The sharp finite coefficient is the square of the smaller guaranteed
retained leaf mass. The unequal-capacity equality construction works for
every permitted scalar data set and every admitted monotone loss, using
zero feature cost. The equal-probability construction also realizes
squared coordinate features. The exact nonuniform zero-energy thresholds
use positive coordinate weight and an injective feature identification;
those assumptions are part of their necessary implications.

Measured rays attain the arbitrary-profile lower bound simultaneously for
all monotone losses. Length-dominating measures attain the length modulus
at every distance. Finite atomic length samples with coordinate features
realize its pointwise infimum and its sharp inverse energy budget; their
number and spatial separation are not fixed. Under critical-only sampling,
the additive coefficient one remains optimal. For separately prescribed
unequal profiles, the envelope comparison is valid and can be strictly
stronger than a common-profile comparison, but joint optimality is not
asserted.

The normalized blind distance is a supremum of $1/2$. It is never attained
by normalized compact-core trees with unique minimum points, and therefore
not by the distinct-critical-value families. Proposition~\ref{prop:p5-ray-radius}
proves this through an exact distance-to-ray formula and an explicit
interleaving through minimum branches. The half-range nonattainment
question is thus settled under these hypotheses. For generic interval
functions with positive coordinate weight, the SP zero-energy supremum
above the all-node threshold is also settled: it is zero. For odd node counts, the pure SP assertion is also settled by recognition
of the interior root. Pure SP has a positive-distance zero-energy
counterexample with four nodes on the interval.

Finally, energy conversion and interleaving comparison are different
optimization problems. The constant $\mathcal K_{q,\alpha,c_h}$ is optimal
for the same-moment energy conversion, and $\mathcal Q_{q,r_h,\alpha,\beta_h}$
is the exact mixed-moment energy envelope for $r_h\ge q\ge1$. The latter
is approached by finite stars satisfying the prescribed energy budget
at every stage. Neither statement proves simultaneous equality in the
subsequent leaf or descendant-fiber interleaving estimate.

\subsection{Open questions}
\label{subsec:p5-open}

The following questions remain beyond the proved statements.

\begin{enumerate}
\item \emph{Positive-energy sharpness with critical-only or fixed-size samples.}
The additive term $(1-m)\Lambda$ is sharp for critical-node samples, but
Theorem~\ref{p5gen:atomic-sharp} uses arbitrarily many regular samples to
attain the positive-energy infimum. The best residual coefficient and
exponent under critical-only sampling, a fixed node count or a prescribed
sampling grid remain to be determined.

\item \emph{Range, category and spatial restrictions.}
The critical-node additive extremizers have a common maximum and different
minima, and match a saddle to a minimum. Their argument does not determine
the best coefficient when both ranges coincide or a category feature
penalizes such matches. The coordinate realizations allow critical or
regular samples to cluster. Sharp moduli under a uniform Lipschitz bound
on the scalar fields or a positive lower bound on sample separation
remain open; these restrictions exclude the explicit SP compression
mechanism.

\item \emph{SP separation outside the generic interval class.}
Theorem~\ref{thm:p5-generic-sp} requires complete critical samples, isolated
extrema with distinct values, a common range and $0<\alpha<1$.
By Theorem~\ref{thm:partial-isometry-fibre}, the largest mass that a zero-energy plan can carry is the largest capacity of a partial isometry of the samples, and by Theorem~\ref{thm:multifurcating-root-orbits} rootings of one core are classified by isometry orbits. How these quantities depend on the function for interval functions with simultaneous extrema, or for coordinate costs that are not injective, is not known. For pure SP, odd node counts and the two-node ray case are already settled.
The four-node interval counterexample proves failure of separation above
the threshold for an even count; the exact above-threshold supremum for
each fixed even count $n\ge4$ is not determined.
These questions differ from a uniform inverse bound with unrestricted
coordinates, which Corollary~\ref{cor:p5-generic-sp-no-modulus} rules out.

\item \emph{Mixed moments below exponent one.}
When $0<q<1$ and $r_h>q$, the explicit higher-moment inequality in
Proposition~\ref{prop:p5-height-higher-moment} is valid, but its optimal
energy envelope is not established. The exact same-moment case $r_h=q$
is already covered by Theorem~\ref{prop:p5-height-features}; the unresolved
regime is genuinely the mixed-moment one.

\item \emph{Optimal composed SP inverse constants.}
Joint equality between a sharp height-energy conversion and a leaf or
fiber interleaving comparison has not been established. Thus the smallest
coefficient in the final interleaving estimates, for both equal and unequal
feature moments, is not determined merely by the sharpness of the
intermediate energy bound.

\item \emph{Jointly optimal unequal profiles.}
Proposition~\ref{prop:p5-separate-profiles} treats different capacities and
regularizes the two lower profiles separately before taking their retained
minimum. This improvement can be strict. The jointly optimal modulus when
both source and target profiles are prescribed independently remains open.
The exact unequal-capacity leaf coefficient is settled by
Proposition~\ref{prop:p5-unequal-leaf-sharp}; it should not be confused with
this multiscale question.

\item \emph{Beyond compact cores.}
The geometric comparison permits infinitely many branches and unbounded
measure support on the upper rays, but assumes a compact real-tree core.
Extensions to noncompact cores require replacement hypotheses ensuring
finite erased leaf sets or a substitute for the finite selection argument.
The appropriate hypotheses and sharp moduli are not determined here.

\item \emph{Penalized or selected transported mass.}
A prescribed mass fixes the deficit. Joint optimization over mass with a
penalty, as in~\cite{baiFused2025}, additionally requires control of the
selected deficit and of the feature term's mass dependence. A theorem
connecting a mass-selection rule to the descendant profile and its blind
radius remains open.

\item \emph{Sharp root-defect gaps.}
Theorem~\ref{thm:partial-isometry-fibre} characterizes zero energy by
partial isometries of sufficient capacity, and
Theorem~\ref{thm:root-defect-certificate} gives finite-sample lower
bounds through the gaps $\mathfrak g^{\mathrm{SP}}$ and $\mathfrak g^{\alpha}$. Closed formulas for these gaps on specified classes of weighted trees, especially when the
transported mass lies below the all-node threshold, and the optimality of the constants of Theorem~\ref{thm:root-defect-certificate}, are open.

\item \emph{Algorithmic classification of partial metric fibers.}
For complete cores, root classes reduce to orbits of the metric
automorphism group. For partial transport, one must enumerate
capacity-feasible isometries between metric subspaces and determine
which extend to rooted isomorphisms. The complexity of this problem,
and efficient algorithms for bounded-degree or bounded-treewidth
classes, remain open.
\end{enumerate}

\appendix
\section{Complete proofs of the full-plan comparisons}
\label{app:p5-foundations}

The two comparisons stated in Section~\ref{subsec:p5-imported} are results of
\cite[Section~3]{compII} and \cite[Sections~4 and~6]{compIII}.
Their proofs are included here, with the same attribution, to make the
geometric and measure-theoretic foundations explicit. No result on partial
transport, no optimization algorithm, and no assertion of continuity of the
loss is used in this appendix.

\subsection{Geometry and a finite covering argument}
\label{app:p5-geometry}

Three elementary ingredients suffice: the three-point inequality for LCA
heights, a finite weighted cover, and maps determined by leaf images.
For all points $x,z,u$ in one tree,
\begin{equation}
 h_T(x)\le U(x,u),\qquad
 U(x,z)\le\max\{U(x,u),U(z,u)\}.
 \label{app:p5-threepoint}
\end{equation}
Indeed, $x\vee u$ and $z\vee u$ are comparable ancestors of $u$.
The higher of them is a common ancestor of $x,z$, giving the second
inequality. The first follows because $x\vee u$ is an ancestor of $x$.
If $b\preceq y$, then
\begin{equation}
 V(y,b)=h_G(y),\qquad V(w,b)\le V(w,y).
 \label{app:p5-descendant-lca}
\end{equation}
The common ancestor $w\vee y$ is also an ancestor of $b$, proving the
inequality. These arguments apply to compact-core real trees.

\begin{lemma}[Weighted coverage, following {\cite[Lemma~3.5]{compII}}]
\label{app:p5-cover}
Let $\mathcal E$ be the set of edges of a finite bipartite graph. Designate some
vertices as required, and assign nonnegative masses $m_e$ and costs $c_e$
to the edges. If the edges at every required vertex have total mass at least
$\eta_0>0$, there is a set $\mathcal R\subseteq\mathcal E$ covering every
required vertex such that
\[
 \sum_{e\in\mathcal R}c_e\le\eta_0^{-1}\sum_{e\in\mathcal E}m_ec_e.
\]
\end{lemma}
\begin{proof}
If there are no edges, the hypothesis permits no required vertices,
and the empty set has the asserted property. Assume $\mathcal E\ne\emptyset$.
Let $\mathsf N$ be the incidence matrix with one row for each required vertex and
one column for each edge: its entry is $1$ when the edge contains the vertex and $0$ otherwise. Consider the compact polytope
\[
 \mathcal P_{\rm cov}=\{\chi\in[0,1]^{\mathcal E}:\mathsf N\chi\ge\mathbf1\}.
\]
\emph{A feasible point of small cost.} The polytope contains the vector $\chi^0$ with $\chi_e^0=\min\{1,m_e/\eta_0\}$. To check one required row, if
some edge at that vertex has mass at least $\eta_0$, its coordinate is $1$.
Otherwise the coordinates of the edges at that vertex are $m_e/\eta_0$, and their sum is
at least $\eta_0/\eta_0=1$. Since the costs are nonnegative and $\chi^0_e\le m_e/\eta_0$,
\[
 \sum_ec_e\chi_e^0\le\eta_0^{-1}\sum_em_ec_e.
\]

\emph{Determinants.} Every square submatrix of $\mathsf N$ has determinant $0$, $1$ or $-1$.
To see this, multiply by $-1$ the rows of the vertices on one side of the bipartition; this does not change the absolute value of any determinant. Each column then has
at most one entry $+1$ and at most one entry $-1$, because an edge has one endpoint on each side. Argue by induction on the size of the square submatrix; size one is clear. A zero
column gives determinant zero. A column with exactly one nonzero entry reduces
the assertion, by cofactor expansion along that column, to a smaller square submatrix.
If every column has two nonzero entries, they are $+1$ and $-1$, the sum of all rows is
zero, and the determinant is zero. Appending rows
of the identity matrix $\mathsf I$ and of $-\mathsf I$ preserves the property, by cofactor expansion along each appended
row, which has a single nonzero entry $\pm1$. Thus every square submatrix of the constraint matrix
\[
 \widetilde{\mathsf N}=\begin{pmatrix}-\mathsf N\\\mathsf I\\-\mathsf I\end{pmatrix}
\]
has determinant $0$, $1$ or $-1$. The polytope is $\{\chi:\widetilde{\mathsf N}\chi\le(-\mathbf1,\mathbf1,\mathbf0)\}$, and its right-hand sides are integers.

\emph{A minimizer with $|\mathcal E|$ independent active constraints.} A minimizer of the linear cost $\chi\mapsto\sum_ec_e\chi_e$ on $\mathcal P_{\rm cov}$ exists by compactness.
Among the minimizers choose one, $\chi^*$, for which the rank of the active constraint rows, those satisfied with equality, is maximal.
Suppose this rank were less than $|\mathcal E|$. Then there is a nonzero vector $\chi'$
orthogonal to all active rows. The finitely many inactive
constraints have positive slack, so $\chi^*\pm t\chi'\in\mathcal P_{\rm cov}$ for all sufficiently small $t>0$. Minimality in both directions forces
$\sum_ec_e\chi'_e=0$. Replacing $\chi'$ by $-\chi'$ if necessary, some inactive constraint decreases its slack along $\chi^*+t\chi'$; this is possible because
$\mathcal P_{\rm cov}$ is bounded, so the half-line leaves it. Increase $t$ until the first
inactive constraint becomes active. The new point is still a minimizer, all previously active constraints remain active because their rows are orthogonal to $\chi'$, and the row of the new active constraint is not orthogonal to $\chi'$, hence not a combination of the previous ones. The active rank has increased,
contradicting its maximality.

\emph{Integrality.} Select $|\mathcal E|$ linearly independent active rows at $\chi^*$. Their
square matrix has determinant $\pm1$, and the corresponding right-hand sides are
integers. By Cramer's rule every coordinate of $\chi^*$ is an
integer, and the bounds $0\le\chi^*_e\le1$ make it $0$ or $1$.
Let $\mathcal R$ be the set of edges with $\chi^*_e=1$. The inequalities $\mathsf N\chi^*\ge\mathbf1$ say that every required vertex lies on an edge of $\mathcal R$, and
\[
 \sum_{e\in\mathcal R}c_e=\sum_ec_e\chi^*_e\le\sum_ec_e\chi^0_e\le\eta_0^{-1}\sum_em_ec_e .
\]
\end{proof}

\begin{lemma}[Leaf data and explicit interleaving maps]
\label{app:p5-leafmaps}
Suppose maps $F_0:L(T)\to L(G)$ and $B_0:L(G)\to L(T)$ satisfy, for
some $e\ge0$ and all source leaves $a,c$ and target leaves $b,d$,
\begin{align*}
 h_G(F_0(a))&\le h_T(a)+e,&
 h_T(B_0(b))&\le h_G(b)+e,\\
 V(F_0(a),F_0(c))&\le U(a,c)+e,&
 U(B_0(b),B_0(d))&\le V(b,d)+e,\\
 U(a,B_0(F_0(a)))&\le h_T(a)+2e,&
 V(b,F_0(B_0(b)))&\le h_G(b)+2e.
\end{align*}
Then $T,G$ admit an $e$-interleaving, even if their leaf sets are infinite.
For finite geometric trees, every finite leaf-covering relation $R$
of distortion $\rho(R)$ also gives a $\rho(R)$-interleaving, even when
the partners of leaves in $R$ are interior points.
\end{lemma}
\begin{proof}
Every point $x$ has a descendant leaf. Indeed, the descendants of $x$ form a closed subset of the compact set $\{h_T\le h_T(x)\}$, so $h_T$ attains its minimum on them at some point $a$; a strict descendant of $a$ would be a descendant of $x$ of smaller height, so $a$ is a leaf. Choose such a leaf $a\preceq x$ and define
\[
 F(x)=\anc_G(F_0(a),h_T(x)+e).
\]
The requested ancestor exists because, by the first height inequality, $h_G(F_0(a))\le h_T(a)+e\le h_T(x)+e$.
For another leaf $c\preceq x$,
$V(F_0(a),F_0(c))\le U(a,c)+e\le h_T(x)+e$, so the two candidates
are the same point by~\eqref{eq:p5-common-height}. This proves
well-definedness. For $y\in G$ choose $b\preceq y$ and define
$B(y)=\anc_T(B_0(b),h_G(y)+e)$. The second height and pair inequalities
prove existence and independence by the same explicit comparison:
$U(B_0(b),B_0(d))\le V(b,d)+e\le h_G(y)+e$ for $b,d\preceq y$.

For comparable points $x\preceq x'$, one may use the same leaf $a$
in the formula for $F$. Its two values are ancestors of $F_0(a)$
at ordered heights, so $F(x)\preceq F(x')$. The formula for $B$
gives $B(y)\preceq B(y')$ when $y\preceq y'$.
Both maps have height shift $e$ and hence are continuous by the
Lipschitz calculation in Section~\ref{subsec:p5-trees}.
To compute $BF(x)$, note that $F_0(a)\preceq F(x)$ is a leaf below $F(x)$ and that $h_G(F(x))=h_T(x)+e$, so the definition of $B$ gives $BF(x)=\anc_T(B_0(F_0(a)),h_T(x)+2e)$.
The source return inequality gives $U(a,B_0(F_0(a)))\le h_T(a)+2e\le h_T(x)+2e$, so by~\eqref{eq:p5-common-height} the points $a$ and $B_0(F_0(a))$ have the same ancestor at the height $h_T(x)+2e$. Since $a\preceq x$,
this ancestor is $\anc_T(a,h_T(x)+2e)=x^{\uparrow2e}$.
For $FB(y)$, use $B_0(b)$ and the target return inequality:
the value $\anc_G(F_0(B_0(b)),h_G(y)+2e)$ equals
$\anc_G(b,h_G(y)+2e)=y^{\uparrow2e}$.

For the assertion about a relation, write $\rho=\rho(R)$. For $x\in T$,
choose a leaf $a\preceq x$ and $(a,y_a)\in R$, and set
$F(x)=\anc_G(y_a,h_T(x)+\rho)$. The diagonal distortion gives
$h_G(y_a)\le h_T(a)+\rho$. For two choices $a,c\preceq x$,
\[
 V(y_a,y_c)\le U(a,c)+\rho\le h_T(x)+\rho.
\]
Thus $F$ exists and is independent of its choices.
Choose $(x_b,b)\in R$ for each target leaf $b$ and define
$B(y)=\anc_T(x_b,h_G(y)+\rho)$ for $b\preceq y$.
Here $h_T(x_b)\le h_G(b)+\rho$ and
$U(x_b,x_d)\le V(b,d)+\rho\le h_G(y)+\rho$, giving the corresponding
existence and independence. Ancestor preservation and continuity follow
as above.

For $BF(x)$ choose a target leaf $b\preceq y_a$. Since $(a,y_a),(x_b,b)$
belong to $R$,
\[
 U(a,x_b)\le V(y_a,b)+\rho
 =h_G(y_a)+\rho\le h_T(a)+2\rho\le h_T(x)+2\rho.
\]
The two ancestors at the final height agree, so $BF(x)=x^{\uparrow2\rho}$.
For $FB(y)$ choose a source leaf $a\preceq x_b$. Then
\[
 V(y_a,b)\le U(a,x_b)+\rho
 =h_T(x_b)+\rho\le h_G(b)+2\rho\le h_G(y)+2\rho,
\]
and $FB(y)=y^{\uparrow2\rho}$. The computations also apply when $\rho=0$.
\end{proof}

\subsection{Exact selection for Borel plans and the leaf comparison}
\label{app:p5-borel-proof}

Let $\pi$ be a Borel probability on $T\times G$ and let
$E_\varphi(\pi)<\infty$. Its loss profile is the Borel function
\[
 \mathfrak a_\pi(x,y)
 =\int_{T\times G}\varphi(|U(x,z)-V(y,w)|)\,d\pi(z,w).
\]
Tonelli's theorem gives
$\int\mathfrak a_\pi\,d\pi=E_\varphi(\pi)$.
The trees are separable: use finite $1/n$-nets in each compact core
and rational heights on the upper rays. Thus $T\times G$ has a countable
open base. The complement of $\supp\pi$ is a union of zero-measure basic
open sets, so it has measure zero.

\begin{lemma}[Selection with an exact profile budget]
\label{app:p5-selection}
Partition each tree into finitely many Borel sets and mark some parts
as required. Suppose every required part has marginal mass at least
$\eta_0>0$. There is a finite set $R\subseteq\supp\pi$ meeting every
required part in the corresponding coordinate and satisfying
\[
 \sum_{\xi\in R}\mathfrak a_\pi(\xi)\le E_\varphi(\pi)/\eta_0.
\]
\end{lemma}
\begin{proof}
For every product cell $Z$ of positive mass $m_Z=\pi(Z)$ define
$c_Z=m_Z^{-1}\int_Z\mathfrak a_\pi\,d\pi$. This number is finite
because its numerator is bounded by the total finite energy.
There exists $\xi_Z\in Z\cap\supp\pi$ with
$\mathfrak a_\pi(\xi_Z)\le c_Z$.
If not, the Borel sets
$Z\cap\supp\pi\cap\{\mathfrak a_\pi-c_Z\ge1/n\}$ would cover
$Z\cap\supp\pi$, a set of positive measure. At least one would have
positive measure, so $\int_Z(\mathfrak a_\pi-c_Z)\,d\pi>0$,
contrary to the definition of $c_Z$.

The cells of positive mass are the edges of a finite bipartite graph whose vertices are the parts of the two partitions. The cells at a part have total mass equal to the marginal
mass of that part, which is at least $\eta_0$ for a required part. Lemma~\ref{app:p5-cover}, with the masses $m_Z$ and the costs $c_Z$, supplies cells covering the required parts with
\[
 \sum_Zc_Z\le\eta_0^{-1}\sum_Zm_Zc_Z=\eta_0^{-1}\sum_Z\int_Z\mathfrak a_\pi\,d\pi
 =E_\varphi(\pi)/\eta_0,
\]
the last sum being over all cells of positive mass, whose union has full measure. Choose the corresponding $\xi_Z$.
They are distinct because their cells are disjoint. Their profiles
are bounded by the cell costs, giving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:p5-import-II} and its Borel version]
It suffices to prove the Borel version, with finite geometric trees and
leaf atoms of mass at least $\bar\eta>0$; atomic sample measures give the
finite version. If the energy is infinite, each positive leaf slice meets
$\supp\pi$. Select one point from each source and target leaf slice.
This gives a finite leaf-covering relation of finite distortion;
Lemma~\ref{app:p5-leafmaps} supplies its interleaving, and the energy
bound is automatic.

Assume finite energy. For $\xi=(x,y)$ and $\xi'=(z,w)$ put
$U_*=U(x,z)$ and $V_*=V(y,w)$. If $U_*\ge V_*$, choose a target leaf $b\preceq y$.
For every source point $a$, \eqref{app:p5-threepoint} gives
$\max\{U(x,a),U(z,a)\}\ge U_*$, whereas, by~\eqref{app:p5-descendant-lca},
$V(y,b)=h_G(y)\le V_*$ and $V(w,b)\le V(w,y)=V_*$.
Hence $|U(x,a)-V(y,b)|\ge U_*-V_*$ or $|U(z,a)-V(w,b)|\ge U_*-V_*$, and since $\varphi$ is nonnegative and nondecreasing,
\[
 \varphi\bigl(|U(x,a)-V(y,b)|\bigr)+\varphi\bigl(|U(z,a)-V(w,b)|\bigr)\ge\varphi(U_*-V_*)
 \qquad(a\in T).
\]
Integrating over the slice $T\times\{b\}$,
which has mass at least $\bar\eta$, and enlarging the domain of integration of the two nonnegative integrands to $T\times G$, gives
\[
 \bar\eta\,\varphi(U_*-V_*)\le
 \mathfrak a_\pi(x,y)+\mathfrak a_\pi(z,w).
\]
If $V_*\ge U_*$, take a source leaf $a\preceq x$. Now
$U(x,a)=h_T(x)\le U_*$ and $U(z,a)\le U(z,x)=U_*$, whereas for every target point $b$
one has $\max\{V(y,b),V(w,b)\}\ge V_*$.
Integration over $\{a\}\times G$ gives the same inequality with $\varphi(V_*-U_*)$ on the left.
Consequently
\begin{equation}
 \bar\eta\,\varphi(|U(x,z)-V(y,w)|)
 \le\mathfrak a_\pi(\xi)+\mathfrak a_\pi(\xi').
 \label{app:p5-pair-profile}
\end{equation}

For a repeated pair there is a stronger inequality:
\begin{equation}
 \bar\eta\,\varphi(|h_T(x)-h_G(y)|)\le\mathfrak a_\pi(x,y).
 \label{app:p5-diag-profile}
\end{equation}
If $h_T(x)\ge h_G(y)$, take $b\preceq y$ a leaf. On its target slice,
$U(x,a)\ge h_T(x)$ and $V(y,b)=h_G(y)$, so the single discrepancy
is at least $h_T(x)-h_G(y)$. If $h_G(y)\ge h_T(x)$, take a leaf
$a\preceq x$; on that source slice $U(x,a)=h_T(x)$ and
$V(y,b)\ge h_G(y)$. Both slices have mass at least $\bar\eta$,
proving~\eqref{app:p5-diag-profile}.

Partition each tree into its singleton leaves and the complement.
Apply Lemma~\ref{app:p5-selection} with the singleton parts required.
The resulting relation covers every leaf and has total profile at most
$E_\varphi(\pi)/\bar\eta$. For two distinct selected points,
their profiles are distinct summands of this nonnegative total; for one
selected point repeated, use~\eqref{app:p5-diag-profile} and count it once.
Thus, writing $\Delta$ for the discrepancy $|U(x,z)-V(y,w)|$ of two points $\xi=(x,y)$ and $\xi'=(z,w)$ of $R$, distinct or not, \eqref{app:p5-pair-profile} and~\eqref{app:p5-diag-profile} give
\[
 \bar\eta\,\varphi(\Delta)\le\sum_{\zeta\in R}\mathfrak a_\pi(\zeta)\le E_\varphi(\pi)/\bar\eta,
 \qquad\text{that is,}\qquad \bar\eta^2\varphi(\Delta)\le E_\varphi(\pi).
\]
The finite maximum $\rho(R)$ of these discrepancies is attained, so the same inequality holds
at $\rho(R)$, without any continuity assumption on $\varphi$.
Lemma~\ref{app:p5-leafmaps} gives $d_I(T,G)\le\rho(R)$, and since $\varphi$ is nondecreasing, $\bar\eta^2\varphi(d_I(T,G))\le\bar\eta^2\varphi(\rho(R))\le E_\varphi(\pi)$.
\end{proof}

\subsection{Erasure representatives and the sharp scale coefficient}
\label{app:p5-multiscale-proof}

We prove Theorem~\ref{thm:p5-import-III} directly on the original trees.
This is the construction of \cite[Section~6]{compIII}; estimating a
projection error and an erasure error separately would lose its unit
coefficient. Fix $s>0$ and write
\[
 L(T_s)=\{v_1,\ldots,v_{n_T}\},\quad
 L(G_s)=\{v'_1,\ldots,v'_{n_G}\},\quad
 u_i=h_T(v_i),\quad t_j=h_G(v'_j).
\]
The finiteness and the exact depth-$s$ property of these leaves were
proved in Section~\ref{subsec:p5-imported}.

For $x\in T$, let $P_Tx$ be the first ancestor of $x$ in $T_s$.
This point exists because $x^{\uparrow s}\in T_s$, and the first point
exists by closedness of $T_s$. Thus
\begin{equation}
 x\preceq P_Tx\preceq x^{\uparrow s}.
 \label{app:p5-projection}
\end{equation}
The map $P_T$ fixes every point of $T_s$, and it preserves ancestors. Indeed, let $x\preceq z$. The point $P_Tz$ is an ancestor of $z$, hence of $x$, and it belongs to $T_s$. The ancestors of $x$ are totally ordered and $P_Tx$ is the lowest of them in $T_s$, so $P_Tx\preceq P_Tz$.
If $x\preceq v_i$, then $P_Tx=v_i$: a first entrance strictly below
$v_i$ would contradict that $v_i$ is a leaf of $T_s$.
Define $P_G$ in the same way.

Choose a lowest descendant leaf $a_i\preceq v_i$ and $b_j\preceq v'_j$.
Compactness gives these minima, and minimality in the erased tree gives
\[
 h_T(a_i)=u_i-s,\qquad h_G(b_j)=t_j-s.
\]
For $x\in T$ let $\iota_T(x)$ be the smallest index $i$ with
$v_i\preceq P_Tx$; every point of the finite tree $T_s$ has a descendant
erased leaf, so it is defined. Define $\iota_G$ by the target indices.
For all $x,z$,
\begin{align}
 h_T(a_{\iota_T(x)})&\le h_T(x),&
 U(x,a_{\iota_T(x)})&\le h_T(x)+s,\label{app:p5-canonical-height}\\
 U(a_{\iota_T(x)},a_{\iota_T(z)})&\le U(x,z).
 \label{app:p5-canonical-pair}
\end{align}
For the first line put $i=\iota_T(x)$. Then
$u_i-s\le h_T(P_Tx)-s\le h_T(x)$, and both $x,a_i$ lie below
$P_Tx$, whose height is at most $h_T(x)+s$.
For the second line put $c=x\vee z$. If $c\in T_s$, both projections
lie below $c$, so their chosen leaves also do. If $c\notin T_s$,
no point between $x$ and $c$ or between $z$ and $c$ belongs to $T_s$,
because $T_s$ is ancestor closed. Hence $P_Tx=P_Tz=P_Tc$ and the
indices coincide. In that case the left side is
$h_T(a_{\iota_T(x)})\le h_T(x)\le h_T(c)$.
This proves both cases. On $G$ the corresponding statements are
\[
 h_G(b_{\iota_G(y)})\le h_G(y),\qquad
 V(y,b_{\iota_G(y)})\le h_G(y)+s,\qquad
 V(b_{\iota_G(y)},b_{\iota_G(w)})\le V(y,w).
\]
For $x\preceq v_i$ one has $P_Tx=v_i$, and the index is $\iota_T(x)=i$, because distinct leaves of $T_s$ are incomparable: of two comparable points of $T_s$ the upper one is not minimal. For distinct $i,k$ and
$x\preceq v_i$, $z\preceq v_k$,
\begin{equation}
 U(x,z)=U(v_i,v_k)=U(a_i,a_k).
 \label{app:p5-crossfiber}
\end{equation}
To prove the first equality, let $c$ be a common ancestor of $x$ and $z$. It is comparable with $v_i$, since both are ancestors of $x$. If $c$ were strictly below $v_i$, then $z\preceq c\prec v_i$, so $v_i$ and $v_k$ would both be ancestors of $z$ and therefore comparable, which is excluded. Hence $v_i\preceq c$, and in the same way $v_k\preceq c$. Conversely a common ancestor of $v_i$ and $v_k$ is a common ancestor of $x$ and $z$. The two pairs have the same common ancestors, hence the same least common ancestor. The second equality is the first one applied to $a_i\preceq v_i$ and $a_k\preceq v_k$. For distinct target indices $j,\ell$ and $y\preceq v'_j$, $w\preceq v'_\ell$ the same proof gives $V(y,w)=V(v'_j,v'_\ell)=V(b_j,b_\ell)$.

\begin{proof}[Proof of Theorem~\ref{thm:p5-import-III}]
Put $\eta_s=\eta_{\bar\mu,\bar\nu}(s)$ and $E=E_\varphi(\pi)$.
If $\eta_s=0$, the left side is zero because $\varphi$ is finite-valued
and $d_I$ is finite. If $E=\infty$, the assertion is immediate.
Hence assume $\eta_s>0$ and $E<\infty$.

\emph{Step 1: select finitely many pairs.}
Partition $T$ by the disjoint descendant fibers $T_{\preceq v_i}$
and their complement, and use the corresponding target partition.
Lemma~\ref{app:p5-selection} gives a finite $R\subseteq\supp\pi$ meeting
all fibers with
\[
 \Sigma_R=\sum_{\xi\in R}\mathfrak a_\pi(\xi)\le E/\eta_s.
\]
For each source index choose $\xi_i=(x_i,y_i)\in R$ with
$x_i\preceq v_i$; for each target index choose
$\zeta_j=(x'_j,y'_j)\in R$ with $y'_j\preceq v'_j$.
Different source indices give different $\xi_i$, and different target
indices give different $\zeta_j$, because the fibers are disjoint.
A source and a target choice can coincide. Define index maps and heights
\[
 \mathfrak f(i)=\iota_G(y_i),\quad
 \mathfrak b(j)=\iota_T(x'_j),\quad
 \widehat t_i=h_G(P_Gy_i),\quad
 \widehat u_j=h_T(P_Tx'_j).
\]
In particular $\widehat t_i\le h_G(y_i)+s$ and
$\widehat u_j\le h_T(x'_j)+s$.

\emph{Step 2: the pair-profile estimate.}
For arbitrary $\xi=(x,y),\zeta=(z,w)$ put
$U_*=U(x,z)$ and $V_*=V(y,w)$.
Suppose $U_*\ge V_*$, and choose $v'_j\preceq P_Gy$.
For every $\bar y\preceq v'_j$,
\[
 V(y,\bar y)\le h_G(P_Gy)\le h_G(y)+s\le V_*+s,
\]
and \eqref{app:p5-threepoint} implies
$V(w,\bar y)\le\max\{V(w,y),V(y,\bar y)\}\le V_*+s$.
For each $\bar x$ at least one of
$U(x,\bar x),U(z,\bar x)$ is at least $U_*$.
The sum of the two nonnegative losses against $(\bar x,\bar y)$
is therefore at least $\varphi((U_*-V_*-s)_+)$.
Integrate over $T\times G_{\preceq v'_j}$, of mass at least $\eta_s$.
If $V_*\ge U_*$, choose $v_i\preceq P_Tx$.
For $\bar x\preceq v_i$ both $U(x,\bar x),U(z,\bar x)$ are at most
$U_*+s$, while at least one of $V(y,\bar y),V(w,\bar y)$
is at least $V_*$. Integrating over
$T_{\preceq v_i}\times G$ gives the other sign. Thus
\begin{equation}
 \eta_s\varphi((|U(x,z)-V(y,w)|-s)_+)
 \le\mathfrak a_\pi(\xi)+\mathfrak a_\pi(\zeta).
 \label{app:p5-scale-pair}
\end{equation}

\emph{Step 3: height and return estimates.}
For $\bar x\preceq v_i$, the source LCA $U(x_i,\bar x)$ is at most
$u_i$, while $V(y_i,\bar y)\ge h_G(y_i)$ for every $\bar y$.
Integration over the source fiber proves
\[
 \eta_s\varphi((h_G(y_i)-u_i)_+)\le\mathfrak a_\pi(\xi_i).
\]
For $\bar y\preceq v'_j$, $V(y'_j,\bar y)\le t_j$, while
$U(x'_j,\bar x)\ge h_T(x'_j)$ for every $\bar x$.
The target-fiber integral gives
$\eta_s\varphi((h_T(x'_j)-t_j)_+)\le\mathfrak a_\pi(\zeta_j)$.

Let $j=\mathfrak f(i)$. The points $y_i,y'_j$ and all
$\bar y\preceq v'_j$ lie below $P_Gy_i$, so both target LCAs against
$\bar y$ are at most $\widehat t_i$.
For every $\bar x$,
$\max\{U(x_i,\bar x),U(x'_j,\bar x)\}\ge U(x_i,x'_j)$.
If $\xi_i\ne\zeta_j$, integrate their two losses over this target
fiber. If $\xi_i=\zeta_j$, then $x_i=x'_j$ and
$U(x_i,\bar x)\ge h_T(x_i)=U(x_i,x'_j)$, so a single loss suffices.
Consequently
\[
 \eta_s\varphi((U(x_i,x'_j)-\widehat t_i)_+)
 \le
 \begin{cases}
 \mathfrak a_\pi(\xi_i)+\mathfrak a_\pi(\zeta_j),&\xi_i\ne\zeta_j,\\
 \mathfrak a_\pi(\xi_i),&\xi_i=\zeta_j.
 \end{cases}
\]
For $i=\mathfrak b(j)$, the point $x'_j$ and the points
$x_i,\bar x\preceq v_i$ all lie below $P_Tx'_j$, since
$v_i\preceq P_Tx'_j$. Thus both source LCAs are at most $\widehat u_j$.
At least one of $V(y'_j,\bar y),V(y_i,\bar y)$ is at least $V(y'_j,y_i)$.
Integration over the source fiber gives
\[
 \eta_s\varphi((V(y'_j,y_i)-\widehat u_j)_+)
 \le
 \begin{cases}
 \mathfrak a_\pi(\zeta_j)+\mathfrak a_\pi(\xi_i),&\zeta_j\ne\xi_i,\\
 \mathfrak a_\pi(\zeta_j),&\zeta_j=\xi_i,
 \end{cases}
\]
where the coincident case uses
$V(y'_j,\bar y)\ge h_G(y'_j)=V(y'_j,y_i)$.

\emph{Step 4: an attained finite certificate.}
Let $\rho_s$ be the maximum of zero and the following finite list:
\[
\begin{gathered}
 (|U(x,z)-V(y,w)|-s)_+\quad
   (\xi=(x,y),\zeta=(z,w)\in R,\ \xi\ne\zeta),\\
 (h_G(y_i)-u_i)_+,\qquad (h_T(x'_j)-t_j)_+,\\
 (U(x_i,x'_{\mathfrak f(i)})-\widehat t_i)_+,\qquad
 (V(y'_j,y_{\mathfrak b(j)})-\widehat u_j)_+.
\end{gathered}
\]
Every number in the list has loss times $\eta_s$ at most $\Sigma_R$,
by Steps~2--3: distinct profiles are counted once each, and a repeated
profile is counted once by the special return estimates.
The maximum is attained, so
\begin{equation}
 \eta_s^2\varphi(\rho_s)\le\eta_s\Sigma_R\le E.
 \label{app:p5-certificate-budget}
\end{equation}
If the maximum is zero, the conclusion uses $\varphi(0)=0$.
No inversion or continuity of $\varphi$ has entered.

\emph{Step 5: verify all leaf-map inequalities.}
Set $e=s+\rho_s$, and for original leaves define
\[
 F_0(a)=b_{\mathfrak f(\iota_T(a))},\qquad
 B_0(b)=a_{\mathfrak b(\iota_G(b))}.
\]
Put $i=\iota_T(a)$. The canonical height and the certificate give
\[
 h_G(F_0(a))\le h_G(y_i)\le u_i+\rho_s
 =h_T(a_i)+s+\rho_s\le h_T(a)+e.
\]
For $j=\iota_G(b)$, the target calculation is
$h_T(B_0(b))\le h_T(x'_j)\le t_j+\rho_s
=h_G(b_j)+e\le h_G(b)+e$.

For two source leaves $a,c$ with the same index, their images are equal
and the height bound just proved gives
$V(F_0(a),F_0(c))\le h_T(a)+e\le U(a,c)+e$.
For different indices $i,k$, use their distinct selected pairs:
\[
 V(F_0(a),F_0(c))
 \le V(y_i,y_k)\le U(x_i,x_k)+s+\rho_s
 =U(a_i,a_k)+e\le U(a,c)+e.
\]
Here the equality is~\eqref{app:p5-crossfiber}, and the last inequality
is~\eqref{app:p5-canonical-pair}.
For target leaves $b,d$ with different indices $j,\ell$,
\[
 U(B_0(b),B_0(d))
 \le U(x'_j,x'_\ell)\le V(y'_j,y'_\ell)+s+\rho_s
 =V(b_j,b_\ell)+e\le V(b,d)+e.
\]
For equal target indices the already proved height bound gives the
same assertion.

For the source return let $i=\iota_T(a)$, $j=\mathfrak f(i)$,
$k=\mathfrak b(j)$. Since $\iota_G(b_j)=j$,
$B_0(F_0(a))=a_k$. By~\eqref{app:p5-threepoint},
$U(a,a_k)\le\max\{U(a,a_i),U(a_i,a_k)\}$.
Its first term is at most $h_T(a)+s$.
For the second, since $\iota_T(x_i)=i$,
\[
\begin{aligned}
 U(a_i,a_k)&\le U(x_i,x'_j)
 \le\widehat t_i+\rho_s
 \le h_G(y_i)+s+\rho_s\\
 &\le u_i+s+2\rho_s
 \le h_T(a)+2s+2\rho_s=h_T(a)+2e.
\end{aligned}
\]
The last inequality uses $u_i\le h_T(P_Ta)\le h_T(a)+s$.
Both terms of the maximum are at most $h_T(a)+2e$.
For the target return put $j=\iota_G(b)$, $i=\mathfrak b(j)$,
$\ell=\mathfrak f(i)$. Then $F_0(B_0(b))=b_\ell$ and
$V(b,b_\ell)\le\max\{V(b,b_j),V(b_j,b_\ell)\}$.
The first term is at most $h_G(b)+s$, and
\[
\begin{aligned}
 V(b_j,b_\ell)&\le V(y'_j,y_i)
 \le\widehat u_j+\rho_s
 \le h_T(x'_j)+s+\rho_s\\
 &\le t_j+s+2\rho_s
 \le h_G(b)+2s+2\rho_s=h_G(b)+2e.
\end{aligned}
\]
Thus all six inequalities of Lemma~\ref{app:p5-leafmaps} hold.

\emph{Step 6: conclude.}
That lemma constructs an $e$-interleaving, so
$(d_I(T,G)-s)_+\le\rho_s$.
Monotonicity and~\eqref{app:p5-certificate-budget} give
$\eta_s^2\varphi((d_I(T,G)-s)_+)\le E$, as claimed.
All selections are finite, all means are exact, and the only maximum
used in the loss estimate is attained. This proves the theorem for
arbitrary Borel probabilities, unbounded measure support, and
discontinuous monotone losses with their stated conventions.
\end{proof}


\begin{thebibliography}{99}

\bibitem{li2025}
M.~Li, X.~Yan, L.~Yan, T.~Needham, and B.~Wang,
\emph{Flexible and probabilistic topology tracking with partial optimal transport},
IEEE Trans. Vis. Comput. Graph. \textbf{31} (2025), no.~10, 7951--7969.
\doi{10.1109/TVCG.2025.3561300}. Preprint version \arxiv{2302.02895v4}.

\bibitem{vayer2020}
T.~Vayer, L.~Chapel, R.~Flamary, R.~Tavenard, and N.~Courty, \emph{Fused Gromov--Wasserstein distance for structured objects}, Algorithms \textbf{13} (2020), no.~9, Art.~212. \doi{10.3390/a13090212}.

\bibitem{chapel2020}
L.~Chapel, M.~Z. Alaya, and G.~Gasso, \emph{Partial optimal transport with applications on positive-unlabeled learning}, Advances in Neural Information Processing Systems~33 (NeurIPS 2020), Curran Associates, 2020, pp.~2903--2913. Preprint version \arxiv{2002.08276v2}. \doi{10.48550/arXiv.2002.08276}.

\bibitem{chhoa2026}
J.~Chhoa, M.~Ivanitskiy, F.~Jiang, S.~Li, D.~McBride, T.~Needham, and K.~O'Hare,
\emph{Metric properties of partial and robust Gromov--Wasserstein distances},
Anal. Geom. Metr. Spaces \textbf{14} (2026), no.~1, Art.~20250041.
\doi{10.1515/agms-2025-0041}. Preprint version \arxiv{2411.02198v2}.

\bibitem{baiFused2025}
Y.~Bai, S.~Wang, H.~Tran, H.~Du, J.~Wang, and S.~Kolouri,
\emph{Fused partial Gromov--Wasserstein for structured objects},
preprint, 2025. \arxiv{2502.09934v2}. \doi{10.48550/arXiv.2502.09934}.

\bibitem{compII}
S.~Pineda Montoya,
\emph{Sharp interleaving bounds and concave transport for finite merge trees},
Hexagon preprint hexagon:2612.00893v1, 2026.
\url{https://hexagonmath.org/2612.00893v1}.

\bibitem{compIII}
S.~Pineda Montoya,
\emph{Inverse stability of Gromov--Wasserstein for measured merge trees: exact moduli from descendant mass},
Hexagon preprint hexagon:2612.00904v1, 2026.
\url{https://hexagonmath.org/2612.00904v1}.

\bibitem{pegoraroSecchi2026}
M.~Pegoraro and P.~Secchi, \emph{Functional data representation with merge trees}, J. Comput. Graph. Statist. \textbf{35} (2026), no.~4, 1989--2005. \doi{10.1080/10618600.2026.2654769}. Preprint version \arxiv{2108.13147v7}.

\bibitem{curry2022}
J.~Curry, H.~Hang, W.~Mio, T.~Needham, and O.~B. Okutan, \emph{Decorated merge trees for persistent topology}, J. Appl. Comput. Topol. \textbf{6} (2022), no.~3, 371--428. \doi{10.1007/s41468-022-00089-3}. Preprint version \arxiv{2103.15804v5}.

\bibitem{memoli2011}
F.~M\'emoli, \emph{Gromov--Wasserstein distances and the metric approach to object matching}, Found. Comput. Math. \textbf{11} (2011), no.~4, 417--487. \doi{10.1007/s10208-011-9093-5}.

\bibitem{chowdhury2019}
S.~Chowdhury and F.~M\'emoli, \emph{The Gromov--Wasserstein distance between networks and stable network invariants}, Inf. Inference \textbf{8} (2019), no.~4, 757--787. \doi{10.1093/imaiai/iaz026}.

\bibitem{pinedaLeaf2026}
S.~Pineda Montoya, E.~Gallego Gonz\'alez, J.~Porras Barrera, and J.~H.~R\'ua Mu\~noz,
\emph{Sharp Leaf Bounds and Intrinsic Distances for Merge Trees}, preprint, 2026. \arxiv{2612.05838v1}. \doi{10.48550/arXiv.2612.05838}.

\bibitem{sea2026}
T.~Beurskens, E.~T. G{\ae}de, T.~Ophelders, W.~Sonke, B.~Speckmann, and K.~Verbeek, \emph{A practical algorithm for (geometry-aware) interleavings between merge trees}, 24th International Symposium on Experimental Algorithms (SEA 2026), LIPIcs, vol.~371, Schloss Dagstuhl--Leibniz-Zentrum f\"ur Informatik, 2026, pp.~6:1--6:18. \doi{10.4230/LIPIcs.SEA.2026.6}.

\bibitem{bauerLesnick2015}
U.~Bauer and M.~Lesnick, \emph{Induced matchings and the algebraic stability of persistence barcodes}, J. Comput. Geom. \textbf{6} (2015), no.~2, 162--191. \doi{10.20382/jocg.v6i2a9}.

\bibitem{codeV}
S.~Pineda Montoya, \emph{Code for ``Partial and fused Gromov--Wasserstein distances between merge trees: sharp interleaving bounds and blind spots''}, version~1.0.0, Zenodo, 2026. \doi{10.5281/zenodo.25034169}.

\bibitem{frankWolfe1956}
M.~Frank and P.~Wolfe, \emph{An algorithm for quadratic programming}, Naval Res. Logist. Quart. \textbf{3} (1956), no.~1--2, 95--110. \doi{10.1002/nav.3800030109}.

\bibitem{huangfuHall2018}
Q.~Huangfu and J.~A.~J. Hall, \emph{Parallelizing the dual revised simplex method}, Math. Program. Comput. \textbf{10} (2018), no.~1, 119--142. \doi{10.1007/s12532-017-0130-5}.

\end{thebibliography}
\end{document}